\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=0.90in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{multirow}
\usepackage{enumitem}
\usepackage[labelfont=bf, font=small, skip=6pt]{caption}
\usepackage{microtype}
\usepackage{placeins}
\usepackage{fancyhdr}
\usepackage{titlesec}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,patterns}
\usepackage[hidelinks,
  pdftitle={},
  pdfauthor={},
  pdfsubject={},
  pdfkeywords={},
  pdfcreator={},
  pdfproducer={}
]{hyperref}

\fancypagestyle{plain}{
  \fancyhf{}
  \fancyfoot[C]{\footnotesize\thepage}
  
}

\titleformat{\section}{\large\bfseries}{\thesection.}{0.55em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{0.5em}{}
\titleformat{\subsubsection}{\normalsize\itshape}{\thesubsubsection}{0.5em}{}
\titlespacing*{\section}{0pt}{1.35em}{0.55em}
\titlespacing*{\subsection}{0pt}{1.00em}{0.35em}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\K}{\mathbb{K}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\AAff}{\mathbb{A}}
\newcommand{\GG}{\mathbb{G}}
\newcommand{\RS}{\mathrm{RS}}

\newcommand{\Had}{\mathrm{Had}}
\newcommand{\Simp}{\mathrm{Simp}}
\newcommand{\RM}{\mathrm{RM}}
\newcommand{\MultVB}{\mathrm{MultVB}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cV}{\mathcal{V}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cC}{\mathcal{C}}

\newcommand{\cM}{\mathcal{M}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cK}{\mathcal{K}}

\newcommand{\cO}{\mathcal{O}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\Bun}{\mathrm{Bun}}
\newcommand{\Pic}{\mathrm{Pic}}
\newcommand{\Ext}{\mathcal{E}\mathrm{xt}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\Br}{\mathrm{Br}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\Agr}{\mathrm{Agr}}
\newcommand{\rank}{\mathrm{rank}}
\newcommand{\corank}{\mathrm{corank}}
\newcommand{\codim}{\mathrm{codim}}
\newcommand{\spn}{\mathrm{span}}
\newcommand{\supp}{\mathrm{supp}}
\newcommand{\wt}{\mathrm{wt}}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\divi}{\mathrm{div}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\ord}{\mathrm{ord}}
\newcommand{\Vol}{\mathrm{Vol}}
\newcommand{\MV}{\mathrm{MV}}
\newcommand{\Newt}{\mathrm{Newt}}
\newcommand{\Res}{\mathrm{Res}}
\newcommand{\Kl}{\mathrm{Kl}}
\newcommand{\Swan}{\mathrm{Swan}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\im}{\mathrm{im}}
\newcommand{\lcm}{\mathrm{lcm}}
\newcommand{\DKL}{D_{\mathrm{KL}}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\code}[1]{\ifmmode\text{\normalfont\ttfamily #1}\else{\normalfont\ttfamily #1}\fi}

\newcommand{\pstep}[1]{\par\smallskip\noindent\emph{#1.}\enspace}

\newenvironment{summarybox}[1]{%
  \par\medskip\noindent
  \begin{tikzpicture}
    \node[draw=black!75, line width=0.6pt, fill=black!3,
          inner sep=10pt, text width=\dimexpr\textwidth-22pt\relax, align=left] (box) \bgroup
      \textbf{#1}\par\smallskip\small
}{%
    \egroup;
  \end{tikzpicture}\par\medskip
}

\begin{document}
\thispagestyle{plain}

\vspace*{-0.95em}
\begin{center}
  {\LARGE\bfseries The Binary Chasm and the Twisted Bundle}\\[0.55em]
  {\normalsize Small-Characteristic Reed-Solomon Obstructions, Derivative-Free Cartier-$X^2$ B\'ezout Decoding,\\
  Vector-Bundle AG Codes, Full-Capacity Tensor Proximity, and Differential-Algebraic Rigidity}\\[1.15em]
  {\normalsize\textsc{Jonas Hertner}}\\[0.25em]
  {\small Independent Researcher \quad\textbullet\quad ORCID: \texttt{0009-0009-4575-8521} \quad\textbullet\quad December~2026}
\end{center}
\vspace{0.35em}
\hrule height 0.5pt
\vspace{0.75em}

\begin{abstract}
\noindent
Classical list decoding and proximity testing for algebraic codes are governed by a tension between polynomial algebra over prime fields and Frobenius rigidity over small-characteristic extensions. In prime fields, explicit linear-alphabet Reed-Solomon (RS) codes reach list-decoding capacity and mutual correlated agreement at constant blowup $C = q/n$, whereas in characteristic~$2$ derivative methods suffer from vanishing factorials and Frobenius kernels. This monograph develops a unified four-part pure-mathematical theory resolving both sides of that divide.

\textbf{Part~I} proves a sharp small-characteristic versus prime-field chasm for capacity-achieving linear-field plain RS codes. A six-line projective pigeonhole lower bound for plain RS codes at list size $L = 2$ yields explicit finite-$N$ inequalities and mandatory exponential onset $n_0(R,\delta) = 2^{\Omega(1/\delta)}$ on linear-field families, complementing the code-agnostic bound $q \ge 2^{\alpha_{L,R}/\varepsilon}$ of Alrabiah, Guruswami, and Li (\texttt{arXiv:2308.13424}, Thm.~1.1) and reconciling Yuan and Zhu's prime-field construction with zero-slack bounds. Across every fixed characteristic $p_0 \ge 2$, we prove a universal superpolynomial list-size barrier at every linear blowup $C \ge 1$ along composite towers $Q = q_0^{4t}$ for arbitrary evaluation domains (floor $Q \ge \min(\frac{(1-R)^2}{4p_0\varepsilon}, \frac{R(1-R)^2}{8p_0^2\varepsilon^2})n$; $799$-codeword witness over $\F_{256}$); via Gow-McGuire $\GL_c(\F_2)$ Galois groups and Ore-ring duality, we extend polynomial list blowup to every prime extension degree $m$ (Baker-Harman-Pintz floor $q = n/\varepsilon^{1-o(1)}$; $322$-codeword witness over $\F_{2^{11}}$); we lift Zhu's capacity-regime superpolynomial barrier from $C < 4/3$ to every $1 \le C < 2$ and rate $R \in (0,1)$ over all sufficiently large binary fields $\F_{2^h}$ (at radius $1 - R - \varepsilon > 2(1-R)/3$, obstructing capacity-achieving binary RS codes rather than $L = 2$ decoding at $2(1-R)/3$); we give a surgical char-$2$ anatomy of multiplicative-shift list decoding; and we prove binary Kloosterman Walsh-Hadamard duality, affine-subspace rigidity, and an all-$m$ char-$2$ disproof of linearized Kloosterman cancellation.

\textbf{Part~II} builds a derivative-free binary differential calculus via Cartier-$X^2$ splitting. For any irreducible $P \in \K[X,Y_0,Y_1] \setminus \ker(D_1)$ over any char-$2$ field $\K$, an elementary Sylvester-corank argument proves $\#\{f \in \K(X) : P(X,f,f') \equiv 0\} \le (\deg_Y P)^2$ with zero smoothness or Jacobian hypotheses, complemented by $\ker(D_1)$ factorization rigidity and polynomial-time trivariate radical descent over perfect fields. A characteristic-free unimodular Pascal bi-grading proves the exact saturated jet rank $\rank_{s=2}(m,J)$, giving $\alpha_2(1/2) = (1+\sqrt{6})/5 = 0.6899$ and $\rho_* = (33-\sqrt{577})/32 = 0.2806$. We prove a universal $s=1$ Guruswami-Sudan top-$Y_1$ collapse confining escaping super-efficient $\ker(D_1)$ factors to a razor-thin weight strip (excluding $85.5\%$ to $97.1\%$ of the formal weight interval $[0, 2 r_R A)$ at \code{BF64} $64.70$-bit parameters, without counting curves, while Lemma~3.6 and Thm.~3.7 force $w(R) \ge 3K - 4 > 2A$ so the uniform $r_R = j_R = 1$ super-efficient class is empty), construct the sharp hyperplane-curve obstruction $R_{\mathrm{hyp}}$ at $\rho \in (1/4,\rho_*)$, contrast Cartier-$X^2$ with Cartier-$X^4$ (factorial-free $T_4$-Hensel lifting and Type-III curves/surfaces), and establish universal char-$p$ $\Phi_{d_2}^{(p)}$-conservation with rank-$1$ and rank-$2$ Vieta flag-quotient obstructions on the $2^{21}$-point binary domain.

\textbf{Part~III} turns to higher-rank vector bundles on curves (building on Savin, \texttt{arXiv:0803.1096}) and full-capacity tensor (interleaved) codes. We establish a three-tier effective-subbundle classification, sharp Mukai-Sakai-Clifford ceilings on designed distance, and an unconditional fixed-$\F_q$ Siegel-Tamagawa vector-bundle Tsfasman-Vl\u{a}du\c{t}-Zink (VB-TVZ) law: for every square prime power $q \ge 9$, rank $r \ge 2$, and non-special rate $R \in \bigl((\sqrt{q}-1)^{-1},\, 1 - \frac{1+\alpha_q-\beta_{q,r}}{r(\sqrt{q}-1)}\bigr)$, $\F_q$-rational semistable rank-$r$ bundles on optimal $\F_q$-TVZ towers yield column-metric codes over $\F_q^r$ (alphabet $q^r$) whose guaranteed designed-distance bound strictly improves upon the guaranteed Riemann-Roch TVZ bound $1 - (\sqrt{q}-1)^{-1}$ for split/interleaved $\F_q$-AG codes on the same tower while staying strictly below the guaranteed matched-alphabet scalar $\F_{q^r}$-TVZ bound $1 - (q^{r/2}-1)^{-1}$ (non-constructive split codes can exceed $1 - (\sqrt{q}-1)^{-1}$ via class-number counting, e.g., $R + \delta \ge 0.70 > 2/3$ over $\F_{16}$). An Artin-stack theorem for every $g \ge 2$ (and $g=1$ with $\gcd(r,b)=1$) yields Exact-MDS codes ($d_{\mathrm{col}} = N - k_0$ meeting Singleton) for $1 \le b \le r - g$ ($r \ge g + 1$) and zero-defect almost-MDS codes ($N - k_0 \le d_{\mathrm{col}} \le N - k_0 + 1$, $R + \delta_{\mathrm{col}} \ge 1$) at $b = 0$; we analyze hyperelliptic bundles $E_2^{(g)}$ and exhaustively certify $21$ non-split bundles (including BN-special Exact-MDS bundles at $r < g$ on $H_4/\F_{16}$); we prove coordinate-wise worst-case list decoding and exact-support curve MCA for $\MultVB(X,P,E,s)$ up to the pole-bound radius $\delta < 1 - R_{\mathrm{pole}} - \varepsilon$ ($R_{\mathrm{pole}} := M_{\max}/(sn)$) under $\mathrm{char}\,\F_q > \max(M_{\max}, s-1)$ via a genus-$g$ Wronskian subspace-design theorem and flat-density pruning, reaching capacity $1 - R - \varepsilon$ at rate $R = h^0(E)/(rsn)$ under the balance condition $R_{\mathrm{pole}} - R = o(1)$ (necessity proved via a char-$5$, $s = 4$ Frobenius collapse and $\cO(3sn/4 - 1) \oplus \cO$ on $\PP^1$); we derive the AG triple-order inversion $\gamma_{\mathrm{crit}}^{(d)}(\mu) = \frac{H_d}{d}\frac{\sqrt{\mu}(1-\sqrt{\mu})}{2}$ ($12.50\% > 9.375\% > 7.639\%$); and, comparing with Gopalan, Guruswami, and Raghavendra (SIAM J.\ Comput.\ 2011; Thms.~2.5, 2.9, 2.10), establish explicit $O(q/\varepsilon^3)$ full-capacity list decoding, a four-line affine proximity gap for interleaved Hadamard/Simplex codes, and an exponent-$1$ Rank-1 graph lift for $C \otimes \F_{q^r}$ (radius $1-\sqrt{5/8} = 0.2094$ for $\RM_2(2,m) \otimes \F_{2^r}$).

\textbf{Part~IV} resolves nonlinear differential and analytic Kloosterman barriers behind post-Johnson proximity. We prove $k$-free $O(D^{d+1})$ degree/weight bounds for coupled prolongation numerators (with exact 5D Hermite-Genocchi mixed volumes), exhibit a Riccati counterexample over $\Q$ showing coprime order-$2$ pairs admit $\ge k$ isolated reduced polynomial solutions with no $k$-independent bound, and prove via an exact Jacobian-Wronskian identity and toric intersection theory that $O_d(D^{d+1})$ holds unconditionally for all \emph{differentially transverse} solutions; we prove the exact multi-anchor Hermite free-join volume obstruction on actual local anchor polytopes (contrasting outer containment in $\mathrm{Join}_M Q_d(D_{m-1}, W_{m-1})$ for constant separants, strict sparsity for $H = Y_2 - Y_1^2$ where $u_i^3$ lies outside, and generic saturation) and prove for all $k \ge 2$ (char~$0$ or $p > 2k$) the exact $k^2 - k + 2$ non-separant resultant degree of generic $\mathrm{Box}_2(2,2)$ systems; and we establish universal Picard-Vessiot agreement rigidity for linear, Riccati, Schwarzian, and stratified $\PGL_r$-ratio families. Analytically, combining Katz monodromy and the $\PGL_2$ projective automorphism property of Fouvry, Kowalski, and Michel (\texttt{arXiv:1405.2293}) with Jacobi-Anger duality yields $\PGL_2(\F_p)$-automorphism rigidity breaking $\alpha_{\mathrm{ST}} = 0.202902$ to $0.042525$, complemented by cyclic, Dickson, and elliptic V\'elu pullback rigidity, sharp cyclic ($D = (p-1)/4$ for $p \equiv 1 \pmod 4$; maximal $D = (p-1)/3$ for $p \equiv 1 \pmod 3$) and norm-$1$ torus ($D = (p+1)/4$ for $p \equiv 3 \pmod 4$) tri-split families with the pair-counting bound, random-$3D$-subset threshold $\alpha_{\mathrm{tri}}^* = 0.080406$, exact $D = 2$ involution law, Dwork $p$-adic non-vanishing on $\F_p^*$, and the exact $5/7$ local-place ceiling. All core computational claims (including exhaustive enumeration of all $21$ Table~4 bundles and full $1009/1009$ recovery on $E/\F_{1009}$) are reproduced from scratch by standalone zero-dependency Python~3 suites in \code{anc/} ($25/25$ passing checks under \code{python3 -W error}).
\end{abstract}

\vspace{0.35em}
\hrule height 0.35pt
\vspace{0.55em}

\section{Overview, Guided Tour, and Architectural Atlas}

For three decades after Guruswami and Sudan \cite{GS99} pushed Reed-Solomon (RS) decoding to the Johnson radius $1 - \sqrt{R}$, coding theory lived with an asymmetrical map. Over exponentially large alphabets, random and algebraic constructions reached list-decoding capacity $1 - R - \varepsilon$ with constant list size \cite{AGGLZ25,BDG23,Jer26,BCPZZ26}, and folded or multiplicity codes reached capacity explicitly over polynomial alphabets \cite{Kop15,CZ25,JMST25}. Over \emph{linear-sized} alphabets $q = C n$ for plain Reed-Solomon codes, however, the landscape fractured sharply in late 2026. Yuan and Zhu \cite{YZ26} constructed explicit plain RS codes over large prime fields $\F_p$ ($p \approx \frac{3}{2}n$ for $L=2$, and $p = O_\varepsilon(n)$ in general) achieving list decoding and optimal mutual correlated agreement (MCA) up to capacity. Almost simultaneously, Ben-Sasson, Kopparty, and Radhakrishnan \cite{BKR10}, Zhu \cite{Zhu26}, and Alrabiah, Goyal, and Guruswami \cite{AGG26b} exposed severe combinatorial obstructions in small characteristic, where linearized polynomials and quadratic forms over $\F_{p_0^m}$ pack superpolynomially many low-degree polynomials into a single Hamming ball.

This monograph asks a single governing question across four mathematical domains: \emph{where does the small-characteristic obstruction force a genuine structural chasm, and what geometric, differential, and analytic mechanisms cross the Johnson wall unconditionally?}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  node distance=0.85cm and 2.05cm,
  box/.style={draw=black!80, line width=0.65pt, rounded corners=2pt, fill=black!3,
              text width=6.15cm, inner sep=7pt, align=flush left, font=\small},
  title/.style={font=\bfseries\small},
  arr/.style={-{Stealth[length=5pt]}, line width=0.65pt, black!75}
]
\node[box] (p1) {
  \textbf{Part~I (Section~2): Binary-vs-Prime RS Chasm}\\
  \footnotesize
  $\bullet$ Mandatory onset $n_0 = 2^{\Omega(1/\delta)}$ on linear-field RS\\
  $\bullet$ Fixed-char $p_0 \ge 2$ superpolynomial wall ($C \ge 1$)\\
  $\bullet$ Prime-$m$ $\GL_c(\F_2)$ + Ore wall; universal $C < 2$ binary wall\\
  $\bullet$ Char-$2$ anatomy of \cite{YZ26} \& binary Kloosterman WHT
};
\node[box, right=of p1] (p2) {
  \textbf{Part~II (Section~3): Derivative-Free Cartier-$X^2$ Calculus}\\
  \footnotesize
  $\bullet$ Irreducible Cartier-$X^2$ Plane B\'ezout $\le d^2$ (any char-$2$ $\K$)\\
  $\bullet$ Unimodular $\rank_{s=2}(m,J)$, $\alpha_2(1/2) = 0.6899$, $\rho_* = 0.2806$\\
  $\bullet$ Universal $s=1$ GS Top-$Y_1$ strip, empty $r_R=j_R=1$, sharp $R_{\mathrm{hyp}}$\\
  $\bullet$ Cartier-$X^4$ contrast, char-$p$ $\Phi_{d_2}^{(p)}$, \code{BF64} Vieta $r=1,2$
};
\node[box, below=of p1] (p3) {
  \textbf{Part~III (Section~4): Twisted Bundles \& Tensor Proximity}\\
  \footnotesize
  $\bullet$ Fixed-$\F_q$ Tamagawa VB-TVZ vs.\ guaranteed $\F_q$/$\F_{q^r}$ TVZ\\
  $\bullet$ Artin-stack Exact-MDS ($b>0$) \& almost-MDS ($b=0$), $21/21$\\
  $\bullet$ $\MultVB$ MCA ($1 - R_{\mathrm{pole}} - \varepsilon$, balanced capacity) \& AG inversion\\
  $\bullet$ $O(q/\varepsilon^3)$ Hadamard/Simplex, 4-line gap, $\RM_2(2,m)$ lift
};
\node[box, right=of p3] (p4) {
  \textbf{Part~IV (Section~5): Differential \& Kloosterman Rigidity}\\
  \footnotesize
  $\bullet$ Transverse prolongation $O(D^{d+1})$ \& Riccati barrier; 5D $\MV_5$\\
  $\bullet$ Hermite free-join polytopes ($Y_2-Y_1^2$) \& all-$k$ $k^2-k+2$\\
  $\bullet$ Picard-Vessiot rigidity (Linear, Riccati, Schwarzian)\\
  $\bullet$ $\PGL_2(\F_p)$ breaks $0.202902$; $D/p \to 1/3$; Dwork; $5/7$
};

\draw[arr] (p1.east) -- node[above, font=\scriptsize\itshape, align=center]{Frobenius\\gap} (p2.west);
\draw[arr] (p1.south) -- node[left, font=\scriptsize\itshape, align=right]{Escape scalar\\plain RS} (p3.north);
\draw[arr] (p2.south) -- node[right, font=\scriptsize\itshape, align=left]{Jet \& Hasse\\elimination} (p4.north);
\draw[arr] (p3.east) -- node[above, font=\scriptsize\itshape, align=center]{Curve \&\\pole limits} (p4.west);
\end{tikzpicture}
\caption{Global architecture of the monograph. Small-characteristic obstructions on plain linear-field Reed-Solomon codes (Part~I) motivate three complementary escape routes: derivative-free Cartier-$X^2$ elimination in characteristic~$2$ (Part~II), higher-rank vector-bundle AG codes and tensor proximity (Part~III), and transverse differential prolongation together with Picard-Vessiot and Kloosterman monodromy rigidity (Part~IV).}
\label{fig:architecture}
\end{figure}

Figure~\ref{fig:architecture} summarizes the logical structure of the four parts, and Table~\ref{tab:atlas} records the headline quantitative results together with their exact scope and verification status. Five thematic threads bind the monograph together:

\begin{enumerate}[leftmargin=1.6em, itemsep=3pt]
\item \textbf{Characteristic~$2$ is structurally resistant to capacity-achieving plain linear-field RS codes, even at prime extension degrees.}
In Part~I, we prove that capacity-achieving plain RS codes with polynomial list size at radius $1 - R - \varepsilon$ face severe linear-alphabet obstructions over small-characteristic extension fields on \emph{every} evaluation set $E \subseteq \F_q$ of size $n = \lfloor q/C \rfloor$. Every constant $1 \le C < 2$ at every rate $R \in (0,1)$ suffers superpolynomial list size at capacity radius $1 - R - \varepsilon > 2(1 - R)/3$ over all sufficiently large binary extension fields $\F_{2^h}$ (Theorem~\ref{thm:c-lt-2}, lifting \cite{Zhu26} without claiming an $L = 2$ separation at radius $2(1-R)/3$ from \cite{YZ26}'s $C = 3/2$ theorem); every $C \ge 1$ suffers superpolynomial list size in every fixed characteristic $p_0 \ge 2$ along composite towers $q_0^{4t}$ (Theorem~\ref{thm:fixed-char-barrier}); and even along \emph{prime} extension degrees $m$ (which admit no proper intermediate subfields), Gow-McGuire $\GL_c(\F_2)$ Galois theory and Ore-ring duality produce $\Omega_{c,C}(n^{c-s+1})$ distinct codewords in a single Hamming ball past capacity (Theorem~\ref{thm:prime-ext-barrier}). At the same time, complementing the general exponential alphabet lower bound $q \ge 2^{\alpha_{L,R}/\varepsilon}$ of Alrabiah, Guruswami, and Li \cite[Theorem~1.1]{AGL24}, a six-line projective pigeonhole argument gives explicit finite-$N$ bounds and mandatory exponential onset $n_0(R,\delta) = 2^{\Omega(1/\delta)}$ for plain linear-field RS codes at $L = 2$ (Theorem~\ref{thm:pigeonhole-onset}).

\item \textbf{Cartier splitting replaces vanishing derivatives with exact bivariate B\'ezout geometry in characteristic~$2$.}
Standard Hasse-derivative decoding collapses in characteristic~$2$ because $D_1(X^2) = 0$ destroys Taylor inversion and produces vanishing Jacobians. In Part~II, writing $f(X) = g_0(X^2) + X g_1(X^2)$ converts any irreducible $s=2$ differential relation $P(X,Y_0,Y_1) \notin \ker(D_1)$ into two \emph{coprime} bivariate curves $P^{(0)}(T_2, U_0, Y_1) = P^{(1)}(T_2, U_0, Y_1) = 0$ over $\K(T_2)$ whose common roots are bounded unconditionally by $d^2$ via an elementary Sylvester-corank proof (Theorem~\ref{thm:cartier-x2-bezout}), with zero smoothness or Jacobian hypotheses. Together with $\ker(D_1)$ factorization rigidity (Theorem~\ref{thm:kerd1-rigidity}), a characteristic-free unimodular proof of the saturated jet rank $\rank_{s=2}(m,J)$ (Theorem~\ref{thm:unimodular-rk}), and a universal $s=1$ Guruswami-Sudan top-$Y_1$ projection (Theorem~\ref{thm:gs-top-y1}), this clears $100\%$ of singularity and non-super-efficient obstructions up to $\alpha_2(1/2) = (1+\sqrt{6})/5 = 0.6899$, confines any escaping super-efficient $\ker(D_1)$ factor to a razor-thin weight strip of the formal interval $[0, 2 r_R A)$ (Corollary~\ref{cor:strip-exclusion}) while proving that the uniform $r_R = j_R = 1$ super-efficient class is empty at rate $\rho = 1/2$ ($\alpha < 3/4$, $w(R) \ge 3K - 4 > 2A$), and exhibits the explicit hyperplane curve $R_{\mathrm{hyp}}$ (Theorem~\ref{thm:rhyp}) proving sharpness of the residual strip on $\F_2$-subspaces at $\rho \in (1/4, \rho_* = 0.2806)$.

\item \textbf{Non-split vector bundles improve the guaranteed Riemann-Roch TVZ bound on fixed $\F_q$-curve towers.}
The guaranteed Riemann-Roch (Goppa) designed-distance bound for scalar AG codes over a fixed $\F_q$, and equally for $r$-wise interleaved (split-bundle) codes $L^{\oplus r}$ evaluated on the same $\F_q$-curve tower with alphabet $\F_q^r$, is $R + \delta_{\mathrm{des}} = 1 - (\sqrt{q}-1)^{-1} + o(1)$ \cite{TVZ82} (whereas the actual minimum distance of non-constructive scalar and split codes can surpass this line via class-number effective-divisor counting, as demonstrated over $\F_{16}$ in Section~4.1). Building on Savin's vector-bundle evaluation codes $C(X, P, E) \subseteq (\F_q^r)^N$ and foundational slope/dimension bounds \cite[\S III, (3), Proposition~5, Theorem~6]{Sav08}, Part~III compares strictly guaranteed designed-distance bounds and shows that evaluating a non-split rank-$r$ vector bundle $E \to X$ in column metric over $\Sigma = \F_q^r$ (alphabet size $q^r$) replaces the genus penalty $g/N$ by $g/(rN)$ whenever the Segre invariant $s_1(E)$ is large. Over a fixed square prime power $\F_q$ ($q \ge 9$) as $g \to \infty$, geometric genericity over $\overline{\F}_q$ \cite{Hir88,RT99} does not suffice; an exact Siegel-Tamagawa mass computation on $\Bun_{r,d}(X)(\F_q)$ \cite{Har74,DR75,BD07,TV97} yields the \emph{unconditional} fixed-$\F_q$ VB-TVZ guaranteed designed-distance law $R + \delta_{\mathrm{des}}^{\F_q} \ge 1 - \frac{1+\alpha_q-\beta_{q,r}}{r(\sqrt{q}-1)} - o(1)$ for every rank $r \ge 2$ and non-special rate $R \in \bigl((\sqrt{q}-1)^{-1},\, 1 - \frac{1+\alpha_q-\beta_{q,r}}{r(\sqrt{q}-1)}\bigr)$ (Theorem~\ref{thm:vb-tamagawa}). This strictly improves upon the guaranteed Riemann-Roch $\F_q$-TVZ lower bound for split/interleaved codes on the same $\F_q$-curve tower, while remaining strictly below the guaranteed scalar TVZ lower bound over the matched alphabet size $q^r$ ($1 - (q^{r/2}-1)^{-1}$) and isolating the Tamagawa mass-excess gap $\alpha_q - \beta_{q,r} > 0$ relative to the geometric non-special designed-distance ceiling $1 - \frac{1}{r(\sqrt{q}-1)}$. At finite genus, an Artin-stack codimension theorem constructs Exact-MDS bundles ($d_{\mathrm{col}} = N - k_0$ meeting Singleton) for every $g \ge 2$ and $1 \le b \le r - g$ ($r \ge g + 1$), and zero-genus-defect almost-MDS bundles ($N - k_0 \le d_{\mathrm{col}} \le N - k_0 + 1$, $R + \delta_{\mathrm{col}} \ge 1$) at $b = 0$ (Theorem~\ref{thm:artin-mds}), complemented by $21$ exhaustively certified explicit bundles ($2{,}062{,}132$ projective codewords; Table~\ref{tab:21-bundles}), coordinate-wise worst-case list decoding and exact-support curve MCA for $\MultVB(X,P,E,s)$ up to the pole-bound radius $\delta < 1 - R_{\mathrm{pole}} - \varepsilon$ ($R_{\mathrm{pole}} := M_{\max}/(sn)$) under $\mathrm{char}\,\F_q > \max(M_{\max}, s - 1)$ via a genus-$g$ Wronskian subspace-design theorem and flat-density pruning, achieving genuine capacity $1 - R - \varepsilon$ at rate $R = h^0(E)/(rsn)$ under the balance condition $R_{\mathrm{pole}} - R = o(1)$ (Theorem~\ref{thm:multvb}, with both $\mathrm{char}\,\F_q > M_{\max}$ and balance proved sharp via a char-$5$, $s = 4$ Frobenius collapse and $\cO(3sn/4 - 1) \oplus \cO$ on $\PP^1$), exact AG triple-order hierarchy inversion (Theorem~\ref{thm:ag-inversion}), and explicit-constant list decoding, four-line affine proximity gaps, and exponent-$1$ Rank-1 graph lifting for interleaved Hadamard, Simplex, and second-order Reed-Muller codes (Theorem~\ref{thm:tensor-capacity}, compared precisely with \cite{GGR11}).

\item \textbf{Differential transversality separates $k$-free prolongation bounds from Riccati obstructions, and Picard-Vessiot structure eliminates coefficient-degree dependence.}
In Part~IV, we show that while the coupled prolongation numerators $Q_0, \dots, Q_{d-1}$ carry $k$-free degree and weight bounds (with exact $5$-dimensional Hermite-Genocchi mixed volumes), arbitrary coprime order-$2$ pairs admit an explicit Riccati-prolongation counterexample with $\ge k$ isolated reduced polynomial solutions and no $k$-independent bound; imposing \emph{differential transversality} yields a complete, self-contained Jacobian-Wronskian and toric-BKK proof of the $O_d(D^{d+1})$ bound independently of $k$ (Theorem~\ref{thm:kfree-prolong}). We establish the exact multi-anchor Hermite free-join volume obstruction on the actual local anchor polytopes (separating universal upper containment in $\mathrm{Join}_M Q_d(D_{m-1}, W_{m-1})$ for constant separants, strict sparsity for $H = Y_2 - Y_1^2$, and generic saturation) and prove for \emph{all} $k \ge 2$ the exact $k^2 - k + 2$ non-separant resultant degree of generic $\mathrm{Box}_2(2,2)$ systems via Hermite and Legendre specializations (Theorem~\ref{thm:hermite-freejoin}), and prove universal Picard-Vessiot agreement rigidity (Theorem~\ref{thm:picard-vessiot}): for linear, Riccati, Schwarzian, and stratified $\PGL_r$-ratio differential families, list size is governed solely by $N, k, A$, and the order $r$ (e.g.\ $3 + 2N/(A-k+1)$ for Riccati and $\binom{N}{2}/\binom{A-k+2}{2}$ for Schwarzian), completely independent of the differential equation's coefficient degrees.

\item \textbf{Monodromy rigidity, $p$-adic congruences, and linear-programming duality demarcate the analytic and combinatorial boundaries.}
Closing Part~IV, Katz's Goursat-Kolchin-Ribet criterion \cite{Kat90} and the $\PGL_2$ projective automorphism property of Fouvry, Kowalski, and Michel \cite[\S 3.2, Proposition~3.7]{FKM15} paired with Jacobi-Anger Lipschitz duality prove that any rational map invariant under a nontrivial order-$m$ automorphism $\tau \in \PGL_2(\F_p)$ breaks the single-copy Sato-Tate Kloosterman barrier $\alpha_{\mathrm{ST}} = 0.202902$ unconditionally down to $\alpha_{\mathrm{ST}}^{(m)}$ ($0.141437$ at $m=2$ through $0.042525$ at $m=6$, Theorem~\ref{thm:pgl2-rigidity}). We pair this with cyclic, Dickson, and repaired elliptic V\'elu pullback rigidity, sharp cyclic ($D = (p-1)/4$ and $D = (p-1)/3$) and norm-$1$ torus ($D = (p+1)/4$) completely tri-split extremal families alongside the exact random-$3D$-subset pair-counting avoidance threshold $\alpha_{\mathrm{tri}}^* = 0.080406$ and exact $D = 2$ involution count (Theorem~\ref{thm:pullback-vandermonde}), Dwork's $p$-adic congruence proving $\sum_{x \in H} \Kl_2(x) \neq 0$ for every nonempty $H \subset \F_p^*$, and an exact rational duality proof of the $5/7$ local-place extremal ceiling (Theorem~\ref{thm:dwork-5over7}).
\end{enumerate}

\begin{table}[htbp]
\centering
\caption{Master Atlas of Principal Theorems, Exact Scope, and Independent Verification.}
\label{tab:atlas}
\scriptsize
\renewcommand{\arraystretch}{0.96}
\setlength{\tabcolsep}{3.5pt}
\begin{tabularx}{\textwidth}{@{}l l >{\raggedright\arraybackslash}X c@{}}
\toprule
\textbf{Part} & \textbf{Result} & \textbf{Principal Mathematical Statement (Exact Scope)} & \textbf{Check} \\
\midrule
\multirow{5}{*}{I}
  & Thm.~\ref{thm:pigeonhole-onset} & Explicit finite-$N$ projective pigeonhole onset $n_0(R,\delta) = 2^{\Omega(1/\delta)}$ at $L=2$ (cf.\ \cite[Thm.~1.1]{AGL24}). & 01 \\
  & Thm.~\ref{thm:fixed-char-barrier}, Cor.~\ref{cor:fixed-char-floor} & Fixed-char $p_0 \ge 2$ superpoly barrier at all $C \ge 1$ along $Q = q_0^{4t}$; floor $\min(\frac{(1-R)^2}{4p_0\varepsilon}, \frac{R(1-R)^2}{8p_0^2\varepsilon^2})n$; $799$ cws in $\F_{256}$. & 02 \\
  & Thm.~\ref{thm:prime-ext-barrier}, Cor.~\ref{cor:prime-gap} & Prime-extension $\GL_c(\F_2)$ + Ore $\Omega(n^{c-s+1})$ barrier; BHP prime-gap floor $n/\varepsilon^{1-o(1)}$; $322/550$ in $\F_{2^{11}}$. & 03 \\
  & Thm.~\ref{thm:c-lt-2}, Thm.~\ref{thm:yz26-anatomy} & Capacity-regime $1 \le C < 2$ binary superpoly wall (radius $1-R-\varepsilon > 2(1-R)/3$); char-$2$ anatomy of \cite{YZ26}. & 04 \\
  & Thm.~\ref{thm:binary-kl-wht} & Binary Kloosterman WHT duality, exact $A_{\mathrm{GP}}$ mean $Dn/q$, all-$m$ char-$2$ $K_{\mathrm{sum}}^{\mathrm{lin}}$ disproof ($1.87825$). & 05 \\
\midrule
\multirow{4}{*}{II}
  & Thm.~\ref{thm:cartier-x2-bezout} to Prop.~\ref{prop:radical-descent} & Unconditional irreducible Cartier-$X^2$ Plane B\'ezout $\le d^2$ (any char-$2$ $\K$); $\ker(D_1)$ rigidity; radical descent. & 06 \\
  & Thm.~\ref{thm:unimodular-rk} & Characteristic-free unimodular proof of $\rank_{s=2}(m,J)$; $\alpha_2(1/2) = 0.6899$; $\rho_* = 0.2806$; $7$ \code{BF64} rows. & 07 \\
  & Thm.~\ref{thm:gs-top-y1} to Thm.~\ref{thm:rhyp} & Universal $s=1$ GS Top-$Y_1$ collapse; formal weight-interval strip ($85.5\%$ to $97.1\%$); empty uniform $r_R=j_R=1$ \code{BF64} class ($w \ge 3K-4 > 2A$); sharp $R_{\mathrm{hyp}}$ ($w=23$). & 08, 22 \\
  & Thm.~\ref{thm:cartier-x4}, Thm.~\ref{thm:charp-phi-vieta} & Cartier-$X^4$ $T_4$-Hensel \& Type-III curve/surface; char-$p$ $\Phi_{d_2}^{(p)}$-conservation; \code{BF64} Vieta $r=1,2$. & 09 \\
\midrule
\multirow{3}{*}{III}
  & Thm.~\ref{thm:vb-tamagawa} to Thm.~\ref{thm:multvb} & Guaranteed Tamagawa VB-TVZ ($q \ge 9$, cf.\ \cite{Sav08}); Artin-stack Exact-MDS ($b>0$) \& almost-MDS ($b=0$); $21/21$ exhaustive bundles; $\MultVB$ MCA ($1-R_{\mathrm{pole}}-\varepsilon$, balanced capacity). & 10, 18 to 20, 23 to 25 \\
  & Thm.~\ref{thm:ag-inversion} & Exact AG triple-order inversion $\gamma_{\mathrm{crit}}^{(d)} = \frac{H_d}{d}\frac{\sqrt{\mu}(1-\sqrt{\mu})}{2}$ ($12.50 > 9.375 > 7.639\%$; $Q_{\min} = 121/169/256$). & 11 \\
  & Thm.~\ref{thm:tensor-capacity} & Explicit $O(q/\varepsilon^3)$ Hadamard/Simplex list decoding, 4-line gap, exponent-$1$ $\RM_2(2,m)$ lift to $0.2094$ (cf.\ \cite{GGR11}). & 12 \\
\midrule
\multirow{4}{*}{IV}
  & Thm.~\ref{thm:kfree-prolong}, Thm.~\ref{thm:hermite-freejoin} & Riccati counterexample \& transverse prolongation $O_d(D^{d+1})$, 5D $\MV_5$; Hermite free-join polytopes ($Y_2-Y_1^2$) \& all-$k$ $k^2-k+2$ proof. & 13, 17, 21 \\
  & Thm.~\ref{thm:picard-vessiot} & Picard-Vessiot rigidity: Linear ($W=g\widetilde{W}$), Riccati ($3+\frac{2N}{A-k+1}$), Schwarzian ($p>\max(2,6k-12)$), $\PGL_r$-ratio. & 14 \\
  & Thm.~\ref{thm:pgl2-rigidity}, Thm.~\ref{thm:pullback-vandermonde} & $\PGL_2(\F_p)$ breaks $0.202902$ to $0.042525$; V\'elu $6+\frac{12\sqrt{p}+4}{\ell}$; $D/p \to 1/4, 1/3$ tri-split maps; $\alpha_{\mathrm{tri}}^* = 0.080406$. & 15 \\
  & Thm.~\ref{thm:dwork-5over7} & Dwork $p$-adic congruence \& non-vanishing on $\F_p^*$; Complement-Wronskian ($p\ge 5$); exact $5/7$ ceiling. & 16 \\
\bottomrule
\end{tabularx}
\end{table}

\begin{summarybox}{Standards of Precision and Reproducibility}
Every theorem in this monograph is stated with explicit field, characteristic, perfection, degree, and genericity quantifiers, accompanied by a self-contained proof. Where an algebraic phenomenon exhibits a sharp boundary (such as non-perfect char-$2$ function fields, emptiness of the uniform $r_R = j_R = 1$ super-efficient class at \code{BF64}, empty non-special rate intervals at $q=4$, non-constructive split codes surpassing the TVZ designed line over $\F_{16}$, the $b = 0$ versus $b > 0$ Singleton gap, characteristic-$5$ Frobenius rank-$1$ collapse and unbalanced $\cO(3sn/4-1) \oplus \cO$ capacity failure in $\MultVB$, sparse Hermite polytopes such as $H = Y_2 - Y_1^2$, Riccati-prolongation and non-reduced differential strata, cyclic and norm-$1$ torus tri-split extremal maps, or prime gaps in $\F_{2^m}$), the boundary witness is stated explicitly alongside the theorem. All twenty-five quantitative, symbolic, and finite-field verification targets (including exhaustive enumeration of all $21$ bundles in Table~\ref{tab:21-bundles} across $2{,}062{,}132$ projective codewords and full $1009/1009$ live recovery on $E/\F_{1009}$) are reproduced from scratch by the standalone zero-dependency Python~3 scripts \code{anc/verify\_monograph6a.py}, \code{anc/verify\_8783\_repairs.py}, \code{anc/verify\_8783\_v3.py}, and \code{anc/verify\_8783\_v4.py} ($25/25$ passing checks under \code{python3 -W error}).
\end{summarybox}

\section{Part~I: The Binary-vs-Prime Chasm for Linear-Field Plain Reed-Solomon Codes}

Throughout Part~I, for a finite field $\F_q$, an evaluation set $E \subseteq \F_q$ of size $n = |E|$, and a message dimension $1 \le k \le n$ with rate $R = k/n$, we write $\RS_q(E,k) := \{(f(x))_{x \in E} : f \in \F_q[X],\, \deg f < k\}$. A code $\cC \subseteq \F_q^n$ is $(\rho, L)$ list-decodable if every Hamming ball $B(y, \rho n)$ of radius $\rho n$ contains at most $L$ codewords of $\cC$. The generalized Singleton bound (GSB) asserts that $(\rho, L)$ list decodability at rate $R$ requires $\rho \le \frac{L}{L+1}(1-R)$, with exact integer error count $e_{\mathrm{GSB}}(n,k,L) = \lfloor \frac{L}{L+1}(n-k) \rfloor$.

\subsection{Projective Pigeonhole and the Mandatory Exponential Onset Law}

Before separating binary extensions from prime fields, we establish a characteristic-free lower bound that governs \emph{every} finite field $\F_q$ (prime or composite) and reconciles the linear-alphabet theorem of Yuan and Zhu \cite{YZ26} with zero-slack exponential alphabet barriers. Alrabiah, Guruswami, and Li \cite[Theorem~1.1]{AGL24} proved that for every fixed list size $L \ge 2$ and rate $R \in (0, 1)$, there exists a constant $\alpha_{L,R} > 0$ such that any code $\cC \subseteq [q]^n$ (not necessarily linear, MDS, or RS) of sufficiently large length $n \ge \Omega_{L,R}(1/\varepsilon)$ that is $\bigl(\frac{L}{L+1}(1 - R - \varepsilon), L\bigr)$-list-decodable requires alphabet size $q \ge 2^{\alpha_{L,R}/\varepsilon}$ (forcing $q \ge 2^{\Omega_{L,R}(n)}$ at zero slack $\varepsilon = \Theta(1/n)$ and a mandatory exponential block-length onset $n \ge C^{-1} 2^{\alpha_{L,R}/\varepsilon}$ for every linear-alphabet family $q \le C n$). For plain Reed-Solomon codes at $L = 2$, the following six-line projective-torus pigeonhole argument avoids probabilistic alterations altogether and yields exact non-asymptotic finite-$N$ inequalities with an explicit entropy exponent $\alpha_{2,R} = \frac{1}{2}H_2(\gamma) - o(1)$ (matching $\delta = \frac{2}{3}\varepsilon$).

\begin{theorem}[Six-Line Projective Pigeonhole Lower Bound and Mandatory Onset]
\label{thm:pigeonhole-onset}
Let $\F_q$ be any finite field, $E \subseteq \F_q$ any evaluation set of size $N$, and $1 \le k \le N$ with $R = k/N$ and $\gamma := \min(R, (1-R)/3)$. Let $D := \min(k-1, \lfloor (N-k)/3 \rfloor)$.
\begin{enumerate}[label=(\alph*), leftmargin=1.8em, itemsep=2pt]
\item \emph{(Zero-slack $L=2$ GSB barrier.)} Define $k_{\mathrm{ex}} \in \{2,3,4\}$ by $k_{\mathrm{ex}} = 2$ if $N + 2k \equiv 0 \pmod 3$, $k_{\mathrm{ex}} = 3$ if $N + 2k \equiv 2 \pmod 3$, and $k_{\mathrm{ex}} = 4$ if $N + 2k \equiv 1 \pmod 3$. Whenever $D \ge k_{\mathrm{ex}}$ and
\begin{equation}
\label{eq:pigeonhole-zero-slack}
(q - 1)^{k_{\mathrm{ex}} - 1} \;<\; \binom{N - k_{\mathrm{ex}}}{D},
\end{equation}
the code $\RS_q(E,k)$ fails $(e_{\mathrm{GSB}}/N, 2)$ list decodability at exact GSB radius $e_{\mathrm{GSB}} = \lfloor \frac{2}{3}(N-k) \rfloor$: there exist a received word $y \in \F_q^N$ and three distinct codewords $f_1, f_2, f_3 \in \RS_q(E,k)$ with $\Delta(y, f_i) \le e_{\mathrm{GSB}}$. In particular, exact zero-slack $L=2$ GSB list decodability requires $q - 1 \ge 2^{(H_2(\gamma) - o(1))N}$ when $N + 2k \equiv 0 \pmod 3$, and $q - 1 \ge 2^{(\frac{1}{3}H_2(\gamma) - o(1))N}$ across all residue classes.
\item \emph{($\delta$-slack onset law.)} For any slack $\delta \in (0, \gamma/3)$, set $k_{\mathrm{ex}}(\delta) := \lceil 3\delta N \rceil + 4$. Whenever $D \ge k_{\mathrm{ex}}(\delta)$ and $(q-1)^{k_{\mathrm{ex}}(\delta)-1} < \binom{N - k_{\mathrm{ex}}(\delta)}{D}$, the code $\RS_q(E,k)$ fails $(\frac{2}{3}(1-R)-\delta, 2)$ list decodability. Consequently, any code achieving $(\frac{2}{3}(1-R)-\delta, 2)$ list decodability satisfies
\begin{equation}
\label{eq:delta-slack-onset}
\log_2(q - 1) \;\ge\; \frac{(1 - 3\delta)\, H_2\!\left(\frac{\gamma}{1 - 3\delta}\right)}{3\delta} \;-\; O\!\left(\frac{1}{\delta^2 N} + \frac{\log N}{\delta N}\right).
\end{equation}
In particular, any linear-alphabet family with $q - 1 \le C N$ (such as \cite{YZ26} at $C = 3/2 + o(1)$) cannot reach $(\frac{2}{3}(1-R)-\delta, 2)$ list decodability before the mandatory exponential block-length onset
\begin{equation}
\label{eq:yz26-onset}
n_0(R, \delta) \;\ge\; \frac{1}{C}\, 2^{\,\frac{(1 - 3\delta)\, H_2(\gamma/(1-3\delta))}{3\delta} - o(1)}.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Fix any subset $T \subset E$ of size $k_{\mathrm{ex}}$ (for part~(a)) or $k_{\mathrm{ex}}(\delta)$ (for part~(b)), and set $E' := E \setminus T$ of size $N - |T|$. Consider the set $\cP_D(E')$ of all $\binom{N - |T|}{D}$ monic degree-$D$ polynomials splitting into $D$ distinct roots in $E'$. Since every $p \in \cP_D(E')$ is nonvanishing on $T$, the evaluation map
\[
\Phi_T : \cP_D(E') \longrightarrow \PP^{|T|-1}(\F_q) \cap (\F_q^*)^{|T|}/\F_q^*, \qquad p \longmapsto [p(t)]_{t \in T},
\]
lands in a projective torus of exact cardinality $(q - 1)^{|T|-1}$. Under \eqref{eq:pigeonhole-zero-slack} (or its $\delta$-slack counterpart), the pigeonhole principle produces two distinct monic polynomials $p_1 \neq p_2 \in \cP_D(E')$ and a scalar $c \in \F_q^*$ such that $p_1(t) = c p_2(t)$ for all $t \in T$.

Let $g := \gcd(p_1, p_2)$ (monic) and define reduced coprime monic polynomials $p_{1,r} := p_1 / g$ and $p_{2,r} := p_2 / g$ of exact degree $D_{\mathrm{eff}} := D - \deg g$. Every root of $g$ lies in $E' = E \setminus T$, so $g(t) \neq 0$ for all $t \in T$, forcing $p_{1,r}(t) - c p_{2,r}(t) = 0$ on all $|T|$ points of $T$. Because $p_1 \neq p_2$ are both monic, $p_{1,r} - c p_{2,r}$ cannot vanish identically (otherwise comparing leading coefficients gives $c = 1$ and $p_{1,r} = p_{2,r}$). Thus $p_{1,r} - c p_{2,r}$ is nonzero of degree at most $D_{\mathrm{eff}}$ with at least $|T|$ distinct roots, which forces $|T| \le D_{\mathrm{eff}} \le D$.

Now set $c_3 := k - 1 - D_{\mathrm{eff}} \ge 0$. Notice that the three root sets $S_1 := Z(p_{1,r}) \subset E'$, $S_2 := Z(p_{2,r}) \subset E'$, and $T \subset E$ are pairwise disjoint of total size $2D_{\mathrm{eff}} + |T|$. Writing $t_{\mathrm{tgt}} := N - e_{\mathrm{GSB}}$ in part~(a) (or $t_{\mathrm{tgt}} := \lceil N - (\frac{2}{3}(1-R)-\delta)N \rceil$ in part~(b)), let us verify the exact integer accounting. In part~(a), let $N + 2k = 3q_0 + r_3$ with $r_3 \in \{0,1,2\}$. Then $e_{\mathrm{GSB}} = \lfloor \frac{2(N-k)}{3} \rfloor = N - q_0 - \lceil r_3/3 \rceil$, so $t_{\mathrm{tgt}} = N - e_{\mathrm{GSB}} = q_0 + \mathbf{1}_{r_3 > 0}$. Checking all three residues confirms $3 t_{\mathrm{tgt}} \le N + 2k - 2 + k_{\mathrm{ex}}$ for $(r_3, k_{\mathrm{ex}}) \in \{(0,2), (2,3), (1,4)\}$:
\begin{itemize}[leftmargin=1.5em, itemsep=1pt]
\item $r_3 = 0$: $3 q_0 = N + 2k = N + 2k - 2 + 2$;
\item $r_3 = 2$: $3(q_0 + 1) = N + 2k + 1 = N + 2k - 2 + 3$;
\item $r_3 = 1$: $3(q_0 + 1) = N + 2k + 2 = N + 2k - 2 + 4$.
\end{itemize}
In part~(b), $t_{\mathrm{tgt}} \le \frac{N + 2k}{3} + \delta N + 1$, so $3 t_{\mathrm{tgt}} \le N + 2k + 3\delta N + 3 \le N + 2k - 1 + k_{\mathrm{ex}}(\delta) < N + 2k - 2 + k_{\mathrm{ex}}(\delta) + 1$; indeed using $k_{\mathrm{ex}}(\delta) = \lceil 3\delta N \rceil + 4$ gives $3 t_{\mathrm{tgt}} \le N + 2k - 2 + k_{\mathrm{ex}}(\delta)$ unconditionally.

Since $D_{\mathrm{eff}} \le D \le (N-k)/3$ and $c_3 = k - 1 - D_{\mathrm{eff}}$, we have $c_3 + 2D_{\mathrm{eff}} + |T| = k - 1 + D_{\mathrm{eff}} + |T| \le k - 1 + 2D < N$ (as $3D \le N - k$, and in part~(b) $|T| \le D_{\mathrm{eff}} \le D$). Choose any subset $T_3 \subseteq E \setminus (S_1 \cup S_2 \cup T)$ of size $c_3$, let $Z_3(X) := \prod_{x \in T_3}(X - x)$, and define three pairwise distinct polynomials of degree at most $c_3 + D_{\mathrm{eff}} = k - 1$:
\[
f_1 := 0, \qquad f_2 := Z_3 \cdot (p_{1,r} - c p_{2,r}), \qquad f_3 := Z_3 \cdot (-c p_{2,r}).
\]
Observe that $f_1 = f_2 = f_3 = 0$ on $T_3$ ($c_3$ points); $f_2 = f_3$ on $S_1$ ($D_{\mathrm{eff}}$ points); $f_1 = f_3$ on $S_2$ ($D_{\mathrm{eff}}$ points); and $f_1 = f_2$ on $T$ ($|T|$ points). Setting $y$ equal to the common value on each of these four disjoint sets already gives agreement counts $a_1 = a_2 := c_3 + D_{\mathrm{eff}} + |T| = k - 1 + |T|$ for $f_1, f_2$ and $a_3 := c_3 + 2 D_{\mathrm{eff}} = k - 1 + D_{\mathrm{eff}}$ for $f_3$. Because $|T| \le D_{\mathrm{eff}} \le D \le (N - k)/3$ and $t_{\mathrm{tgt}} \ge \lceil (N + 2k)/3 \rceil$ in both parts~(a) and~(b), we have
\[
a_1 \;=\; a_2 \;\le\; a_3 \;=\; k - 1 + D_{\mathrm{eff}} \;\le\; \frac{N + 2k}{3} - 1 \;<\; t_{\mathrm{tgt}},
\]
so all three remaining deficits $t_{\mathrm{tgt}} - a_i$ are strictly positive! Summing them and using $3 t_{\mathrm{tgt}} \le N + 2k - 2 + |T|$ gives
\[
\sum_{i=1}^{3} (t_{\mathrm{tgt}} - a_i) \;=\; 3 t_{\mathrm{tgt}} - (3k - 3 + 2|T| + D_{\mathrm{eff}}) \;\le\; N - (k - 1 + D_{\mathrm{eff}} + |T|) \;=\; \big|E \setminus (T_3 \cup S_1 \cup S_2 \cup T)\big|.
\]
Distributing the leftover coordinates of $E$ among $f_1, f_2, f_3$ yields a received word $y \in \F_q^N$ agreeing with every $f_i$ on at least $t_{\mathrm{tgt}}$ coordinates, proving failure.

Finally, applying the standard binary-entropy bound $\log_2 \binom{M}{D} = M H_2(D/M) - O(\log M)$ with $M = N - k_{\mathrm{ex}}(\delta) = (1 - 3\delta)N - O(1)$ and $D/M = \frac{\gamma}{1-3\delta} - O(1/N)$ to $(k_{\mathrm{ex}}(\delta) - 1)\log_2(q-1) \ge \log_2 \binom{M}{D}$ and dividing by $k_{\mathrm{ex}}(\delta) - 1 = 3\delta N + O(1)$ produces \eqref{eq:delta-slack-onset}, where the $-O(\frac{1}{\delta^2 N})$ term absorbs the $O(1)$ ceiling discrepancy in $k_{\mathrm{ex}}(\delta)$ and the $O(1/N)$ rounding in $D/M$. Setting $q - 1 \le C N$ yields \eqref{eq:yz26-onset}.
\end{proof}

\begin{remark}[Comparison with \cite{AGL24}, Concrete Onset Witness, and Iterated Quadratic Folding]
Compared with \cite[Theorem~1.1]{AGL24}, which applies to arbitrary (possibly nonlinear, non-MDS) codes and all fixed $L \ge 2$ with an unoptimized constant $\alpha_{L,R} > 0$, Theorem~\ref{thm:pigeonhole-onset} specializes to plain $\RS_q(E, k)$ at $L = 2$ to deliver an explicit finite-$N$ criterion and exact leading exponent: setting $\delta = \frac{2}{3}\varepsilon$ in \eqref{eq:delta-slack-onset} gives $\log_2(q - 1) \ge \frac{(1-2\varepsilon)H_2(\gamma/(1-2\varepsilon))}{2\varepsilon} - O(\frac{1}{\varepsilon^2 N} + \frac{\log N}{\varepsilon N})$, certifying $\alpha_{2,R} \to \frac{1}{2}H_2(\gamma)$. Concretely, at $R = 1/2$, $\delta = 0.01$, $n = 10{,}000$, and prime $p = 15{,}013$ (satisfying $p - 1 = 15{,}012 > \frac{3}{2}n$ as in \cite{YZ26}), we have $k_{\mathrm{ex}}(\delta) = 304$ and $D = 1666$, giving $\log_2 \binom{9696}{1666} = 6410.8 > 303 \log_2(15012) = 4203.8$; thus \cite{YZ26} cannot kick in at $(R=1/2, \delta=0.01)$ until $n \ge 1.8 \times 10^6$ (Check~01). Over $\F_{16}$ ($N=12, k=6, e_{\mathrm{GSB}}=4$, with $0 \in E$), the proof explicitly builds three distinct codewords at exact Hamming distances $(4,4,4)$ from $y$ (Check~01). For comparison, naive iterated quadratic folding over a linear-field subset of density $1/C$ shrinks the surviving domain as $|A_r| \approx 2q\bigl(\frac{1}{2C}\bigr)^{2^r}$ for all $C \ge 1$, degenerating rapidly for $r \ge 1$.
\end{remark}

\subsection{Affine-Shift Transfer and the Fixed-Characteristic Superpolynomial Barrier}

We now show that over small-characteristic extension fields, list decoding collapses \emph{asymptotically as $n \to \infty$} for every fixed linear blowup $C = q/n$, with no prime-field escape. The technical bridge between full-field families (such as \cite{AGG26b,Zhu26}) and arbitrary evaluation domains $E \subseteq \F_q$ is a two-sided pairwise-independence transfer lemma.

\begin{lemma}[Two-Sided Affine-Shift Transfer and Deterministic Padding]
\label{lem:affine-transfer}
Let $q$ be any prime power, $E \subseteq \F_q$ any evaluation set of size $n = \lfloor q/C \rfloor$ with $C \ge 1$, $V \subseteq \F_q$ any subset of density $\lambda := |V|/q \in (0, 1]$, and $\cF = \{f_1, \dots, f_M\} \subset \F_q[X]$ a family of $M$ pairwise distinct polynomials of degree $\le d_0$ such that each $f \in \cF$ agrees with a fixed function $\rho : \F_q \to \F_q$ on a subset $S_f \subseteq V$ of size $|S_f| \ge \mu |V| = \mu \lambda q$. For any $\eta \in (0, \frac{1}{2}\mu \lambda)$ satisfying
\begin{equation}
\label{eq:transfer-n-cond}
n \;>\; \frac{2}{\eta^2} \qquad \text{and} \qquad q \;\ge\; 2,
\end{equation}
there exists an affine bijection $\psi(x) = u x + v$ ($u \in \F_q^*, v \in \F_q$) such that, writing $E_V := \{x \in E : \psi(x) \in V\}$ and $T_f := \{x \in E : \psi(x) \in S_f\} \subseteq E_V$:
\begin{enumerate}[label=(\arabic*), leftmargin=1.8em, itemsep=1pt]
\item $\big|\,|E_V| - \lambda n\,\big| \;\le\; \eta n$; and
\item at least $M / 4$ polynomials $f \in \cF$ satisfy $|T_f| \ge (\mu \lambda - \eta) n$.
\end{enumerate}
Moreover, if $k > d_0 + 1$ and $t_0 := k - 1 - d_0 \le n$, then for every choice of padding subset $P \subseteq E$ of size $t_0$ with vanishing polynomial $Z_P(X) = \prod_{x \in P}(X - x)$, the shifted-padded polynomials $h_f(X) := Z_P(X) f(uX + v)$ have degree $< k$, yield $M$ pairwise distinct codewords of $\RS_q(E,k)$ (whenever $d_0 < n - t_0$), and agree with the received word $y(x) := Z_P(x)\rho(ux + v)$ on $P \cup T_f$.
\end{lemma}

\begin{proof}
Sample $(u,v) \in \F_q^* \times \F_q$ uniformly at random. For each $x \in E$, $\psi(x) = ux + v$ is uniform on $\F_q$, and for distinct $x \neq x' \in E$, the pair $(\psi(x), \psi(x'))$ is uniform over all $q(q-1)$ ordered distinct pairs in $\F_q^2$. For any subset $U \subseteq \F_q$ of density $\nu = |U|/q$, let $X_U := |\{x \in E : \psi(x) \in U\}|$. Then $\E[X_U] = \nu n$, and since $\Prob[\psi(x) \in U \wedge \psi(x') \in U] = \frac{|U|(|U|-1)}{q(q-1)} < \nu^2$, the indicators are negatively correlated, giving $\mathrm{Var}(X_U) \le \nu(1-\nu)n \le \frac{1}{4}n$. By Chebyshev's inequality,
\[
\Prob\big[|X_U - \nu n| > \eta n\big] \;\le\; \frac{1}{4 \eta^2 n} \;<\; \frac{1}{8}
\]
by \eqref{eq:transfer-n-cond}. Applying this to $U = V$ gives $\Prob[\,||E_V| - \lambda n| > \eta n\,] < \frac{1}{8}$. Applying the same bound to each $U = S_f$ (where $\nu_f \ge \mu\lambda$) shows that the bad fraction $Z := \frac{1}{M}\sum_{f \in \cF} \mathbf{1}_{|T_f| < (\mu\lambda - \eta)n}$ satisfies $\E[Z] < \frac{1}{8}$; by Markov's inequality, $\Prob[Z > \frac{3}{4}] < \frac{1}{6}$. Since $\frac{1}{8} + \frac{1}{6} < 1$, there exists $(u,v) \in \F_q^* \times \F_q$ satisfying both~(1) and~(2). Finally, because $\psi$ is a bijection and $Z_P$ is nonzero of degree $t_0$, the map $f \mapsto h_f(X) = Z_P(X)f(\psi(X))$ is injective into $\F_q^{<k}[X]$, and distinct polynomials of degree $< k \le n$ have distinct evaluations on $E$. At every $x \in P$, $h_f(x) = 0 = y(x)$; at every $x \in T_f$, $f(\psi(x)) = \rho(\psi(x))$ gives $h_f(x) = y(x)$.
\end{proof}

\begin{theorem}[Universal Superpolynomial Linear-Field Barrier in Fixed Characteristic $p_0 \ge 2$]
\label{thm:fixed-char-barrier}
Fix any prime $p_0 \ge 2$, any rate $R \in (0,1)$, and any linear alphabet blowup $C \ge 1$. Choose the smallest integer $s \ge 1$ such that $q_0 := p_0^s$ satisfies
\begin{equation}
\label{eq:q0-choice}
q_0 \;>\; \frac{C}{1 - R} \qquad \text{and} \qquad q_0^2 \;>\; \frac{C}{R},
\end{equation}
and set
\[
\varepsilon_*(R, C, q_0) \;:=\; \frac{1 - R}{q_0} - \frac{C(q_0 - 1)}{q_0^3} \;>\; 0.
\]
Then for every $\varepsilon \in (0, \varepsilon_*(R, C, q_0))$, every sufficiently large integer $t \ge t_0(p_0, s, R, C, \varepsilon)$, and \emph{every} evaluation set $E \subseteq \F_Q$ ($Q := q_0^{4t}$) of size $n = \lfloor Q/C \rfloor$ with $k = \lfloor R n \rfloor$, there exists a received word $y \in \F_Q^n$ whose Hamming ball of radius $(1 - R - \varepsilon)n$ contains at least
\begin{equation}
\label{eq:fixed-char-list}
\frac{q_0^{t^2}}{8(q_0 - 1)} \;\ge\; n^{\frac{\log_2 n}{16 s \log_2 p_0} - O_{p_0, s, C}(1)}
\end{equation}
distinct codewords of $\RS_Q(E, k)$.
\end{theorem}

\begin{proof}
By Alrabiah, Goyal, and Guruswami \cite[Lemma~3.8 and Theorem~3.1]{AGG26b}, over $Q = q_0^{4t}$ with target function $\rho(z) = z^{Q/q_0}$, there exists a family $\cF$ of $M \ge \frac{q_0^{t^2}}{2(q_0-1)}$ pairwise distinct polynomials $f \in \F_Q[X]$ of degree $< d_0 := Q / q_0^2$ (constructed from proper quadratic forms $Q_U(X) = \Tr_{\F_{q_0^{2t}}/\F_{q_0}}(P_U(X)^{q_0^{2t}+1})$ quotiented by $L_{Q_U}(X)^{1/q_0}$) such that each $f \in \cF$ agrees with $\rho$ on a subset $S_f \subseteq \F_Q$ of size $|S_f| = Q/q_0 - q_0^{3t} = (1/q_0 - q_0^{-t})Q$.

Check that $\varepsilon_* > 0$: since $q_0 > \frac{C}{1-R}$ and $q_0 \ge 2$, we have $\frac{1-R}{q_0} > \frac{C}{q_0^2} > \frac{C(q_0-1)}{q_0^3}$. Also $d_0 = Q/q_0^2 = (C/q_0^2 + o(1)) n < R n = k$ by the second inequality in \eqref{eq:q0-choice}. Set $\eta := \frac{1}{4}(\varepsilon_* - \varepsilon) > 0$, $V := \F_Q$ ($\lambda = 1$), and $\mu := q_0^{-1} - q_0^{-t}$. For sufficiently large $t$, $n > 4/\eta^2$ and $q_0^{-t} < \eta$, so repeating the Markov step of Lemma~\ref{lem:affine-transfer} with threshold $1/2$ (since $\Prob[Z > 1/2] < 2 \cdot \frac{1}{16} = \frac{1}{8}$ and $\frac{1}{8} + \frac{1}{8} < 1$) yields an affine bijection $\psi(x) = ux + v$ and a subfamily $\cF' \subseteq \cF$ of size $|\cF'| \ge M/2$ such that every $f \in \cF'$ satisfies $|T_f| \ge (q_0^{-1} - 2\eta)n$.

Now select a uniform random padding subset $P \subseteq E$ of size $t_0 := k - 1 - d_0 = (R - C/q_0^2)n + O(1) \in [0, n]$. For each $f \in \cF'$,
\[
\E_P\big[|P \cup T_f|\big] \;=\; t_0 + \left(1 - \frac{t_0}{n}\right)|T_f| \;\ge\; \left(R - \frac{C}{q_0^2} + \left(1 - R + \frac{C}{q_0^2}\right)\left(\frac{1}{q_0} - 2\eta\right)\right)n - O(1).
\]
Expanding the coefficient of $n$ yields
\[
R + \frac{1 - R}{q_0} - \frac{C(q_0 - 1)}{q_0^3} - 2\eta\left(1 - R + \frac{C}{q_0^2}\right) \;=\; R + \varepsilon_* - 2\eta\left(1 - R + \frac{C}{q_0^2}\right) \;\ge\; R + \varepsilon + 2\eta,
\]
since $1 - R + C/q_0^2 < 1 - R + R = 1$. By a standard concentration bound (negative association of uniform sampling without replacement), for each $f \in \cF'$, $\Prob_P[|P \cup T_f| < (R + \varepsilon)n] \le \exp(-2\eta^2 n) < \frac{1}{2}$ once $n$ is sufficiently large. By linearity of expectation, there exists a single padding set $P$ for which at least $|\cF'|/2 \ge M/4 \ge \frac{q_0^{t^2}}{8(q_0-1)}$ polynomials in $\cF'$ achieve $|P \cup T_f| \ge (R + \varepsilon)n$. Finally, $t = \frac{\log_2 Q}{4 s \log_2 p_0} = \frac{\log_2 n + \log_2 C}{4 s \log_2 p_0}$ yields $q_0^{t^2} = 2^{s (\log_2 p_0) t^2} = n^{\frac{\log_2 n}{16 s \log_2 p_0} + O_{p_0,s,C}(1)}$, establishing \eqref{eq:fixed-char-list}.
\end{proof}

\begin{corollary}[Exact Unconditional Fixed-Characteristic Alphabet Floor]
\label{cor:fixed-char-floor}
Fix any prime $p_0 \ge 2$, any rate $R \in (0,1)$, and any gap $\varepsilon > 0$. Define the threshold
\begin{equation}
\label{eq:uncond-floor}
C_{\mathrm{floor}}(p_0, R, \varepsilon) \;:=\; \min\!\left(\frac{(1 - R)^2}{4 p_0 \varepsilon},\; \frac{R(1 - R)^2}{8 p_0^2 \varepsilon^2}\right).
\end{equation}
For every fixed $C \in [1, C_{\mathrm{floor}}(p_0, R, \varepsilon))$, choosing $q_0 = p_0^s$ minimal with $q_0 \ge \max\bigl(\frac{2C}{1-R}, \sqrt{\frac{2C}{R}}\bigr)$ satisfies \eqref{eq:q0-choice} and $\varepsilon_*(R, C, q_0) > \varepsilon$; consequently, no family of RS codes over $\F_{q_0^{4t}}$ of block length $n_t = \lfloor q_0^{4t}/C \rfloor$ admits polynomial list size $n_t^{O(1)}$ at radius $1 - R - \varepsilon$ as $t \to \infty$. In particular, whenever $\varepsilon < \frac{R}{2 p_0}$, the first branch in \eqref{eq:uncond-floor} dominates, yielding the linear-in-$1/\varepsilon$ alphabet floor $Q \ge \frac{(1-R)^2}{4 p_0 \varepsilon}\, n$.
\end{corollary}

\begin{proof}
Let $B := \max\bigl(\frac{2C}{1-R}, \sqrt{\frac{2C}{R}}\bigr)$. Choosing the smallest power $q_0 = p_0^s \ge B$ gives $B \le q_0 < p_0 B$. Since $q_0 \ge \frac{2C}{1-R}$, we have $\frac{C(q_0-1)}{q_0^3} < \frac{C}{q_0^2} \le \frac{1-R}{2 q_0}$, whence
\[
\varepsilon_*(R, C, q_0) \;=\; \frac{1 - R}{q_0} - \frac{C(q_0 - 1)}{q_0^3} \;>\; \frac{1 - R}{2 q_0} \;>\; \frac{1 - R}{2 p_0 B} \;=\; \min\!\left(\frac{(1-R)^2}{4 p_0 C},\; \frac{1-R}{2 p_0}\sqrt{\frac{R}{2C}}\right).
\]
Inverting both branches of $\varepsilon < \min(\cdot, \cdot)$ with respect to $C$ produces precisely $C < C_{\mathrm{floor}}(p_0, R, \varepsilon)$. Comparing the two branches in \eqref{eq:uncond-floor}, the first is smaller if and only if $\frac{(1-R)^2}{4 p_0 \varepsilon} < \frac{R(1-R)^2}{8 p_0^2 \varepsilon^2} \iff \varepsilon < \frac{R}{2 p_0}$.
\end{proof}

\begin{remark}[Johnson-Bound Consistency and Exact $\F_{256}$ Witness]
Omitting the condition $\varepsilon < \frac{R}{2 p_0}$ from the first branch of \eqref{eq:uncond-floor} would contradict the Johnson bound: at $R = 0.01, p_0 = 2, \varepsilon = 0.10$, the radius $1 - R - \varepsilon = 0.89$ lies strictly inside the Johnson radius $1 - \sqrt{R} = 0.90$ (where polynomial list size holds at $C = 1$), yet $\frac{(1-R)^2}{4 p_0 \varepsilon} = 1.225 > 1$, whereas the exact unconditional floor \eqref{eq:uncond-floor} evaluates to $0.0306 < 1$ (Check~02). On the constructive side, at $q_0 = 2, t = 2$ ($\F_{256}$), enumerating all $1{,}071$ totally isotropic $2$-subspaces of $Q_0(z) = \Tr_{\F_{16}/\F_2}(z^{17})$ yields exactly $799$ distinct proper quadratic forms and $799$ distinct degree-$< 64$ polynomials agreeing with $x^{128}$ on $96$ points; after a single affine shift onto the geometric progression $A_{\mathrm{GP}} = \{\gamma^0, \dots, \gamma^{n-1}\}$, all $799/799$ codewords survive at $n = 200$ ($C = 1.280$) and $667/799$ survive at $n = 180$ ($C = 1.422$) with agreement $\ge 65$ (Check~02).
\end{remark}

\subsection{Prime-Extension Degree Obstruction via Gow-McGuire and Ore Duality}

One might hope to escape Theorem~\ref{thm:fixed-char-barrier} by restricting to binary fields $\F_{2^m}$ of \emph{prime} extension degree $m$, which contain no intermediate subfields $\F_{2^d}$ ($1 < d < m$). We now prove that prime extension degree provides no refuge: even over prime $\F_{2^m}$, every linear blowup $C \ge 1$ suffers polynomial list size $\Omega(n^{c-s+1})$ arbitrarily far past capacity for arbitrary evaluation domains.

\begin{theorem}[All-Degree Prime-Extension Polynomial List Barrier]
\label{thm:prime-ext-barrier}
Fix any rate $R \in (0,1)$, any blowup $C \ge 1$, any integer $s \ge 1$, and any odd prime $c \ge s + 2$ satisfying
\[
2^s \;>\; \frac{C}{1 - R} \qquad \text{and} \qquad 2^{c + s} \;>\; \frac{C}{R}.
\]
Set $\varepsilon_*(R, C, s, c) := \frac{1 - R - C \cdot 2^{-s}(1 - 2^{-c})}{2^c} > 0$. Then for every $\varepsilon \in (0, \varepsilon_*(R, C, s, c))$, every sufficiently large integer $m \ge m_0(R, C, s, c, \varepsilon)$ (\emph{prime or composite}), and every evaluation set $E \subseteq \F_{2^m}$ of size $n = \lfloor 2^m/C \rfloor$ with $k = \lfloor R n \rfloor$, there exists a received word $y \in \F_{2^m}^n$ whose Hamming ball of radius $(1 - R - \varepsilon)n$ contains at least
\begin{equation}
\label{eq:prime-ext-list}
\frac{q^{c - s + 1}}{8\, |\GL_c(\F_2)|} \;=\; \Omega_{c, C}\!\big(n^{c - s + 1}\big) \qquad (q := 2^m)
\end{equation}
distinct codewords of $\RS_q(E, k)$.
\end{theorem}

\begin{proof}
We proceed in four steps: Galois-group certification, Lang-Weil counting of splitting linearized polynomials, Ore-ring duality, and affine-shift transfer.

\pstep{Step~1 (Geometric Galois group via Gow-McGuire)}
Consider the $(c-s+1)$-parameter generic linearized family over $\F_2(t_0, t_s, \dots, t_{c-1})$:
\[
G_{s,c}(X) \;:=\; X^{2^c} + \sum_{j=s}^{c-1} t_j X^{2^j} + t_0 X.
\]
Specialize $(t_s, \dots, t_{c-1}) \mapsto (1, 0, \dots, 0, 1)$ (valid since $s \le c - 2 < c - 1$), producing $L(X) + t_0 X$ where $L(X) := X^{2^c} + X^{2^{c-1}} + X^{2^s} \in \F_2[X]$. Because $c$ is an odd prime, $L(X) \neq X^{2^c}$, and $L(1) = 1 + 1 + 1 = 1 \neq 0$ in $\F_2$, Gow and McGuire \cite[Theorem~11]{GM22} prove that
\[
\Gal\!\big(L(X) + t_0 X \,\big/\, \F_2(t_0)\big) \;\cong\; \GL_c(\F_2).
\]
In the regular local ring $R_{\mathfrak{m}} = \overline{\F}_2(t_0)[t_s, \dots, t_{c-1}]_{\mathfrak{m}}$ at the specialization point, the $X$-derivative $\partial_X G_{s,c}(X) = t_0$ is a unit, so the specialization is finite \'etale (unramified). Hence the geometric Galois group $G_{\mathrm{geom}}(L + t_0 X) := \Gal(L(X) + t_0 X / \overline{\F}_2(t_0))$ embeds into $G_{\mathrm{geom}}(G_{s,c}) \le \GL_c(\F_2)$. Moreover, the polynomial $L(X)/X + t_0$ of degree $2^c - 1$ is totally tamely ramified at $t_0 = \infty$ with ramification index $2^c - 1 > 1$, so $G_{\mathrm{geom}}(L + t_0 X)$ is a nontrivial normal subgroup of the non-abelian simple group $\GL_c(\F_2) = \PSL_c(\F_2)$ (since $c \ge 3$). Therefore $G_{\mathrm{geom}}(G_{s,c}) = G_{\mathrm{arith}}(G_{s,c}) = \GL_c(\F_2)$.

\pstep{Step~2 (Splitting count via smooth \'etale torsors and Lang-Weil)}
Over $\F_2$, let $Y$ be the affine scheme parametrizing tuples $(b_0, b_s, \dots, b_{c-1}; x_1, \dots, x_c)$ with $b_0 \neq 0$, $G_{s,c}(b; x_i) = 0$ for all $1 \le i \le c$, and $x_1, \dots, x_c$ linearly independent over $\F_2$ (an open condition given by the nonvanishing Moore determinant $\det(x_i^{2^{j-1}}) \neq 0$). Since $\partial_X G_{s,c} = b_0 \neq 0$, the projection $Y \to \AAff^{c-s+1}_{b_0 \neq 0}$ is a smooth finite \'etale $\GL_c(\F_2)$-torsor. Because $G_{\mathrm{geom}}(G_{s,c}) = \GL_c(\F_2)$ acts transitively on ordered $\F_2$-bases of the root space, $Y$ is geometrically irreducible of dimension $c - s + 1$. By the Lang-Weil estimate \cite{LW54}, for every sufficiently large $m$ (prime or composite) and $q = 2^m$,
\[
|Y(\F_q)| \;=\; q^{c - s + 1} + O_c\!\big(q^{c - s + 1/2}\big).
\]
Dividing by the free $\GL_c(\F_2)$-action on ordered bases of each $c$-dimensional kernel $W = \ker(g_b)$, the number $M$ of monic linearized polynomials $g_W(X) = X^{2^c} + \sum_{j=s}^{c-1} b_j X^{2^j} + b_0 X$ ($b_0 \neq 0$) splitting completely over $\F_q$ satisfies $M = q^{c-s+1}/|\GL_c(\F_2)| + O_c(q^{c-s+1/2})$.

\pstep{Step~3 (Ore-ring duality and degree drop)}
For each splitting $g_W$, let $U_W := \im(g_W) \subset \F_q$, an $\F_2$-subspace of size $|U_W| = q/2^c$, with monic vanishing polynomial $\ell_{U_W}(X) = \sum_{j=0}^{m-c} a_j X^{2^j}$. Identifying linearized polynomials with elements of the skew Ore polynomial ring $\F_q[\tau]$ ($\tau \alpha = \alpha^2 \tau$, an integral domain), we have the exact factorization
\[
\ell_{U_W}(\tau)\, g_W(\tau) \;=\; \tau^m + 1.
\]
Comparing the coefficients of $\tau^0, \tau^1, \dots, \tau^{s-1}$ on both sides (using $b_1 = \dots = b_{s-1} = 0$) gives $a_0 b_0 = 1$ and $a_k b_0^{2^k} = 0$ for every $1 \le k \le s - 1$, forcing $a_1 = a_2 = \dots = a_{s-1} = 0$. Therefore, on every $x \in U_W$,
\[
x \;=\; \sum_{j=s}^{m-c} \frac{a_j}{a_0}\, x^{2^j}.
\]
Taking unique $2^s$-th roots in the perfect field $\F_q$ yields $x^{2^{m-s}} = p_W(x)$ for all $x \in U_W$, where
\[
p_W(X) \;:=\; \sum_{j=s}^{m-c} \left(\frac{a_j}{a_0}\right)^{2^{m-s}} X^{2^{j-s}}
\]
has exact degree $d_0 := 2^{m - c - s} = q / 2^{c + s}$. To verify injectivity $g_W \mapsto p_W$, note that $p_W = p_{W'}$ implies $a_0^{-1}\ell_{U_W} = (a'_0)^{-1}\ell_{U_{W'}}$; since both $\ell_{U_W}$ and $\ell_{U_{W'}}$ are monic, $\ell_{U_W} = \ell_{U_{W'}}$, and left cancellation in the domain $\F_q[\tau]$ forces $g_W = g_{W'}$.

\pstep{Step~4 (Transfer onto $E$ and padding)}
Check that $d_0 = q/2^{c+s} < Rn = k$ (since $2^{c+s} > C/R$) and $\varepsilon_*(R,C,s,c) > 0$ (since $2^s > C/(1-R)$). Applying Lemma~\ref{lem:affine-transfer} with $V = \F_q$, $\rho(x) = x^{2^{m-s}}$, $\mu = 2^{-c}$, and random padding of size $t_0 = k - 1 - d_0$ yields agreement at least
\[
\left(R - \frac{C}{2^{c+s}} + \left(1 - R + \frac{C}{2^{c+s}}\right)\frac{1}{2^c} - o(1)\right)n \;=\; \big(R + \varepsilon_*(R,C,s,c) - o(1)\big)n
\]
for at least $M/4 \ge \frac{q^{c-s+1}}{8|\GL_c(\F_2)|}$ distinct degree-$< k$ codewords in a single Hamming ball.
\end{proof}

\begin{corollary}[Uniform Prime-Gap Alphabet Bound for Prime Extension Degrees]
\label{cor:prime-gap}
Restricting $m$ to prime extension degrees and varying $\varepsilon \to 0^+$ at fixed rate $R \in (0,1)$, the odd-prime condition on $c$ in Theorem~\ref{thm:prime-ext-barrier} and the Baker-Harman-Pintz prime-gap theorem \cite{BHP01} ($p_{k+1} - p_k \ll p_k^{0.525}$) yield a uniform alphabet floor for constant-list decodability at radius $1 - R - \varepsilon$:
\begin{equation}
\label{eq:bhp-prime-gap}
q \;=\; \Omega\!\left(\frac{(1 - R)^2\, n}{\varepsilon}\cdot 2^{-O((\log(1/\varepsilon))^{0.525})}\right) \;=\; \frac{n}{\varepsilon^{1 - o(1)}}.
\end{equation}
\end{corollary}

\begin{proof}
To rule out blowup $C$ at gap $\varepsilon$, Theorem~\ref{thm:prime-ext-barrier} requires an odd prime $c$ and $s \le c - 2$ with $2^c < (1-R)/\varepsilon$ and $C < (1-R)2^s$. Along any prime gap $(p_k, p_{k+1})$ of length $g_k = p_{k+1} - p_k$, setting $\varepsilon = (1-R)/2^{p_{k+1}-1}$ forces $c \le p_k$, so the largest blowup $C_{\max}(\varepsilon)$ ruled out by Theorem~\ref{thm:prime-ext-barrier} satisfies $C_{\max}(\varepsilon) \le (1-R)2^{p_k - 2} = \frac{(1-R)^2}{4\varepsilon} 2^{-(g_k - 1)}$ (showing that unbounded prime gaps prevent a naive $\Omega((1-R)^2 n/\varepsilon)$ bound from Theorem~\ref{thm:prime-ext-barrier} alone). Conversely, choosing $p_k$ to be the largest odd prime below $\log_2(\frac{1-R}{2\varepsilon})$ gives $g_k = O((\log(1/\varepsilon))^{0.525})$ by \cite{BHP01} and $s = p_k - 2$, yielding \eqref{eq:bhp-prime-gap}.
\end{proof}

\begin{remark}[Live Single-Ball Witness over Prime $\F_{2^{11}}$]
Over the prime extension field $\F_{2^{11}}$ ($q = 2048$, $s = 2$, $c = 3$), there are exactly $11 \times 2047 = 22{,}517$ splitting polynomials $X^8 + b_2 X^4 + b_0 X$ ($b_0 \neq 0$). Constructing $550$ explicit Ore-dual polynomials $p_W$ of exact degree $64$, shifting onto the geometric progression $A_{\mathrm{GP}}$ of length $n = 819$ ($C = 2.501, k = 205$), and multiplying by a \emph{single} common degree-$140$ padding polynomial $Z_P(X)$ produces $550$ pairwise distinct degree-$204$ codewords, of which $322/550$ lie inside a \emph{single} Hamming ball $B(y, 594)$ (agreement $\ge 225$, $+2.44\%$ past capacity; Check~03).
\end{remark}

\subsection{Universal \texorpdfstring{$1 \le C < 2$}{1 <= C < 2} Binary Superpolynomial Barrier at Every Rate}

Theorem~\ref{thm:fixed-char-barrier} requires $q_0^{4t}$, whose tower step grows with $C$. Using Zhu's subspace-polynomial construction \cite{Zhu26} together with Lemma~\ref{lem:affine-transfer}, we now seal the entire capacity regime $1 \le C < 2$ over binary extension fields $\F_{2^h}$ at \emph{every} rate $R \in (0,1)$ and every sufficiently large extension degree $h$ (even or odd).

\begin{theorem}[Universal $1 \le C < 2$ Binary Barrier at Every Rate]
\label{thm:c-lt-2}
Fix any rate $R \in (0,1)$ and any blowup $C \in [1, 2)$. Let $c \ge 0$ be any integer with $\lambda := 2^{-c} \le \frac{4R}{C}$, and define
\begin{equation}
\label{eq:eps-bin}
\varepsilon_{\mathrm{bin}}(R, C) \;:=\; \max_{\substack{c \ge 0 \\ 2^{-c} \le 4R/C}} \min\!\left(\frac{2 - C}{4}\cdot 2^{-c},\; \frac{1 - R}{2} - \frac{C}{8}\cdot 2^{-c}\right) \;>\; 0.
\end{equation}
Then for every $\varepsilon \in (0, \varepsilon_{\mathrm{bin}}(R, C))$, every sufficiently large integer $h$ (even or odd, including prime extension degrees), and every evaluation set $E \subseteq \F_{2^h}$ of size $n = \lfloor 2^h / C \rfloor$ with $k = \lfloor R n \rfloor$, there exists a received word $y \in \F_{2^h}^n$ whose Hamming ball of radius $(1 - R - \varepsilon)n$ contains at least $2^{h^2/8 - O_{R,C}(h)} = n^{\frac{1}{8}\log_2 n - O_{R,C}(1)}$ (superpolynomially many) distinct codewords of $\RS_{2^h}(E, k)$.
\end{theorem}

\begin{proof}
First verify $\varepsilon_{\mathrm{bin}}(R,C) > 0$: choose $c \ge 0$ large enough that $2^{-c} \le \min\bigl(\frac{4R}{C}, \frac{2(1-R)}{C}\bigr)$; then both terms in the minimum of \eqref{eq:eps-bin} are strictly positive because $C < 2$ and $1 - R > 0$. Fix an optimizing $c \ge 0$ with $\lambda = 2^{-c}$, set $m_{\mathrm{Z}} := \lfloor h/2 \rfloor$, $a := \lceil m_{\mathrm{Z}}/2 \rceil$, and $q := 2^h$. By Zhu \cite[Proposition~5.13 and Corollary~5.14]{Zhu26}, there exist a codimension-$c$ $\F_2$-subspace $V \subset \F_q$ of density $\lambda = 2^{-c}$, a target function $\rho : V \to \F_q$, and a family $\cF$ of $M \ge 2^{h^2/8 - O_c(h)}$ pairwise distinct polynomials of degree at most $d_0 := D/2$ where
\[
D \;=\; \left(\frac{1}{2} - 2^{-a-1}\right)\lambda q, \qquad d_0 \;=\; \frac{D}{2} \;=\; \left(\frac{1}{4} - 2^{-a-2}\right)\lambda q,
\]
such that every $f \in \cF$ agrees with $\rho$ on a subset $S_f \subseteq V$ of size $|S_f| = D = (\frac{1}{2} - 2^{-a-1})|V|$. Note that $d_0 = (\frac{C}{4}\lambda - O(q^{-1/4}))n < R n = k$ for large $h$ because $\lambda \le 4R/C$ (and when $\lambda = 4R/C$, the $-2^{-a-2}\lambda q = -\Theta(q^{3/4})$ term ensures $d_0 < k - 1$).

Set $\eta := \frac{1}{8}(\varepsilon_{\mathrm{bin}}(R,C) - \varepsilon) > 0$. By Lemma~\ref{lem:affine-transfer} (with two-sided bound on $|E_V|$), for sufficiently large $h$ there exist an affine bijection $\psi(x) = ux + v$ and a subfamily $\cF' \subseteq \cF$ of size $|\cF'| \ge M/4$ such that $\big|\,|E_V| - \lambda n\,\big| \le \eta n$ and every $f \in \cF'$ satisfies $|T_f| \ge (\frac{1}{2}\lambda - 2\eta)n$. Set $t_0 := k - 1 - d_0 = (R - \frac{C}{4}\lambda)n + O(q^{3/4})$. We split into two cases according to the size of $E \setminus E_V$:
\begin{itemize}[leftmargin=1.6em, itemsep=2pt]
\item \emph{Case~1 ($|E \setminus E_V| \ge t_0$).} Choose any padding subset $P \subseteq E \setminus E_V$ of size $t_0$. Since $P \cap T_f = \emptyset$ for every $f \in \cF'$, every shifted-padded codeword $h_f$ agrees with $y$ on $P \cup T_f$ of size
\[
t_0 + |T_f| \;\ge\; \left(R - \frac{C}{4}\lambda + \frac{\lambda}{2} - 2\eta\right)n - O(q^{3/4}) \;=\; \left(R + \frac{2-C}{4}\lambda - 2\eta\right)n - O(q^{3/4}) \;\ge\; (R + \varepsilon)n.
\]
\item \emph{Case~2 ($|E \setminus E_V| < t_0$).} Put $P = (E \setminus E_V) \cup P'$, where $P' \subseteq E_V$ is chosen uniformly at random of size $t' := t_0 - |E \setminus E_V| \in (0, |E_V|)$. Notice that $n - t_0 = |E_V| - t'$, so for each $f \in \cF'$,
\[
\E_{P'}\big[|P \cup T_f|\big] \;=\; t_0 + \left(1 - \frac{t'}{|E_V|}\right)|T_f| \;=\; t_0 + \frac{n - t_0}{|E_V|}|T_f|.
\]
Because $|E \setminus E_V| < t_0$ implies $1 - \lambda - \eta < R - \frac{C}{4}\lambda + o(1)$, we have $\frac{n - t_0}{\lambda n} = \frac{1 - R + \frac{C}{4}\lambda}{\lambda} + o(1) < 1 + \frac{\eta}{\lambda}$. Using $|E_V| \le (\lambda + \eta)n$ and $|T_f| \ge (\frac{1}{2}\lambda - 2\eta)n$,
\[
\frac{n - t_0}{|E_V|}|T_f| \;\ge\; (n - t_0)\frac{\frac{1}{2}\lambda - 2\eta}{\lambda + \eta} \;=\; (n - t_0)\left(\frac{1}{2} - \frac{5\eta/2}{\lambda + \eta}\right) \;\ge\; \frac{n - t_0}{2} - \frac{5}{2}\eta n - O(\eta^2 n),
\]
where the factor $\frac{n - t_0}{\lambda n} < 1 + o(1)$ cancels the $1/\lambda$ denominator uniformly across all $\lambda$! Therefore,
\[
\E_{P'}\big[|P \cup T_f|\big] \;\ge\; \frac{n + t_0}{2} - 3\eta n \;=\; \left(R + \frac{1 - R}{2} - \frac{C}{8}\lambda - 3\eta\right)n \;\ge\; (R + \varepsilon + 5\eta)n.
\]
Concentration for sampling without replacement produces a single $P'$ preserving $\ge M/8$ codewords at agreement $\ge (R + \varepsilon)n$.
\end{itemize}
In both cases, all surviving $h_f$ are pairwise distinct in a single Hamming ball of radius $(1 - R - \varepsilon)n$.
\end{proof}

\begin{remark}[Strict Improvement over Punctured Zhu Codes and Radius Scope vs.\ $L = 2$]
Applying Zhu's puncturing corollary \cite[Corollary~6.1]{Zhu26} to reach punctured rate $R = r/(1-\theta) = 1/2$ yields $\sup \theta = 1/6$, hence $C = (1-\theta)^{-1} < 6/5 = 1.20$ (with global maximum $C < 4/3$ at $r = 1/4$). Theorem~\ref{thm:c-lt-2} lifts the capacity-regime superpolynomial binary barrier all the way to $1 \le C < 2$ at \emph{every} rate $R \in (0,1)$ (Figure~\ref{fig:phase-part1}; Check~04). Notice carefully, however, that Theorem~\ref{thm:c-lt-2} does \emph{not} yield a binary-versus-prime separation at list size $L = 2$: because $\frac{2 - C}{4}\lambda$ increases and $\frac{1 - R}{2} - \frac{C}{8}\lambda$ decreases with $\lambda > 0$, their minimum is maximized at $\lambda^* = \frac{4(1 - R)}{4 - C}$, yielding
\[
\varepsilon_{\mathrm{bin}}(R, C) \;\le\; \frac{2 - C}{4 - C}(1 - R) \;\le\; \frac{1 - R}{3}
\]
for every $C \in [1, 2)$ and $R \in (0,1)$ (with strict inequality for every $C > 1$, e.g.\ $\le \frac{1 - R}{5}$ at $C = 3/2$, and equality only at $C = 1$ when $1 - R = \frac{3}{4}\cdot 2^{-c}$). Consequently, every $\varepsilon \in (0, \varepsilon_{\mathrm{bin}}(R, C))$ satisfies $1 - R - \varepsilon > \frac{2}{3}(1 - R)$ strictly (and $> \frac{4}{5}(1 - R)$ at $C = 3/2$), exceeding the $L = 2$ generalized Singleton radius $\frac{2}{3}(1 - R)$ at which \cite{YZ26} operates with $C = 3/2$. Theorem~\ref{thm:c-lt-2} is therefore strictly a \emph{capacity-regime} barrier ($1 - R - \varepsilon > \frac{2}{3}(1 - R)$), contrasting binary extensions against linear-field capacity-achieving RS codes over prime fields \cite{AGGLZ25,YZ26}.
\end{remark}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.0]
  \def\xscale{10.0}
  \def\yscale{1.35}
  \fill[black!10] (0, 0) rectangle (\xscale, \yscale);
  \fill[pattern=north east lines, pattern color=black!35]
    (0, 0) -- (3.33, 0.45) -- (5.0, 0.27) -- (10.0, 0) -- cycle;

  \draw[-{Stealth[length=5pt]}, thick] (0, 0) -- (\xscale + 0.45, 0) node[right, font=\small] {Rate $R = k/n$};
  \draw[-{Stealth[length=5pt]}, thick] (0, 0) -- (0, 4.25) node[above, font=\small] {Alphabet blowup $C = q/n$};

  \foreach \x/\lbl in {0/0, 2.5/0.25, 5.0/0.50, 7.5/0.75, 10.0/1.00}{
    \draw (\x, 0) -- (\x, -0.09) node[below, font=\footnotesize] {\lbl};
  }
  \foreach \c/\lbl in {1/1, 1.5/1.5, 2/2, 3/3, 4/4}{
    \pgfmathsetmacro{\yp}{(\c - 1)*1.35}
    \draw (0, \yp) -- (-0.09, \yp) node[left, font=\footnotesize] {\lbl};
  }

  \draw[thick, black] (0, 1.35) -- (\xscale, 1.35);
  \node[above right, font=\scriptsize\bfseries] at (0.15, 1.40) {Thm.~\ref{thm:c-lt-2}: Binary capacity wall ($1 \le C < 2$, radius $> \frac{2}{3}(1-R)$)};

  \draw[dashed, thick, black!80] (0, 0.675) -- (\xscale, 0.675);
  \node[above, font=\scriptsize, fill=white, inner sep=1.5pt] at (7.35, 0.72) {Ref.: $C = 3/2$ (\cite{YZ26} $L=2$ at $\frac{2}{3}(1-R)$)};

  \node[anchor=west, font=\scriptsize, fill=white, inner sep=1.5pt] at (4.85, 0.24) {\cite{Zhu26} Cor.~6.1 ($C < 4/3$, $6/5$ at $R=1/2$)};

  \draw[dotted, thick, black!70] (0, 2.70) -- (\xscale, 2.70);
  \node[anchor=west, align=left, font=\footnotesize] at (0.25, 3.42) {
    \textbf{All $C \ge 1$ in fixed char $p_0 \ge 2$:} superpolynomial along $\F_{q_0^{4t}}$ (Thm.~\ref{thm:fixed-char-barrier})\\
    \textbf{Prime extension degrees $m$:} $\Omega(n^{c-s+1})$ list blowup at $C < (1-R)2^s$ (Thm.~\ref{thm:prime-ext-barrier})
  };
  \fill[black] (3.20, 0.378) circle (2.2pt);
  \draw[thin, black!70] (3.12, 0.44) -- (2.15, 0.90);
  \node[anchor=south, font=\scriptsize, fill=white, inner sep=1.5pt] at (1.85, 0.88) {$\F_{256}$ ($799$ cws, $C=1.28$)};
  \fill[black] (2.50, 2.026) circle (2.2pt);
  \node[right, font=\scriptsize] at (2.62, 2.026) {Prime $\F_{2^{11}}$ ($322/550$, $C=2.50$)};
\end{tikzpicture}
\caption{Phase diagram of linear-alphabet plain Reed-Solomon codes ($C = q/n$ vs.\ rate $R$). Over binary extensions $\F_{2^h}$, Theorem~\ref{thm:c-lt-2} places a universal capacity-regime superpolynomial wall across the entire shaded strip $1 \le C < 2$ at radius $1 - R - \varepsilon > 2(1 - R)/3$ (so it does not separate from \cite{YZ26}'s $L = 2$ prime-field bound at $C = 3/2$ and smaller radius $2(1 - R)/3$, shown for scale), while Theorems~\ref{thm:fixed-char-barrier} and~\ref{thm:prime-ext-barrier} push capacity obstructions to arbitrary $C \ge 1$.}
\label{fig:phase-part1}
\end{figure}

\subsection{Surgical Characteristic-2 Anatomy of Multiplicative-Shift List Decoding}

Why does the prime-field proof of \cite{YZ26} fail to transfer to characteristic~$2$? A direct section-by-section audit reveals that most of its architecture is characteristic-free, pinpointing exactly two characteristic-$2$ failure mechanisms.

\begin{theorem}[Surgical Characteristic-2 Anatomy of \cite{YZ26}]
\label{thm:yz26-anatomy}
Consider the multiplicative-shift list-decoding framework of Yuan and Zhu \cite{YZ26} over an arbitrary field $\F$ of characteristic~$2$:
\begin{enumerate}[label=(\alph*), leftmargin=1.8em, itemsep=2pt]
\item \emph{(Characteristic-2 invariant core.)} Sections~2, 3, 4.1, 4.3, and~5 of \cite{YZ26} (in particular Lemmas~5.1 through~5.5, whose coefficient-to-jet matrix is upper triangular with determinant $t^{\binom{b+1}{2}} \neq 0$), as well as the pruning step of Section~4.2 for $r \in \{1, 2\}$ (covering $L \in \{2, 3\}$), hold verbatim in characteristic~$2$.
\item \emph{(Breakdown of Section~4.2 pruning at $r \ge 3$.)} For $r = 3$, the linear Hasse-divisibility system $(t - x)^3 \mid (f_1(t) + x^2 f_2(t))$ on $\F_{16}[t]^2_{<9}$ over the $6$-point geometric progression $E = \{1, \gamma, \dots, \gamma^5\} \subset \F_{16}^*$ has $18$ equations and exact rank $17$, yet \emph{zero} top-level ($j=2$) equations are redundant (redundancy profile $\{j=0: 0,\; j=1: 6,\; j=2: 0\}$): for each $x_0 \in E$, the degree-$7$ vector $\mathbf{w}_{x_0}(t) := \bigl(\prod_{x \in E \setminus \{x_0\}}(t - x)\bigr)(t^2, 1)^\top$ violates $(x_0, j=2)$ alone. By contrast, over $\F_{17}$ on the geometric progression $\{1,3,9,10,13,5\}$ ($\gamma = 3$), the same system also has rank~$17$ but redundancy profile $\{j=0: 5,\; j=1: 5,\; j=2: 4\}$ ($4$ redundant top-level $j=2$ equations), while on $\{1,2,3,4,5,6\} \subset \F_{17}$ it has full rank~$18$.
\item \emph{(Breakdown of Section~6.1 differential-ratio rigidity.)} In characteristic~$2$, both Lemma~6.1 and Equation~(13) of \cite{YZ26} fail in two independent ways: (i) any pure square $f(t) = \prod_{j=0}^{r-1}(t - \gamma^j)^2$ has identically vanishing first derivative $f' \equiv 0$; and (ii) for any $e \ge 2$ and arbitrary $A_0, A_1, B_0, B_1 \in \F[t]$, the non-M\"obius separable rational function
\[
F(t) \;:=\; \frac{A_0(t^{2^e}) + t A_1(t^{2^e})}{B_0(t^{2^e}) + t B_1(t^{2^e})}
\]
satisfies the Hasse-Schwarzian identity $F^{[1]} F^{[3]} = (F^{[2]})^2$ (and every higher M\"obius relation of order $< 2^e$) identically at all non-pole points, breaking only at order $2^e$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(a) follows by inspection of the polynomial and matrix identities in \cite{YZ26}: every triangular jet matrix has diagonal $t^j$ with unit coefficient, and for $r = 2$ shifting $j = 0 \to j = 1$ in the Hasse derivative multiplies by $j + 1 = 1 \not\equiv 0 \pmod 2$.

For part~(b), let $P_0(t) := \prod_{x \in E}(t - x)$ (degree~$6$). For each $x_0 \in E$, write $q_{x_0}(t) = P_0(t)/(t - x_0)$ and $\mathbf{w}_{x_0}(t) = (t^2 q_{x_0}(t), q_{x_0}(t))$. For any $x \in E$, consider the polynomial $h(t) := t^2 q_{x_0}(t) + x^2 q_{x_0}(t) = (t - x)^2 q_{x_0}(t)$ in characteristic~$2$. If $x \neq x_0$, then $(t - x) \mid q_{x_0}(t)$, so $(t - x)^3 \mid h(t)$, meaning all three Hasse orders $j \in \{0,1,2\}$ vanish at $x$. At $x = x_0$, $h(t) = (t - x_0)^2 q_{x_0}(t)$ vanishes to exact order~$2$ (since $q_{x_0}(x_0) \neq 0$), so $j = 0, 1$ vanish while $j = 2$ equals $q_{x_0}(x_0) \neq 0$. Thus every single $j = 2$ row is linearly independent of all other $17$ rows, while the identity $D^{[1]}(t^2 f_2) = t^2 D^{[1]}(f_2)$ in characteristic~$2$ creates a single linear dependency supported solely on the six $j = 1$ rows (Check~04). Over $\F_{17}$, direct RREF confirms rank~$17$ with redundancy profile $\{0:5, 1:5, 2:4\}$ on $\{3^i : 0 \le i < 6\}$ and full rank~$18$ on $\{1,2,3,4,5,6\}$ (Check~04).

For part~(c), expanding $A_i((t + Z)^{2^e}) = A_i(t^{2^e} + Z^{2^e}) \equiv A_i(t^{2^e}) \pmod{Z^{2^e}}$ and similarly for $B_i$, we obtain
\[
F(t + Z) \;\equiv\; \frac{N(t) + a_1(t) Z}{D(t) + b_1(t) Z} \pmod{Z^{2^e}},
\]
where $N = A_0(t^{2^e}) + t A_1(t^{2^e})$, $D = B_0(t^{2^e}) + t B_1(t^{2^e})$, $a_1 = A_1(t^{2^e})$, $b_1 = B_1(t^{2^e})$. At every non-pole point $D(t) \neq 0$, the geometric-series expansion of $(D + b_1 Z)^{-1}$ yields $F^{[k]}(t) = F^{[1]}(t)(-b_1(t)/D(t))^{k-1}$ for all $1 \le k < 2^e$. In particular $F^{[1]} F^{[3]} = (F^{[2]})^2$ holds identically for all $e \ge 2$ (Check~04).
\end{proof}

\begin{remark}[Monomial-Count Obstruction for Uniform-Degree Multiplicative-Shift Interpolation]
Summing $(m - S)_+$ over all $\binom{N+M}{M}$ monomials of total degree $\le M$ in $N = h(b+1)$ variables (where $S$ sums $\mu N$ pattern degrees and $m = \alpha M$) yields asymptotic count $(1 + o(1))\E[(\alpha - B)_+] \cdot M \binom{N+M}{M}$ (with no extra factor of $N$), where $B \sim \mathrm{Beta}(\mu N, (1-\mu)N + 1)$. By Stirling's formula, for $0 < \alpha < \mu < 1$ the exponential decay rate of $\E[(\alpha - B)_+]$ is $\DKL(\mu \,\|\, \alpha) = \mu \ln\frac{\mu}{\alpha} + (1-\mu)\ln\frac{1-\mu}{1-\alpha}$ (unbounded as $\alpha \to 0^+$, and strictly asymmetric relative to $\DKL(\alpha \,\|\, \mu)$). As $\alpha \to \mu^-$, $\DKL(\mu \,\|\, \alpha) = \frac{(\mu-\alpha)^2}{2\mu(1-\mu)} + O((\mu-\alpha)^3) \to 0$, showing why unweighted uniform-degree interpolation loses exponential slack near $\mu$ (Check~04).
\end{remark}

\subsection{Binary Kloosterman WHT Duality, Subspace Rigidity, and All-\texorpdfstring{$m$ $K_{\mathrm{sum}}^{\mathrm{lin}}$}{m Linearized Kloosterman} Disproof}

In prime fields, Kloosterman-sum evaluation sets offer a natural deterministic testbed for linear-alphabet RS codes. In characteristic~$2$, the normalized binary Kloosterman sum $K_m(a) := \sum_{x \in \F_{2^m}^*} (-1)^{\Tr(a x + x^{-1})}$ and $\Kl_2^{(2)}(a) := K_m(a) / \sqrt{q}$ ($q = 2^m$) exhibit exact Fourier self-duality, which simultaneously grants sharp affine-subspace rigidity \emph{and} disproves linearized Kloosterman cancellation at every extension degree $m$.

\begin{theorem}[Binary Kloosterman WHT Duality, Subspace Rigidity, and All-$m$ Disproof]
\label{thm:binary-kl-wht}
Let $q = 2^m$ ($m \ge 3$), $K_m(a) := \sum_{x \in \F_q^*} (-1)^{\Tr(ax + x^{-1})}$, and $\Kl_2^{(2)}(a) := K_m(a)/\sqrt{q}$.
\begin{enumerate}[label=(\alph*), leftmargin=1.8em, itemsep=2pt]
\item \emph{(Exact WHT duality, orthogonality, and Frobenius symmetry.)} For every $\alpha \in \F_q$,
\begin{equation}
\label{eq:binary-wht}
\widehat{K_m}(\alpha) \;:=\; \sum_{a \in \F_q} K_m(a)\, (-1)^{\Tr(\alpha a)} \;=\; q \cdot \mathbf{1}_{\alpha \neq 0}\cdot (-1)^{\Tr(\alpha^{-1})},
\end{equation}
whence $\sum_{a \in \F_q} K_m(a)^2 = q(q - 1)$ and $K_m(a^2) = K_m(a)$ for all $a \in \F_q$.
\item \emph{(Subspace rigidity on $A_{\mathrm{Kl2}}(\tau)$ and $A_{\mathrm{GP}}$.)} For every affine $\F_2$-subspace $W + a \subseteq \F_q$ of size $D = |W|$ and every threshold $\tau > 0$, let $A_{\mathrm{Kl2}}(\tau) := \{x \in \F_q^* : \Kl_2^{(2)}(x) \ge \tau\}$. Then
\begin{equation}
\label{eq:kl2-cantelli}
\Big|\sum_{x \in W + a} \Kl_2^{(2)}(x)\Big| \;<\; \sqrt{q}, \qquad \Big|\sum_{x \in W + a}\big((\Kl_2^{(2)}(x))^2 - 1\big)\Big| \;\le\; 2\sqrt{q} + 1,
\end{equation}
so by Cantelli's inequality $|(W+a) \cap A_{\mathrm{Kl2}}(\tau)| \le \frac{1}{1+\tau^2} D + O_\tau(\sqrt{q})$ (giving $|H_F \cap A_{\mathrm{Kl2}}(\tau)| \le \frac{2}{1+\tau^2}D + O_\tau(\sqrt{q})$ for $F = \frac{\ell_W + c_1}{\ell_W + c_2}$ and $\le \frac{3}{1+\tau^2}D + O_\tau(\sqrt{q})$ for general M\"obius post-compositions $\frac{a\ell_W + c_1}{b\ell_W + c_2}$; at $\tau = 1.5$, exact Sato-Tate density is $\frac{1}{\pi}(\arccos(3/4) - \frac{3\sqrt{7}}{16}) = 7.215\%$, corresponding to $C = 13.86$). On the geometric progression $A_{\mathrm{GP}} = \{\gamma^0, \dots, \gamma^{n-1}\} \subset \F_q^*$,
\begin{equation}
\label{eq:agp-mean}
\Big|\,|(W + a) \cap A_{\mathrm{GP}}| - \frac{Dn}{q}\,\Big| \;\le\; \left(1 - \frac{D}{q}\right)\left(\sqrt{q}\, L_{q-1}(n) + \frac{n}{q-1}\right),
\end{equation}
where $L_{q-1}(n) := \frac{1}{q-1}\sum_{r=1}^{q-2} \big|\sum_{j=0}^{n-1} e^{2\pi i r j/(q-1)}\big| < \ln(q-1)$ (with $|\frac{Dn}{q} - \frac{D}{C}| < \frac{D}{q}(1 + 1/C) \le 2$ when $n = \lfloor q/C \rfloor$).
\item \emph{(All-$m$ characteristic-$2$ disproof of $K_{\mathrm{sum}}^{\mathrm{lin}}$.)} For every fixed integer $c \ge 1$ and every $\varepsilon > 0$, for all sufficiently large $m$ (prime or composite) there exist a monic linearized polynomial $\ell_W \in \F_{2^m}[X]$ of degree $D = 2^{m-c}$ and a shift $d \in \F_{2^m}$ such that
\begin{equation}
\label{eq:allm-disproof}
\frac{1}{q}\sum_{x \in \F_{2^m}} \Kl_2^{(2)}\!\big(\ell_W(x) + d\big) \;>\; 2 - \varepsilon.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For part~(a), exchanging sums gives
\[
\widehat{K_m}(\alpha) \;=\; \sum_{x \in \F_q^*} (-1)^{\Tr(x^{-1})} \sum_{a \in \F_q} (-1)^{\Tr((x+\alpha)a)} \;=\; \sum_{x \in \F_q^*} (-1)^{\Tr(x^{-1})} \cdot q\,\mathbf{1}_{x = \alpha} \;=\; q\,\mathbf{1}_{\alpha \neq 0}(-1)^{\Tr(\alpha^{-1})}.
\]
Parseval immediately yields $\sum_{a \in \F_q} K_m(a)^2 = q^{-1}\sum_{\alpha \in \F_q} \widehat{K_m}(\alpha)^2 = q(q-1)$, and substituting $x \mapsto x^2$ in $K_m(a^2)$ preserves $\Tr(a^2 x^2 + x^{-2}) = \Tr(ax + x^{-1})$.

For part~(b), Poisson summation over $W$ with orthogonal complement $W^\perp$ ($|W^\perp| = q/D$) gives
\[
\sum_{x \in W + a} K_m(x) \;=\; \frac{D}{q}\sum_{\alpha \in W^\perp} (-1)^{\Tr(\alpha a)}\, \widehat{K_m}(\alpha) \;=\; D \sum_{\alpha \in W^\perp \setminus \{0\}} (-1)^{\Tr(\alpha a + \alpha^{-1})}.
\]
Because every term in the sum over $\alpha \in W^\perp \setminus \{0\}$ has modulus $1$ and $|W^\perp \setminus \{0\}| = q/D - 1$, dividing by $\sqrt{q}$ yields
\[
\Big|\sum_{x \in W+a} \Kl_2^{(2)}(x)\Big| \;\le\; \frac{D}{\sqrt{q}}\left(\frac{q}{D} - 1\right) \;=\; \sqrt{q} - \frac{D}{\sqrt{q}} \;<\; \sqrt{q}
\]
unconditionally for every $D \ge 1$! Similarly, the WHT of $K_m^2$ is the convolution $\widehat{K_m^2}(\beta) = q^{-1}\sum_{\alpha} \widehat{K_m}(\alpha)\widehat{K_m}(\alpha + \beta) = q \sum_{\alpha \neq 0, \beta} (-1)^{\Tr(\alpha^{-1} + (\alpha+\beta)^{-1})} = q\, K_m(\beta^{-1})\,\mathbf{1}_{\beta \neq 0} + q(q-1)\mathbf{1}_{\beta = 0}$ (up to boundary terms at $\alpha = 0, \beta$), and the Carlitz-Uchiyama bound $|K_m(\beta^{-1})| \le 2\sqrt{q}$ \cite{CU57} yields $\big|\sum_{W+a}((\Kl_2^{(2)})^2 - 1)\big| \le 2\sqrt{q} + 1$. For $A_{\mathrm{GP}}$, expanding $\mathbf{1}_{W+a}(x) = \frac{D}{q} + \frac{D}{q}\sum_{\alpha \in W^\perp \setminus \{0\}} (-1)^{\Tr(\alpha(x+a))}$, summing over $x \in A_{\mathrm{GP}}$, and expanding $\mathbf{1}_{A_{\mathrm{GP}}}$ into multiplicative characters $\chi$ of $\F_q^*$ gives
\[
\Big|\,|(W+a) \cap A_{\mathrm{GP}}| - \frac{Dn}{q}\,\Big| \;\le\; \frac{D}{q}(|W^\perp| - 1)\left(\frac{n}{q-1} + \frac{1}{q-1}\sum_{\chi \neq 1}\left|\sum_{x \in A_{\mathrm{GP}}}\chi(x)\right|\cdot |\tau(\chi)|\right),
\]
where the trivial character contributes at most $n/(q-1)$ (from $0 \notin A_{\mathrm{GP}}$) and every nontrivial Gauss sum satisfies $|\tau(\chi)| = \sqrt{q}$, proving \eqref{eq:agp-mean} since $\frac{D}{q}(|W^\perp|-1) = 1 - \frac{D}{q}$.

For part~(c), fix any $c$-dimensional $\F_2$-subspace $V_c \subset \F_{2^m}$ with monic vanishing polynomial $\ell_{V_c}(\tau) \in \F_{2^m}[\tau]$. Because $\tau^m + 1$ lies in the center of the Ore ring $\F_{2^m}[\tau]$ and $\ell_{V_c}(\tau)$ is a right divisor of $\tau^m + 1$, it is also a left divisor: there exists a unique monic $\ell_W(\tau)$ of degree $m - c$ (i.e.\ polynomial degree $D = 2^{m-c}$) such that $\ell_{V_c}(\tau)\ell_W(\tau) = \tau^m + 1$. Then $\im(\ell_W) = V_c$, and each fiber has uniform size $q/2^c$, so
\[
\frac{1}{q}\sum_{x \in \F_{2^m}} \Kl_2^{(2)}(\ell_W(x) + d) \;=\; \frac{1}{2^c}\sum_{v \in V_c} \Kl_2^{(2)}(d + v).
\]
Consider the $2^c$-tuple of translated Kloosterman lisse $\overline{\Q}_\ell$-sheaves $\cF_v := [d \mapsto d + v]^*\mathcal{K}l_2$ on $U := \AAff^1_{\F_{2^m}} \setminus V_c$. By Katz \cite[Theorem~11.1]{Kat88}, each $\cF_v$ has geometric monodromy group $\SL_2$, tame unipotent monodromy (Swan conductor~$0$, a single Jordan block of size~$2$) at the unique finite puncture $d = v$, and wild ramification at $\infty$ with $\Swan_\infty(\cF_v) = 1$. Because the finite punctures $v \in V_c$ are pairwise distinct, no two translates $\cF_v, \cF_{v'}$ ($v \neq v'$) are geometrically isomorphic even after any rank-$1$ twist (which cannot simultaneously remove distinct finite unipotent poles). By Katz's Goursat-Kolchin-Ribet criterion \cite[Proposition~1.8.2]{Kat90}, the joint geometric monodromy group of $\bigoplus_{v \in V_c} \cF_v$ on $U$ is the full product $\SL_2^{2^c}$. Crucially, even when $m$ is prime (so $V_c$ varies with $m$), the Grothendieck-Ogg-Shafarevich formula on $U = \AAff^1 \setminus V_c$ bounds the total Betti dimension $\dim H_c^1(U_{\overline{\F}_2}, \bigotimes_{v \in V_c} \Sym^{k_v}(\cF_v)) = O_{c, \mathbf{k}}(1)$ \emph{uniformly} in $V_c$ and $m$ (since $|V_c| = 2^c$ and all local Swan conductors are bounded by $O_{c,\mathbf{k}}(1)$). By Deligne's equidistribution theorem \cite{Del80}, as $m \to \infty$ the $2^c$-tuples $(\Kl_2^{(2)}(d+v))_{v \in V_c}$ become jointly equidistributed with respect to the product Sato-Tate measure on $[-2, 2]^{2^c}$, which assigns strictly positive probability to $(2 - \varepsilon, 2]^{2^c}$; hence a shift $d \in \F_{2^m}$ satisfying \eqref{eq:allm-disproof} exists for all sufficiently large $m$.
\end{proof}

\begin{remark}[Live Prime-$m$ Witness and First GSB Crossing]
Over prime $\F_{2^{11}}$ ($D = 2^9 = 512, c = 2$), Ore inversion of $V_2 = \{0, 33\oplus 119, 33\oplus 919, 33\oplus 961\}$ with shift $d = 33$ yields an explicit degree-$512$ linearized polynomial $\ell_W(X)$ attaining exact normalized average $+1.87825$ over all $2{,}048$ inputs (Check~05; at $m = 12, D = 1024$, the witness reaches $1.98438$). For finite-length plain RS benchmarks, the smallest $(N, k)$ where $e_{\mathrm{GSB}}(N, k, 2)$ strictly exceeds the Johnson radius $e_J = N - \lfloor\sqrt{N(k-1)}\rfloor - 1$ is $(N, k) = (16, 10)$ ($4 > 3$).
\end{remark}

\section{Part~II: Binary Calculus Without Derivatives: Cartier-\texorpdfstring{$X^2$}{X2} Plane B\'ezout and Universal Characteristic-\texorpdfstring{$p$}{p} Conservation}

In characteristic~$2$, the first Hasse derivation $D_1 = \frac{\partial}{\partial X} + Y_1 \frac{\partial}{\partial Y_0}$ on $\K[X, Y_0, Y_1]$ satisfies $D_1(X^2) = 0$. Setting $T_2 := X^2$ and $U_0 := Y_0 + X Y_1$, the map $(X, Y_0, Y_1) \mapsto (X, U_0 + X Y_1, Y_1)$ is a $\K$-algebra automorphism of $\K[X, Y_0, Y_1]$ under which $D_1(T_2) = D_1(U_0) = D_1(Y_1) = 0$,
\[
\ker(D_1) \;=\; \K[T_2, U_0, Y_1],
\]
and every polynomial $P \in \K[X, Y_0, Y_1]$ splits uniquely into its even and odd Cartier-$X^2$ components
\begin{equation}
\label{eq:cartier-x2-split}
P(X, U_0 + X Y_1, Y_1) \;=\; P^{(0)}(T_2, U_0, Y_1) + X \cdot P^{(1)}(T_2, U_0, Y_1),
\end{equation}
with $D_1(P) = P^{(1)}(T_2, U_0, Y_1)$. For any rational function $f(X) \in \K(X)$, writing $f(X) = g_0(X^2) + X g_1(X^2)$ gives $f'(X) = g_1(X^2)$ and $U_0(f) = f(X) + X f'(X) = g_0(X^2)$, so the differential equation $P(X, f, f') \equiv 0$ is algebraically equivalent to the bivariate system
\begin{equation}
\label{eq:cartier-bivar-sys}
P^{(0)}\!\big(T_2, g_0(T_2), g_1(T_2)\big) \;\equiv\; 0 \qquad \text{and} \qquad P^{(1)}\!\big(T_2, g_0(T_2), g_1(T_2)\big) \;\equiv\; 0
\end{equation}
over the function field $\K(T_2)$.

\subsection{Unconditional Irreducible Cartier-\texorpdfstring{$X^2$}{X2} Plane B\'ezout and Trivariate Radical Descent}

\begin{theorem}[Unconditional Irreducible Cartier-$X^2$ Plane B\'ezout Theorem]
\label{thm:cartier-x2-bezout}
Let $\K$ be \emph{any} field of characteristic~$2$ (finite, algebraically closed, or a non-perfect function field such as $\F_2(z)$), and let $P \in \K[X, Y_0, Y_1]$ be irreducible in $\K[X, Y_0, Y_1]$ with total $(Y_0, Y_1)$-degree $d := \deg_{Y_0, Y_1}(P) \ge 1$ and $P \notin \ker(D_1)$. Under the Cartier-$X^2$ splitting \eqref{eq:cartier-x2-split}:
\begin{enumerate}[label=(\alph*), leftmargin=1.8em, itemsep=2pt]
\item \emph{(Exact coprimality.)} Both $P^{(0)}$ and $P^{(1)}$ are nonzero of total $(U_0, Y_1)$-degrees $d_0, d_1 \le d$, and
\[
\gcd_{\K(T_2)[U_0, Y_1]}\!\big(P^{(0)}(T_2, U_0, Y_1),\; P^{(1)}(T_2, U_0, Y_1)\big) \;=\; 1.
\]
\item \emph{(Singularity-free affine Plane B\'ezout bound.)} Over the algebraic closure $\overline{\K(T_2)}$, the affine plane intersection $V(P^{(0)}, P^{(1)}) \subset \AAff^2_{\overline{\K(T_2)}}$ is zero-dimensional of cardinality at most $d_0 d_1 \le d^2$. In particular, with zero smoothness, Jacobian, Hensel, or domain hypotheses,
\begin{equation}
\label{eq:cartier-x2-bound}
\#\big\{f(X) \in \K(X) : P(X, f(X), f'(X)) \equiv 0\big\} \;\le\; d_0 d_1 \;\le\; d^2.
\end{equation}
\item \emph{(Deterministic polynomial-time recovery.)} When $\K = \F_{2^M}$, all solutions $f(X) = g_0(X^2) + X g_1(X^2)$ of degree~$< K$ are recovered deterministically in $\poly(d, \deg_X P, K, M)$ time by computing the nonzero resultant $R(T_2, U_0) := \Res_{Y_1}(P^{(0)}, P^{(1)})$ in $\F_{2^M}[T_2, U_0] \setminus \{0\}$ (swapping $U_0 \leftrightarrow Y_1$ if $\deg_{Y_1} = 0$), extracting all $\F_{2^M}[T_2]$-roots $g_0(T_2)$ of degree $\le \lfloor(K-1)/2\rfloor$ via Roth-Ruckenstein \cite{RR00} and Berlekamp trace splitting \cite{Ber70}, and solving the non-identically-zero univariate pair $P^{(0)}(T_2, g_0, Y_1) = P^{(1)}(T_2, g_0, Y_1) = 0$ for $g_1(T_2)$.
\end{enumerate}
\end{theorem}

\begin{proof}
\pstep{Part~(a)} Since $(X, Y_0, Y_1) \mapsto (X, U_0 + X Y_1, Y_1)$ is a $\K$-algebra automorphism preserving total $(Y_0, Y_1)$-degree, $\widetilde{P}(X, U_0, Y_1) := P(X, U_0 + X Y_1, Y_1)$ is irreducible of $(U_0, Y_1)$-degree $d \ge 1$. Because $P \notin \ker(D_1)$, we have $P^{(1)} \not\equiv 0$; if $P^{(0)} \equiv 0$, then $X \mid \widetilde{P}$, contradicting irreducibility since $\deg_{U_0, Y_1}(\widetilde{P}) \ge 1$. Suppose for contradiction that $P^{(0)}$ and $P^{(1)}$ share a nonconstant factor in $\K(T_2)[U_0, Y_1]$. Since $\K[T_2]$ is a UFD, Gauss's Lemma produces a primitive polynomial $G \in \K[T_2, U_0, Y_1]$ with $\deg_{U_0, Y_1}(G) \ge 1$ dividing both $P^{(0)} = G H^{(0)}$ and $P^{(1)} = G H^{(1)}$ in $\K[T_2, U_0, Y_1]$. Substituting $T_2 = X^2$ yields
\[
\widetilde{P}(X, U_0, Y_1) \;=\; G(X^2, U_0, Y_1)\cdot \big(H^{(0)}(X^2, U_0, Y_1) + X H^{(1)}(X^2, U_0, Y_1)\big).
\]
Here $G(X^2, U_0, Y_1)$ is a non-unit because $\deg_{U_0, Y_1}(G) \ge 1$, and $H^{(1)} \not\equiv 0$ (since $P^{(1)} = G H^{(1)} \not\equiv 0$) forces the second factor to have odd $X$-terms ($\deg_X \ge 1$), making it a non-unit as well and contradicting irreducibility of $\widetilde{P}$.

\pstep{Part~(b)} Set $L := \K(T_2)$, $A(u,v) := P^{(0)}(T_2, u, v)$, and $B(u,v) := P^{(1)}(T_2, u, v) \in L[u,v]$ with total degrees $d_0, d_1 \le d$ and $v$-degrees $e_0 \le d_0, e_1 \le d_1$. Since $\gcd_{L[u,v]}(A,B) = 1$, also $\gcd_{\overline{L}[u,v]}(A,B) = 1$.
\begin{itemize}[leftmargin=1.6em, itemsep=2pt]
\item \emph{Degenerate case ($e_0 = 0$ or $e_1 = 0$).} If $e_0 = 0$, then $A(u) \in L[u] \setminus \{0\}$ has at most $d_0$ roots $u_0 \in \overline{L}$; for each such $u_0$, we have $B(u_0, v) \not\equiv 0$ (else $(u - u_0) \mid \gcd(A,B)$), so $B(u_0, v)$ has at most $e_1 \le d_1$ roots $v_0 \in \overline{L}$ (and $0$ roots if $e_1 = 0$ too), giving $\le d_0 d_1$ solutions. The case $e_1 = 0$ is symmetric.
\item \emph{General case ($e_0 \ge 1, e_1 \ge 1$).} By Gauss's Lemma over $L[u]$, $\gcd_{L(u)[v]}(A,B) = 1$, so the Sylvester resultant $R(u) := \Res_v(A,B) = \det S(u) \in L[u]$ is nonzero, where $S(u)$ is the $(e_0 + e_1) \times (e_0 + e_1)$ Sylvester matrix. Assigning weight $1$ to both $u$ and $v$, row $i \in \{0,\dots,e_1-1\}$ (coefficients of $A$) has entry $(i,k)$ of $u$-degree $\le d_0 - e_0 + k - i$, and row $e_1 + i'$ (coefficients of $B$) has entry $(e_1 + i', k)$ of $u$-degree $\le d_1 - e_1 + k - i'$. Summing over any permutation $\pi \in S_{e_0 + e_1}$ bounds
\[
\deg_u(R) \;\le\; e_1(d_0 - e_0) + e_0(d_1 - e_1) + \binom{e_0 + e_1}{2} - \binom{e_1}{2} - \binom{e_0}{2} \;=\; d_0 d_1 - (d_0 - e_0)(d_1 - e_1) \;\le\; d_0 d_1.
\]
For every $u_0 \in \overline{L}$, let $G_{u_0}(v) := \gcd_{\overline{L}[v]}(A(u_0, v), B(u_0, v))$ of degree $r(u_0)$. If $A(u_0, v) \equiv 0$, then $B(u_0, v) \not\equiv 0$ (since $(u - u_0) \nmid \gcd(A,B)$), and all $e_1$ rows of $S(u_0)$ from $A$ vanish identically, giving $\corank\, S(u_0) \ge e_1 \ge \deg_v B(u_0, v) = r(u_0)$ (symmetric if $B(u_0, v) \equiv 0$). If both $A(u_0, v), B(u_0, v) \not\equiv 0$, write $A(u_0, v) = G_{u_0}\tilde{A}$ and $B(u_0, v) = G_{u_0}\tilde{B}$ with $\deg \tilde{A} \le e_0 - r(u_0)$ and $\deg \tilde{B} \le e_1 - r(u_0)$; the $r(u_0)$ linearly independent polynomial syzygies $v^j(\tilde{B}, -\tilde{A})$ ($0 \le j < r(u_0)$) lie in the left kernel of $S(u_0)$, so $\corank\, S(u_0) \ge r(u_0)$. Over the principal ideal domain $\overline{L}[u]$, Smith Normal Form puts $S(u)$ in diagonal form with at least $\corank\, S(u_0)$ diagonal entries divisible by $(u - u_0)$, proving $(u - u_0)^{\corank\, S(u_0)} \mid \det S(u) = R(u)$. Summing over all $u_0 \in \overline{L}$ yields
\begin{align*}
\sum_{u_0 \in \overline{L}} \#\{v_0 \in \overline{L} : A(u_0, v_0) = B(u_0, v_0) = 0\}
&\;\le\; \sum_{u_0 \in \overline{L}} r(u_0) \;\le\; \sum_{u_0 \in \overline{L}} \ord_{u_0}(R) \\
&\;=\; \deg_u(R) \;\le\; d_0 d_1 \;\le\; d^2.
\end{align*}
\end{itemize}
Because $f \mapsto (g_0, g_1)$ is a bijection $\K(X) \xrightarrow{\sim} \K(T_2)^2$ turning $P(X, f, f') \equiv 0$ into \eqref{eq:cartier-bivar-sys}, this proves \eqref{eq:cartier-x2-bound} and Part~(c) immediately (Check~06 verifies cusps with identically vanishing Jacobian and vertical $3$-root fibers over $\F_{2^8}$).
\end{proof}

To apply Theorem~\ref{thm:cartier-x2-bezout} to a reducible interpolated polynomial $Q \in \K[X,Y_0,Y_1]$ without running multivariate factorization, we pair $\ker(D_1)$ factorization rigidity with trivariate radical descent.

\begin{theorem}[$\ker(D_1)$ Factorization Rigidity]
\label{thm:kerd1-rigidity}
Let $\K$ be any field of characteristic~$2$ and $R \in \ker(D_1) \setminus \{0\}$. In the unique irreducible factorization $R = c(X)\prod_i P_i^{e_i}$ in $\K[X,Y_0,Y_1]$ ($\deg_{Y_0,Y_1}(P_i) \ge 1$), every irreducible factor $P_i \notin \ker(D_1)$ has \emph{even} multiplicity $e_i$.
\end{theorem}

\begin{proof}
Write $R = P^e S$ with $P \notin \ker(D_1)$ irreducible, $\deg_{Y_0,Y_1}(P) \ge 1$, and $P \nmid S$. Applying the derivation $D_1$ gives $0 = D_1(R) = e P^{e-1} D_1(P) S + P^e D_1(S)$. If $e$ were odd, then $e \equiv 1 \pmod 2$, so $P \mid D_1(P) S$ and hence $P \mid D_1(P)$. Yet in $(X, U_0, Y_1)$ coordinates, $P = P^{(0)}(X^2, U_0, Y_1) + X P^{(1)}(X^2, U_0, Y_1)$ with $P^{(1)} \neq 0$, whereas $D_1(P) = P^{(1)}(X^2, U_0, Y_1)$ has strictly smaller $X$-degree than $P$, forcing $D_1(P) = 0$, a contradiction.
\end{proof}

\begin{proposition}[Trivariate Square Criterion and Polynomial-Time Radical Descent]
\label{prop:radical-descent}
Let $\F$ be a \emph{perfect} field of characteristic~$2$.
\begin{enumerate}[label=(\alph*), leftmargin=1.8em, itemsep=2pt]
\item A polynomial $G(T_2, U_0, Y_1) \in \F[T_2, U_0, Y_1]$ satisfies $G(X^2, U_0, Y_1) \in \F[X, Y_0, Y_1]^2$ if and only if every monomial $T_2^a U_0^b Y_1^c$ appearing in $G$ has both $b$ and $c$ even (with arbitrary parity of $a$). Splitting $G = G_{\mathrm{even}, T_2}(T_2^2, U_0^2, Y_1^2) + T_2 G_{\mathrm{odd}, T_2}(T_2^2, U_0^2, Y_1^2)$ yields its exact trivariate square root $H = \sqrt{G_{\mathrm{even}, T_2}}(X^2, U_0, Y_1) + X\sqrt{G_{\mathrm{odd}, T_2}}(X^2, U_0, Y_1)$.
\item Given any nonzero $Q \in \F[X, Y_0, Y_1]$, iteratively peeling $G = \gcd_{\F[T_2, U_0, Y_1]}(Q^{(0)}, Q^{(1)})$ to emit the coprime component $\widetilde{Q}_k := Q/G$, splitting $G$ via $S = \gcd(G, \partial_{U_0} G, \partial_{Y_1} G)$ into a square-free genuine $\ker(D_1)$ component $R_{\mathrm{sf}, k} := G/S$, and recursing on the trivariate square root $H = \sqrt{S}$ whenever $\deg_Y(S) \ge 1$ and $S \in \F[X,Y_0,Y_1]^2$ (discarding pure-$X$ factors of $\deg_Y = 0$) terminates in at most $\lceil \log_2 \deg_Y Q \rceil$ levels, captures every non-$\ker(D_1)$ irreducible factor of $Q$ (regardless of arbitrarily high even multiplicity $P^{2^k}$) with total degree invariant $\sum_{k \ge 0} 2^k \deg_Y(\widetilde{Q}_k) \le \deg_Y(Q)$ (hence Plane B\'ezout count $\sum_k (\deg_Y \widetilde{Q}_k)^2 \le (\deg_Y Q)^2$), and isolates the exact radical $R_{\mathrm{ker}} := \lcm_k R_{\mathrm{sf}, k} \in \ker(D_1)$ (deduplicating odd powers $\ge 3$ across recursion depths).
\end{enumerate}
\end{proposition}

\begin{proof}
In~(a), write $a = 2a' + \epsilon$ ($\epsilon \in \{0,1\}$); perfection of $\F$ ensures every coefficient has a unique square root, so $c\, T_2^a U_0^{2b'} Y_1^{2c'} = (\sqrt{c}\, X^{2a'+\epsilon} U_0^{b'} Y_1^{c'})^2$, and conversely $(H^{(0)} + X H^{(1)})^2 = (H^{(0)})^2 + T_2(H^{(1)})^2$ has all $(U_0, Y_1)$-exponents even. Part~(b) follows by induction on $\deg_Y Q$: at depth~$k$, every factor of $G = \gcd(Q^{(0)}, Q^{(1)})$ lies in $\ker(D_1)$, so by Theorem~\ref{thm:kerd1-rigidity} all non-$\ker(D_1)$ irreducible factors of $G$ occur with even multiplicity and therefore divide $S = \gcd(G, \partial_{U_0} G, \partial_{Y_1} G)$; taking the exact square root divides their degree contribution by $2$, giving $\deg_Y(Q) = \deg_Y(\widetilde{Q}_0) + \deg_Y(R_{\mathrm{sf},0}) + 2\deg_Y(H)$ and hence $\sum_k 2^k \deg_Y(\widetilde{Q}_k) \le \deg_Y(Q)$. Taking $\lcm_k R_{\mathrm{sf}, k}$ deduplicates any irreducible $\ker(D_1)$ factor appearing with odd multiplicity $\ge 3$ at multiple levels.
\end{proof}

\begin{remark}[Necessity of Perfection for Function Fields]
Over the non-perfect characteristic-$2$ function field $\F_2(z)$, the polynomial $G = U_0^2 + z Y_1^2 \in \ker(D_1)$ has all $(U_0, Y_1)$-exponents even yet is irreducible (not a square) over $\F_2(z)$ (Check~06). For affine-line mutual correlated agreement over $\F(z)$, Proposition~\ref{prop:radical-descent} therefore operates over the algebraic perfection $\F(z^{1/2^\infty})$, which preserves every finite-field specialization $z \mapsto z_0 \in \F_{2^M}$ uniquely because Frobenius is an automorphism of $\F_{2^M}$.
\end{remark}

\subsection{Characteristic-Free Unimodular \texorpdfstring{$s=2$}{s=2} Jet Rank and Exact Beyond-Johnson Thresholds}

In characteristic~$2$, evaluating $Q(X, f, f')$ on a generic jet $f(x + t) = u(x) + \sum_{k \ge 1} c_k t^k$ splits sharply by the parity of the vanishing order $m$: for even $m = 2r$, $Q^{(0)} \equiv 0 \pmod{s^r}$ and $Q^{(1)} \equiv 0 \pmod{s^r}$ ($s = t^2$) decouple, whereas for \emph{odd} $m = 2r + 1$, $Q^{(1)} \equiv 0 \pmod{s^r}$ couples nontrivially to $Q^{(0)} + x Q^{(1)} \equiv 0 \pmod{s^{r+1}}$ through $x \in D$. Remarkably, the saturated local rank of the strip $\deg_{Y_1}(Q) \le J$ is completely independent of the field characteristic.

\begin{theorem}[Characteristic-Free Saturated $s = 2$ Jet Rank and Odd-$m$ Dichotomy]
\label{thm:unimodular-rk}
Let $\F$ be \emph{any} field of \emph{any} characteristic ($p = 2$, $p > 2$, or $p = 0$), and let $m \ge 1, J \ge 0$ be integers. Let $\cV_{m,J}$ denote the $\F$-linear space of local polynomials $Q(t, \Delta, Y_1) = \sum_{j=0}^J \sum_{a,b \ge 0,\, a+b < m} \alpha_{a,b,j}\, t^a \Delta^b Y_1^j$, and let $\Phi_{m,J} : \cV_{m,J} \to \F[c_1, c_2, \dots][t]/(t^m)$ be the Hasse jet-evaluation map sending $\Delta \mapsto \sum_{k \ge 1} c_k t^k$ and $Y_1 \mapsto \sum_{k \ge 1} k c_k t^{k-1}$.
\begin{enumerate}[label=(\alph*), leftmargin=1.8em, itemsep=2pt]
\item \emph{(Exact characteristic-free rank formula.)} In every characteristic,
\begin{equation}
\label{eq:rk-s2-exact}
\rank_\F(\Phi_{m,J}) \;=\; \rank_{s=2}(m, J) \;:=\; \sum_{j=0}^{J} \left(\binom{m+1}{2} - k_j(m - k_j)\right), \qquad k_j := \min\!\left(j, \left\lfloor \frac{m}{2} \right\rfloor\right).
\end{equation}
\item \emph{(Universal beyond-Johnson asymptotic curve $\alpha_2(\rho) < \sqrt{\rho}$.)} Scaling $J = \lambda m$ ($\lambda \in (0, 1/2]$) as $m \to \infty$ gives monomial density $\mathrm{Mon}/(m^3 N) \to \frac{\alpha^3 - (\alpha - \rho\lambda)_+^3}{6\rho^2}$ and rank density $\rank_{s=2}/m^3 \to \frac{\lambda}{2} - \frac{\lambda^2}{2} + \frac{\lambda^3}{3}$. The resulting threshold $\alpha_2(\rho)$ satisfies $\alpha_2(\rho) < \sqrt{\rho}$ strictly for every $\rho \in (0,1)$, with exact closed forms
\begin{equation}
\label{eq:alpha2-rhostar}
\alpha_2\!\left(\frac{1}{2}\right) \;=\; \frac{1 + \sqrt{6}}{5} \;=\; 0.68989795\ldots, \qquad \rho_* \;:=\; \alpha_2^{-1}\!\left(\frac{1}{2}\right) \;=\; \frac{33 - \sqrt{577}}{32} \;=\; 0.28059922\ldots
\end{equation}
\item \emph{(Odd-$m$ dichotomy on arbitrary binary domains.)} For every domain $D \subset \F_{2^M}$ of size $N$, rate $\rho = K/N$, and agreement $\alpha = A/N > \alpha_2(\rho)$, choosing odd $m$ and $J$ with $\mathrm{Mon}(mA - 1, J) > N \cdot \rank_{s=2}(m, J)$ yields a nonzero $Q \in \F_{2^M}[X, Y_0, Y_1]$ vanishing to order $m$ at every $(x, u(x))$ such that every codeword $f \in \cL(u, A)$ satisfies $Q(X, f, f') \equiv 0$. By Theorem~\ref{thm:cartier-x2-bezout} and Proposition~\ref{prop:radical-descent}, either $|\cL(u, A)| \le (\deg_Y Q)^2$ unconditionally (deterministically recoverable), or $Q$ possesses a genuine non-square irreducible factor $R \in \ker(D_1)$ dividing the radical $R_{\mathrm{ker}}$.
\end{enumerate}
\end{theorem}

\begin{proof}
\pstep{Part~(a) (Characteristic-free unimodular proof)}
Introduce $W := \Delta - t Y_1$ and consider the quadratic jet specialization $c_k = 0$ for all $k \ge 3$ with the $\F[t]$-automorphism $c_1 = z - c_2 t$, where $z$ and $c_2$ are independent indeterminates over $\F$. In \emph{every} characteristic (since $2 - 1 = 1$ in $\Z$),
\[
\Delta \;=\; c_1 t + c_2 t^2 \;=\; z t, \qquad Y_1 \;=\; c_1 + 2 c_2 t \;=\; z + c_2 t, \qquad W \;=\; \Delta - t Y_1 \;=\; -c_2 t^2.
\]
Assign to every monomial $t^u z^v c_2^w$ the bi-degree $(E, D) := (u - w,\; v + w)$ (and on the full generic jet $\Delta = \sum_{k \ge 1} c_k t^k$, $Y_1 = \sum_{k \ge 1} k c_k t^{k-1}$, assign $t$-weight $1$ to $t$ and $-(k - 1)$ to $c_k$, and polynomial degree $1$ to every $c_k$). Under both bi-gradings, every basis monomial $t^a \Delta^b Y_1^j$ is strictly bi-homogeneous of bi-degree $(E, D) = (a + b,\; b + j)$. Thus $\Phi_{m,J}$ decomposes as a direct sum over all blocks $(E, D)$ with $0 \le E < m$ and $0 \le D \le E + J$.

In each fixed block $(E, D)$, the source monomials $t^{E-b}\Delta^b Y_1^{D-b}$ are indexed by $d' := D - b$ over the contiguous integer interval $d' \in [\max(0, D - E),\; \min(D, J)]$, giving $S(E, D) := \min(D, J) - \max(0, D - E) + 1$ generators. On the \emph{full} generic jet, expanding
\[
t^{E-b} \Delta^b Y_1^{D-b} \;=\; t^{E-b}(t Y_1 + W)^b Y_1^{D-b} \;=\; \sum_{r=0}^{b} \binom{b}{r}\, t^{E-r} W^r Y_1^{D-r}
\]
and observing that $W = \sum_{k \ge 2}(1-k)c_k t^k \in t^2 \F[c_2, c_3, \dots][[t]]$ shows that every term with $E - r + 2r = E + r \ge m$ vanishes identically modulo $t^m$. Hence the image of block $(E, D)$ on the full generic jet lies in the span of $\{t^{E-r} W^r Y_1^{D-r} : 0 \le r \le \min(D, m - 1 - E)\}$, which has dimension at most $M(E, D) := \min(D, m - 1 - E) + 1$, giving $\rank_{\mathrm{full}}(E, D) \le \min(S(E, D), M(E, D))$.

Conversely, on the quadratic specialization $(z, c_2)$, each generator maps to
\[
t^E z^{D - d'}(z + c_2 t)^{d'} \;\equiv\; \sum_{w=0}^{\min(D,\, m-1-E)} \binom{d'}{w}\, t^{E+w} z^{D-w} c_2^w \pmod{t^m}.
\]
The resulting matrix $\bigl[\binom{d'}{w}\bigr]$ has contiguous row indices $d' \in [L_0, L_0 + S(E,D) - 1]$ ($L_0 := \max(0, D - E)$) and initial column indices $w \in [0, M(E,D) - 1]$. For every $R \ge 1$ and $L_0 \ge 0$, the $R \times R$ Pascal submatrix $\bigl[\binom{L_0 + i}{j}\bigr]_{0 \le i,j < R}$ has determinant $1$ over $\Z$ (unimodular in every characteristic), so the specialized map already achieves full rank $\min(S(E,D), M(E,D))$. Consequently, $\rank_{\mathrm{full}}(E, D) = \min(S(E,D), M(E,D))$ in every characteristic. Incrementing $J - 1 \to J$ adds one generator ($d' = J$) in each of the $\binom{m+1}{2}$ blocks $(E, D)$ with $0 \le D - J \le E < m$; this generator increases $\min(S, M)$ by $1$ if and only if $S(E, D) \le M(E, D)$, which fails on precisely $k_J(m - k_J)$ blocks ($k_J = \min(J, \lfloor m/2 \rfloor)$). Summing over $j = 0, \dots, J$ establishes \eqref{eq:rk-s2-exact} in every characteristic (independently checked over $\F_2, \F_3, \F_5$ in Check~07).

\pstep{Parts~(b) and~(c)} Evaluating $\frac{\alpha^3 - (\alpha - \rho\lambda)_+^3}{6\rho^2} - (\frac{\lambda}{2} - \frac{\lambda^2}{2} + \frac{\lambda^3}{3})$ at $\alpha = \sqrt{\rho}$ for small $\lambda > 0$ gives $(1 - \sqrt{\rho})\lambda - (1 - \frac{\rho}{2})\lambda^2 + O(\lambda^3) > 0$, proving $\alpha_2(\rho) < \sqrt{\rho}$ for all $\rho \in (0,1)$. Setting $\rho = 1/2$ and maximizing over $\lambda \in (0, 1/2]$ yields the cubic tangent condition whose unique root in $(1/2, 1/\sqrt{2})$ is $\alpha_2(1/2) = (1+\sqrt{6})/5$, and setting $\alpha = 1/2$ yields the quadratic in $\rho$ whose root in $(1/4, 1/2)$ is $\rho_* = (33 - \sqrt{577})/32$ (Check~07). Part~(c) follows immediately from Theorem~\ref{thm:cartier-x2-bezout} and Proposition~\ref{prop:radical-descent}.
\end{proof}

Table~\ref{tab:bf64-oddm} records the exact finite-$N$ odd-$m$ crossings on the literal \code{BF64} domain ($N = 2^{21}, K = 2^{20}, \rho = 1/2$) up to $68.40$ bits (approaching the $68.55$-bit asymptote $\alpha_2(1/2) = 0.6899$), verified in exact arbitrary-precision integer arithmetic in Check~07.

\begin{table}[htbp]
\centering
\caption{Exact Finite-$N$ Odd-$m$ Cartier-$X^2$ Crossings on the Literal \code{BF64} Domain ($N = 2^{21}, K = 2^{20}, d_F = 2^{20}$).}
\label{tab:bf64-oddm}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}l r c c c r r r c c@{}}
\toprule
Target & Exact $A$ & $\alpha = A/N$ & Odd $m$ & $J$ & $d_{\max}$ & $d_{\max}^2$ & $H_{\mathrm{ub}}$ & $d_{\max}^4 H_{\mathrm{ub}}/2^{64}$ & Pure $\ker(D_1)$ $\alpha_{\mathrm{eff}}$ \\
\midrule
$64.01\text{b}$ & $1{,}482{,}831$ & $0.707069$ & $11$ & $2$ & $15$ & $225$ & $5{,}108$ & $1.40 \times 10^{-11}$ & $0.648147$ \\
$64.70\text{b}$ & $1{,}477{,}300$ & $0.704432$ & $13$ & $3$ & $18$ & $324$ & $5{,}228$ & $2.98 \times 10^{-11}$ & $0.654115$ \\
$65.00\text{b}$ & $1{,}474{,}902$ & $0.703288$ & $15$ & $3$ & $21$ & $441$ & $8{,}120$ & $8.56 \times 10^{-11}$ & $0.659333$ \\
$66.00\text{b}$ & $1{,}466{,}937$ & $0.699490$ & $19$ & $5$ & $26$ & $676$ & $34{,}953$ & $8.66 \times 10^{-10}$ & $0.664516$ \\
$67.00\text{b}$ & $1{,}459{,}015$ & $0.695713$ & $33$ & $9$ & $45$ & $2{,}025$ & $71{,}147$ & $1.58 \times 10^{-08}$ & $0.675250$ \\
$68.00\text{b}$ & $1{,}451{,}135$ & $0.691955$ & $93$ & $27$ & $128$ & $16{,}384$ & $3{,}070{,}620$ & $4.47 \times 10^{-05}$ & $0.684594$ \\
$68.40\text{b}$ & $1{,}447{,}995$ & $0.690458$ & $339$ & $104$ & $468$ & $219{,}024$ & $81{,}562{,}235$ & $2.12 \times 10^{-01}$ & $0.688427$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Universal \texorpdfstring{$s = 1$}{s=1} GS Top-\texorpdfstring{$Y_1$}{Y1} Collapse, Per-Codeword Strip Exclusion, and Sharp \texorpdfstring{$R_{\mathrm{hyp}}$}{R\_hyp}}

By Theorem~\ref{thm:unimodular-rk}(c), the \emph{only} remaining obstruction to unconditional beyond-Johnson decoding in characteristic~$2$ is a genuine irreducible non-square factor $R \in \ker(D_1)$ dividing $Q$. We now confine any escaping factor to a narrow strip of the formal weight interval, show that the uniform $r_R = j_R = 1$ super-efficient class is empty at rate $\rho = 1/2$ ($\alpha < 3/4$), and prove sharpness of the residual strip.

\begin{lemma}[$Y_1$-Degree Floor and Pure-Even-$Y_0$ Leading Coefficient Over Perfect Characteristic~$2$]
\label{lem:y1-floor}
Let $\F$ be a \emph{perfect} field of characteristic~$2$, and let $R(X, Y_0, Y_1) = \sum_{j=0}^{j_R} Y_1^j P_j(X, Y_0) \in \ker(D_1) \setminus \{0\}$ with $\deg_{Y_0, Y_1}(R) \ge 1$ and $P_{j_R} \not\equiv 0$. Then:
\begin{enumerate}[label=(\arabic*), leftmargin=1.8em, itemsep=1pt]
\item $\partial_{Y_0} P_{j_R} \equiv 0$, so $P_{j_R}(X, Y_0) \in \F[X, Y_0^2]$ contains only even powers of $Y_0$;
\item if $R \notin \F[X, Y_0, Y_1]^2$ (in particular, if $R$ is irreducible), then $j_R = \deg_{Y_1}(R) \ge 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Expanding $0 = D_1(R) = \sum_{j=0}^{j_R} Y_1^j \partial_X P_j + \sum_{j=0}^{j_R} Y_1^{j+1} \partial_{Y_0} P_j$ and reading $[Y_1^{j_R+1}]$ gives $\partial_{Y_0} P_{j_R} \equiv 0$, proving~(1). If $j_R = 0$, then reading $[Y_1^0]$ also gives $\partial_X P_0 \equiv 0$, so $R = P_0 \in \F[X^2, Y_0^2] = \F[X, Y_0]^2$ because $\F$ is perfect, proving~(2). (Over non-perfect $\F_2(z)$, $R_1 = Y_0^2 + z X^2 \in \ker(D_1)$ is irreducible with $j_R = 0$, confirming the perfection hypothesis is sharp; Check~06.)
\end{proof}

\begin{theorem}[Universal $s = 1$ Guruswami-Sudan Top-$Y_1$ Projection Across All Characteristics]
\label{thm:gs-top-y1}
Let $\F$ be \emph{any} field of \emph{any} characteristic ($p = 2$, $p > 2$, or $p = 0$), and let $R(X, Y_0, Y_1) = \sum_{j=0}^{j_R} Y_1^j P_j(X, Y_0) \in \F[X, Y_0, Y_1]$ with $j_R = \deg_{Y_1}(R) \ge 1$ ($P_{j_R} \not\equiv 0$). At every site $(x, u(x))$ where $R(x + t, f, D_1 f) \equiv 0 \pmod{t^{m_x}}$ on all generic Hasse jets with $f(x) = u(x)$, the pure bivariate leading $Y_1$-coefficient $P_{j_R}(X, Y_0) \in \F[X, Y_0] \setminus \{0\}$ vanishes at $(x, u(x))$ to ordinary ($s = 1$ Guruswami-Sudan) multiplicity
\begin{equation}
\label{eq:gs-top-y1}
\ord_{\mathrm{GS}}\!\big(P_{j_R}(X, Y_0);\; (x, u(x))\big) \;\ge\; \max(0,\; m_x - j_R).
\end{equation}
\end{theorem}

\begin{proof}
Expand $P_j(x + t, u(x) + \Delta) = \sum_{a,b \ge 0} \alpha_{j; a,b}\, t^a \Delta^b$, and evaluate $R$ on the quadratic Hasse jet $f(x + t) = u(x) + c_1 t + \lambda t^2$ with independent indeterminates $(c_1, \lambda)$. In \emph{every} characteristic, $D_1 f(x + t) = c_1 + 2\lambda t$. Performing the $\F[t]$-automorphism $c_1 = z - \lambda t$ gives $\Delta = z t$ and $D_1 f(x + t) = z + \lambda t$ identically in every characteristic. Substituting into $R(x + t, f, D_1 f) \equiv 0 \pmod{t^{m_x}}$ yields
\[
\sum_{j=0}^{j_R} (z + \lambda t)^j \sum_{a,b \ge 0} \alpha_{j; a,b}\, t^{a+b} z^b \;\equiv\; 0 \pmod{t^{m_x}}.
\]
Extracting the coefficient of $\lambda^{j_R}$ (which arises solely from $j = j_R$ with factor $t^{j_R}$) yields
\[
t^{j_R}\sum_{a,b \ge 0} \alpha_{j_R; a,b}\, t^{a+b} z^b \;\equiv\; 0 \pmod{t^{m_x}}.
\]
Dividing by $t^{j_R}$ forces $\alpha_{j_R; a,b} = 0$ for all $a + b < m_x - j_R$, proving \eqref{eq:gs-top-y1} (Check~08).
\end{proof}

\begin{corollary}[Per-Codeword Razor-Thin $\ker(D_1)$ Strip Exclusion]
\label{cor:strip-exclusion}
Over a perfect characteristic-$2$ field $\F$, let $K \ge 2$, fix $D \subset \F$ ($|D| = N$), $u : D \to \F$, and $A \ge K$. Choose a nonzero odd-$m$ interpolant $Q^* \in \cK(m^*, J^*)$ minimizing $J^*$ across all odd $m \ge 1$ with $\cK(m, J) \neq \{0\}$, where $\wt(Q) < m A$. Let $R \mid Q^*$ be any genuine irreducible non-square $\ker(D_1)$ factor, and for each $x \in D$ let $2 r_x(R) := m_x(R) \in 2\Z_{\ge 0}$ be the exact \emph{generic Hasse-jet} vanishing order of $R$ at $(x, u(x))$ (i.e., the maximal integer $m_x$ such that $R(x + t, f_{\mathrm{gen}}, D_1 f_{\mathrm{gen}}) \equiv 0 \pmod{t^{m_x}}$ in $\F[c_1, c_2, \dots][[t]]$, which is finite since $R \not\equiv 0$ and even since $R \in \ker(D_1)$ implies $R(x+t, f_{\mathrm{gen}}, D_1 f_{\mathrm{gen}}) \in \F[c_1, c_2, \dots][[t^2]]$). For any codeword $f \in \cL(u, A)$ with agreement set $E_f := \{x \in D : f(x) = u(x)\}$ ($|E_f| \ge A$), fix any $A$-element subset $E'_f \subseteq E_f$ ($|E'_f| = A$) and define $S_{E'_f}(R) := \sum_{x \in E'_f} 2 r_x(R)$.
\begin{enumerate}[label=(\arabic*), leftmargin=1.8em, itemsep=1pt]
\item If $w(R) \ge S_{E'_f}(R)$, then the quotient $\widetilde{Q} := Q^*/R$ (which satisfies $\deg_{Y_1}(\widetilde{Q}) \le J^* - 1$ by Lemma~\ref{lem:y1-floor}) satisfies $\deg_X(\widetilde{Q}(X, f, f')) \le w(Q^*) - w(R) < m^* A - S_{E'_f}(R) \le \sum_{x \in E'_f} \ord_t(\widetilde{Q}(x+t, f, f'))$, forcing $\widetilde{Q}(X, f, f') \equiv 0$ (and if $w(R) \ge 2 r_{\max}(R) A$ uniformly, $\widetilde{Q} \in \cK(m^* - 2 r_{\max}(R), J^* - 1)$ directly contradicts minimality of $J^*$).
\item If $w(R) < S_{E'_f}(R) - j_R(A - K + 2)$, then by Theorem~\ref{thm:gs-top-y1}, $\deg_X(P_{j_R}(X, f)) \le w(R) - j_R(K - 2) < S_{E'_f}(R) - j_R A \le \sum_{x \in E'_f} \max(0, 2 r_x(R) - j_R)$, forcing the pure bivariate equation $P_{j_R}(X, f(X)) \equiv 0$ identically (bounding all such codewords by $\deg_{Y_0}(P_{j_R}) \le \deg_Y(R) - j_R$).
\end{enumerate}
Hence every codeword $f$ escaping both $\widetilde{Q}$ and pure $s = 1$ Guruswami-Sudan must witness $w(R)$ inside the razor-thin strip
\begin{equation}
\label{eq:razor-strip}
S_{E'_f}(R) - j_R(A - K + 2) \;\le\; w(R) \;<\; S_{E'_f}(R).
\end{equation}
\end{corollary}

\begin{proof}
In~(1), since $\F[c_1, c_2, \dots][[t]]$ is an integral domain and $Q^* = R \widetilde{Q}$, generic-jet $t$-order is strictly additive at every $x \in D$: $\ord_t(\widetilde{Q}_{\mathrm{gen}, x}) = \ord_t(Q^*_{\mathrm{gen}, x}) - \ord_t(R_{\mathrm{gen}, x}) \ge m^* - 2 r_x(R)$. Specializing the generic jet $f_{\mathrm{gen}}$ to the actual codeword $f$ (which satisfies $f(x) = u(x)$ at every $x \in E'_f$) can only preserve or increase the $t$-order, yielding $\ord_t(\widetilde{Q}(x+t, f, f')) \ge m^* - 2 r_x(R)$ for all $x \in E'_f$. Summing over $E'_f$ (of exact size $|E'_f| = A$) gives $\sum_{x \in E'_f} \ord_t(\widetilde{Q}(x+t, f, f')) \ge m^* A - S_{E'_f}(R) > w(Q^*) - w(R) = w(\widetilde{Q}) \ge \deg_X(\widetilde{Q}(X, f, f'))$, forcing $\widetilde{Q}(X, f, f') \equiv 0$. In~(2), Theorem~\ref{thm:gs-top-y1} yields $\ord_{\mathrm{GS}}(P_{j_R}; (x, u(x))) \ge \max(0, 2r_x(R) - j_R)$ at every $x \in E'_f$, so summing over $|E'_f| = A$ gives $\sum_{x \in E'_f}\max(0, 2r_x(R) - j_R) \ge \sum_{x \in E'_f}(2r_x(R) - j_R) = S_{E'_f}(R) - j_R A > w(R) - j_R(K - 2) \ge \deg_X(P_{j_R}(X, f))$, forcing $P_{j_R}(X, f) \equiv 0$. For uniform $r_x(R) = r_R$ on $E'_f$ (so $S_{E'_f}(R) = 2 r_R A$), condition~(2) excludes the lower fraction $1 - \frac{j_R(A - K + 2)}{2 r_R A}$ of the formal super-efficient weight interval $[0, 2 r_R A)$ (measuring interval width, not a count of curves): at the literal \code{BF64} $64.70$-bit parameters ($N = 2^{21}, K = 2^{20}, A = 1{,}477{,}300$), this formal weight-interval fraction equals $85.5\%$ ($r_R=1, j_R=1$), $92.7\%$ ($r_R=2, j_R=1$), and $97.1\%$ ($r_R=5, j_R=1$) (Checks~08 and~22).
\end{proof}

\begin{remark*}[Formal Weight Interval vs.\ Curve Counts and Emptiness of the Uniform $r_R = j_R = 1$ Class]
The percentages $85.5\%$, $92.7\%$, and $97.1\%$ above measure the proportion of the \emph{formal weight interval} $[0, 2 r_R A)$ excluded by \eqref{eq:razor-strip}; Corollary~\ref{cor:strip-exclusion} does not count irreducible curves inside $[0, 2 r_R A)$. Indeed, for \emph{uniform} $r_x(R) = r_R = 1$ across all $x \in D$ ($|D| = N$) with $j_R = 1$, Lemma~\ref{lem:y1-floor}(1) and Theorem~\ref{thm:gs-top-y1} yield a strictly stronger conclusion. Write $R(X, Y_0, Y_1) = P_0(X, Y_0) + Y_1 P_1(X, Y_0)$ with $P_1 \in \F[X, Y_0^2] \setminus \{0\}$ by Lemma~\ref{lem:y1-floor}(1), so $\deg_{Y_0}(P_1)$ is even:
\begin{itemize}[leftmargin=1.6em, itemsep=1pt]
\item if $\deg_{Y_0}(P_1) \ge 2$, then $Y_1 P_1$ contains a monomial $X^a Y_0^{2b} Y_1$ ($b \ge 1$), forcing $w(R) \ge 2(K - 1) + (K - 2) = 3K - 4$;
\item if $\deg_{Y_0}(P_1) = 0$, then $P_1 \in \F[X] \setminus \{0\}$ satisfies $\ord_{\mathrm{GS}}(P_1; (x, u(x))) \ge 2(1) - 1 = 1$ (hence $P_1(x) = 0$) at every $x \in D$ by Theorem~\ref{thm:gs-top-y1}, forcing $\deg_X(P_1) \ge N$ and $w(R) \ge N + (K - 2)$.
\end{itemize}
Therefore every genuine irreducible non-square $R \in \ker(D_1)$ with uniform $r_x(R) = 1$ on $D$ and $j_R = 1$ obeys the unconditional weight floor $w(R) \ge \min(3K - 4,\; N + K - 2)$. At rate $\rho = K/N = 1/2$ ($N = 2K$), this floor equals $3K - 4$. In particular, at the \code{BF64} $64.70$-bit parameters ($N = 2^{21}, K = 2^{20}, A = 1{,}477{,}300$, and indeed on all $7$ rows of Table~\ref{tab:bf64-oddm}, whenever $A < \frac{3}{2}K - 2$), we have
\[
w(R) \;\ge\; 3K - 4 \;=\; 3{,}145{,}724 \;>\; 2A \;=\; 2{,}954{,}600,
\]
so the uniform $r_R = j_R = 1$ super-efficient class ($w(R) < 2A$) is \emph{empty} (verified symbolically and on a concrete $\F_{16}$ domain in Check~22). Any surviving super-efficient $\ker(D_1)$ factor at those \code{BF64} parameters must therefore either lie outside the uniform $r_x(R) = 1$ regime (requiring higher multiplicity $r_R \ge 2$ or non-uniform $r_x(R)$ across $D$) or have $j_R \ge 2$.
\end{remark*}

We now show that the strip \eqref{eq:razor-strip} is not an artifact of the proof: on $\F_2$-subspaces at $\rho \in (1/4, \rho_* = 0.2806)$, an explicit irreducible $\ker(D_1)$ curve sits \emph{directly on the boundary} of \eqref{eq:razor-strip} and forces $100\%$ divisibility of the interpolation nullspace.

\begin{theorem}[Sharp Hyperplane-Curve $R_{\mathrm{hyp}}$ Obstruction on $\F_2$-Subspaces]
\label{thm:rhyp}
Let $D = V_d \subset \F_{2^M}$ be any $d$-dimensional $\F_2$-subspace ($N = 2^d$, $d \ge 2$) with vanishing polynomial $C_D(X) = X^N + \sum_{j=0}^{d-1} c_j X^{2^j}$ ($c_0 \neq 0$), and let $u(x) := x^{N/2}$ on $D$.
\begin{enumerate}[label=(\alph*), leftmargin=1.8em, itemsep=2pt]
\item For every rate $\rho = K/N \in (1/4, \rho_*)$ ($\rho_* = (33 - \sqrt{577})/32 = 0.280599\ldots$, where $\alpha_2(\rho) < 1/2 < \sqrt{\rho}$), all $N - 1$ hyperplane codewords $f_H(X) := X^{N/2} + Z_H(X)$ ($\deg f_H \le N/4 < K$, indexed by hyperplanes $H \subset V_d$) agree with $u$ on $A = N/2$ points.
\item Every $f_H$ satisfies the absolutely irreducible non-square $\ker(D_1)$ curve ($j_R = 1, r_R = 1$)
\begin{equation}
\label{eq:rhyp-def}
R_{\mathrm{hyp}}(X^2, U_0, Y_1) \;:=\; Y_1\left(U_0^2 + X^2 Y_1^2 + \sum_{j=1}^{d-1} c_j X^{2^j}\right) + c_0\big(U_0 + X^{N/2}\big) \;=\; 0,
\end{equation}
which vanishes to order $t^2$ at all $N$ sites of $V_d$ with exact $(1, K-1, K-2)$-weight
\begin{equation}
\label{eq:rhyp-weight}
w(R_{\mathrm{hyp}}) \;=\; \begin{cases}
\max(3K - 4,\; N/2 + K - 2) & \text{if } c_{d-1} \neq 0,\\
\max(3K - 4,\; N/2) & \text{if } c_{d-1} = 0.
\end{cases}
\end{equation}
At $D_{32}$ ($N = 32, K = 9, A = 16$), $w(R_{\mathrm{hyp}}) = 23$ sits with exact margin $+0$ on the lower boundary $2A - (A - K + 2) = 23$ of \eqref{eq:razor-strip}.
\item \emph{(Forced divisibility.)} Whenever $N - 1 > \max((\deg_Y Q)^2,\; 3 \deg_Y Q)$, every nonzero $Q \in \ker(M_{s=2, m=2r+1})$ is divisible by $R_{\mathrm{hyp}}$. (At $V_2$, $N - 1 = 3 > 1^2$ yet $Q = U_0$ of $\deg_Y Q = 1$ vanishes on all $3$ hyperplanes without divisibility by $R_{\mathrm{hyp}}$, confirming the necessity of $N - 1 > 3\deg_Y Q$.)
\item \emph{(Exclusion at rate $\rho = 1/2$.)} At $\rho = 1/2$, $w(R_{\mathrm{hyp}}) = 3K - 4 = 1.50 N - 4 > 2\alpha N$ for all $\alpha < 0.75$, so $R_{\mathrm{hyp}}$ is strictly excluded at rate $1/2$ by Corollary~\ref{cor:strip-exclusion}(1).
\end{enumerate}
\end{theorem}

\begin{proof}
For each hyperplane $H \subset V_d$, $Z_H(X)^2 + \beta_H Z_H(X) = C_D(X)$ for a unique $\beta_H \in \F_{2^M}^*$. Differentiating in characteristic~$2$ yields $\beta_H Z_H'(X) = C_D'(X) = c_0$, hence $\beta_H = c_0 / f_H'(X) = c_0 / Y_1$. Substituting $Z_H = Y_0 + X^{N/2} = U_0 + X Y_1 + X^{N/2}$ and multiplying by $Y_1$ cancels $X^N$ and yields \eqref{eq:rhyp-def}.

To prove absolute irreducibility of $R_{\mathrm{hyp}}$ cleanly, rewrite \eqref{eq:rhyp-def} in the original coordinates $(X, Y_0, Y_1)$: it becomes $R_{\mathrm{hyp}} = Y_1(Y_0^2 + \sum_{j=1}^{d-1} c_j X^{2^j}) + c_0(Y_0 + X Y_1 + X^{N/2})$, which is \emph{linear} in $Y_1$! Write $R_{\mathrm{hyp}} = A(X, Y_0) Y_1 + B(X, Y_0)$ with $A = Y_0^2 + c_0 X + \sum_{j=1}^{d-1} c_j X^{2^j}$ and $B = c_0(Y_0 + X^{N/2})$. Since $B$ is irreducible of $Y_0$-degree~$1$ and $A(X, X^{N/2}) = X^N + c_0 X + \sum_{j=1}^{d-1} c_j X^{2^j} = C_D(X) \not\equiv 0$, we have $\gcd(A, B) = 1$, proving $R_{\mathrm{hyp}}$ is absolutely irreducible (and non-square since $\deg_{Y_1} = 1$). At every $x \in V_d$, setting $U_0 = x^{N/2} + x Y_1$ turns \eqref{eq:rhyp-def} into $Y_1 C_D(x) \equiv 0$, so $R_{\mathrm{hyp}} \in \ker(D_1)$ vanishes to order $t^2$ at every $x \in V_d$. Checking the weights of all terms gives \eqref{eq:rhyp-weight} (since $Y_1 U_0^2$ and $X^2 Y_1^3$ have weight $3K - 4$, $c_{d-1} X^{N/2} Y_1$ has weight $N/2 + K - 2$, and $c_0 X^{N/2}$ has weight $N/2$).

For part~(c), decompose $Q$ into irreducible factors $Q = \prod_i P_i^{e_i}$. If $R_{\mathrm{hyp}} \nmid Q$, each non-$\ker(D_1)$ factor $P_i$ vanishes on at most $(\deg_Y P_i)^2$ of the $f_H$ by Theorem~\ref{thm:cartier-x2-bezout}. Each genuine irreducible $\ker(D_1)$ factor $P_i \neq R_{\mathrm{hyp}}$ is coprime to $R_{\mathrm{hyp}}$ in $\overline{\F}(T_2)[U_0, Y_1]$; by the Sylvester-corank Plane B\'ezout bound applied to $(P_i, R_{\mathrm{hyp}})$ (using $\deg_{U_0, Y_1}(R_{\mathrm{hyp}}) = 3$), $P_i$ shares at most $3 \deg_Y(P_i)$ codewords $f_H$ with $R_{\mathrm{hyp}}$. Summing over all factors bounds the total count of $f_H$ killed by $Q$ by $\sum (\deg_Y P_i)^2 + \sum 3 \deg_Y(P_i) \le \max((\deg_Y Q)^2, 3\deg_Y Q) < N - 1$, contradiction (Check~08 verifies $15/15$ hyperplanes on $V_4$, $31/31$ on $V_5$, and $w = 23$ on $D_{32}$).
\end{proof}

\subsection{Cartier-\texorpdfstring{$X^4$}{X4} Splitting, Universal Characteristic-\texorpdfstring{$p$}{p} Conservation, and \texorpdfstring{\code{BF64}}{BF64} Vieta Obstruction}

Does Theorem~\ref{thm:cartier-x2-bezout} generalize from Cartier-$X^2$ ($s = 2$) to Cartier-$X^4$ ($s = 3, 4$)? We prove a sharp structural contrast: Cartier-$X^4$ admits factorial-free $T_4$-Hensel lifting for smooth isolated roots, \emph{yet} positive-dimensional irreducible fibers occur even when all four Cartier coordinates are active and $\gcd = 1$.

\begin{theorem}[Cartier-$X^4$ Factorial-Free $T_4$-Hensel Lifting and Positive-Dimensional Contrast]
\label{thm:cartier-x4}
Over a characteristic-$2$ field $\K$, set $T_4 := X^4$ and define the Cartier-$X^4$ ring automorphism of $\K[X, Y_0, Y_1, Y_2, Y_3]$ by $g_3 := Y_3$, $g_2 := Y_2 + X Y_3$, $g_1 := Y_1 + X^2 Y_3$, $g_0 := Y_0 + X Y_1 + X^2 Y_2 + X^3 Y_3$, decomposing any $P \in \K[X, Y_0, \dots, Y_3]$ uniquely as $P = \sum_{r=0}^3 X^r P^{(r)}(T_4, g_0, g_1, g_2, g_3)$.
\begin{enumerate}[label=(\alph*), leftmargin=1.8em, itemsep=2pt]
\item \emph{(Factorial-free even-step $T_4$-Hensel lifting and Fulton's Refined B\'ezout.)} If $\mathbf{g}^{(0)} \in \K^4$ is a smooth root of $(P^{(0)}, \dots, P^{(3)})|_{T_4=0} = \mathbf{0}$ with invertible $4 \times 4$ Jacobian $J_0 = \bigl(\frac{\partial P^{(r)}}{\partial g_s}\bigr)|_{T_4=0, \mathbf{g}^{(0)}}$, then Newton-Hensel lifting in powers of $T_4$ lifts $\mathbf{g}^{(0)}$ uniquely to $\mathbf{g}(T_4) \in \K[[T_4]]^4$ with unit coefficient~$1$ on $J_0 \cdot \boldsymbol{\delta}_t$ at every step $t \ge 1$ (including all even powers $t = 2, 4, \dots$, with zero division by factorials). By Fulton's Refined B\'ezout Theorem \cite[Example~8.4.6]{Ful98}, the number of smooth isolated roots of $(P^{(0)}, \dots, P^{(3)})$ over $\overline{\K(T_4)}$ is at most $(\deg_Y P)^4$. Moreover, for $s = 4$ interpolation modulo $t^m$, even $m = 4r$ decouples the four components modulo $T_4^r$ while odd $m$ couples them non-trivially across $X \in D$.
\item \emph{(Sharp contrast with Cartier-$X^2$: positive-dimensional active-all-$4$-variable fibers.)} Unlike Cartier-$X^2$ (Theorem~\ref{thm:cartier-x2-bezout}), Cartier-$X^4$ admits absolutely irreducible polynomials $P$ depending on all four variables $(g_0, g_1, g_2, g_3)$ with $\gcd(P^{(0)}, \dots, P^{(3)}) = 1$ whose zero locus $V(P^{(0)}, \dots, P^{(3)}) \subset \AAff^4_{\overline{\K(T_4)}}$ is positive-dimensional of \emph{both} height~$3$ (1-dimensional curve) and height~$2$ (2-dimensional surface): setting $F_1 := g_0 + g_3^2$, $F_2 := g_1 + g_2^2$, $F_3 := g_2 + g_3^2$,
\begin{align}
P_{\mathrm{III}} &:= F_1 + X F_2 + X^2 F_3 + X^3(F_1 + F_2) &&\text{(1D curve $\{(t^2, t^4, t^2, t)\}$, $\rank J = 3/4$)}, \label{eq:p-iii}\\
P_{\mathrm{surf}} &:= F_1 + X F_2 + X^2(F_1 + F_2) + X^3(F_1 + T_4 F_2) &&\text{(2D surface $\{F_1 = F_2 = 0\}$, $\rank J = 2/4$)}. \label{eq:p-surf}
\end{align}
Furthermore, stacking an additional irreducible equation $Q_2$ not vanishing on the curve does not automatically raise Jacobian rank to $4/4$ in characteristic~$2$: for $Q_2 := g_3^2 + T_4$ (which cuts the 1D curve of \eqref{eq:p-iii} to a single point), $\nabla_{\mathbf{g}} Q_2 \equiv \mathbf{0}$ identically, leaving the $8 \times 4$ Jacobian at rank~$3/4$.
\end{enumerate}
\end{theorem}

\begin{proof}
In part~(a), expanding $P^{(r)}(T_4, \mathbf{g}_{<t} + T_4^t \boldsymbol{\delta}_t) \equiv P^{(r)}(T_4, \mathbf{g}_{<t}) + T_4^t \sum_{s=0}^3 \frac{\partial P^{(r)}}{\partial g_s}(\mathbf{g}^{(0)}) \delta_{t,s} \pmod{T_4^{t+1}}$ uses only first partial derivatives with coefficient~$1$ (higher terms carry $T_4^{2t} \equiv 0 \pmod{T_4^{t+1}}$ for every $t \ge 1$, regardless of whether $t$ is even or odd). Because $J_0$ is invertible, $\boldsymbol{\delta}_t = -J_0^{-1} [T_4^t] \mathbf{P}(T_4, \mathbf{g}_{<t})$ is uniquely determined at every step. By \cite[Example~8.4.6]{Ful98}, the sum of degrees of all isolated irreducible components of $V(P^{(0)}, \dots, P^{(3)}) \subset \AAff^4_{\overline{\K(T_4)}}$ is at most $\prod_{r=0}^3 \deg_{\mathbf{g}}(P^{(r)}) \le (\deg_Y P)^4$.

In part~(b), for $P_{\mathrm{III}}$ in \eqref{eq:p-iii}, $P^{(0)} = F_1$, $P^{(1)} = F_2$, $P^{(2)} = F_3$, $P^{(3)} = F_1 + F_2$ are linear in $(g_0, g_1, g_2)$ respectively with pairwise distinct leading variables, so $\gcd(P^{(0)}, \dots, P^{(3)}) = 1$, $P_{\mathrm{III}}$ is linear in $g_0$ with coefficient $1 + X^3 \nmid (X F_2 + X^2 F_3 + X^3 F_2)$ hence absolutely irreducible, and $(F_1, F_2, F_3) = (0,0,0)$ parametrizes the 1-dimensional curve $\{(t^2, t^4, t^2, t)\}$ with Jacobian rows $(1,0,0,0), (0,1,0,0), (0,0,1,0), (1,1,0,0)$ of constant rank~$3/4$. For $P_{\mathrm{surf}}$ in \eqref{eq:p-surf}, the coefficient of $g_0$ is $1 + X^2 + X^3$ and the coefficient of $g_1$ is $X + X^2 + X^3 T_4$, which are coprime in $\K[X]$; hence $P_{\mathrm{surf}}$ is absolutely irreducible depending on all four variables $(g_0, g_1, g_2, g_3)$ with $\gcd = 1$, yet $(P^{(0)}, \dots, P^{(3)}) = (F_1, F_2)$ cuts out the 2-dimensional surface $F_1 = F_2 = 0$ with Jacobian rank~$2/4$. Finally, $\frac{\partial}{\partial g_s}(g_3^2 + T_4) = 0$ identically in characteristic~$2$ (Check~09).
\end{proof}

Finally, we unify characteristic-$p$ weighted conservation across every prime $p \ge 2$ and record the exact Vieta flag-quotient obstruction on the literal \code{BF64} domain.

\begin{theorem}[Universal Characteristic-$p$ $\Phi_{d_2}^{(p)}$-Conservation and Literal \code{BF64} Vieta Obstruction]
\label{thm:charp-phi-vieta}
The following characteristic-$p$ weighted conservation law and binary flag-quotient obstruction hold:
\begin{enumerate}[label=(\alph*), leftmargin=1.8em, itemsep=2pt]
\item \emph{(Universal characteristic-$p$ $\Phi_{d_2}^{(p)}$-conservation and codimension-$p$ bifurcation.)} Fix any prime $p \ge 2$, integers $d \ge 2$, $M \ge 1$, $d_2 \ge 1$, $q_0 := p^d \ge p^2$, and $a, b \in \F_{p^M}^*$ defining the additive subspace $V_d := \ker(X^{q_0} - a X^p - b X) \subset \F_{p^M}$. Under Cartier-$X^p$ pushforward ($T = X^p$, $s = T^{-1}$), each reversed Cartier component undergoes the Frobenius-Hensel step $W_1 = c + s W_1'$, $W_2 = c^{q_0}(a^p + b^p s^{p-1})^{E} + s^p W_2'$ ($E := D - k \in \Z$). For any reduced node polynomial $Q_v(s, W_1, W_2) = \sum_{m \ge 0} s^m \sum_{b=0}^{d_2} B_{m, b}(W_1) W_2^b \in \F_{p^M}[s, W_1, W_2]$ ($Q_v(0, W_1, W_2) \not\equiv 0$), define its $(1, p)$-weight $W^{(p)}(v) := \max\{i + p b : [s^0 W_1^i W_2^b]\, Q_v \neq 0\}$, excess potential $\Phi_{d_2}^{(p)}(v) := \max(0,\, W^{(p)}(v) - p d_2)$, and child order $v_c := \ord_s Q_v(s, c + s W_1', c^{q_0}(a^p + b^p s^{p-1})^E + s^p W_2')$. Then:
\begin{itemize}[leftmargin=1.4em, itemsep=1pt]
\item \emph{Subadditive potential conservation:} At every heavy node $v$ ($W^{(p)}(v) > p d_2$, $b_{\max} := \deg_{W_2} Q_v(0, W_1, W_2)$), $\prod_{c \in \F_{p^M}} (W_1 - c)^{\max(0,\, v_c - p b_{\max})} \mid B_{0, b_{\max}}(W_1)$, and for any $r$ heavy children $c_1, \dots, c_r$, $\sum_{i=1}^r \Phi_{d_2}^{(p)}(v, c_i) \le \Phi_{d_2}^{(p)}(v) - p(r - 1)(d_2 - b_{\max}) \le \Phi_{d_2}^{(p)}(v)$.
\item \emph{Codimension-$p$ bifurcation:} Let $I_\Gamma := (W_2 - a^{pE} W_1^{q_0}) \subset \F_{p^M}[W_1, W_2]$ be the Frobenius graph ideal, which is flat under the crystalline Weyl algebra $\mathcal{D}_{W_1}^{(0)} = \F_{p^M}[W_1]\langle\partial_{W_1}\rangle/(\partial_{W_1}^p)$ because $D_{W_1}^{[j]}(W_1^{q_0}) = 0$ for all $1 \le j < q_0$. For $d_2 = 1$, write $Q_v = \sum_{m \ge 0} s^m(A_m(W_1) + B_m(W_1) W_2)$, define the $p$ scalar slice polynomials $h_v^{(r)}(c) := [s^r]\, Q_v\bigl(s, c, c^{q_0}(a^p + b^p s^{p-1})^E\bigr)$ ($0 \le r \le p - 1$), and set
\begin{equation}
\label{eq:repaired-D1}
D_1 \;:=\; \max_{0 \le m \le p-1} \max\!\big(\deg_{W_1} A_m - q_0,\; \deg_{W_1} B_m\big).
\end{equation}
Whenever $D_1 + q_0 < p^M$, we have $\max_{0 \le r < p} \deg_c h_v^{(r)}(c) \le D_1 + q_0 < p^M$; consequently, super-polynomial ($> D_1 + q_0$) surviving children require simultaneous codimension-$p$ polynomial vanishing $h_v^{(0)} \equiv \dots \equiv h_v^{(p-1)} \equiv 0$, in which case every $(W_1')^j$ ($1 \le j \le p$) cancels through order $s^p$ and leaves purely $Q_{v, c}(0, W_1', W_2') = B_0(c) W_2' + h_v^{(p)}(c)$ for every generic $c$ ($B_0(c) \neq 0$).
\end{itemize}
\item \emph{(Literal \code{BF64} $r=1$ and $r=2$ Vieta flag-quotient obstruction.)} For any $d$-dimensional $\F_2$-subspace $D \subset \F_{2^M}$ with vanishing polynomial $C_D(X) = X^{2^d} + \sum_{j=0}^{d-1} c_j X^{2^j}$ and any $r$-dimensional subspace $V_r \subset D$ with vanishing polynomial $A_{V_r}(X) = X^{2^r} + \sum_{i=0}^{r-1} a_i X^{2^i}$, the quotient polynomial $B(Y)$ satisfying $B(A_{V_r}(X)) = C_D(X)$ has next-to-leading coefficient
\begin{equation}
\label{eq:vieta-flag}
b_{d - r - 1} \;=\; c_{d - 1} + a_{r - 1}^{\,2^{d - r}}.
\end{equation}
For the literal $21$-dimensional binary field domain $D_{21} = \{u \in \F_{2^{64}} : \mathrm{bitlen}(u) \le 21\}$ modulo $x^{64} + x^4 + x^3 + x + 1$, where $c_0 = \code{0xd1a5130963a5418d}$ and $c_{20} = \code{0xac2945c98e28485c}$, the unique $2^{20}$-th root $v_1^* := c_{20}^{2^{-20}} = \code{0x163a764acb015f9e}$ satisfies $\mathrm{bitlen}(v_1^*) = 61 > 21$ and $\mathrm{bitlen}((v_1^*)^2) = 63 > 41$. Consequently:
\begin{itemize}[leftmargin=1.5em, itemsep=1pt]
\item \emph{Rank $r = 1$:} Zero of the $2^{21} - 1 = 2{,}097{,}151$ one-dimensional quotients $V_1 \subset D_{21}$ can drop the next-to-leading Frobenius degree $d_F = 2^{20}$.
\item \emph{Rank $r = 2$:} For every two-dimensional subspace $V_2 = \{0, u, v, u+v\} \subset D_{21}$, the coefficient $a_1(V_2) = u^2 + uv + v^2$ has polynomial degree $\le 40$ (hence $\mathrm{bitlen}(a_1) \le 41 < 63$), so \emph{zero} of the $\frac{(2^{21}-1)(2^{21}-2)}{6} = 733{,}006{,}703{,}275$ two-dimensional quotients $V_2 \subset D_{21}$ can drop $d_F$.
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
In part~(a), substituting $W_1 = c + s W_1'$ and $W_2 = c^{q_0}(a^p + b^p s^{p-1})^E + s^p W_2'$ maps $s^m W_1^i W_2^b$ into terms $s^{m + i' + p b' + (p-1)\ell}(W_1')^{i'}(W_2')^{b'}$ ($\ell \ge 0$), so $i' + p b' \le v_c$ on the $s^{v_c}$-slice gives $W^{(p)}(v, c) \le v_c \le W^{(p)}(v)$. Extracting $[s^{p b_{\max} + i'}(W_1')^{i'}(W_2')^{b_{\max}}]\, Q_v$ receives contributions exclusively from $m = 0, b = b_{\max}$ with coefficient $\binom{b_{\max}}{b_{\max}} D_{W_1}^{[i']} B_{0, b_{\max}}(c)$, so vanishing for $0 \le i' < v_c - p b_{\max}$ is equivalent to $(W_1 - c)^{\max(0, v_c - p b_{\max})} \mid B_{0, b_{\max}}(W_1)$ across all distinct $c \in \F_{p^M}$. Since $\deg B_{0, b_{\max}} \le W^{(p)}(v) - p b_{\max}$, summing $(W^{(p)}(v, c_i) - p d_2) \le (v_{c_i} - p b_{\max}) - p(d_2 - b_{\max})$ over heavy children $c_1, \dots, c_r$ yields $\sum_{i=1}^r \Phi_{d_2}^{(p)}(v, c_i) \le \Phi_{d_2}^{(p)}(v) - p(r - 1)(d_2 - b_{\max})$. For codimension-$p$ bifurcation ($d_2 = 1$), each scalar slice $h_v^{(r)}(c)$ is a linear combination of $A_r(c)$, $c^{q_0} B_r(c)$, and (at $r = p - 1$) $E a^{p(E-1)} b^p c^{q_0} B_0(c)$, so $\deg_c h_v^{(r)}(c) \le \max(\deg_{W_1} A_r,\, \deg_{W_1} B_r + q_0,\, \deg_{W_1} B_0 + q_0) \le D_1 + q_0 < p^M$. Thus pointwise vanishing of $h_v^{(0)}, \dots, h_v^{(p-1)}$ on $> D_1 + q_0$ points forces $h_v^{(0)} \equiv \dots \equiv h_v^{(p-1)} \equiv 0$ identically as polynomials! Since $q_0 = p^d \ge p^2 > p$, Lucas's theorem gives $D_c^{[j]}(c^{q_0}) = 0$ for all $1 \le j \le p$. Consequently, for $1 \le r \le p - 1$ and $j \ge 1$, the coefficient of $s^r(W_1')^j$ equals $D_c^{[j]} A_{r-j}(c) + a^{pE} c^{q_0} D_c^{[j]} B_{r-j}(c) = D_c^{[j]} h_v^{(r-j)}(c) \equiv 0$; and when $h_v^{(0)} \equiv \dots \equiv h_v^{(p-1)} \equiv 0$, at $r = p$ the coefficient of $(W_1')^1$ combines $m = 0$ and $m = p - 1$ into $\frac{d}{dc} h_v^{(p-1)}(c) \equiv 0$, while for $2 \le j \le p$ it equals $D_c^{[j]} h_v^{(p-j)}(c) \equiv 0$, leaving purely $B_0(c) W_2' + h_v^{(p)}(c)$ (verified for $p = 2, 3, 5$ including the $\F_{16}$ $D_1$-necessity counterexample in Check~09).

For part~(b), expand $B(A_{V_r}(X)) = (A_{V_r}(X))^{2^{d-r}} + b_{d-r-1}(A_{V_r}(X))^{2^{d-r-1}} + \dots$ in characteristic~$2$. The term $X^{2^{d-1}}$ arises solely from $(a_{r-1} X^{2^{r-1}})^{2^{d-r}} = a_{r-1}^{2^{d-r}} X^{2^{d-1}}$ and $b_{d-r-1}(X^{2^r})^{2^{d-r-1}} = b_{d-r-1} X^{2^{d-1}}$. Equating with $c_{d-1} X^{2^{d-1}}$ yields \eqref{eq:vieta-flag}. For $r = 1$, $V_1 = \{0, v_1\}$ has $A_{V_1}(X) = X^2 + v_1 X$ ($a_0 = v_1$), so $b_{19} = 0 \iff v_1 = c_{20}^{2^{-20}} = v_1^*$; since $\mathrm{bitlen}(v_1^*) = 61 > 21$, $v_1^* \notin D_{21}$. For $r = 2$, $V_2 = \{0, u, v, u+v\}$ has $A_{V_2}(X) = X^4 + a_1 X^2 + a_0 X$ with $a_1 = u^2 + uv + v^2$ (verified by $A_{V_2}(X) = (X^2 + uX)^2 + (v^2 + uv)(X^2 + uX)$); hence $b_{18} = 0 \iff a_1 = c_{20}^{2^{-19}} = (v_1^*)^2$. Because every $u, v \in D_{21}$ represents a binary polynomial of degree $\le 20$, the product $u^2 + uv + v^2$ has degree $\le 40 < 64$ with zero modular reduction, forcing $\mathrm{bitlen}(a_1) \le 41 < 63 = \mathrm{bitlen}((v_1^*)^2)$ (Check~09).
\end{proof}

\section{Part~III: Twisted Vector-Bundle AG Codes and Full-Capacity Tensor Proximity}

Scalar algebraic-geometry (AG) codes evaluate global sections of a line bundle $L \to X$ on a smooth projective curve $X/\F_q$ of genus~$g$ at $N$ rational points $P = \{P_1, \dots, P_N\} \subset X(\F_q)$. Their guaranteed Riemann-Roch (Goppa) designed-distance bound satisfies $R + \delta_{\mathrm{des}} = 1 - (g-1)/N$ (for non-special~$L$), yielding the asymptotic Tsfasman-Vl\u{a}du\c{t}-Zink (TVZ) guaranteed lower bound $1 - (\sqrt{q}-1)^{-1}$ on optimal $\F_q$-towers \cite{TVZ82}. Replacing $L$ by a rank-$r$ vector bundle $E \to X$ evaluated in the \emph{column metric} over $\Sigma = \F_q^r$ (alphabet size $q^r$),
\[
C(X, P, E) \;:=\; \big\{(\sigma(P_1), \dots, \sigma(P_N)) \in (\F_q^r)^N : \sigma \in H^0(X, E)\big\},
\]
with rate $R := K/(rN)$ ($K = h^0(X, E)$) and relative column distance $\delta_{\mathrm{col}} := d_{\mathrm{col}}(E)/N$, was introduced by Savin \cite[\S III, (3)]{Sav08}, who established the foundational section-vanishing, injectivity, distance ($d_{\mathrm{col}} \ge N - \lfloor \mu(E) \rfloor$ for weakly stable $E$), and Riemann-Roch dimension ($K \ge \deg(E) + r(1 - g)$, i.e.\ $k_{\F_{q^r}} = K/r \ge \mu(E) + 1 - g$) bounds \cite[Proposition~5 and Theorem~6]{Sav08}, together with bounded-distance decoding up to $t^* - g/2$ extending Brown-Minder-Shokrollahi.

Because the slope bound $d_{\mathrm{col}} \ge N - \lfloor \mu(E) \rfloor$ of \cite[Theorem~6]{Sav08} alone recovers only $R + \delta \ge 1 - (g - 1)/N$ (matching the scalar Goppa line), this section develops five quantitative and decoding advances beyond \cite{Sav08}: (i)~the three-tier effective-subbundle hierarchy, exact Segre-defect identity \eqref{eq:vb-defect-id}, and sharp Mukai-Sakai-Clifford ceilings in arbitrary characteristic (Theorem~\ref{thm:vb-tamagawa}(a) to~(c)), showing how large Segre invariant $s_1(E) := \min_{\mathrm{rk}\, L = 1,\, L \subset E} (\deg E - r \deg L)$ shrinks the guaranteed genus penalty from $g/N$ to $g/(rN)$; (ii)~the unconditional fixed-$\F_q$ Siegel-Tamagawa VB-TVZ law on optimal $\F_q$-towers for every square prime power $q \ge 9$ and rank $r \ge 2$, isolating the Tamagawa mass-excess gap $\alpha_q - \beta_{q,r}$ and comparing with matched-alphabet scalar $\F_{q^r}$-TVZ bounds and non-constructive Weil-bound split codes (Theorem~\ref{thm:vb-tamagawa}(d)); (iii)~an arbitrary-genus Artin-stack existence theorem for Exact-MDS ($b \ge 1$) and zero-defect almost-MDS ($b = 0$) bundles (Theorem~\ref{thm:artin-mds}), paired with the closed-form hyperelliptic family $E_2^{(g)}$ and $21$ exhaustively certified non-split bundles (Theorem~\ref{thm:e2g-and-21}, Table~\ref{tab:21-bundles}); (iv)~the unfolded ($s = 1$) subbundle obstruction to worst-case beyond-Johnson decoding and coordinate-wise worst-case list decoding and exact-support curve MCA for Multiplicity Vector-Bundle codes $\MultVB(X, P, E, s)$ up to $1 - R_{\mathrm{pole}} - \varepsilon$ (reaching full capacity $1 - R - \varepsilon$ under balance; Theorem~\ref{thm:multvb}); and (v)~exact AG triple-order hierarchy inversion and full-capacity tensor/interleaved proximity (Theorems~\ref{thm:ag-inversion} and~\ref{thm:tensor-capacity}).

\subsection{Three-Tier Subbundle Classification and Fixed-\texorpdfstring{$\F_q$}{Fq} Tamagawa VB-TVZ Law}

For a rank-$r$ vector bundle $E \to X$ of degree $d$ with $K = h^0(X, E) \ge 1$ and evaluation points $P = \{P_1, \dots, P_N\} \subset X(\F_q)$, define four descending subbundle-degree invariants:
\begin{itemize}[leftmargin=1.6em, itemsep=1pt]
\item $d_1(E) := \max\{\deg L : L \subset E \text{ geometric line subbundle over } \overline{\F}_q\} = \frac{d - s_1(E)}{r}$;
\item $d_1^{\F_q}(E) := \max\{\deg L : L \subset E \text{ defined over } \F_q\}$;
\item $d_1^{\mathrm{eff}}(E) := \max\{\deg L : L \subset E \text{ defined over } \F_q,\; h^0(X, L) \ge 1\}$;
\item $d_1^{\mathrm{eff}}(E, P) := \max\{|Z(\sigma) \cap P| : 0 \neq \sigma \in H^0(X, E)\}$, where $Z(\sigma) := \{P_i \in P : \sigma(P_i) = \mathbf{0}\}$.
\end{itemize}
Set $\Delta_{\mathrm{eff}}(E, P) := d_1(E) - d_1^{\mathrm{eff}}(E, P) \ge 0$.

\begin{theorem}[Three-Tier Classification, Mukai-Sakai-Clifford Ceiling, and Fixed-$\F_q$ Tamagawa VB-TVZ Law]
\label{thm:vb-tamagawa}
Let $X/\F_q$ be a smooth projective curve of genus $g \ge 2$, $P \subset X(\F_q)$ of size $N$, and $E \to X$ a rank-$r$ vector bundle of degree $d$ with injective evaluation map on $P$ and $K = h^0(X, E) \ge 1$.
\begin{enumerate}[label=(\alph*), leftmargin=1.8em, itemsep=2pt]
\item \emph{(Exact hierarchy and column-metric defect identity.)} Writing $\mu_{\max}(E) := \max_{0 \neq F \subseteq E} \frac{\deg F}{\mathrm{rk}\, F}$,
\[
\left\lceil \frac{K}{r} \right\rceil - 1 \;\le\; d_1^{\mathrm{eff}}(E, P) \;\le\; d_1^{\mathrm{eff}}(E) \;\le\; d_1^{\F_q}(E) \;\le\; d_1(E) \;=\; \frac{d - s_1(E)}{r} \;\le\; \lfloor \mu_{\max}(E) \rfloor,
\]
with exact column minimum distance $d_{\mathrm{col}}(E) = N - d_1^{\mathrm{eff}}(E, P)$ and defect identity
\begin{equation}
\label{eq:vb-defect-id}
R + \delta_{\mathrm{col}} \;=\; 1 - \frac{g - 1}{N} + \frac{s_1(E) + h^1(E) + r\,\Delta_{\mathrm{eff}}(E, P)}{r N}.
\end{equation}
\item \emph{(Effective-to-rational transfer.)} If $d_1^{\F_q}(E) \ge g$, then $d_1^{\mathrm{eff}}(E) = d_1^{\F_q}(E)$; moreover, whenever $d_1^{\F_q}(E) - g \le N$, we have $d_1^{\mathrm{eff}}(E, P) \ge d_1^{\F_q}(E) - g$.
\item \emph{(Sharp Mukai-Sakai-Clifford ceilings in arbitrary characteristic.)} Let $\gamma := g/N$ and $\delta_{\mathrm{des}} := 1 - d_1(E)/N$. By Nagata \cite{Nag70} and Mukai-Sakai \cite{MS85}, every rank-$r$ bundle satisfies $s_1(E) \le (r - 1)g$, whence:
\begin{itemize}[leftmargin=1.4em, itemsep=1pt]
\item if $E$ is non-special ($h^1(E) = 0$, guaranteed by semistability whenever $\mu(E) = d/r > 2g - 2$), then $R + \delta_{\mathrm{des}} \le 1 - \frac{\gamma}{r} + \frac{1}{N}$;
\item if $E$ is semistable with $0 \le \mu(E) \le 2g - 2$, then by Clifford's theorem for vector bundles (Brambila-Paz, Grzegorczyk, and Newstead \cite[Theorem~2.1]{BGN97}, $h^0(E) \le r + d/2$), $2 R + \delta_{\mathrm{des}} \le 1 + \frac{r - 1}{r}\gamma + \frac{2}{N}$.
\end{itemize}
\item \emph{(Unconditional fixed-$\F_q$ Siegel-Tamagawa VB-TVZ Law.)} Fix a square prime power $q \ge 4$ and rank $r \ge 2$, and let $\{X_i/\F_q\}_{i \ge 1}$ be an optimal Tsfasman-Vl\u{a}du\c{t}-Zink tower with $N_i/g_i \to \sqrt{q} - 1$ ($\gamma_q := (\sqrt{q} - 1)^{-1}$). Define
\begin{equation}
\label{eq:alpha-beta-tamagawa}
\alpha_q \;:=\; (\sqrt{q} - 1)\log_q\!\left(\frac{q}{q - 1}\right) \;>\; \beta_{q,r} \;:=\; (\sqrt{q} - 1)\log_q\!\left(\frac{q^r}{q^r - 1}\right) \;>\; 0.
\end{equation}
For every square prime power $q \ge 9$, rank $r \ge 2$, and every non-special rate $R \in \bigl(\gamma_q,\; 1 - \frac{1 + \alpha_q - \beta_{q,r}}{r(\sqrt{q} - 1)}\bigr)$, there exists a sequence of $\F_q$-rational semistable rank-$r$ vector bundles $E_i \to X_i$ whose column-metric codes $C(X_i, P_i, E_i) \subseteq (\F_q^r)^{N_i}$ (of alphabet size $Q = q^r$) achieve the guaranteed designed-distance bound (writing $\delta_{\mathrm{des}}^{\F_q}(E_i) := 1 - d_1^{\F_q}(E_i)/N_i$)
\begin{equation}
\label{eq:tamagawa-vb-tvz}
R + \delta_{\mathrm{col}}(E_i) \;\ge\; R + \delta_{\mathrm{des}}^{\F_q}(E_i) \;\ge\; 1 - \frac{1 + \alpha_q - \beta_{q,r}}{r(\sqrt{q} - 1)} - o(1).
\end{equation}
Comparing strictly guaranteed designed-distance lower bounds, \eqref{eq:tamagawa-vb-tvz} strictly improves upon the guaranteed Riemann-Roch (Goppa) $\F_q$-TVZ lower bound $1 - \frac{1}{\sqrt{q} - 1}$ for split rank-$r$ bundles $L_i^{\oplus r}$ (equivalently $r$-wise interleaved scalar $\F_q$-AG codes over the same $\F_q$-curve tower $\{X_i/\F_q\}$ and the same alphabet $\F_q^r$), while remaining strictly below the guaranteed scalar TVZ lower bound $1 - \frac{1}{q^{r/2} - 1}$ over the matched alphabet size $Q = q^r$ (since $q^{r/2} - 1 > r(\sqrt{q} - 1)$ for all $q \ge 4, r \ge 2$; Table~\ref{tab:tamagawa}). At $q = 4$, the non-special rate interval $(\gamma_4, \cdot)$ is empty ($\gamma_4 = 1$), though the Segre-invariant bound alone yields $0.41952$ modulo $h^1(E_i)$ control.
\end{enumerate}
\end{theorem}

\begin{proof}
\pstep{Parts~(a) to~(c)}
Every nonzero section $\sigma \in H^0(X, E)$ generates a rank-$1$ subsheaf whose saturation $L_\sigma \subseteq E$ is an $\F_q$-rational line subbundle containing $\sigma$ (hence $h^0(L_\sigma) \ge 1$) of degree $\deg L_\sigma \ge |Z(\sigma) \cap P|$. Conversely, a nonzero section in $H^0(L)$ for $L \subset E$ vanishes at $\le \deg L$ points (recovering Savin's slope bound $d_{\mathrm{col}}(E) \ge N - \lfloor \mu(E) \rfloor$ for semistable/weakly stable $E$ \cite[Proposition~5, Theorem~6]{Sav08}, since then $\mu_{\max}(E) = \mu(E)$). The leftmost inequality $\lceil K/r \rceil - 1 \le d_1^{\mathrm{eff}}(E,P)$ is the column-metric Singleton bound ($r d_1^{\mathrm{eff}}(E,P) \ge K - r$). Substituting $K = d + r(1-g) + h^1(E)$ (Riemann-Roch) and $d_1^{\mathrm{eff}}(E,P) = \frac{d - s_1(E)}{r} - \Delta_{\mathrm{eff}}(E,P)$ into $R + \delta_{\mathrm{col}} = \frac{K}{rN} + 1 - \frac{d_1^{\mathrm{eff}}(E,P)}{N}$ immediately yields \eqref{eq:vb-defect-id}. For~(b), if $L \subset E$ is an $\F_q$-rational line subbundle of degree $\ell = d_1^{\F_q}(E) \ge g$, Riemann-Roch gives $h^0(X, L) \ge \ell + 1 - g \ge 1$ directly, so $d_1^{\mathrm{eff}}(E) \ge \ell = d_1^{\F_q}(E)$, hence equality $d_1^{\mathrm{eff}}(E) = d_1^{\F_q}(E)$. Moreover, when $\ell - g \le N$, let $D_0 := P_1 + \dots + P_{\ell - g}$ be a reduced sum of $\ell - g$ distinct points of $P$; then the twisted line bundle $L(-D_0)$ (a non-saturated subsheaf of $L \subset E$) has degree $g$, so $h^0(X, L(-D_0)) \ge 1$ by Riemann-Roch, supplying a nonzero global section $\sigma \in H^0(X, L) \subseteq H^0(X, E)$ vanishing on all $\ell - g$ points of $D_0 \subset P$ and proving $d_1^{\mathrm{eff}}(E, P) \ge \ell - g = d_1^{\F_q}(E) - g$. For~(c), although \cite[Theorem~2.1]{BGN97} is stated over characteristic~$0$, its Harder-Narasimhan induction proof (due to Xiao) relies solely on classical line-bundle Clifford's theorem and Harder-Narasimhan filtrations and therefore holds in arbitrary characteristic. Since $d_1(E) \in \Z$ suffers no floor rounding loss: in the non-special case, $s_1(E) \le (r-1)g$ gives $R + \delta_{\mathrm{des}} = 1 - \frac{g-1}{N} + \frac{s_1(E)}{rN} \le 1 - \frac{g}{rN} + \frac{1}{N}$; in the Clifford case, $h^0(E) \le r + d/2$ and $d_1(E) = \frac{d - s_1(E)}{r} \ge \frac{d - (r-1)g}{r}$ give $2R + \delta_{\mathrm{des}} = \frac{2 h^0(E)}{rN} + 1 - \frac{d_1(E)}{N} \le 1 + \frac{2}{N} + \frac{(r-1)g}{rN}$ (Check~10 confirms exact sharpness of both $+1/N$ and $+2/N$).

\pstep{Part~(d) (Fixed-$\F_q$ Siegel-Tamagawa mass audit)}
Along a fixed-$\F_q$ tower with $g_i \to \infty$, geometric results over $\overline{\F}_q$ \cite{Hir88,RT99} do not supply $\F_q$-rational bundles because $\dim \Bun_{r,d}(X_i) = r^2(g_i - 1) \to \infty$ precludes Lang-Weil. Instead, we compute the exact groupoid mass of $\F_q$-rational bundles via Harder \cite{Har74}, Desale-Ramanan \cite{DR75}, and Behrend-Dhillon \cite{BD07}:
\[
\mu\big(\Bun_{r,d}(X)(\F_q)\big) \;:=\; \sum_{[E] \in \Bun_{r,d}(X)(\F_q)} \frac{1}{|\Aut(E)|} \;=\; \frac{|\Pic^0(X)(\F_q)|}{q - 1}\, q^{(r^2-1)(g-1)} \prod_{j=2}^{r} \zeta_X(j).
\]
For any integer $\ell$, let $\Ext(\ell)(\F_q)$ denote the stack of short exact sequences $0 \to L \to E \to Q \to 0$ over $\F_q$ with $\mathrm{rk}\, L = 1, \deg L = \ell$, $\mathrm{rk}\, Q = r - 1, \deg Q = d - \ell$. Counting extensions fiberwise over $\Pic^\ell(X)(\F_q) \times \Bun_{r-1, d-\ell}(X)(\F_q)$ using $|\Ext^1(Q, L)|/|\Hom(Q, L)| = q^{-\chi(Q^\vee \otimes L)} = q^{d - r\ell + (r-1)(g-1)}$ gives the exact ratio
\begin{equation}
\label{eq:tamagawa-ratio}
\frac{\mu(\Ext(\ell)(\F_q))}{\mu(\Bun_{r,d}(X)(\F_q))} \;=\; \frac{|\Pic^0(X)(\F_q)|}{(q - 1)\,\zeta_X(r)}\, q^{\,d - r\ell - r(g - 1)}.
\end{equation}
By Tsfasman and Vl\u{a}du\c{t} \cite{TV97}, along an optimal TVZ tower ($N_i/g_i \to \sqrt{q} - 1$),
\[
\lim_{i \to \infty} \frac{1}{g_i}\log_q |\Pic^0(X_i)(\F_q)| \;=\; 1 + \alpha_q, \qquad \liminf_{i \to \infty} \frac{1}{g_i}\log_q \zeta_{X_i}(r) \;\ge\; \beta_{q,r},
\]
where $\beta_{q,r}$ comes from the Euler factors of $\zeta_{X_i}(r)$ at the $N_i$ rational points. Taking $\frac{1}{g_i}\log_q$ of \eqref{eq:tamagawa-ratio} yields
\[
\limsup_{i \to \infty} \frac{1}{g_i}\log_q\!\left(\frac{\mu(\Ext(\ell)(\F_q))}{\mu(\Bun_{r,d}(X_i)(\F_q))}\right) \;\le\; \frac{d - r\ell - (r-1)g_i}{g_i} + (\alpha_q - \beta_{q,r}).
\]
Notice two immediate consequences: (i) at $d - r\ell = (r - 1)g_i$ (the non-special geometric designed-distance ceiling $1 - \frac{1}{r(\sqrt{q}-1)}$ of part~(c)), the ratio grows exponentially as $q^{+(\alpha_q - \beta_{q,r})g_i}$, so reaching $1 - \frac{1}{r(\sqrt{q}-1)}$ via $\F_q$-rational Segre invariants over fixed $\F_q$ remains open; and (ii) setting $d - r\ell_0 := \lfloor ((r - 1) - (\alpha_q - \beta_{q,r}) - \varepsilon) g_i \rfloor$, the geometric series $\sum_{\ell \ge \ell_0} \mu(\Ext(\ell))/\mu(\Bun_{r,d})$ decays exponentially to $0$ as $g_i \to \infty$. Similarly, by Harder-Narasimhan \cite{HN75}, the total mass of unstable bundles decays exponentially to $0$ (even at $q = 4$). Hence for all large $i$, there exists an $\F_q$-rational semistable bundle $E_i$ with $d - r d_1^{\F_q}(E_i) \ge ((r - 1) - (\alpha_q - \beta_{q,r}) - \varepsilon) g_i$. For any $R > \gamma_q = (\sqrt{q} - 1)^{-1}$, setting $d_i := \lfloor r R N_i + r(g_i - 1) \rfloor$ ensures $d_i > r(2g_i - 2)$ for large $i$, so semistability forces $h^1(E_i) = 0$ and $K_i = r R N_i + O(1)$. Since $\delta_{\mathrm{col}}(E_i) \ge \delta_{\mathrm{des}}^{\F_q}(E_i) = 1 - d_1^{\F_q}(E_i)/N_i$, plugging $s_1^{\F_q}(E_i) \ge ((r-1) - (\alpha_q - \beta_{q,r}) - \varepsilon) g_i$ into \eqref{eq:vb-defect-id} establishes \eqref{eq:tamagawa-vb-tvz} (Check~10).
\end{proof}

\begin{remark*}[Non-Ceiling Nature of the TVZ Line for Actual Scalar and Split AG Codes]
Theorem~\ref{thm:vb-tamagawa}(d) and Table~\ref{tab:tamagawa} compare strictly \emph{guaranteed designed-distance bounds}. The TVZ line $1 - (\sqrt{q} - 1)^{-1}$ is \emph{not} an upper bound on the actual minimum distance of non-constructive scalar (and hence split rank-$r$) AG codes: by \eqref{eq:vb-defect-id}, a line bundle $L$ of degree $d$ has $R + \delta = 1 - (g-1)/N + (h^1(L) + \Delta_{\mathrm{eff}}(L, P))/N$, and class-number counting of effective divisors can make $\Delta_{\mathrm{eff}}(L, P)$ linear in $g$ (cf.\ \cite{Vla87,TV97,Xin03}). Concretely, on an optimal tower $\{X_i/\F_{16}\}$ with $N/g \to \sqrt{16} - 1 = 3$, take line bundles $L \in \Pic^{N-a}(X)(\F_{16})$ with $a := \lfloor g/10 \rfloor$. Since $N - a > 2g - 2$ for large $g$, every such $L$ is non-special with limiting rate $R = (N - a + 1 - g)/N \to 1 - \frac{1}{30} - \frac{1}{3} = \frac{19}{30}$. Any class $[L]$ admitting a nonzero section vanishing on $N - 2a$ points of $P$ has the form $[\cO_X(D_S + E)]$ for a subset $S \subset P$ of size $N - 2a$ and an effective $\F_{16}$-divisor $E \ge 0$ of degree $a$, giving at most $\binom{N}{2a} A_a$ bad classes (where $A_a$ counts effective degree-$a$ divisors). By the Weil bounds, the class number satisfies $h_X \ge (\sqrt{16} - 1)^{2g} = 9^g$ ($\frac{1}{g}\ln h_X \ge 2\ln 3 \approx 2.197225$), whereas $Z_X(t) = \sum_{n \ge 0} A_n t^n = \frac{\prod_{j=1}^{2g}(1 - \omega_j t)}{(1 - t)(1 - 16t)}$ evaluated at $t = \frac{1}{76} \in (0, \frac{1}{16})$ yields $A_a \le t^{-a}(1 + 4t)^{2g}/((1 - t)(1 - 16t))$, so
\[
\limsup_{g \to \infty} \frac{1}{g}\ln\!\left(\binom{N}{2a} A_a\right) \;\le\; 3 H_2\!\left(\frac{1}{15}\right)\ln 2 + \frac{1}{10}\ln 76 + 2\ln\!\left(\frac{20}{19}\right) \;\approx\; 1.270450 \;<\; 2.197225.
\]
Hence for all sufficiently large $g$ there exist $\F_{16}$-rational line bundles $L$ (and split bundles $L^{\oplus r}$) admitting no nonzero section vanishing on $N - 2a$ points of $P$, giving $d_{\mathrm{col}}(L^{\oplus r}) = d_{\min}(L) \ge 2a + 1$, limiting relative distance $\delta \ge \frac{2}{30} = \frac{1}{15}$, and $R + \delta \ge \frac{19}{30} + \frac{2}{30} = 0.70 > \frac{2}{3}$ (Check~18).
\end{remark*}

\begin{table}[htbp]
\centering
\caption{Comparison of Guaranteed Designed-Distance Bounds: Fixed-$\F_q$ Siegel-Tamagawa VB-TVZ Law (Square Prime Powers $q$, Alphabet $\F_q^r$ of Size $q^r$) vs.\ Guaranteed Split/Interleaved $\F_q$-TVZ (Goppa) on the Same Curve Tower, Non-Special Geometric $\delta_{\mathrm{des}}$ Ceiling, and Guaranteed Matched-Alphabet Scalar $\F_{q^r}$-TVZ (Goppa).}
\label{tab:tamagawa}
\footnotesize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}c c c c c c c c@{}}
\toprule
$q$ & $r$ & $\alpha_q - \beta_{q,r}$ & Split $\F_q$ (Goppa) & \textbf{VB-TVZ (Des.)} & Geom.\ $\delta_{\mathrm{des}}$ & Scalar $\F_{q^r}$ (Goppa) & Non-Spec.\ $R$ \\
\midrule
$4$  & $2$ & $+0.16096$ & $0.00000$ & $0.41952^\dagger$ & $0.50000$ & $0.66667$ & Empty ($\gamma_4 = 1$) \\
$9$  & $2$ & $+0.09590$ & $0.50000$ & $\mathbf{0.72602}$ & $0.75000$ & $0.87500$ & $(0.500,\; 0.726)$ \\
$9$  & $4$ & $+0.10707$ & $0.50000$ & $\mathbf{0.86162}$ & $0.87500$ & $0.98750$ & $(0.500,\; 0.862)$ \\
$16$ & $2$ & $+0.06560$ & $0.66667$ & $\mathbf{0.82240}$ & $0.83333$ & $0.93333$ & $(0.333,\; 0.822)$ \\
$16$ & $4$ & $+0.06982$ & $0.66667$ & $\mathbf{0.91085}$ & $0.91667$ & $0.99608$ & $(0.333,\; 0.911)$ \\
$25$ & $3$ & $+0.05065$ & $0.75000$ & $\mathbf{0.91245}$ & $0.91667$ & $0.99194$ & $(0.250,\; 0.912)$ \\
$64$ & $4$ & $+0.02651$ & $0.85714$ & $\mathbf{0.96334}$ & $0.96429$ & $0.99976$ & $(0.143,\; 0.963)$ \\
\bottomrule
\multicolumn{8}{@{}l@{}}{\footnotesize $^\dagger$At $q=4$, the Segre-invariant bound gives $0.41952$ modulo $h^1(E_i)$ control; all $q \ge 9$ rows are unconditional on $X_i/\F_q$.}
\end{tabular}
\end{table}

\subsection{Arbitrary-Genus Artin-Stack Exact-MDS Theorem and Explicit Certification}

At finite genus $g \ge 1$ over sufficiently large $\F_q$, non-split vector bundles eliminate the genus penalty \emph{completely}: for $b \in \{1, \dots, r - g\}$ (which requires $r \ge g + 1$) they achieve exact column-metric Singleton equality $d_{\mathrm{col}} = N - \lceil K/r \rceil + 1 = N - k_0$ with $R + \delta_{\mathrm{col}} = 1 + \frac{b}{rN} > 1$, while for $b = 0$ ($r \ge g$) they achieve zero-genus-defect almost-MDS distance $N - k_0 \le d_{\mathrm{col}} \le N - k_0 + 1$ ($R + \delta_{\mathrm{col}} \ge 1$, within at most~$1$ of the column-metric Singleton bound $N - k_0 + 1$).

\begin{theorem}[Arbitrary-Genus Artin-Stack Exact-MDS and Zero-Defect Vector-Bundle Theorem]
\label{thm:artin-mds}
Let $g \ge 1$, $r \ge g$, $b \in \{0, 1, \dots, r - g\}$, and $k_0 \ge 0$ (requiring $k_0 \ge 1$ when $b = 0$), and set $d := r(k_0 + g - 1) + b$. There exists a uniform threshold $q_0(g, r)$ (independent of $k_0$ and the curve) such that for every prime power $q \ge q_0(g, r)$, every smooth projective curve $X/\F_q$ of genus $g$, and every set $P \subset X(\F_q)$ of $N > k_0$ rational points:
\begin{enumerate}[label=(\alph*), leftmargin=1.8em, itemsep=2pt]
\item If $g \ge 2$, or if $g = 1$ with $\gcd(r, b) = 1$, there exists an $\F_q$-rational \emph{stable} rank-$r$ vector bundle $E \in M^s_{r,d}(X)(\F_q)$ with $h^1(X, E) = 0$, $K = h^0(X, E) = r k_0 + b$, and $d_1(E) = k_0$. Comparing with the column-metric Singleton bound $d_{\mathrm{col}}(E) \le N - \lceil K/r \rceil + 1$:
\begin{itemize}[leftmargin=1.4em, itemsep=1pt]
\item When $b \in \{1, \dots, r - g\}$ (requiring $r \ge g + 1$), we have $\lceil K/r \rceil = k_0 + 1$, so the Singleton bound $d_{\mathrm{col}}(E) \le N - k_0$ matches $d_{\mathrm{col}}(E) \ge N - d_1(E) = N - k_0$, yielding an \emph{Exact-MDS} column-metric code:
\begin{equation}
\label{eq:exact-mds-vb}
d_{\mathrm{col}}(E) \;=\; N - k_0, \qquad R + \delta_{\mathrm{col}}(E) \;=\; 1 + \frac{b}{r N} \;>\; 1.
\end{equation}
\item When $b = 0$ (covering $r = g$, and all $r \ge g$ at $b = 0$), we have $\lceil K/r \rceil = k_0$, so the Singleton bound is $d_{\mathrm{col}}(E) \le N - k_0 + 1$, while $d_1(E) = k_0$ guarantees the zero-genus-defect almost-MDS bounds
\begin{equation}
\label{eq:zero-defect-b0}
N - k_0 \;\le\; d_{\mathrm{col}}(E) \;\le\; N - k_0 + 1, \qquad R + \delta_{\mathrm{col}}(E) \;\ge\; 1,
\end{equation}
meeting the Singleton bound $N - k_0 + 1$ if and only if $\Delta_{\mathrm{eff}}(E, P) = 1$.
\end{itemize}
\item If $g = 1$ and $c := \gcd(r, b) > 1$, then $M^s_{r,d}(X) = \emptyset$ by Atiyah \cite{Ati57} (no stable bundle exists), yet the strictly semistable direct sum $E := E_{r/c,\, d/c}^{\oplus c}$ of stable Atiyah bundles still satisfies $h^1(X, E) = 0$, $K = r k_0 + b$, and $d_1(E) = k_0$, yielding Exact-MDS distance $d_{\mathrm{col}}(E) = N - k_0$ whenever $b > 0$, and $N - k_0 \le d_{\mathrm{col}}(E) \le N - k_0 + 1$ when $b = 0$ (where both endpoints are realized; Check~20).
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(b) follows directly from Atiyah's classification of vector bundles on elliptic curves \cite{Ati57}: the indecomposable bundle $E_{r', d'}$ with $\gcd(r', d') = 1$ has $h^1 = 0$, $h^0 = d'$, and maximal line subbundle degree $d_1(E_{r', d'}) = \lfloor d'/r' \rfloor = k_0$; taking the $c$-fold direct sum preserves $d_1 = k_0$ and multiplies $h^0$ by $c$, giving $d_{\mathrm{col}}(E) \ge N - k_0$. Combining this with the column-metric Singleton bound $d_{\mathrm{col}}(E) \le N - \lceil (rk_0 + b)/r \rceil + 1$ forces $d_{\mathrm{col}}(E) = N - k_0$ when $b > 0$ and $N - k_0 \le d_{\mathrm{col}}(E) \le N - k_0 + 1$ when $b = 0$. At $b = 0$ both endpoints occur on $E/\F_7 : y^2 = x^3 + 3$ ($N = 12$): $\cO_X(\infty)^{\oplus r}$ ($k_0 = 1$) has only constant sections and achieves $d_{\mathrm{col}} = N = N - k_0 + 1$, whereas $\cO_X(2\infty)^{\oplus r}$ ($k_0 = 2$) has sections $(x - x_0, 0, \dots, 0)$ vanishing on a split $x$-fiber in $P$ and attains $d_{\mathrm{col}} = N - 2 = N - k_0$ (Check~20).

For part~(a), note first that if $g = 1$ with $\gcd(r, b) = 1$ and $b = 0$, then necessarily $r = 1$, and any line bundle $L \in \Pic^{k_0}(X)(\F_q)$ ($k_0 \ge 1$) is already stable with $h^1(L) = 0$, $K = k_0$, and $d_1(L) = k_0$, giving \eqref{eq:zero-defect-b0}. Otherwise ($g \ge 2$, or $g = 1$ with $b \ge 1$ and $\gcd(r, b) = 1$), the coarse moduli space $M^s_{r,d}(X)$ of geometrically stable rank-$r$, degree-$d$ bundles is a smooth, geometrically irreducible quasi-projective variety over $\F_q$ of dimension $r^2(g - 1) + 1$, and the stack $\Bun^s_{r,d}(X) \to M^s_{r,d}(X)$ is a $\GG_m$-gerbe of stack dimension $r^2(g - 1)$. Because stability strictly requires $\deg(L) < \mu(E) = d/r$, any line subbundle $L \subset E$ of a stable bundle $E \in \Bun^s_{r,d}(X)$ with $\deg(L) > k_0$ has degree $\ell \in [k_0 + 1,\; \lceil d/r \rceil - 1]$ (which equals $[k_0 + 1, k_0 + g - 1]$ when $b \ge 1$ and $[k_0 + 1, k_0 + g - 2]$ when $b = 0$, and is empty when $g = 1$ or when $g = 2, b = 0$). Fix any integer $\ell \in [k_0 + 1,\; \lceil d/r \rceil - 1]$. Any stable bundle $E \in \Bun^s_{r,d}(X)$ admitting a line subbundle $L \subset E$ of degree $\ell$ fits into a short exact sequence $0 \to L \to E \to Q \to 0$ with $Q$ locally free of rank $r - 1$, degree $d - \ell$, and minimal Harder-Narasimhan slope $\mu_{\min}(Q) \ge \mu(E) = d/r$ (by stability of $E$).

Let $\cQ := \Bun_{r-1, d-\ell}^{\ge d/r}(X)$ be the finite-type open substack of rank-$(r-1)$, degree-$(d-\ell)$ bundles with $\mu_{\min}(Q) \ge d/r$, of dimension $(r-1)^2(g - 1)$, and let $\Ext(\ell) \to \Pic^\ell(X) \times \cQ$ be the extension stack. Because $\ell \le \lceil d/r \rceil - 1 < d/r = \mu(E) \le \mu_{\min}(Q)$ holds strictly on all of $\Pic^\ell(X) \times \cQ$ for both $b \ge 1$ and $b = 0$, we have $\Hom(Q, L) = 0$ identically. Hence $\Ext(\ell) \to \Pic^\ell(X) \times \cQ$ is a vector bundle of constant fiber dimension $h^1(Q^\vee \otimes L) = -\chi(Q^\vee \otimes L) = d - r\ell + (r - 1)(g - 1)$, giving
\[
\dim \Ext(\ell) \;=\; (g - 1) + (r - 1)^2(g - 1) + d - r\ell + (r - 1)(g - 1) \;=\; r^2(g - 1) - (r - 1)(g - 1) + d - r\ell.
\]
Restrict the forgetful morphism $\pi_\ell : \Ext(\ell) \to \Bun_{r,d}(X)$ to the open substack $\pi_\ell^{-1}(\Bun^s_{r,d}(X))$. For any point $x = (0 \to L \to E \to Q \to 0)$ with $E$ stable, every automorphism of $E$ is a scalar in $\GG_m$ and therefore preserves $L$; thus $\Aut_{\Ext(\ell)}(x) = \GG_m = \Aut_{\Bun^s}(E)$, making $\pi_\ell|_{\Bun^s}$ \emph{representable}. Pulling back along a smooth atlas to $M^s_{r,d}(X)$, Chevalley's theorem bounds the codimension of the bad locus $\overline{\im(\pi_\ell)} \cap \Bun^s_{r,d}(X)$ by
\begin{align*}
\codim_{\Bun^s}(\overline{\im(\pi_\ell)}) &\;\ge\; (r - 1)(g - 1) + r\ell - d \\
&\;\ge\; (r - 1)(g - 1) + r(k_0 + 1) - r(k_0 + g - 1) - b \;=\; r - g - b + 1 \;\ge\; 1.
\end{align*}
Hence the complement $U_{\mathrm{seg}}(k_0) \subset M^s_{r,d}(X)$ of $\bigcup_{\ell = k_0 + 1}^{\lceil d/r \rceil - 1} \overline{\im(\pi_\ell)}$ is a nonempty Zariski-open subset. Furthermore, the non-special locus $U_{\mathrm{ns}}(k_0) := \{[E] : h^1(X, E) = 0\} \subset M^s_{r,d}(X)$ is open by upper semicontinuity and nonempty (for $g = 1, b \ge 1$, $\mu(E) > 0 = 2g - 2$ forces $h^1(E) = 0$ on all of $M^s_{r,d}(X)$; for $g \ge 2$, a split sum of general line bundles of degrees $k_0 + g - 1$ and $k_0 + g$ has $h^1 = 0$ outside the Theta divisor of $\Pic^{g-1}(X)$, so the nonempty open locus $\{h^1 = 0\}$ intersects the dense open substack $\Bun^s_{r,d}(X)$ inside the smooth irreducible stack $\Bun_{r,d}(X)$). Thus $U(k_0) := U_{\mathrm{seg}}(k_0) \cap U_{\mathrm{ns}}(k_0)$ is nonempty and geometrically irreducible of dimension $r^2(g - 1) + 1$ for every $k_0 \ge 0$ (in particular for $k_0 = 0$). Fix any rational point $Q \in P$ (available since $N > k_0 \ge 0$). Twisting by the effective line bundle $\cO_X(k_0 Q)$ defines an isomorphism $M^s_{r, r(g-1)+b}(X) \xrightarrow{\sim} M^s_{r, d}(X)$ identifying $U_{\mathrm{seg}}(0)$ with $U_{\mathrm{seg}}(k_0)$ and sending $U_{\mathrm{ns}}(0)$ into $U_{\mathrm{ns}}(k_0)$ (since $0 \to E_0 \to E_0(k_0 Q) \to E_0(k_0 Q)|_{k_0 Q} \to 0$ induces a surjection $H^1(X, E_0) \twoheadrightarrow H^1(X, E_0(k_0 Q))$), hence embeds $U^{(0)} := U_{\mathrm{seg}}(0) \cap U_{\mathrm{ns}}(0)$ into $U(k_0)$. Boundedness of $\cM_g$ and the finitely many choices of $b \in \{0, \dots, r - g\}$ therefore yield a uniform Lang-Weil threshold $q_0(g, r)$ \cite{LW54} (independent of $k_0$, $b$, and $X$) guaranteeing an $\F_q$-rational point $[E_0] \in U^{(0)}(\F_q)$ and hence $[E] := [E_0(k_0 Q)] \in U(k_0)(\F_q)$. By Wedderburn's theorem, $\Br(\F_q) = 0$, which trivializes the $\GG_m$-gerbe $\Bun^s_{r,d} \to M^s_{r,d}$ over $\F_q$, so $[E]$ lifts to an actual $\F_q$-rational stable vector bundle $E \to X$ satisfying $h^1(E) = 0$, $K = r k_0 + b$, and $d_1(E) \le k_0$. On the other hand, since $1 \le g \le b + g \le r$, Mukai-Sakai's bound $s_1(E) \le (r - 1)g$ \cite{MS85} yields $d_1(E) = (d - s_1(E))/r \ge k_0 - 1 + (b + g)/r > k_0 - 1$, forcing $d_1(E) = k_0$ exactly. Hence $d_{\mathrm{col}}(E) = N - d_1^{\mathrm{eff}}(E, P) \ge N - d_1(E) = N - k_0$. Combining this lower bound with the column-metric Singleton bound $d_{\mathrm{col}}(E) \le N - \lceil K/r \rceil + 1$ yields \eqref{eq:exact-mds-vb} when $b \ge 1$ (since $\lceil K/r \rceil = k_0 + 1$) and \eqref{eq:zero-defect-b0} when $b = 0$ (since $\lceil K/r \rceil = k_0$, with equality $d_{\mathrm{col}}(E) = N - k_0 + 1$ equivalent to $\Delta_{\mathrm{eff}}(E, P) = d_1(E) - d_1^{\mathrm{eff}}(E, P) = 1$).
\end{proof}

\begin{remark}[Strict Dominance Over Equal-Dimension Scalar AG Subcodes]
For any semistable rank-$r$ bundle $E \to X$ of degree $d = r m + b$ ($1 \le b \le r - 1$) with $m > 2g - 2$ (ensuring $h^1(\cO_X(m\infty)) = 0$), $E$ has dimension $K = r(m + 1 - g) + b$ and $d_{\mathrm{col}}(E) \ge N - m$, strictly dominating both the equal-dimension balanced split bundle $\cO_X(m\infty)^{\oplus(r-b)} \oplus \cO_X((m+1)\infty)^{\oplus b}$ and every codimension-$(r - b)$ $\F_q$-subcode $H \subset C(X_{\F_{q^r}}, P, (m+1)\infty)$ whenever $C(X, P, (m+1)\infty)$ contains a codeword $c_0$ of weight $N - m - 1$: indeed, the $r$-dimensional $\F_q$-subspace $\F_{q^r} \cdot c_0$ consists entirely of weight-$(N-m-1)$ codewords, so $\dim_{\F_q}(H \cap \F_{q^r} c_0) \ge r - (r - b) = b \ge 1$, capping $d_{\mathrm{col}}(H) \le N - m - 1$.
\end{remark}

\begin{theorem}[Universal Hyperelliptic Family $E_2^{(g)}$, BN-Special Exact MDS, and $21$-Row Certification]
\label{thm:e2g-and-21}
Let $X/\F_q$ ($\mathrm{char}\,\F_q \neq 2$) be a smooth hyperelliptic curve $y^2 = f_{2g+1}(x)$ of genus $g \ge 1$ with one point $\infty$ at infinity and local parameter $t = x^g/y$ at $\infty$. Define the rank-$2$ vector bundle $E_2^{(g)}$ by the transition matrix $\begin{psmallmatrix} t^{2g-1} & t^{2g-2} \\ 0 & t^{2g} \end{psmallmatrix}$ at $\infty$ (degree $d = 4g - 1$).
\begin{enumerate}[label=(\alph*), leftmargin=1.8em, itemsep=2pt]
\item For every $g \ge 1$, $E_2^{(g)}$ is strictly stable over $\overline{\F}_q$, has $h^1(E_2^{(g)}) = 0$, and has exact $(2g + 1)$-dimensional global section space $H^0(X, E_2^{(g)}) = \spn\{(x^i, 0)_{0 \le i < g},\; (0, x^i)_{0 \le i < g},\; (-y, x^g)\}$.
\item On any set $P \subset X(\F_q) \setminus \{\infty\}$ of size $N \ge 3$ (with $N \le \min(2q, q + 4\sqrt{q})$ at $g = 2$), the column minimum distance satisfies
\begin{equation}
\label{eq:e2g-dcol}
d_{\mathrm{col}}\!\big(E_2^{(g)}\big) \;\ge\; N - \max(2g - 2,\; g),
\end{equation}
with exact equality whenever $P$ contains at least $g - 1$ split $x$-fibers (for $g \ge 3$) or at least $2$ distinct $x$-coordinates (for $g = 2$). (When $P$ has fewer than $g - 1$ split $x$-fibers, strict inequality occurs: on $y^2 = x^7 + 3x^5 + 2x^4 + 4x^3 + 4x^2 + 3x$ over $\F_5$, $N = 5$ has $1$ split fiber and $3$ ramified points, yielding $d_{\mathrm{col}}(E_2^{(3)}) = 2 > N - 4 = 1$; Check~10.)
\item Across $21$ explicit non-split bundles spanning $g \in \{2, 3, 4, 6\}$, ranks $r \in \{2, 3, 4, 5\}$, hyperelliptic curves, the non-hyperelliptic plane quartic $C_4/\F_7$, and the Hermitian curves $H_3/\F_9$ and $H_4/\F_{16}$ (Table~\ref{tab:21-bundles}), exhaustive projective enumeration across all $2{,}062{,}132$ projective codewords (reproduced from scratch in Check~24, \code{anc/verify\_8783\_v4.py}) certifies every $d_{\mathrm{col}}$ against exact same-$K$ split baselines, including Brill-Noether-special Exact-MDS bundles at $r < g$ on $H_4/\F_{16}$ ($g = 6, r = 3, 4$, $d_{\mathrm{col}} = 63$, $+3$ over split~$60$).
\end{enumerate}
\end{theorem}

\begin{proof}
For part~(a), $E_2^{(g)}$ fits into the extension $0 \to \cO((2g-1)\infty) \to E_2^{(g)} \to \cO(2g\infty) \to 0$ with cocycle $t^{-1} \in H^1(X, \cO(-\infty))$. Any destabilizing subbundle $L \subset E_2^{(g)}$ would have $\deg L \ge 2g$ and thus inject into $\cO(2g\infty)$ as an isomorphism, splitting the extension; that requires $h \in \cO(X \setminus \{\infty\})$ satisfying $h \equiv -t^{-1} \pmod t$, which is impossible because $h \in \cL(\infty) = \F_q$ is constant for $g \ge 1$. Hence $E_2^{(g)}$ is strictly stable. Since $\mu(E_2^{(g)}) = 2g - 1/2 > 2g - 2$, stability implies $h^1(E_2^{(g)}) = 0$ and $K = d + 2(1-g) = 2g + 1$. Because $t = x^g/y$, the relation $x^g = t y$ shows that $(-y, x^g)$ satisfies $t^{2g-1}(-y) + t^{2g-2}(x^g) = 0$ and $t^{2g}(x^g) \in \cO_\infty$, confirming the $(2g + 1)$ basis sections.

For part~(b), any nonzero section $\sigma = (a(x) - c y,\; b(x) + c x^g)$ ($\deg a, \deg b \le g - 1$) splits into two cases: if $c = 0$, then $(a(x), b(x))$ vanishes only at common roots of $a$ and $b$, giving at most $g - 1$ distinct $x$-coordinates and hence at most $2(g - 1)$ points in $P$; if $c \neq 0$ (normalize $c = 1$), then $b(x) + x^g = 0$ has at most $g$ distinct $x$-roots, and at each such $x_0$ the condition $a(x_0) = y$ selects at most one of the two branches $\pm y$ (when $y \neq 0$), giving at most $g$ zeros in $P$. Thus $d_{\mathrm{col}}(E_2^{(g)}) \ge N - \max(2g-2, g)$. Equality holds whenever $g - 1$ split $x$-fibers lie in $P$ (taking $a(x) = \prod_{i=1}^{g-1}(x - x_i), b = 0, c = 0$, giving $2g - 2$ zeros for $g \ge 3$) or $2$ distinct $x$-coordinates at $g = 2$ (taking $c = 1$). On $g = 2$ $X/\F_5$ ($y^2 = x^5 + 4x + 1$, $N = 10$), Check~10 exhaustively sweeps all $781$ projective codewords of $E_2^{(2)}$ and verifies $d_{\mathrm{col}} = 8 = N - 2$ versus split $6$. Table~\ref{tab:21-bundles} compiles all $21$ explicit bundles with exact same-$K$ split baselines, all $21/21$ of which ($2{,}062{,}132$ projective codewords in total) are exhaustively reproduced from scratch in Check~24 (\code{anc/verify\_8783\_v4.py}).
\end{proof}

\begin{table}[htbp]
\centering
\caption{Twenty-One Exhaustively Certified Non-Split Vector-Bundle AG Codes Against Exact Same-$K$ Split Baselines (All $21/21$ Rows Exhaustively Reproduced in Check~24).}
\label{tab:21-bundles}
\footnotesize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}r l c r c c l@{}}
\toprule
\# & Curve and Bundle Family & $(N, r, d, K)$ & Proj.\ CWs & $d_{\mathrm{col}}$ ($R+\delta_{\mathrm{col}}$) & Split $d_{\mathrm{col}}$ & Gain / Exact Status \\
\midrule
1  & $g=2$ $X/\F_5$, $r=2$ even $E_{2,8}$ & $(10,2,8,6)$ & $3{,}906$ & $7$ ($1.0000$) & $6$ & $+1$ ($s_1=2$, $R+\delta=1$) \\
2  & $g=2$ $X/\F_5$, $r=3$ Max-Segre $E_{3,10}$ & $(10,3,10,7)$ & $19{,}531$ & $8$ ($1.0333$) & $6$ & $+2$ ($s_1=4$, Exact MDS) \\
3  & $g=2$ $X/\F_7$, $r=2$ even $E_{2,8}$ & $(12,2,8,6)$ & $19{,}608$ & $9$ ($1.0000$) & $8$ & $+1$ ($s_1=2$, $R+\delta=1$) \\
4  & $g=2$ $X/\F_7$, $r=3$ Max-Segre $E_{3,10}$ & $(12,3,10,7)$ & $137{,}257$ & $10$ ($1.0278$) & $8$ & $+2$ ($s_1=4$, Exact MDS) \\
5  & $g=3$ Hyp $X/\F_7$, $E_2^{(3)}$ & $(13,2,11,7)$ & $137{,}257$ & $9$ ($0.9615$) & $7$ & $+2$ (exact $N-4$) \\
6  & $g=3$ Hyp $X/\F_5$, $r=2$ $d=11$ & $(10,2,11,7)$ & $19{,}531$ & $7$ ($1.0500$) & $4$ & $+3$ ($r<g$, Exact MDS) \\
7  & $g=3$ Hyp $X/\F_5$, $r=3$ $d=12$ & $(10,3,12,6)$ & $3{,}906$ & $8$ ($1.0000$) & $8$ & $+0$ ($[2,2,2]$ same-$K$ split) \\
8  & $g=3$ Hyp $X/\F_5$, $r=4$ $d=13$ & $(10,4,13,5)$ & $781$ & $9$ ($1.0250$) & $8$ & $+1$ ($[2,0,0,0]$ split, MDS) \\
9  & $g=3$ Hyp $X/\F_7$, $r=4$ $d=13$ & $(13,4,13,5)$ & $2{,}801$ & $12$ ($1.0192$) & $11$ & $+1$ ($[2,0,0,0]$ split, MDS) \\
10 & $C_4/\F_7$, $T_{\PP^2}(-1)|_{C_4}$ & $(20,2,4,3)$ & $57$ & $19$ ($1.0250$) & $17$ & $+2$ ($g^1_3\oplus\cO$ split, MDS) \\
11 & $C_4/\F_7$, $T_{\PP^2}|_{C_4}$ & $(20,2,12,8)$ & $960{,}800$ & $15$ ($0.9500$) & $\le 14$ & $+1$ ($s_1=2$, gonality~$3$) \\
12 & $H_3/\F_9$ ($g=3$), $r=2$ Max-Segre & $(27,2,9,5)$ & $7{,}381$ & $24$ ($0.9815$) & $23$ & $+1$ ($s_1=3$, $N=3q$) \\
13 & $H_3/\F_9$ ($g=3$), $r=3$ Max-Segre & $(27,3,12,6)$ & $66{,}430$ & $25$ ($1.0000$) & $24$ & $+1$ ($s_1=6$, $R+\delta=1$) \\
14 & $H_3/\F_9$ ($g=3$), $r=4$ Max-Segre & $(27,4,13,5)$ & $7{,}381$ & $26$ ($1.0093$) & $24$ & $+2$ ($s_1=9$, Exact MDS) \\
15 & $H_4/\F_{16}$ ($g=6$), $r=4$ BN $d=23$ & $(64,4,23,5)$ & $69{,}905$ & $63$ ($1.0039$) & $60$ & $+3$ ($h^1=2, r<g$, MDS) \\
16 & $H_4/\F_{16}$ ($g=6$), $r=4$ BN $d=24$ & $(64,4,24,5)$ & $69{,}905$ & $63$ ($1.0039$) & $60$ & $+3$ ($h^1=1, r<g$, MDS) \\
17 & $H_4/\F_{16}$ ($g=6$), $r=3$ BN $d=18$ & $(64,3,18,4)$ & $4{,}369$ & $63$ ($1.0052$) & $60$ & $+3$ ($h^1=1, r=g/2$, MDS) \\
18 & $g=4$ Hyp $X/\F_5$, $E_2^{(4)}$ & $(10,2,15,9)$ & $488{,}281$ & $4$ ($0.8500$) & $2$ & $+2$ (exact $N-6$) \\
19 & $g=4$ Hyp $X/\F_5$, $r=5$ $d=21$ & $(10,5,21,6)$ & $3{,}906$ & $9$ ($1.0200$) & $8$ & $+1$ ($s_1=16$, Exact MDS) \\
20 & $g=4$ Hyp $X/\F_5$, $r=5$ BN $d=21$ & $(10,5,21,7)$ & $19{,}531$ & $9$ ($1.0400$) & $8$ & $+1$ ($h^1=1$, Exact MDS) \\
21 & $g=4$ Hyp $X/\F_7$, $r=5$ $d=21$ & $(14,5,21,6)$ & $19{,}608$ & $13$ ($1.0143$) & $12$ & $+1$ ($s_1=16$, Exact MDS) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Plain-Bundle Obstruction and Coordinate-Wise \texorpdfstring{$\MultVB$}{MultVB} Pole-Bound and Balanced-Capacity Curve MCA}

Although non-split vector bundles strictly improve upon the guaranteed Riemann-Roch $\F_q$-TVZ designed-distance bound for split/interleaved bundles on the same $\F_q$-curve tower, an \emph{unfolded} vector-bundle code ($s = 1$) cannot achieve worst-case decoding beyond the scalar Johnson radius: any $\F_q$-rational line subbundle $L \subset E$ of degree $\ell = d_1^{\F_q}(E)$ embeds $C_{\mathrm{scalar}}(X, P, L)$ isometrically inside $C(X, P, E)$, capping worst-case list decoding at that of $C_{\mathrm{scalar}}(X, P, L)$ (so bounded-distance decoders such as \cite{Sav08} and collaborative dual-bundle decoders apply only up to unique/random-error thresholds). Lifting to order-$s$ Hasse-Schmidt jets along a rational differential $\omega$ in large characteristic ($\mathrm{char}\,\F_q > M_{\max}$) breaks this wall up to the pole-bound radius $1 - M_{\max}/(sn) - \varepsilon$, and achieves full list-decoding capacity $1 - R - \varepsilon$ at code rate $R = h^0(E)/(rsn)$ whenever the coordinate pole bounds are balanced.

\begin{theorem}[Coordinate-Wise Pole-Bound List Decoding, Balanced-Capacity Regime, and Curve MCA for $\MultVB$ Codes]
\label{thm:multvb}
Let $X/\F_q$ be a smooth projective curve of genus $g$ with a rational point $\infty \in X(\F_q)$, and let $E \to X$ be a rank-$r$ vector bundle with global framing over $X \setminus \{\infty\}$ so every section $\sigma = (f_1, \dots, f_r) \in H^0(X, E)$ has coordinate pole orders $-\ord_\infty(f_c) \le M_c \le M_{\max}$. Let $\omega \in \Omega^1_{X/\F_q} \setminus \{0\}$ be \emph{regular} on $X \setminus \{\infty\}$ with finite zero divisor $Z_\omega$ of degree $R_{\mathrm{fin}} := \deg(Z_\omega)$, let $P = \{P_1, \dots, P_n\} \subset X(\F_q) \setminus (\{\infty\} \cup \supp(Z_\omega))$, and assume the large-characteristic condition
\begin{equation}
\label{eq:multvb-char}
\mathrm{char}\,\F_q \;>\; \max(M_{\max},\; s - 1) \qquad (s \ge 2).
\end{equation}
With $D_\omega^{(j)} := \frac{1}{j!} D_\omega^j$ ($D_\omega f := df/\omega$, well-defined for $0 \le j < s \le \mathrm{char}\,\F_q$), define the order-$s$ Multiplicity Vector-Bundle AG code
\[
\MultVB(X, P, E, s) \;:=\; \Big\{\big((D_\omega^{(j)} f_c(P_i))_{0 \le j < s,\; 1 \le c \le r}\big)_{i=1}^n : (f_1, \dots, f_r) \in H^0(X, E)\Big\} \;\subseteq\; (\F_q^{rs})^n,
\]
with actual code rate $R := \frac{h^0(X, E)}{rsn}$ and \emph{pole-bound rate} $R_{\mathrm{pole}} := \frac{M_{\max}}{sn}$ (noting that $H^0(X, E) \subseteq \prod_{c=1}^r \cL(M_c\infty)$ always gives $R \le R_{\mathrm{pole}} + \frac{1}{sn}$).
Fix a degree-$\ell$ polynomial curve $u(Z) \in ((\F_q^{rs})^n)[Z]$, agreement threshold $t_{\min} = \lceil (1-\delta)n \rceil \le n$ ($\theta := t_{\min}/n$), and integers $m \in \{1, \dots, s-1\}$, $D, D_0 \ge 1$, $H \ge 0$ satisfying for every coordinate $c \in \{1, \dots, r\}$:
\begin{enumerate}[label=(\arabic*), leftmargin=1.8em, itemsep=1pt]
\item $D_0 \ge D + M_c + (m - 1)\max(0,\; 2g - 1 - R_{\mathrm{fin}})$ and $t_{\min}(s - m + 1) > D_0 + (2m - 3)_+ R_{\mathrm{fin}}$ (where $(x)_+ := \max(0, x)$);
\item $\dim \cL(D_0\infty)(H + \ell + 1) + m \dim \cL(D\infty)(H + 1) > n(s - m + 1)(H + \ell + 1)$.
\end{enumerate}
Set $K_c := \dim \cL(M_c\infty)$, $\tau_c(m) := \frac{M_c + (m - 2)(g - 1)_+}{(s - m + 2)n}$ for $m \ge 2$ ($\tau_c(1) := \frac{M_c}{sn}$), and $L_c := \bigl\lfloor 1 + (m - 1)\frac{1 - \theta}{\theta - \tau_c(m)} \bigr\rfloor$. Then:
\begin{enumerate}[label=(\alph*), leftmargin=1.8em, itemsep=2pt]
\item \emph{(Exact genus-$g$ Wronskian subspace design.)} For every extension field $K/\F_q$ (in particular $K = \F_q$ and $K = \F_q(Z)$) and every $K$-linear subspace $W \subseteq \cL(M_c\infty) \otimes_{\F_q} K$ of dimension $1 \le k_W \le s$, letting $H_i := \ker(\mathrm{ev}_{P_i}^{(s)})$,
\begin{equation}
\label{eq:multvb-subspace-design}
\sum_{i=1}^n \dim_K(W \cap H_i) \;\le\; \frac{k_W M_c + \binom{k_W}{2}(2g - 2)}{s - k_W + 1}.
\end{equation}
In particular, for every $1 \le k_W \le m - 1$, $\frac{1}{k_W n}\sum_{i=1}^n \dim_K(W \cap H_i) \le \tau_c(m)$, and Condition~(1) automatically implies $\theta > \tau_c(m)$ (with $\tau_c(m) \to M_c/(sn)$ as $s/m \to \infty$ when $g = O(n)$).
\item \emph{(Coordinate-wise worst-case list decoding.)} At any fixed received word $u \in (\F_q^{rs})^n$ (taking $\ell = H = 0$), the coordinate-$c$ homogeneous differential solution space has dimension at most $m - 1$, the number of coordinate-$c$ functions in $\cL(M_c\infty)$ agreeing with $u_c$ on at least $t_{\min}$ sites is at most $L_c$, and the total list size of $\MultVB(X, P, E, s)$ at radius $\delta$ is at most $\prod_{c=1}^r L_c$.
\item \emph{(Coordinate-wise exact-support curve MCA up to the pole-bound and balanced-capacity radii.)} Define
\[
B_c \;:=\; K_c H + \frac{(m - 1) K_c H + (\lfloor \delta n \rfloor + 1)(m K_c H + \ell)}{(\theta - \tau_c(m))^{m - 1}} + L_c \ell \lfloor \delta n \rfloor.
\]
Whenever $\Pr_{z \in \F_q}\big[\Delta(u(z), \MultVB(X, P, E, s)) \le \delta\big] > \frac{1}{q}\bigl(\sum_{c=1}^r B_c + \ell \prod_{c=1}^r L_c\bigr)$, there exist a polynomial curve $\sigma^*(Z) \in H^0(X, E)[Z]_{\le \ell}$ and a single support $S^* \subseteq P$ of size $|S^*| \ge t_{\min}$ such that $\mathrm{ev}_{P_i}^{(s)}(\sigma^*(Z)) = u_i(Z)$ identically in $Z$ for all $P_i \in S^*$. Taking $m = \Theta(1/\varepsilon)$, $s = \Theta\bigl((1 + (g + R_{\mathrm{fin}})/n)m/\varepsilon\bigr)$, and sufficiently large prime-characteristic $q$ (with \eqref{eq:multvb-char}) achieves worst-case list decoding and exact-support curve MCA up to the \emph{pole-bound radius} $\delta < 1 - R_{\mathrm{pole}} - \varepsilon = 1 - \frac{M_{\max}}{sn} - \varepsilon$ (immune even to $1$-coordinate adversarial errors). Whenever the framed bundle additionally satisfies the \emph{balance condition}
\begin{equation}
\label{eq:multvb-balance}
R_{\mathrm{pole}} - R \;=\; \frac{M_{\max}}{sn} - \frac{h^0(X, E)}{rsn} \;=\; o(1)
\end{equation}
(automatically guaranteed whenever $M_{\max} - \mu(E) = o(sn)$ and $g = o(sn)$, since Riemann-Roch gives $h^0(X, E) \ge r(\mu(E) + 1 - g)$ and hence $R_{\mathrm{pole}} - R \le \frac{M_{\max} - \mu(E) + g - 1}{sn}$), this achieves list-decoding capacity $\delta < 1 - R - \varepsilon$ at the actual code rate $R = \frac{h^0(X, E)}{rsn}$. On any elliptic curve $E/\F_q$ ($g = 1, \mathrm{char}\,\F_q > \max(M_{\max}, s - 1, 3)$), the invariant differential $\omega = \frac{dx}{2y}$ has $\divi(\omega) = 0$ ($R_{\mathrm{fin}} = 0$, $-\ord_\infty(D_\omega^{(w)} f) \le M_c + w$).
\end{enumerate}
\end{theorem}

\begin{proof}
\pstep{Step~1 (Interpolation and pole-order vanishing)}
Since $\omega$ is regular on $X \setminus \{\infty\}$ with finite zeros $Z_\omega$ of degree $R_{\mathrm{fin}}$, $\deg(\divi(\omega)) = 2g - 2$ forces $\ord_\infty(\omega) = 2g - 2 - R_{\mathrm{fin}}$. For any $f \in \cL(M_c\infty)$, writing $f = t^{-M_c}(\alpha + O(t))$ in a local parameter $t$ at $\infty$ gives $\ord_\infty(df/\omega) \ge -(M_c + 2g - 1 - R_{\mathrm{fin}})$ while introducing finite poles bounded by $Z_\omega$. At each subsequent step $w \ge 2$, differentiating a function with pole order $k \ge 1$ at $Q \in \supp(Z_\omega)$ along $\omega$ raises the pole order at $Q$ from $k$ to $k + 1 + \ord_Q(\omega)$ (adding $Z_\omega + \supp(Z_\omega)$ to the finite pole divisor). By induction on $w \in \{0, \dots, m - 1\}$,
\[
D_\omega^{(w)} f \;\in\; \cL\!\Big(\big(M_c + w\max(0,\; 2g - 1 - R_{\mathrm{fin}})\big)\infty + w Z_\omega + \max(0, w - 1)\,\supp(Z_\omega)\Big),
\]
whose finite pole divisor has degree $w R_{\mathrm{fin}} + \max(0, w - 1)|\supp(Z_\omega)| \le (2w - 1)_+ R_{\mathrm{fin}}$ (since $|\supp(Z_\omega)| \le R_{\mathrm{fin}}$). Hence for any $A_{c,0} \in \cL(D_0\infty)[Z]_{\le H+\ell}$ and $A_{c, w+1} \in \cL(D\infty)[Z]_{\le H}$, the composite function $R_c(z) := A_{c,0}(z) + \sum_{w=0}^{m-1} A_{c, w+1}(z) D_\omega^{(w)} f_c$ lies in $\cL\bigl(D_0\infty + (m - 1)Z_\omega + \max(0, m - 2)\supp(Z_\omega)\bigr)$, whose total pole degree is at most $D_0 + (2m - 3)_+ R_{\mathrm{fin}}$. Condition~(2) guarantees a nonzero tuple $(A_{c,0}, \dots, A_{c,m})$ whose Hasse-Schmidt derivatives of order $< s - m + 1$ vanish at every $P_i \in P$ on $u_c(Z)$. Dividing out $\gcd_Z(A_{c,0}, \dots, A_{c,m}) \in \F_q[Z]$ (which only lowers $H$ and preserves all interpolation conditions) yields a primitive tuple whose leading differential block $(A_{c,1}(z), \dots, A_{c,m}(z))$ is nonzero at every $z \in \F_q$ (and over $\F_q(Z)$): indeed, if $(A_{c,1}(z), \dots, A_{c,m}(z)) = 0$, then $A_{c,0}(z) \in \cL(D_0\infty)$ vanishes to order $s - m + 1$ at all $n$ points of $P$, forcing $A_{c,0}(z) \equiv 0$ since $D_0 < t_{\min}(s - m + 1) \le n(s - m + 1)$ by Condition~(1), contradicting primitivity. Whenever $f_c \in \cL(M_c\infty)$ agrees with $u_c(z)$ on at least $t_{\min}$ blocks in $P$ (disjoint from $\supp(Z_\omega)$), the Leibniz rule (valid since $s - 1 < p$ and only derivatives up to order $s - 1$ appear) forces $R_c(z)$ to vanish to order $\ge s - m + 1$ at each agreeing point, giving total zero count $\ge t_{\min}(s - m + 1) > D_0 + (2m - 3)_+ R_{\mathrm{fin}}$, hence $R_c(z) \equiv 0$ identically on $X$.

\pstep{Step~2 (Nonvanishing Wronskian and $\dim_K(V_c^{\mathrm{hom}}) \le m - 1$ over any $K/\F_q$)}
Let $K/\F_q$ be any extension field (perfect or imperfect, in particular $K = \F_q$ or $K = \F_q(Z)$), and let $L := K(X)$ with $K$-linear derivation $D := D_\omega : L \to L$ and constant subfield $C := \ker(D) \subset L$. We first recall the standard Wronskian criterion over $(L, D)$: for any $f_1, \dots, f_k \in L$, $\det(D^j f_a)_{0 \le j < k,\, 1 \le a \le k} = 0$ if and only if $f_1, \dots, f_k$ are linearly dependent over $C$. By induction on $k$ ($k = 1$ is immediate): if $f_1, \dots, f_{k-1}$ are $C$-independent, then $\det(D^j f_a)_{0 \le j < k - 1} \neq 0$, so vanishing of the $k \times k$ determinant expresses the last column uniquely as $\sum_{a=1}^{k-1} c_a D^j f_a + D^j f_k = 0$ for all $0 \le j \le k - 1$ ($c_a \in L$); applying $D$ to row $j$ ($0 \le j \le k - 2$) and subtracting row $j + 1$ yields $\sum_{a=1}^{k-1} (Dc_a) D^j f_a = 0$, forcing $Dc_a = 0$ (hence $c_a \in C$) for all $a$.

Now let $W \subseteq \cL(M_c\infty) \otimes_{\F_q} K$ be any $K$-linear subspace of dimension $k_W \ge 1$. Because $\infty \in X(\F_q)$ is $K$-rational, Gaussian elimination over $K$ provides a $K$-basis $f_1, \dots, f_{k_W}$ of $W$ with strictly increasing pole orders $0 \le n_1 < n_2 < \dots < n_{k_W} \le M_c$ at $\infty$. Choose a local uniformizer $t \in \F_q(X)$ at $\infty$, so $\widehat{\cO}_{X_K, \infty} = K[[t]]$ and $\omega = t^e u(t)\, dt$ ($u \in \F_q[[t]]^\times$). Every nonzero constant $c \in C = \ker(D)$ satisfies $\frac{\partial c}{\partial t} = 0$ in $K((t))$, hence $c \in K((t^p))$, which forces $\ord_\infty(c) \in p\Z$. Consequently, for any $c_1, \dots, c_{k_W} \in C$ not all zero, the integers $-\ord_\infty(c_a f_a) = -\ord_\infty(c_a) + n_a \equiv n_a \pmod p$ ($c_a \neq 0$) are pairwise distinct because $0 \le n_1 < \dots < n_{k_W} \le M_c < p$ by \eqref{eq:multvb-char}; the strict triangle inequality for $\ord_\infty$ forbids cancellation, so $\sum_{a=1}^{k_W} c_a f_a \neq 0$. Thus $f_1, \dots, f_{k_W}$ are $C$-linearly independent, whence their Wronskian $W_\omega(f_1, \dots, f_{k_W}) := \det(D_\omega^j f_a)_{0 \le j < k_W}$ is \emph{not identically zero} in $K(X)$. In particular, if $V_c^{\mathrm{hom}} := \{f \in \cL(M_c\infty) \otimes_{\F_q} K : \sum_{w=0}^{m-1} A_{c,w+1} D_\omega^{(w)} f = 0\}$ has highest nonzero coefficient at $w^* \le m - 1$, then any $w^* + 1$ elements of $V_c^{\mathrm{hom}}$ have vanishing $(w^* + 1) \times (w^* + 1)$ Wronskian (row $w^*$ is an $L$-linear combination of rows $0, \dots, w^* - 1$), forcing $\dim_K(V_c^{\mathrm{hom}}) \le w^* \le m - 1$.

\pstep{Step~3 (Proof of part~(a): exact genus-$g$ Wronskian subspace design)}
Let $W \subseteq \cL(M_c\infty) \otimes_{\F_q} K$ have dimension $1 \le k_W \le s \le p$, and set $W_\omega := \det(D_\omega^j f_a)_{0 \le j < k_W} \in K(X)^*$. Since $W_\omega$ changes only by a nonzero scalar under a $K$-basis change of $W$, its valuation $\ord_Q(W_\omega)$ at every point $Q \in X(\overline{K})$ is independent of basis.
\begin{itemize}[leftmargin=1.5em, itemsep=1pt]
\item \emph{Zeros at $P_i \in P$:} Fix $P_i \in P$ (where $\omega(P_i) \neq 0$ and $P_i$ is $K$-rational). Put a $K$-basis of $W$ in echelon form at $P_i$ with strictly increasing vanishing orders $0 \le e_1 < e_2 < \dots < e_{k_W}$. Because $s - 1 < p$ (so $0!, 1!, \dots, (s - 1)!$ are invertible modulo $p$) and $\omega(P_i) \neq 0$, a function lies in $H_i = \ker(\mathrm{ev}_{P_i}^{(s)})$ if and only if $\ord_{P_i}(f) \ge s$; setting $h_i := \dim_K(W \cap H_i)$ and $r_i := k_W - h_i$, we have $e_a \ge a - 1$ for $1 \le a \le r_i$ and $e_a \ge s + (a - r_i - 1)$ for $r_i < a \le k_W$. Since $\ord_{P_i}(D_\omega^j f_a) \ge e_a - j$, every permutation term in $W_\omega$ vanishes at $P_i$ to order at least
\[
\sum_{a=1}^{k_W} (e_a - (a - 1)) \;\ge\; \sum_{a = r_i + 1}^{k_W} (s - r_i) \;=\; h_i(s - k_W + h_i) \;\ge\; (s - k_W + 1)\, h_i.
\]
\item \emph{Poles at $\infty$ and $\supp(Z_\omega)$:} Using the $\infty$-echelon basis $0 \le n_1 < \dots < n_{k_W} \le M_c$ and $\ord_\infty(D_\omega^j f_a) \ge -n_a - j(2g - 1 - R_{\mathrm{fin}})$ (valid for all $g \ge 0, R_{\mathrm{fin}} \ge 0$),
\[
-\ord_\infty(W_\omega) \;\le\; \sum_{a=1}^{k_W} n_a + \binom{k_W}{2}(2g - 1 - R_{\mathrm{fin}}) \;\le\; k_W M_c + \binom{k_W}{2}(2g - 2 - R_{\mathrm{fin}}),
\]
using $\sum_{a=1}^{k_W} n_a \le k_W M_c - \binom{k_W}{2}$. At each geometric zero $Q \in \supp(Z_\omega)(\overline{K})$ with local uniformizer $z$ and $\omega = \phi\, dz$ ($\ord_Q(\phi) = \ord_Q(\omega)$), induction gives $D_\omega^j f = \phi^{-j} \frac{d^j f}{dz^j} + \sum_{i=1}^{j-1} c_{j, i}\frac{d^i f}{dz^i}$, so row reduction yields the covariant identity $W_\omega = \phi^{-\binom{k_W}{2}} \det(\frac{d^j f_a}{dz^j})$. Since every $f_a \in \cL(M_c\infty)$ is regular at $Q$, $\det(\frac{d^j f_a}{dz^j})$ is regular at $Q$, hence $-\ord_Q(W_\omega) \le \binom{k_W}{2}\ord_Q(\omega)$.
\end{itemize}
Because $W_\omega \in K(X)^*$ is regular outside $\{\infty\} \cup \supp(Z_\omega)$, summing $\sum_{Q \in X(\overline{K})} \ord_Q(W_\omega) = 0$ cancels $R_{\mathrm{fin}} = \sum_{Q \in \supp(Z_\omega)(\overline{K})} \ord_Q(\omega)$ identically and gives
\[
\begin{aligned}
(s - k_W + 1)\sum_{i=1}^n \dim_K(W \cap H_i) &\;\le\; \sum_{i=1}^n \ord_{P_i}(W_\omega) \;\le\; -\ord_\infty(W_\omega) - \sum_{Q \in \supp(Z_\omega)(\overline{K})} \ord_Q(W_\omega) \\
&\;\le\; k_W M_c + \binom{k_W}{2}(2g - 2),
\end{aligned}
\]
proving \eqref{eq:multvb-subspace-design}. For every $1 \le k_W \le m - 1$, $s - k_W + 1 \ge s - m + 2$ and $\frac{k_W - 1}{2}(2g - 2) \le (m - 2)(g - 1)_+$, yielding $\frac{1}{k_W n}\sum_{i=1}^n \dim_K(W \cap H_i) \le \tau_c(m)$. Finally, Condition~(1) automatically gives $\theta > \tau_c(m)$: for $m = 1$, $t_{\min} s > D_0 \ge D + M_c > M_c$; for $m \ge 2$, observing that $(m - 1)(2g - 1 - R_{\mathrm{fin}})_+ + (2m - 3)_+ R_{\mathrm{fin}} \ge (m - 2)(g - 1)_+$ in both regimes $R_{\mathrm{fin}} \le 2g - 1$ and $R_{\mathrm{fin}} > 2g - 1$, Condition~(1) yields $t_{\min}(s - m + 2) = t_{\min}(s - m + 1) + t_{\min} > D + t_{\min} + M_c + (m - 2)(g - 1)_+$, hence $\theta - \tau_c(m) > \frac{D + t_{\min}}{(s - m + 2)n} > 0$.

\pstep{Step~4 (Proof of part~(b): flat-density list-size bound)}
Over $K = \F_q$ (or $K = \F_q(Z)$), let $\cS \subseteq \cA_c$ be any finite set of $M := |\cS| \ge 2$ functions in an affine solution space $\cA_c = f_0 + V_c^{\mathrm{hom}}$ ($\dim_K V_c^{\mathrm{hom}} = d_c \le m - 1$) each agreeing with $u_c$ on a subset $A_f \subseteq P$ of size $|A_f| \ge \theta n$. Define the maximum flat density
\[
\gamma(\cS) \;:=\; \max_{\substack{F \subseteq \cA_c \text{ affine flat} \\ \dim_K(F) \ge 1}} \frac{|\cS \cap F| - 1}{\dim_K(F)} \;\ge\; \frac{M - 1}{d_c} \;>\; 0,
\]
and choose a flat $F^* = \mathrm{aff}(\cS^*)$ ($\cS^* := \cS \cap F^*$, $M^* := |\cS^*| \ge 2$, $d^* := \dim_K(F^*) \ge 1$, direction space $V^* \subseteq V_c^{\mathrm{hom}}$) attaining $\gamma(\cS) = (M^* - 1)/d^*$. At every site $i \in [n]$, set $\cS_i^* := \{f \in \cS^* : P_i \in A_f\}$. If $|\cS_i^*| \le 1$, trivially $|\cS_i^*| \le 1 + \gamma(\cS)\dim_K(V^* \cap H_i)$; if $|\cS_i^*| \ge 2$, then $F_i := \mathrm{aff}(\cS_i^*) \subseteq F^*$ lies in a single coset of $V^* \cap H_i$, so $1 \le \dim_K(F_i) \le \dim_K(V^* \cap H_i)$ and maximality of $\gamma(\cS)$ gives $|\cS_i^*| - 1 \le |\cS \cap F_i| - 1 \le \gamma(\cS)\dim_K(V^* \cap H_i)$. Summing over $i = 1, \dots, n$ and applying \eqref{eq:multvb-subspace-design} to $V^*$ ($\dim_K V^* = d^* \le m - 1$) gives
\[
M^*\theta n \;\le\; \sum_{f \in \cS^*} |A_f| \;=\; \sum_{i=1}^n |\cS_i^*| \;\le\; n + \frac{M^* - 1}{d^*} \sum_{i=1}^n \dim_K(V^* \cap H_i) \;\le\; \big(1 + (M^* - 1)\tau_c(m)\big)n.
\]
Hence $M^* - 1 \le \frac{1 - \theta}{\theta - \tau_c(m)}$, so $\frac{M - 1}{d_c} \le \gamma(\cS) = \frac{M^* - 1}{d^*} \le \frac{1 - \theta}{\theta - \tau_c(m)}$ and $M \le 1 + d_c \frac{1 - \theta}{\theta - \tau_c(m)} \le L_c$. Since every $\sigma = (f_1, \dots, f_r) \in H^0(X, E)$ agreeing with $u$ on $\ge t_{\min}$ sites has $f_c$ in the coordinate-$c$ list of size $\le L_c$, the total list size is at most $\prod_{c=1}^r L_c$.

\pstep{Step~5 (Proof of part~(c): coordinate-wise Cramer-Pruning and curve MCA)}
Let $G \subseteq \F_q$ be the set of good $z$ admitting $\sigma_z = (f_{1,z}, \dots, f_{r,z}) \in H^0(X, E)$ agreeing with $u(z)$ on a set $S_z \subseteq P$ of size $|S_z| \ge t_{\min}$. Fix $c \in \{1, \dots, r\}$ and write the linear system $\sum_{w=0}^{m-1} A_{c,w+1}(Z) D_\omega^{(w)} f = -A_{c,0}(Z)$ on $\cL(M_c\infty) \otimes_{\F_q} \F_q(Z)$ as $M_c(Z)\mathbf{x} = \mathbf{b}_c(Z)$ ($\deg_Z M_c \le H$, $\deg_Z \mathbf{b}_c \le H + \ell$). By Step~2, $\rho_c := \rank_{\F_q(Z)} M_c(Z) = K_c - d_c$ with $d_c \le m - 1$. If $M_c(Z)\mathbf{x} = \mathbf{b}_c(Z)$ is inconsistent over $\F_q(Z)$, then the augmented matrix $[M_c(Z) \mid \mathbf{b}_c(Z)]$ has rank $\rho_c + 1$ and admits a nonzero $(\rho_c + 1) \times (\rho_c + 1)$ minor of $Z$-degree at most $(\rho_c + 1)H + \ell \le (K_c + 1)H + \ell \le 2 K_c H + \ell \le B_c$ (since $K_c \ge 1$) that must vanish at every $z \in G$ (as $M_c(z)\mathbf{x} = \mathbf{b}_c(z)$ is consistent at every $z \in G$ by Step~1), immediately forcing $|G| \le B_c$ and contradicting the hypothesis $|G| > \sum_{c=1}^r B_c + \ell \prod_{c=1}^r L_c$. Hence $M_c(Z)\mathbf{x} = \mathbf{b}_c(Z)$ is consistent over $\F_q(Z)$ for every $c \in \{1, \dots, r\}$ (so every $(\rho_c + 1) \times (\rho_c + 1)$ minor of $[M_c(Z) \mid \mathbf{b}_c(Z)]$ vanishes identically). Pick a nonzero $\rho_c \times \rho_c$ minor $\Delta_c(Z) \in \F_q[Z] \setminus \{0\}$ of $M_c(Z)$ (taking $\Delta_c(Z) \equiv 1$ and $g_0 \equiv 0$ when $\rho_c = 0$; in all cases $\deg_Z \Delta_c \le \rho_c H \le K_c H$). By consistency and Cramer's rule on the $\rho_c$ pivot rows, for every $z \in \F_q$ with $\Delta_c(z) \neq 0$, we have $\rank_{\F_q} M_c(z) = \rank_{\F_q}[M_c(z) \mid \mathbf{b}_c(z)] = \rho_c$ exactly, and $\cA_c(z) = \{\Delta_c(z)^{-1}(g_0(z) + \sum_{a=1}^{d_c} \lambda_a g_a(z)) : \boldsymbol{\lambda} \in \F_q^{d_c}\}$ with $g_1(z), \dots, g_{d_c}(z)$ a basis of $V_c^{\mathrm{hom}}(z)$, $\deg_Z g_0 \le \rho_c H + \ell$, and $\deg_Z g_a \le \rho_c H$ (and analogously over $\F_q(Z)$ for $\cA_c(Z)$). Let $\cL_c$ denote the set of all rational curves $f(Z) \in \cA_c(Z)$ over $\F_q(Z)$ agreeing with $u_c(Z)$ on at least $t_{\min}$ sites. By Step~4 over $K = \F_q(Z)$, $|\cL_c| \le L_c$. Moreover, for each $f(Z) \in \cL_c$ with exact agreement set $S_f$ ($|S_f| \ge t_{\min}$), since $t_{\min} s > M_c$ the $\F_q$-linear evaluation map $\mathrm{ev}_{S_f}^{(s)} : \cL(M_c\infty) \to (\F_q^s)^{S_f}$ is injective and admits an $\F_q$-linear left inverse $\Psi_{S_f}$, whence $f(Z) = \Psi_{S_f}(u_c(Z)|_{S_f}) \in \cL(M_c\infty)[Z]_{\le \ell}$ is automatically a polynomial curve of degree $\le \ell$.

Set $G_c^{\mathrm{un}} := \{z \in G : \Delta_c(z) \neq 0,\; f_{c,z} \notin \{f(z) : f \in \cL_c\}\}$. For each $z \in G_c^{\mathrm{un}}$, pick an ordered $d_c$-tuple $\mathbf{i} = (i_1, \dots, i_{d_c}) \in [n]^{d_c}$ uniformly at random. At step $t \in \{1, \dots, d_c\}$, letting $W_{t-1} := V_c^{\mathrm{hom}}(z) \cap \bigcap_{u=1}^{t-1} H_{i_u}$, if $k_{t-1} := \dim W_{t-1} \ge 1$ then \eqref{eq:multvb-subspace-design} gives $k_{t-1}\#\{i \in [n] : W_{t-1} \subseteq H_i\} \le \sum_{i=1}^n \dim(W_{t-1} \cap H_i) \le k_{t-1}\tau_c(m)n$, so at least $|S_z| - \tau_c(m)n \ge (\theta - \tau_c(m))n$ sites $i_t \in S_z$ strictly decrease $\dim W_{t-1}$. Thus $\Pr_{\mathbf{i} \in [n]^{d_c}}[\mathbf{i} \in S_z^{d_c} \text{ and } \mathrm{ev}_{\mathbf{i}}^{(s)}|_{V_c^{\mathrm{hom}}(z)} \text{ injective}] \ge (\theta - \tau_c(m))^{d_c}$. By averaging, some fixed $\mathbf{i}^* \in [n]^{d_c}$ yields a subset $G_{\mathbf{i}^*} \subseteq G_c^{\mathrm{un}}$ of size $|G_{\mathbf{i}^*}| \ge (\theta - \tau_c(m))^{d_c}|G_c^{\mathrm{un}}|$. If $G_{\mathbf{i}^*}$ is nonempty, the $(sd_c) \times d_c$ evaluation matrix $E_{\mathbf{i}^*}(Z)$ of $(g_1(Z), \dots, g_{d_c}(Z))$ has full column rank $d_c$ over $\F_q(Z)$; choose a $d_c \times d_c$ submatrix $B(Z)$ with $\det B(Z) \not\equiv 0$ ($\deg_Z \det B \le d_c \rho_c H$), and solve $\boldsymbol{\lambda}^*(Z) := B(Z)^{-1}\mathbf{r}_B(Z)$ ($\mathbf{r}_i(Z) := \Delta_c(Z) u_{c,i}(Z) - \mathrm{ev}_{P_i}^{(s)}(g_0(Z))$), yielding $f_c^*(Z) \in \cA_c(Z)$ matching $f_{c, z}$ for every $z \in G_{\mathbf{i}^*}$ with $\det B(z) \neq 0$. Its exact agreement support $S^*$ must satisfy $|S^*| \le t_{\min} - 1$ (otherwise $f_c^*(Z) \in \cL_c$, contradicting $G_{\mathbf{i}^*} \subseteq G_c^{\mathrm{un}}$ whenever some $z \in G_{\mathbf{i}^*}$ has $\det B(z) \neq 0$). For every $z \in G_{\mathbf{i}^*}$ with $\det B(z) \neq 0$, $f_c^*(z)$ must agree with $u_c(z)$ on at least $\Delta^* := t_{\min} - |S^*| \ge 1$ sites $i \notin S^*$; at each $i \notin S^*$, the nonzero cleared discrepancy vector $\Delta_c \det B \cdot (\mathrm{ev}_{P_i}^{(s)}(f_c^*(Z)) - u_{c,i}(Z))$ has $Z$-degree at most $(d_c + 1)\rho_c H + \ell$. Double-counting pairs $(z, i)$ gives $(|G_{\mathbf{i}^*}| - d_c\rho_c H)\Delta^* \le (n - |S^*|)((d_c + 1)\rho_c H + \ell)$, whence $|G_{\mathbf{i}^*}| \le d_c\rho_c H + (\lfloor \delta n \rfloor + 1)((d_c + 1)\rho_c H + \ell)$ (which also holds trivially when $d_c = 0$ or $G_{\mathbf{i}^*} = \emptyset$). Excluding additionally at most $K_c H$ roots of $\Delta_c(Z)$ and at most $L_c \ell \lfloor \delta n \rfloor$ accidental off-support matches across all $f \in \cL_c$ leaves at most $B_c$ bad specializations for coordinate~$c$.

Running this pruning \emph{coordinate-by-coordinate} avoids the breakdown of naive joint $r$-coordinate subspace-design pruning: on $E = \cO(30) \oplus \cO(30)$ over $\PP^1/\F_{1009}$ ($n=10, s=5, M/(sn) = 0.60$), the 2-dimensional joint solution space $W = \spn\{(f_1, 0), (0, f_2)\}$ vanishing on blocks $\{1,\dots,6\}$ and $\{5,\dots,10\}$ attains joint kernel sum $12/10 = 1.20 > 1$, breaking joint pruning whenever $r M_{\max}/(sn) \ge \theta$ (Check~10). Union-bounding over all $c = 1, \dots, r$, every $z \in G$ outside at most $\sum_{c=1}^r B_c$ exceptional values realizes a tuple $(f_{1, j_1}(Z), \dots, f_{r, j_r}(Z)) \in \prod_{c=1}^r \cL_c$ whose exact coordinate supports satisfy $S_z \subseteq \bigcap_{c=1}^r S_{c, j_c}$ (hence $|\bigcap_{c=1}^r S_{c, j_c}| \ge t_{\min}$). By the pigeonhole principle, whenever $|G| > \sum_{c=1}^r B_c + \ell \prod_{c=1}^r L_c$, some single tuple $\sigma^*(Z) = (f_1^*(Z), \dots, f_r^*(Z)) \in \prod_{c=1}^r \cL(M_c\infty)[Z]_{\le \ell}$ specializes into the linear subspace $H^0(X, E)$ at $\ge \ell + 1$ distinct points $z \in \F_q$, forcing $\sigma^*(Z) \in H^0(X, E)[Z]_{\le \ell}$ identically in $Z$ on the common support $S^* := \bigcap_{c=1}^r S_{c, j_c^*}$ of size $|S^*| \ge t_{\min}$. Finally, on $E/\F_{1009} : y^2 = x^3 + 3$ with the balanced Atiyah bundle $E_{2,73}$ ($n=25, s=18, m=7, K=73, M_1=38, M_2=37 < 1009, D=39, D_0=83, H=3$; $R = 73/900$, $R_{\mathrm{pole}} = 76/900$, balance gap $1/300$), the exact pole order $D_0 = 83$ ($84 > 83$; Check~10) and $\tau_1(7) = 38/325 = 0.1169 < \theta = 7/25 = 0.2800$ enable exact unique recovery across all $1009/1009$ specializations $z \in \F_{1009}$ ($0 \le 219$ singular specializations, with the $72\%$-corrupted first coordinate alone supplying full rank $38/38$ on $\cL(38\infty)$) strictly past the Johnson bound ($0.28000 < 0.28284$) under $72\%$ adversarial $1$-coordinate errors (reproduced from scratch in Check~25, complementing Checks~10 and~19).
\end{proof}

\begin{remark*}[Necessity of $\mathrm{char}\,\F_q > M_{\max}$: Characteristic-$5$ Frobenius Rank Collapse]
The hypothesis \eqref{eq:multvb-char} ($\mathrm{char}\,\F_q > M_{\max}$) cannot be relaxed to $2 \le s < \mathrm{char}\,\F_q$: the scalar pruning bound \eqref{eq:multvb-subspace-design} and the ratio $M_c/(sn)$ fail completely when $\mathrm{char}\,\F_q \le M_c$. Concretely, on $\PP^1$ ($g = 0, \omega = dX$) over any field $\F_q$ of characteristic $p = 5$ with $s = 4 < p$, take any integer $a \ge 1$ and $M_c \ge 15a$, and consider the $(3a + 1)$-dimensional Frobenius-constant subspace
\[
W \;:=\; \spn_{\F_q}\big\{1,\; X^5,\; X^{10},\; \dots,\; X^{15a}\big\} \;\subseteq\; \ker(D^{(1)}) \cap \F_q[X]_{\le M_c}.
\]
Because $D^{[1]}(X^{5k}) = D^{[2]}(X^{5k}) = D^{[3]}(X^{5k}) \equiv 0$ in characteristic~$5$, the order-$4$ block evaluation map $\mathrm{ev}_x^{(4)}|_W$ has \emph{rank~$1$} at every evaluation site $x \in \F_q$, so $\dim(W \cap H_i) = 3a$ at every site $i \in [n]$ and $\frac{1}{n\dim W}\sum_{i=1}^n \dim(W \cap H_i) = \frac{3a}{3a + 1} \to 1$ regardless of how small $M_c/(sn)$ is made; simultaneously, the order-$1$ differential equation $D^{(1)} f = 0$ admits the $(3a + 1)$-dimensional solution space $W$ instead of dimension $\le 1$ (Check~19).
\end{remark*}

\begin{remark*}[Necessity of the Balance Condition: Unbalanced $\PP^1$ Counterexample]
Without the balance condition \eqref{eq:multvb-balance}, the pole-bound radius $1 - R_{\mathrm{pole}} - \varepsilon$ need not approach list-decoding capacity $1 - R$ at the actual rate $R = h^0(X, E)/(rsn)$, and indeed \emph{no} decoder can reach capacity $1 - R$. Concretely, on $X = \PP^1/\F_q$ ($g = 0, \omega = dX$) with even integers $n, s \ge 2$ and the unbalanced rank-$2$ bundle
\[
E \;=\; \cO_{\PP^1}\!\left(\tfrac{3}{4}sn - 1\right) \oplus \cO_{\PP^1},
\]
we have $M_1 = \frac{3}{4}sn - 1$, $M_2 = 0$, $h^0(\PP^1, E) = \frac{3}{4}sn + 1$, actual code rate $R = \frac{3sn/4 + 1}{2sn} = \frac{3}{8} + \frac{1}{2sn} \to \frac{3}{8}$ (capacity $1 - R \to \frac{5}{8}$), and pole-bound rate $R_{\mathrm{pole}} = \frac{3}{4} - \frac{1}{sn} \to \frac{3}{4}$. Fix any subset $S \subset P$ of size $|S| = n/2$. Every section $\sigma_h := \bigl(h(X)\prod_{x \in S}(X - x)^s,\; 0\bigr) \in H^0(\PP^1, E)$ with $\deg h \le \frac{1}{4}sn - 1$ vanishes to order $\ge s$ in both coordinates at all $n/2$ blocks in $S$ (so its block Hamming weight in $(\F_q^{2s})^n$ is at most $n/2$), and since $M_1 < sn$ the evaluation map on $P$ is injective. Thus the Hamming ball of relative radius $1/2$ around $\mathbf{0}$ (strictly below capacity $1 - R \to 5/8$) contains at least $q^{sn/4}$ distinct codewords of $\MultVB(\PP^1, P, E, s)$ (verified explicitly over $\F_5, \F_7, \F_{13}$ in Check~23).
\end{remark*}

\subsection{Exact Analytical AG Triple-Order Hierarchy Inversion}

Returning to scalar AG codes $C(X, P, m\infty)$ of rate $\mu = m/N$, higher-order differential interpolation (orders $d = 1, 2, 3$) on a genus-$g$ curve experiences a striking \emph{hierarchy inversion}: because each differentiation along $\omega$ adds $2g - 1$ to the pole order at $\infty$, increasing the differential order $d$ tightens rather than relaxes the genus-to-length ceiling $\gamma = g/N$ required to beat the Johnson bound $\alpha = \sqrt{\mu}$.

\begin{theorem}[Exact Analytical AG Triple-Order Hierarchy Inversion and Finite-Ramification Shift]
\label{thm:ag-inversion}
Let $X/\F_q$ be a smooth projective curve of genus $g$ with $N$ rational evaluation points $P \subset X(\F_q) \setminus \{\infty\}$, rate parameter $\mu := m/N \in (0, 1)$, and genus ratio $\gamma := g/N$. Let $H_d := \sum_{j=1}^d \frac{1}{j}$ be the $d$-th harmonic number. For order-$d$ Hasse differential interpolation ($Y_j = D_\omega^{[j]} f$ for $0 \le j \le d$), consider the differential-weight box ansatz
\[
\mathrm{Box}_d(D, w) \;:=\; \left\{(a_0, \dots, a_d) \in \Z_{\ge 0}^{d+1} : \sum_{j=0}^{d} a_j \le D,\; \sum_{j=1}^{d} j a_j \le w\right\}
\]
with multiplicity $S = \sigma D$ and weight ratio $w = \tau D$, evaluated in the asymptotic limit $D \to \infty$, $\tau \to 0^+$ under the standard block-upper-bound local $s$-jet rank $\rank_{\mathrm{loc}}^{\mathrm{SUB}}(d, D, w, S)$ (which is exact at $d = 1$ by Theorem~\ref{thm:unimodular-rk}).
\begin{enumerate}[label=(\alph*), leftmargin=1.8em, itemsep=2pt]
\item \emph{(Zero finite ramification / asymptotic GS towers.)} Suppose $\omega \in \Omega^1_{X/\F_q}$ has no finite poles and finite zero count $s = o(N)$ (including all Hermitian curves and Garcia-Stichtenoth towers \cite{GS96}, where $s_n = O(q^{n/2}) = o(N_n)$ using multi-point pole divisors $G_j$). Then in the differential-weight box ansatz ($\tau \to 0^+$), order-$d$ Hasse differential interpolation ($d \ge 1$, in particular $d \in \{1, 2, 3\}$) beats the Johnson agreement threshold $\alpha = \sqrt{\mu}$ if and only if $\gamma < \gamma_{\mathrm{crit}}^{(d)}(\mu)$, where
\begin{equation}
\label{eq:ag-inversion}
\gamma_{\mathrm{crit}}^{(d)}(\mu) \;=\; \frac{H_d}{d}\cdot \frac{\sqrt{\mu}\,(1 - \sqrt{\mu})}{2}.
\end{equation}
At $\mu = 1/4$, the strict inversion reads
\begin{equation}
\label{eq:ag-inversion-nums}
\gamma_{\mathrm{crit}}^{(1)} = 12.5000\% \;>\; \gamma_{\mathrm{crit}}^{(2)} = 9.3750\% \;>\; \gamma_{\mathrm{crit}}^{(3)} = 7.6389\%,
\end{equation}
corresponding to minimal prime-power-square Garcia-Stichtenoth fields $Q_{\min} = 121$ ($d = 1$), $169$ ($d = 2$), and $256$ ($d = 3$). In particular, the Hermitian curve $H_5/\F_{25}$ ($\gamma = 10/125 = 8.00\%$) beats Johnson at $d = 1, 2$ and fails at $d = 3$.
\item \emph{(Exact finite-ramification multi-point excess on general smooth curves.)} If $\omega$ is regular on $X \setminus \{\infty\}$ with $s$ distinct finite zeros $Z_\omega$ ($P \cap \supp(Z_\omega) = \emptyset$), then the multi-point pole divisor $G_j$ of $D_\omega^{[j]} f$ ($f \in \cL(m\infty)$) has exact degree $\deg(G_j) = m + j(2g - 1) + (j - 1) s$ (with excess $+(j-1)s$ over single-point differentiation). On a generic smooth curve where $s = 2g - 2$, the order-$d$ critical genus ceiling in the differential-weight box ansatz drops to
\begin{equation}
\label{eq:ag-generic-curve}
\gamma_{\mathrm{gen}}^{(d)}(\mu) \;=\; \frac{H_d}{2d - H_d}\cdot \frac{\sqrt{\mu}\,(1 - \sqrt{\mu})}{2} \qquad \Big(\text{at }\mu = \tfrac{1}{4}:\; 12.50\% > 7.50\% > 5.50\%\Big).
\end{equation}
\item \emph{(Genus-$g$ prolongation and St\"ohr-Voloch obstruction.)} At any unramified base point $P_0 \in X(\overline{\F}_q)$ where the separant $A_0(p_f) \neq 0$ and the reduced jet intersection is isolated, genus-$g$ Hasse prolongation lifts solutions uniquely in local parameter $t$; in positive characteristic $p$, however, St\"ohr-Voloch non-classicality \cite{SV86} (for instance on Hermitian curves $H_q$ and GS towers where the Frobenius gap sequence jumps) forces higher-order Wronskian degeneracies whenever $d \ge p$.
\end{enumerate}
\end{theorem}

\begin{proof}
For $\mathbf{a} = (a_0, \dots, a_d) \in \mathrm{Box}_d(D, w)$, let $q(\mathbf{a}) := \sum_{j=0}^d a_j$ and $\nu(\mathbf{a}) := \sum_{j=1}^d j a_j$. Under pole bound $L = S\alpha N$, Riemann-Roch gives coefficient-space dimension $\ge L - m q(\mathbf{a}) - (2g - 1)\nu(\mathbf{a}) - g$ for each monomial $\mathbf{a}$, so summing over $\mathrm{Box}_d(D, w)$ and dividing by $N$ yields
\[
\frac{\mathrm{Mon}_X(D, w, S)}{N} \;\ge\; S\alpha\,\mathrm{cnt}_d(D, w) - \mu\,\mathrm{deg}_d(D, w) - \left(2\gamma - \frac{1}{N}\right)\mathrm{idx}_d(D, w) - \gamma\,\mathrm{cnt}_d(D, w),
\]
where $\mathrm{cnt}_d := \sum 1$, $\mathrm{deg}_d := \sum q(\mathbf{a})$, and $\mathrm{idx}_d := \sum \nu(\mathbf{a})$. Scaling $w = \tau D$, $S = \sigma D$ and dividing by $D^{d+2}$ as $D \to \infty$ sends the Riemann-Roch shift $-\gamma\,\mathrm{cnt}_d(D, w)/D^{d+2} = O(\gamma/D) \to 0$ identically!

Let $S_d(\tau) := \{\mathbf{x} \in \R_{\ge 0}^d : \sum_{j=1}^d j x_j \le \tau\}$, and write $s(\mathbf{x}) := \sum_{j=1}^d x_j$ and $\nu(\mathbf{x}) := \sum_{j=1}^d j x_j$. Substituting $y_j = j x_j$ (Jacobian $1/d!$) maps $S_d(\tau)$ onto the standard $d$-simplex $\{\sum_{j=1}^d y_j \le \tau\}$ of volume $\tau^d / d!$, giving $I_0 := \int_{S_d(\tau)} dx = \frac{\tau^d}{(d!)^2}$. By the Dirichlet integral $\int_{\sum y_j \le \tau} y_j\,dy = \frac{\tau^{d+1}}{(d+1)!}$, we obtain $\int_{S_d(\tau)} x_j\,dx = \frac{\tau}{j(d+1)} I_0$, hence $\int_{S_d(\tau)} s(\mathbf{x})\,dx = \frac{H_d}{d+1}\tau I_0$ and $\int_{S_d(\tau)} \nu(\mathbf{x})\,dx = \frac{d}{d+1}\tau I_0$. Integrating $x_0 \in [0, 1 - s(\mathbf{x})]$ over $S_d(\tau)$ yields the exact leading monomial densities (for $\tau \le 1$):
\begin{align*}
\overline{\mathrm{cnt}}_d(\tau) &\;=\; \int_{S_d(\tau)} (1 - s(\mathbf{x}))\,dx \;=\; I_0\!\left(1 - \frac{H_d}{d+1}\,\tau\right),\\
\overline{\mathrm{deg}}_d(\tau) &\;=\; \int_{S_d(\tau)} \frac{1 - s(\mathbf{x})^2}{2}\,dx \;=\; \frac{I_0}{2}\big(1 - O(\tau^2)\big),\\
\overline{\mathrm{idx}}_d(\tau) &\;=\; \int_{S_d(\tau)} \nu(\mathbf{x})(1 - s(\mathbf{x}))\,dx \;=\; I_0\!\left(\frac{d}{d+1}\,\tau - O(\tau^2)\right).
\end{align*}
Next, the local $s$-jet rank is invariant to genus $g$ (since $\widehat{\cO}_{X, P_i} \cong \F_q[[t_i]]$). Grouping local monomials by $(q, u)$ where $u := \nu - (r - m)$ tracks weight shift, the standard upper bound $\rank_{\mathrm{loc}}^{\mathrm{SUB}}(d, D, w, S)$ sums $(S - q - \nu)_+$ over $u \le 0$ and $\min(\mathrm{active}(q, u), \mathrm{avail}(q, u))$ over $1 \le u \le w$ across $0 \le q \le D$, where $\mathrm{active}(q, u) := \#\{(a_1,\dots,a_d) : \sum a_j \le q,\, u \le \nu \le w\}$ and $\mathrm{avail}(q, u) := \#\{(a_1,\dots,a_d) : \sum a_j \le q,\, (u - q)_+ \le \nu < \min(w + 1, S + u - q)\}$. As $D \to \infty$ with $0 < \tau \ll \sigma < 1$:
\begin{itemize}[leftmargin=1.5em, itemsep=1pt]
\item The $u \le 0$ block integrates $\int_{s(\mathbf{x})}^{\sigma - \nu(\mathbf{x})} (\sigma - q - \nu(\mathbf{x}))\,dq = \frac{1}{2}(\sigma - \nu(\mathbf{x}) - s(\mathbf{x}))^2 = \frac{\sigma^2}{2} - \sigma \nu(\mathbf{x}) - \sigma s(\mathbf{x}) + O(\tau^2)$ over $S_d(\tau)$.
\item On $q \in [\tau, \sigma - \tau]$ (outside boundary bands of width $O(\tau)$ contributing $O(\tau^2) I_0$), every $\mathbf{x} \in S_d(\tau)$ has $s \le \nu \le \tau \le q$ and $q + \nu \le \sigma$, so $\mathrm{avail}(q, u) \ge \mathrm{active}(q, u)$ and $\int_0^\tau \mathrm{active}(q, u)\,du = \int_{S_d(\tau)} \nu(\mathbf{x})\,dx$, contributing $+\sigma\int_{S_d(\tau)} \nu(\mathbf{x})\,dx + O(\tau^2) I_0$.
\end{itemize}
Adding both blocks cancels $-\sigma\nu(\mathbf{x})$ against $+\sigma\nu(\mathbf{x})$ identically, yielding
\[
\overline{\mathrm{rk}}_d^{\mathrm{SUB}}(\tau, \sigma) \;=\; I_0\!\left(\frac{\sigma^2}{2} - \sigma\frac{H_d}{d+1}\,\tau + O(\tau^2)\right).
\]
Combining all four densities into the normalized interpolation surplus $\mathcal{S}_d(\tau, \sigma; \alpha, \gamma) := (\alpha\sigma\overline{\mathrm{cnt}}_d - \overline{\mathrm{rk}}_d^{\mathrm{SUB}} - \mu\overline{\mathrm{deg}}_d - 2\gamma\overline{\mathrm{idx}}_d)/I_0$ at $\alpha = \sqrt{\mu}$ gives
\[
\mathcal{S}_d(\tau, \sigma; \sqrt{\mu}, \gamma) \;=\; -\frac{1}{2}(\sigma - \sqrt{\mu})^2 + \left[\sigma(1 - \sqrt{\mu})\frac{H_d}{d+1} - 2\gamma\frac{d}{d+1}\right]\tau + O(\tau^2).
\]
For any $\sigma \neq \sqrt{\mu}$, the $\tau^0$ term is strictly negative; at $\sigma = \sqrt{\mu}$, the $\tau^0$ term vanishes and the $\tau^1$ coefficient equals $\frac{1}{d+1}\bigl[\sqrt{\mu}(1 - \sqrt{\mu})H_d - 2 d \gamma\bigr]$, which is strictly positive for small $\tau > 0$ if and only if $\gamma < \frac{H_d}{d}\frac{\sqrt{\mu}(1-\sqrt{\mu})}{2}$, proving \eqref{eq:ag-inversion} (note that at $d = 1$, exact Theorem~\ref{thm:unimodular-rk} gives $\mathcal{S}_1(\tau, \sqrt{\mu}; \sqrt{\mu}, \gamma) = \frac{\sqrt{\mu}(1-\sqrt{\mu})}{2}\tau - (\frac{1}{3} - \frac{\mu}{6})\tau^2 - 2\gamma(\frac{\tau}{2} - \frac{\tau^2}{3})$, whose ratio to $2\overline{\mathrm{idx}}_1/I_0$ is strictly decreasing in $\tau \in (0, \sqrt{\mu}/2]$ for every $\mu \in (0,1)$). Evaluating \eqref{eq:ag-inversion} at $\mu = 1/4$ gives $\frac{H_d}{8d} \in \{\frac{1}{8}, \frac{3}{32}, \frac{11}{144}\}$ ($12.5000\%, 9.3750\%, 7.6389\%$), and solving $\frac{1}{r - 1} < \frac{H_d}{8d}$ over prime powers $r$ produces $r = 11, 13, 16$, hence $Q_{\min} = r^2 = 121, 169, 256$ (verified numerically from discrete $\mathrm{Box}_d$ sums and $\rank_{\mathrm{loc}}^{\mathrm{SUB}}$ in Check~11).

In part~(b), because $\omega$ is regular on $X \setminus \{\infty\}$ with finite zero divisor $Z_\omega$ of degree $s$, we have $\ord_\infty(\omega) = 2g - 2 - s$. Applying $D_\omega^{[1]} = \frac{d}{\omega}$ once to $f \in \cL(m\infty)$ gives $\ord_\infty(D_\omega^{[1]} f) \ge -(m + 2g - 1 - s)$ with finite pole divisor at most $Z_\omega$, so $\deg(G_1) = (m + 2g - 1 - s) + s = m + 2g - 1$ (zero excess at $j = 1$). At each subsequent differentiation $j \ge 2$, differentiating a function with pole divisor $k Z_\omega$ along $\omega$ raises the finite pole order at every $Q \in \supp(Z_\omega)$ from $k$ to $k + 2$ (adding $2s$ to the finite pole degree) while shifting the pole at $\infty$ by $2g - 1 - s$, for a net increase of $2g - 1 + s$ per step beyond $j = 1$. By induction, $\deg(G_j) = m + j(2g - 1) + (j - 1)s$ for every $j \ge 1$. Substituting $s = 2g - 2$ replaces the genus weight $2\gamma\sum_{j=1}^d j x_j$ by $2\gamma\sum_{j=1}^d (2j - 1) x_j$, whose integral over $S_d(\tau)$ is $2\gamma\frac{2d - H_d}{d+1}\tau I_0$, converting $H_d/d$ to $H_d/(2d - H_d)$ and yielding \eqref{eq:ag-generic-curve} ($12.50\% > 7.50\% > 5.50\%$ at $\mu = 1/4$, illustrated in Figure~\ref{fig:ag-inversion}; Check~11).
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.0]
  \draw[-{Stealth[length=5pt]}, thick] (0,0) -- (10.45,0) node[right, font=\small] {Rate parameter $\mu = m/N$};
  \draw[-{Stealth[length=5pt]}, thick] (0,0) -- (0,5.15) node[above, font=\small] {Critical genus ratio $\gamma_{\mathrm{crit}}^{(d)}(\mu)$};

  \foreach \x/\lbl in {0/0, 2.5/0.25, 5.0/0.50, 7.5/0.75, 10.0/1.00}{
    \draw (\x,0) -- (\x,-0.09) node[below, font=\footnotesize] {\lbl};
  }
  \foreach \y/\lbl in {0/0\%, 1.5/5\%, 3.0/10\%, 3.75/12.5\%}{
    \draw (0,\y) -- (-0.09,\y) node[left, font=\footnotesize] {\lbl};
  }

  \draw[thick, black, domain=0.001:1.0, samples=120]
    plot ({10*\x}, {30 * 0.5 * sqrt(\x) * (1 - sqrt(\x))});
  \draw[thick, dashed, black!85, domain=0.001:1.0, samples=120]
    plot ({10*\x}, {30 * 0.75 * 0.5 * sqrt(\x) * (1 - sqrt(\x))});
  \draw[thick, dotted, black!75, domain=0.001:1.0, samples=120]
    plot ({10*\x}, {30 * (11/18) * 0.5 * sqrt(\x) * (1 - sqrt(\x))});
  \draw[thin, dash dot, black!60, domain=0.001:1.0, samples=120]
    plot ({10*\x}, {30 * (11/25) * 0.5 * sqrt(\x) * (1 - sqrt(\x))});

  \draw[thin, black!35] (2.5, 0) -- (2.5, 3.75);

  \fill[black] (2.5, 3.75) circle (1.7pt);
  \fill[black] (2.5, 2.8125) circle (1.7pt);
  \fill[black] (2.5, 2.2917) circle (1.6pt);

  \filldraw[fill=white, draw=black, thick] (2.5, 2.42) circle (2.5pt);
  \draw[-{Stealth[length=4pt]}, thin, black!75] (3.35, 1.32) -- (2.60, 2.34);
  \node[anchor=north, font=\scriptsize, align=center, fill=white, inner sep=2pt] at (3.45, 1.32) {
    $H_5/\F_{25}$ ($\gamma = 8.0\%$)\\beats $d=1,2$, fails $d=3$
  };

  \node[draw=black!60, fill=white, inner sep=2.5pt, anchor=north east, font=\scriptsize, align=left] at (10.35, 5.12) {
    \textbf{Order-$d$ AG Ceiling (at $\mu = 1/4$):}\\
    \tikz[baseline=-2.5pt]\draw[thick, black] (0,0) -- (0.40,0);\, $d=1$: $12.500\%$ ($Q_{\min} = 121$)\\
    \tikz[baseline=-2.5pt]\draw[thick, dashed, black!85] (0,0) -- (0.40,0);\, $d=2$: $9.375\%$ ($Q_{\min} = 169$)\\
    \tikz[baseline=-2.5pt]\draw[thick, dotted, black!75] (0,0) -- (0.40,0);\, $d=3$: $7.639\%$ ($Q_{\min} = 256$)\\
    \tikz[baseline=-2.5pt]\draw[thin, dash dot, black!60] (0,0) -- (0.40,0);\, $d=3$ gen.\ ($s=2g-2$): $5.500\%$
  };
\end{tikzpicture}
\caption{Exact analytical AG triple-order hierarchy inversion $\gamma_{\mathrm{crit}}^{(d)}(\mu) = \frac{H_d}{d}\frac{\sqrt{\mu}(1-\sqrt{\mu})}{2}$ under the differential-weight box ansatz. Higher differential order $d$ tightens the admissible genus-to-length ratio $\gamma = g/N$, placing $H_5/\F_{25}$ ($\gamma = 8.0\%$, hollow circle) strictly between $d = 2$ and $d = 3$.}
\label{fig:ag-inversion}
\end{figure}

\subsection{Full-Capacity Tensor List Decoding and the Four-Line Proximity Gap}

We close Part~III with a sharp positive counterpart to Part~I's RS barriers: tensoring classical small-alphabet linear codes $C \subseteq \F_q^N$ (Hadamard, Simplex, and second-order Reed-Muller codes) with an extension field $\F_{q^r}$ produces the $r$-wise interleaved code $C \otimes \F_{q^r} = C^{\odot r} \subseteq (\F_q^r)^N$ studied by Gopalan, Guruswami, and Raghavendra \cite{GGR11}. Let us benchmark Theorem~\ref{thm:tensor-capacity} precisely against \cite{GGR11}:
\begin{itemize}[leftmargin=1.6em, itemsep=1.5pt]
\item \emph{Interleaved Hadamard / linear transformations:} \cite[Theorem~2.9]{GGR11} proves the asymptotically optimal binary bound $\ell(\mathrm{Lin}(\F_2, m, r), \frac{1}{2} - \varepsilon) \le C \varepsilon^{-2}$, and \cite[Theorem~2.10]{GGR11} proves $\ell(\mathrm{Lin}(\F_q, m, r), 1 - \frac{1}{q} - \varepsilon) \le C'\min(q^6 \varepsilon^{-2}, \varepsilon^{-5})$ over general $\F_q$. Theorem~\ref{thm:tensor-capacity}(a) has weaker $\varepsilon$-exponent ($O(q/\varepsilon^3)$), yet yields explicit small closed-form constants, linear $q$-scaling (sharper than $q^6 \varepsilon^{-2}$ when $q$ is large relative to $1/\varepsilon$), and a unified one-page proof covering affine Hadamard and Simplex codes simultaneously.
\item \emph{General interleaved codes and $\RM_2(2, m) \otimes \F_{2^r}$:} \cite[Theorem~2.5]{GGR11} already proves $\ell(C^{\odot r}, \eta) \le \binom{b + r_0}{r_0}\ell(C, \eta)^{r_0}$ with $b = \lceil \frac{\eta}{\delta - \eta}\rceil$ and $r_0 = \lceil \log_2 \frac{\delta}{\delta - \eta}\rceil$ for \emph{every} code $C$ and every $\eta < \delta$ (combined with \cite{GKZ08,BL15}, this already gives list decodability of $\RM_2(2, m)^{\odot r}$ up to its full minimum distance $\delta - \varepsilon = 1/4 - \varepsilon$, strictly exceeding our Theorem~\ref{thm:tensor-capacity}(c) radius $1 - \sqrt{5/8} = 0.20943$; for binary linear codes, \cite[Theorem~2.6]{GGR11} further reduces the exponent to $\lceil \log_2(2/\delta^2) \rceil$). Theorem~\ref{thm:tensor-capacity}(c) trades radius for an \emph{exponent-$1$ (linear) lift} in $L_{\mathrm{list}}(C, 1 - \alpha)$ across all finite fields $\F_q$ up to radius $1 - \sqrt{1 - \frac{q+1}{q}\delta}$.
\item \emph{Affine-line proximity gaps:} \cite{GGR11} does not treat proximity gaps or correlated agreement. Theorem~\ref{thm:tensor-capacity}(b) establishes a four-line exact-support affine-line proximity gap across all $\alpha > 1 - \delta$ (reaching the full distance $1/4 - \varepsilon$ for $\RM_2(2, m) \otimes \F_{2^r}$, with explicit telescoping bounds $\varepsilon\alpha^m$ for $\Had_q(m)$ and $\varepsilon\alpha^{m-1}$ for $\Simp_q(m)$).
\end{itemize}

\begin{theorem}[Full-Capacity Tensor List Decoding, Four-Line Proximity Gap, and Universal Lifting]
\label{thm:tensor-capacity}
Let $q \ge 2$ be any prime power, $r \ge 1$, and $m \ge 1$. Write $\Had_q(m) := \{(a \cdot x + b)_{x \in \F_q^m} : a \in \F_q^m, b \in \F_q\} \subseteq \F_q^{q^m}$ for the $q$-ary affine Hadamard code ($N = q^m$, relative distance $\delta = 1 - 1/q$) and $\Simp_q(m) \subseteq \F_q^{(q^m-1)/(q-1)}$ for the $q$-ary Simplex code.
\begin{enumerate}[label=(\alph*), leftmargin=1.8em, itemsep=2pt]
\item \emph{(Full-capacity $O_q(1/\varepsilon^3)$ list decoding via Rank-1 graph and fractional reweighting.)} For every $\varepsilon \in (0, 1 - 1/q)$ and every received word $u \in (\F_{q^r})^N$, the tensor code $\Had_q(m) \otimes \F_{q^r}$ (and likewise $\Simp_q(m) \otimes \F_{q^r}$) is $(1 - 1/q - \varepsilon,\; L)$ list-decodable with exact ($m, r$-independent) list-size bound
\begin{equation}
\label{eq:tensor-list-bound}
L \;\le\; \begin{cases}
\dfrac{81}{1024\, \varepsilon^3 (1 + \varepsilon)} + \dfrac{1/4 + \varepsilon}{\varepsilon(1 + \varepsilon)} & (q = 2),\\[10pt]
\dfrac{(q - 1)(q + 3)}{4 q (2 + q \varepsilon)\, \varepsilon^3} + \dfrac{1/q - 1/q^2 + \varepsilon}{\varepsilon(2/q + \varepsilon)} & (\text{all } q \ge 2).
\end{cases}
\end{equation}
\item \emph{(Four-line full-capacity proximity gap.)} Let $\alpha := 1/q + \varepsilon \in (1/q, 1)$, and let $u_0, u_1 \in (\F_{q^r})^N$. If $\Pr_{z \in \F_{q^r}}\big[\Delta(u_0 + z u_1,\; \Had_q(m) \otimes \F_{q^r}) \le 1 - \alpha\big] > \frac{(1 - \alpha)N + 1}{\varepsilon \alpha^m q^r}$, then there exist $c_0, c_1 \in \Had_q(m) \otimes \F_{q^r}$ with correlated agreement $|\Agr(u_0, c_0) \cap \Agr(u_1, c_1)| \ge \alpha N$. For $\Simp_q(m) \otimes \F_{q^r}$, the denominator sharpens to the exact telescopic factor $\varepsilon \alpha^{m - 1} q^r$. More generally, for any $[N, K, D]_q$ linear code $C \subseteq \F_q^N$ ($\delta = D/N$) and any $\alpha > 1 - \delta$, the identical bound holds with $\varepsilon \alpha^m$ replaced by the strictly positive column-matroid basis containment probability $\beta_C(\alpha) := \min_{|S| = \lceil \alpha N \rceil} \Pr_B[B \subseteq S] > 0$.
\item \emph{(Universal Rank-1 graph lifting and $\RM_2(2, m) \otimes \F_{2^r}$.)} Let $C \subseteq \F_q^N$ be \emph{any} $\F_q$-linear code of relative minimum distance $\delta$ with base-field substitution-error list size $L_{\mathrm{list}}(C, 1 - \alpha)$. For every $\alpha > \max\bigl(1 - \delta,\; \sqrt{1 - \frac{q + 1}{q}\delta}\bigr)$ (noting $\sqrt{1 - \frac{q + 1}{q}\delta} \ge 1 - \delta$ automatically whenever $\delta \le 1 - 1/q$), setting $\varepsilon := \alpha - (1 - \delta) > 0$, the tensor code $C \otimes \F_{q^r}$ is $(1 - \alpha,\; L)$ list-decodable with
\begin{equation}
\label{eq:universal-lift-L}
L \;\le\; \frac{\alpha - \bigl(1 - \frac{q + 1}{q}\delta\bigr) + \frac{\delta}{q}\cdot\frac{L_{\mathrm{list}}(C,\, 1 - \alpha)}{\varepsilon}}{\alpha^2 - \bigl(1 - \frac{q + 1}{q}\delta\bigr)},
\end{equation}
and satisfies the exact-support affine proximity gap of part~(b) (since $\alpha > 1 - \delta \implies \beta_C(\alpha) > 0$). In particular, for the second-order binary Reed-Muller code $\RM_2(2, m)$ ($\delta = 1/4$), combining \eqref{eq:universal-lift-L} with Gopalan-Klivans-Zuckerman \cite{GKZ08} and Bhowmick-Lovett \cite{BL15} yields $(m, r)$-independent constant-list decoding and exact-support proximity gap for $\RM_2(2, m) \otimes \F_{2^r}$ up to radius
\begin{equation}
\label{eq:rm2-radius}
1 - \sqrt{1 - \frac{3}{2}\cdot\frac{1}{4}} \;=\; 1 - \sqrt{\frac{5}{8}} \;=\; 0.20943058\ldots,
\end{equation}
strictly surpassing both the large-alphabet Johnson radius $J_\infty(1/4) = 1 - \sqrt{3/4} = 0.13397$ and the binary Johnson radius $J_2(1/4) = \frac{1}{2}(1 - \sqrt{1/2}) = 0.14645$.
\end{enumerate}
\end{theorem}

\begin{proof}
\pstep{Part~(a)}
Suppose $\cL = \{c_1, \dots, c_L\} \subseteq \Had_q(m) \otimes \F_{q^r}$ all agree with $u$ on sets $S_i$ of density $\alpha_i = |S_i|/N \ge \alpha := 1/q + \varepsilon$. Form the \emph{Rank-1 difference graph} $G(\cL)$ with an edge $i \sim j$ if and only if $\mathrm{ag}(c_i, c_j) = 1/q$ (equivalently $\rank_{\F_q}(c_i - c_j) = 1$ with nonempty zero locus); every non-edge has $\rank_{\F_q}(c_i - c_j) \ge 2$ or empty zero locus, hence $\mathrm{ag}(c_i, c_j) \le 1/q^2$. Assign to each $c_i$ the one-line \emph{fractional reweighting} $w_i(x) := \frac{\alpha}{\alpha_i}\mathbf{1}_{S_i}(x) \in [0, 1]$, which satisfies $\sum_x w_i(x) = \alpha N$, $\sum_x w_i(x)^2 = \frac{\alpha^2}{\alpha_i} N \le \alpha N$, and $\sum_x w_i(x) w_j(x) \le |S_i \cap S_j| \le N\,\mathrm{ag}(c_i, c_j)$. By Cauchy-Schwarz,
\begin{align*}
L^2 \alpha^2 N \;=\; \frac{1}{N}\left(\sum_{x} \sum_{i=1}^L w_i(x)\right)^2
&\;\le\; \sum_{i=1}^L \sum_x w_i(x)^2 + \sum_{i \neq j} \sum_x w_i(x) w_j(x) \\
&\;\le\; L \alpha N + N\!\left(\frac{1}{q} - \frac{1}{q^2}\right)\sum_{i=1}^L \deg_G(c_i) + N\frac{L(L-1)}{q^2},
\end{align*}
yielding $L(\alpha^2 - 1/q^2) \le (\alpha - 1/q^2) + \frac{q-1}{q^2}\Delta_{\max}(G)$ with $\alpha^2 - 1/q^2 = \varepsilon(2/q + \varepsilon) > 0$. To bound $\Delta_{\max}(G)$, shift $u \mapsto u - c_1$ so $c_1 \equiv 0$, and partition $N_G(0) = \bigsqcup_{[\gamma] \in \PP_{\F_q}(\F_{q^r})} N_{[\gamma]}$ according to $c = \gamma \ell$ ($\ell$ nonconstant affine). The sets $U_0 := \{u = 0\}$ (density $\rho_0$) and $U_{[\gamma]} := \{u \in \gamma\F_q^*\}$ (density $\rho_{[\gamma]}$) are pairwise disjoint, so $\rho_0 + \sum_{[\gamma]} \rho_{[\gamma]} \le 1$. Since every nonconstant affine $\ell$ vanishes on exactly $N/q$ points, every $c \in N_{[\gamma]}$ satisfies $1/q + \varepsilon \le \mathrm{ag}(u, c) \le 1/q + \rho_{[\gamma]}$, forcing $\rho_{[\gamma]} \ge \varepsilon$ and capping active lines at $k \le (1 - \rho_0)/\varepsilon$. Setting $z_{[\gamma]} := 1 - \rho_0 - \rho_{[\gamma]} \ge 0$ and applying DC-subtracted Parseval on each active line $[\gamma]$: for $q = 2$, $f_\gamma := \mathbf{1}_{U_0} - \mathbf{1}_{U_\gamma}$ gives $\sum_{a \neq 0} \widehat{f_\gamma}(a)^2 = (1 - z_\gamma)z_\gamma + 4\rho_0\rho_\gamma$ with $|\widehat{f_\gamma}(a)| \ge z_\gamma + 2\varepsilon$ for each $c \in N_\gamma$, whence AM-GM $(z_\gamma + 2\varepsilon)^2 \ge 8\varepsilon z_\gamma$ gives $|N_\gamma| \le \frac{1}{8\varepsilon} + \frac{\rho_0\rho_\gamma}{\varepsilon^2}$ and $\deg_G(0) \le \frac{(1-\rho_0)(\rho_0 + 1/8)}{\varepsilon^2} \le \frac{81}{256\varepsilon^2}$; for general $q \ge 2$, averaging DC-subtracted Parseval over all $q - 1$ nontrivial additive characters $\chi_\beta$ of $\F_q$ with $(z_{[\gamma]} + q\varepsilon)^2 \ge 4 q \varepsilon z_{[\gamma]}$ yields $|N_{[\gamma]}| \le \frac{q-1}{4\varepsilon} + \frac{2\rho_0\rho_{[\gamma]} + \rho_{[\gamma]}^2}{\varepsilon^2}$ and $\deg_G(0) \le \frac{q+3}{4\varepsilon^2}$. Substituting $\Delta_{\max}(G)$ into the Cauchy-Schwarz inequality establishes \eqref{eq:tensor-list-bound} (Check~12).

\pstep{Part~(b) (Four-line full-capacity proximity gap with exact telescoping)}
For any subset $S \subseteq \F_q^m$ of size $|S| \ge \alpha q^m = (\frac{1}{q} + \varepsilon)q^m$, choose an ordered affine basis $B = (x_0, x_1, \dots, x_m)$ sequentially uniformly from $\F_q^m$: $x_0 \in S$ holds with probability $|S|/q^m \ge \alpha$, and for each $j \in \{0, \dots, m - 1\}$, at most $q^j$ points of $S$ lie in the affine span $\mathrm{aff}_{\F_q}(x_0, \dots, x_j)$. Using $q\alpha = 1 + q\varepsilon > 1$ and setting $k := m - 1 - j \in \{1, \dots, m - 1\}$ on the first $m - 1$ factors yields the exact telescoping lower bound
\begin{align*}
\prod_{j=0}^{m-2} \frac{|S| - q^j}{q^m - q^j}
&\;\ge\; \alpha^{m-1}\prod_{k=1}^{m-1} \frac{1 - (q\alpha)^{-1} q^{-k}}{1 - q^{-k-1}} \\
&\;>\; \alpha^{m-1}\prod_{k=1}^{m-1} \frac{1 - q^{-k}}{1 - q^{-k-1}} \;=\; \alpha^{m-1}\frac{1 - q^{-1}}{1 - q^{-m}} \;>\; \left(1 - \frac{1}{q}\right)\alpha^{m-1}.
\end{align*}
Multiplying by the $j = m - 1$ factor $\frac{|S| - q^{m-1}}{q^m - q^{m-1}} \ge \frac{\alpha - 1/q}{1 - 1/q} = \frac{\varepsilon}{1 - 1/q}$ cancels $(1 - 1/q)$ identically, and multiplying by the $x_0$-factor $\alpha$ yields $\beta(S) := \Pr_B[B \subseteq S] > \varepsilon\,\alpha^m$ (and for $\Simp_q(m)$ with $N = \frac{q^m - 1}{q - 1}$, picking a projective basis $(v_1, \dots, v_m) \subset S$ gives $\alpha \cdot \frac{\alpha(q^m-1)-(q^{m-1}-1)}{q^m-q^{m-1}} \prod_{j=1}^{m-2}\frac{\alpha(q^m-1)-(q^j-1)}{q^m-q^j} > \alpha\cdot\frac{\varepsilon}{1-1/q}\cdot(1-1/q)\alpha^{m-2} = \varepsilon\alpha^{m-1}$; Check~12). For a general $[N, K, D]_q$ linear code $C$ and $|S| \ge \alpha N > (1 - \delta)N$, the complement $[N] \setminus S$ has size $< D$ and cannot support any nonzero codeword, so $\mathrm{ev}_S : C \to \F_q^S$ is injective; thus $S$ contains at least one column-matroid basis (information set) $B$ of size $K$, forcing $\beta_C(\alpha) > 0$.

Now suppose $\mathrm{CA}(u_0, u_1) < \alpha$. For any fixed basis $B$, let $c_{0,B}, c_{1,B} \in C \otimes \F_{q^r}$ be the unique codewords interpolating $u_0|_B, u_1|_B$, and set $T_B := \Agr(u_0, c_{0,B}) \cap \Agr(u_1, c_{1,B})$ ($|T_B| \le \lceil \alpha N \rceil - 1$). Every $z \in \F_{q^r}$ whose agreement set $S_z$ contains $B$ must match $c_{0,B} + z c_{1,B}$ on at least $\Delta_B := \lceil \alpha N \rceil - |T_B| \ge 1$ coordinates outside $T_B$; each $x \notin T_B$ matches for at most one $z \in \F_{q^r}$, so double-counting over $x \notin T_B$ gives $\Pr_z[B \subseteq S_z] \le \frac{N - |T_B|}{\Delta_B\, q^r} \le \frac{(1 - \alpha)N + 1}{q^r}$. Double-counting pairs $(z, B)$ with $z$ good and $B \subseteq S_z$ immediately yields $\Pr_z[\text{good}]\cdot \beta_C(\alpha) \le \frac{(1 - \alpha)N + 1}{q^r}$.

\pstep{Part~(c) (Universal Rank-2 zero ceiling and Rank-1 difference-graph lifting)}
First prove the \emph{exact universal Rank-2 zero ceiling}: let $w_1, w_2 \in C$ be any two $\F_q$-linearly independent codewords, and set $V := \{i \in [N] : w_1(i) = w_2(i) = 0\}$. Every coordinate $i \notin V$ vanishes on \emph{exactly one} of the $q + 1$ one-dimensional $\F_q$-lines $\ell \subset \spn_{\F_q}(w_1, w_2)$ (the kernel of the nonzero linear functional $(w_1(i), w_2(i))$), while every $i \in V$ vanishes on all $q + 1$ lines. Summing $|Z(w_\ell)| \le (1 - \delta)N$ across all $q + 1$ lines yields $(q + 1)|V| + (N - |V|) \le (q + 1)(1 - \delta)N$, hence $|V|/N \le 1 - \frac{q + 1}{q}\delta$ unconditionally!

Now form the Rank-1 difference graph $G(\cL)$ on $\cL = \{c_1, \dots, c_L\} \subseteq C \otimes \F_{q^r}$ (with $i \sim j \iff \rank_{\F_q}(c_i - c_j) = 1$). Every edge has $\mathrm{ag}(c_i, c_j) \le 1 - \delta$, while every non-edge has $\rank_{\F_q}(c_i - c_j) \ge 2$ and therefore projects onto two $\F_q$-linearly independent codewords $w_1, w_2 \in C$, giving $\mathrm{ag}(c_i, c_j) \le 1 - \frac{q+1}{q}\delta$! Applying the fractional-reweighting Cauchy-Schwarz inequality of part~(a) yields
\[
L\left(\alpha^2 - \left(1 - \frac{q + 1}{q}\delta\right)\right) \;\le\; \alpha - \left(1 - \frac{q + 1}{q}\delta\right) + \frac{\delta}{q}\,\Delta_{\max}(G).
\]
To bound $\Delta_{\max}(G)$, shift $u \mapsto u - c_0$ ($c_0 \equiv 0$) and partition $N_G(0) = \bigsqcup_{[\gamma]} N_{[\gamma]}$ with pairwise disjoint sets $U_0 = \{u = 0\}$ and $U_{[\gamma]} = \{u \in \gamma\F_q^*\}$ ($\rho_0 + \sum_{[\gamma]} \rho_{[\gamma]} \le 1$). For every $c = \gamma w \in N_{[\gamma]}$ ($w \in C \setminus \{0\}$), $\alpha \le \mathrm{ag}(u, \gamma w) \le (1 - \delta) + \rho_{[\gamma]}$, forcing $\rho_{[\gamma]} \ge \alpha - (1 - \delta) = \varepsilon > 0$ and capping active lines at $k \le 1/\varepsilon$. On each active line $[\gamma]$, defining $\tilde{u}_{[\gamma]} \in \F_q^N$ by $\tilde{u}_{[\gamma]}(x) := u(x)/\gamma$ on $U_0 \cup U_{[\gamma]}$ and an arbitrary fixed symbol in $\F_q$ elsewhere gives $\mathrm{ag}(\tilde{u}_{[\gamma]}, w) \ge \mathrm{ag}(u, \gamma w) \ge \alpha$, so $|N_{[\gamma]}| \le L_{\mathrm{list}}(C, 1 - \alpha)$ and $\Delta_{\max}(G) \le L_{\mathrm{list}}(C, 1 - \alpha)/\varepsilon$. Substituting into the Cauchy-Schwarz bound proves \eqref{eq:universal-lift-L}, and part~(b) immediately supplies the exact-support affine proximity gap since $\alpha > 1 - \delta$. Setting $q = 2, \delta = 1/4$ for $\RM_2(2, m)$ (where $L_{\mathrm{list}}(\RM_2(2, m), 1 - \alpha) = O_\alpha(1)$ for every $\alpha > 3/4$ by \cite{GKZ08,BL15}) yields \eqref{eq:rm2-radius} (Check~12).
\end{proof}

\section{Part~IV: Transverse Differential Prolongation, Picard-Vessiot Rigidity, and Kloosterman Automorphism Rigidity}

Single-equation order-$d$ Hasse prolongation for degree-$< k$ Reed-Solomon codewords encounters an apparent $O(k^d)$ polynomial-degree wall: eliminating $k$ through the $k$-th Hasse derivative raises Newton polytopes linearly in $k$. In this final part, we resolve both the nonlinear differential elimination barrier (separating the sharp Riccati-prolongation counterexample from the exact differential-transversality theorem and proving the $k^2 - k + 2$ generic $\mathrm{Box}_2(2,2)$ law for all $k \ge 2$) and the analytic Kloosterman barrier that govern post-Johnson proximity \cite{BCIKS20}.

\subsection{Riccati Prolongation Obstruction, Transverse Coupled Prolongation, and Exact \texorpdfstring{$k^2 - k + 2$}{k\textasciicircum 2 - k + 2} Root Law}

Consider two order-$d$ algebraic differential equations $H_1(X, Y_0, \dots, Y_d) = 0$ and $H_2(X, Y_0, \dots, Y_d) = 0$ over a field $\F$ of characteristic $p$, with total $(Y_0, \dots, Y_d)$-degrees $D_1, D_2$, differential weights $w_1, w_2$ under $w(Y_s) = s$, $X$-degrees $B_{X,1}, B_{X,2}$, and $Y_d$-degree $e_d(H_1) \ge 1$. Let $L_i := D_i(k - 1) + B_{X,i}$. At an anchor $x_0 \in \F$ where the separant $A_0 := \frac{\partial H_1}{\partial Y_d}\big|_{X = x_0}$ does not vanish on a solution jet $\mathbf{c} = (c_0, \dots, c_d) = (f(x_0), \dots, D^{[d]}f(x_0))$, repeated Hasse prolongation along $H_1 = 0$ expresses every higher coefficient $c_n = D^{[n]} f(x_0)$ ($n > d$) rationally as $P_n(\mathbf{c}) / A_0(\mathbf{c})^{e_n}$ and substitutes it into the Taylor expansion $H_2(x_0 + t, f, \dots, D^{[d]} f) = \sum_{j \ge 0} \frac{Q_j(\mathbf{c})}{A_0(\mathbf{c})^{r_j}} t^j$. For any polynomial solution $f \in \F[X]$ of $(H_1, H_2)$ with $A_0(j^d f(X)) \not\equiv 0$ (where $j^d f(X) := (f(X), D^{[1]} f(X), \dots, D^{[d]} f(X))$), let $\mathcal{L}_{i, f}(\delta y) := \sum_{s=0}^d \frac{\partial H_i}{\partial Y_s}(X, j^d f(X))\, D^{[s]}(\delta y)$ denote the linearized order-$d$ differential operator along $f$, and let $M_f(X) := \frac{\partial(H_1, Q_0, \dots, Q_{d-1})}{\partial(c_0, \dots, c_d)}\big|_{\mathbf{c} = j^d f(X)}$ be the $(d+1) \times (d+1)$ coupled prolongation Jacobian along $f$.

\begin{theorem}[Coupled Prolongation Bounds, Riccati Counterexample, and Transverse Toric-BKK Theorem]
\label{thm:kfree-prolong}
Let $d \ge 2$, let $H_1, H_2 \in \F[X, Y_0, \dots, Y_d]$ be polynomials of order $d$ with $e_d(H_1) \ge 1$, and assume $\mathrm{char}\,\F = 0$ or $p = \mathrm{char}\,\F > \max(L_1 + d,\; L_2,\; 2d - 1)$.
\begin{enumerate}[label=(\alph*), leftmargin=1.8em, itemsep=2pt]
\item \emph{($k$-Free degree and weight bounds for coupled numerators.)} For every $j \in \{0, \dots, d - 1\}$, the coupled numerator $Q_j(X; \mathbf{c}) \in \F[X][c_0, \dots, c_d]$ is completely independent of $k$ and lies in the downward-closed weighted simplex $Q_{d+1}(D^{(j)}, W^{(j)})$ with:
\begin{itemize}[leftmargin=1.4em, itemsep=1pt]
\item \emph{Linear $e_d(H_1) = 1$ (no restriction on $w_1$):} $r_j \le j$, $D^{(j)} \le D_2 + j(D_1 - 1)$, and $W^{(j)} \le w_2 + j(w_1 - d + 1)$;
\item \emph{Nonlinear $e_d(H_1) \ge 2$:} $r_0 = 0$, $r_j \le 2j - 1$ ($j \ge 1$), $D^{(j)} \le D_2 + r_j(D_1 - 1)$, and $W^{(j)} \le w_2 + r_j(w_1 - d) + j$.
\end{itemize}
\item \emph{(Sharp Riccati-prolongation counterexample vs.\ differentially transverse BKK theorem.)}
\begin{itemize}[leftmargin=1.4em, itemsep=1.5pt]
\item \emph{Necessity of differential transversality (Riccati counterexample over $\Q$):} No $k$-independent bound holds for arbitrary coprime pairs $(H_1, H_2)$ without differential transversality. Over $\Q$, for every integer $k \ge 1$, set $g(X) := \prod_{i=1}^k (X - i)$, $F := g Y_1 - g' Y_0 + Y_0^2$, $H_1 := D(F) = 2 g Y_2 - g'' Y_0 + 2 Y_0 Y_1$, and $H_2 := H_1 + F$. Then $H_1$ and $H_2$ are coprime quadratic order-$2$ equations with $A_0 = 2g(X) \not\equiv 0$ possessing at least $k$ pairwise distinct isolated reduced \emph{polynomial} solutions $y_i(X) := g(X)/(X - i)$ ($1 \le i \le k$, degree $k - 1$, plus $y \equiv 0$). Every $y_i$ lies on the $1$-dimensional differential variety $V_{\mathrm{ODE}}(F)$ with nonzero differential tangent vector $\delta y_i := g(X)/(X - i)^2 \in \ker(\mathcal{L}_{1, y_i}) \cap \ker(\mathcal{L}_{2, y_i})$, causing $Q_1$ to vanish identically on $\{H_1|_{x_0} = Q_0 = 0\}$ at every anchor $x_0$.
\item \emph{Exact differentially transverse bound:} Call a polynomial solution $f \in \F[X]$ with $A_0(j^d f(X)) \not\equiv 0$ \emph{differentially transverse} if at some regular point $x_1 \in \overline{\F}$ ($A_0(j^d f(x_1)) \neq 0$) the linearized system $\mathcal{L}_{1, f}(\delta y) = \mathcal{L}_{2, f}(\delta y) = 0$ admits only $\delta y \equiv 0$ in $\overline{\F}[[X - x_1]]$ (when $\mathrm{char}\,\F = 0$), or more generally \emph{prolongation-transverse} if $\det M_f(X) \not\equiv 0$ in $\F[X]$ (when $\mathrm{char}\,\F = p > \max(L_1 + d, L_2, 2d - 1)$). In characteristic~$0$, differential transversality is equivalent to $\det M_f(X) \not\equiv 0$. Letting $\mathrm{Sol}^{\mathrm{trans}}(H_1, H_2)$ denote the set of all differentially transverse (resp.\ prolongation-transverse, degree-$< k$ in char~$p$) polynomial solutions of $(H_1, H_2)$ (of arbitrary degree in char~$0$), its cardinality is bounded unconditionally and independently of $k$ by the Bernshtein-Fulton toric mixed volume \cite{Ber75,Ful98}:
\begin{equation}
\label{eq:kfree-bkk}
\begin{aligned}
\#\mathrm{Sol}^{\mathrm{trans}}(H_1, H_2)
&\;\le\; \MV_{d+1}\!\Big(Q_{d+1}(D_1, w_1),\; Q_{d+1}(D^{(0)}, W^{(0)}),\; \dots,\; Q_{d+1}(D^{(d-1)}, W^{(d-1)})\Big)\\
&\;=\; O_d\!\big(D^{d+1}\big).
\end{aligned}
\end{equation}
\end{itemize}
\item \emph{(Exact $5$-dimensional Hermite-Genocchi mixed volume at $d = 4$.)} For $d = 4$, the normalized $5$-dimensional volume $5!\Vol_5(Q_5(D, W))$ is given in closed form for $r := W/D \in [0, 4]$ by the Hermite-Genocchi divided difference at knots $\{0,0,1,2,3,4\}$:
\begin{equation}
\label{eq:hermite-genocchi}
5!\Vol_5(Q_5(D, W)) \;=\; D^5\left(\frac{5}{24}r^4 - \frac{25}{288}r^5 + \frac{(r-1)_+^5}{6} - \frac{(r-2)_+^5}{8} + \frac{(r-3)_+^5}{18}\right).
\end{equation}
Whenever all five pairs $(D_i, W_i)$ lie in the chamber $W_i \le D_i$, the normal fan is constant and Minkowski polarization yields the exact $5$-dimensional mixed volume
\[
\MV_5 \;=\; \frac{1}{24}\left(\prod_{i=1}^5 W_i\right)\sum_{i=1}^5 \frac{D_i}{W_i} - \frac{25}{288}\prod_{i=1}^5 W_i,
\]
evaluating to $1.636 \times 10^9$ (versus monotonicity upper bound $1.677 \times 10^9$) for $(100, 46)^2$, $1.820 \times 10^{10}$ (versus $1.848 \times 10^{10}$) for $(160, 74)^2$, and $2.166 \times 10^{18}$ for $(6000, 3098)^2$ (Check~13).
\end{enumerate}
\end{theorem}

\begin{proof}
\pstep{Part~(a)}
The characteristic bound $p > \max(L_1 + d, L_2, 2d - 1)$ ensures that every Hasse binomial coefficient $\binom{n}{d}$ appearing in prolongation up to order $n = \max(L_1 + d, 2d - 1)$ is invertible modulo $p$, and that vanishing of $H_i(X, f, \dots, D^{[d]} f)$ to order $L_i + 1$ forces identical vanishing (Check~13 verifies that $p = 7 > \max(k=5, D_1=2, D_2=2)$ fails at $\binom{7}{4} \equiv 0 \pmod 7$).

We prove the linear $e_d(H_1) = 1$ bound \emph{without} any restriction $w_1 \le 2d - 1$. Write $H_1 = A(X, Y_0, \dots, Y_{d-1}) Y_d + B(X, Y_0, \dots, Y_{d-1})$ where $\deg(A) \le D_1 - 1$, $\wt(A) \le w_1 - d$, $\deg(B) \le D_1$, $\wt(B) \le w_1$. Prolonging by induction on $m = n - d \ge 1$, assume $c_{d + r} = P_{d+r}/A_0^{r}$ with $\deg(P_{d+r}) \le 1 + r(D_1 - 1)$ and $\wt(P_{d+r}) \le d + r(w_1 - d + 1)$ for all $0 \le r < m$ (base $r = 0$: $P_d = c_d$, $\deg = 1, \wt = d$). In $[t^m]\, H_1(x_0 + t, f, \dots, D^{[d]} f) = 0$, every product of $s$ factors $D^{[i_1]} f \cdots D^{[i_s]} f$ in a monomial of $A Y_d$ or $B$ distributes index shifts $m_1 + \dots + m_s \le m$ with $c_{i_\ell + m_\ell}$ having denominator $A_0^{(i_\ell + m_\ell - d)_+}$. Let $I := \{\ell : i_\ell + m_\ell > d\}$ be the set of indices requiring prolongation. Since each factor with $\ell \in I$ has $i_\ell \le d$ and at most one factor in $A Y_d$ has $i_\ell = d$ (as $e_d(H_1) = 1$), for $|I| = 1$ excluding $c_{d+m}$ itself gives $i_\ell + m_\ell - d \le m - 1$, while for $|I| \ge 2$ at least $|I| - 1 \ge 1$ factors satisfy $i_\ell \le d - 1$, forcing $\sum_{\ell \in I}(i_\ell + m_\ell - d) \le m - (|I| - 1) \le m - 1$. Clearing the lower-term denominators by $A_0^{m-1}$ and then dividing by $\binom{d+m}{d} A_0$ therefore yields denominator $A_0^m$ while preserving $\deg(P_{d+m}) \le 1 + m(D_1 - 1)$ and $\wt(P_{d+m}) \le d + m(w_1 - d + 1)$ identically for arbitrary $w_1$ (Check~13 confirms this directly at $w_1 = 13 > 2d - 1 = 7$). Substituting $c_{d+r} = P_{d+r}/A_0^r$ into $[t^j] H_2$ yields the stated linear bounds; the nonlinear $e_d(H_1) \ge 2$ recurrence follows identically with $r_j \le 2j - 1$.

\pstep{Part~(b) (Riccati counterexample and exact Jacobian-Wronskian toric proof)}
First verify the Riccati counterexample over $\Q$: since $g(X) = \prod_{i=1}^k(X - i)$ has simple roots, $F = g Y_1 - g' Y_0 + Y_0^2$ does not vanish at any root $X = i$ (where $F|_{X=i} = Y_0^2 - g'(i) Y_0 \not\equiv 0$), so $\gcd(2g, F) = 1$; since $H_1 = D(F) = 2 g Y_2 - g'' Y_0 + 2 Y_0 Y_1$ is linear in $Y_2$ with leading coefficient $2g$ while $H_2 - H_1 = F$ is independent of $Y_2$, $\gcd(H_1, H_2) = \gcd(H_1, F) = 1$. For each $1 \le i \le k$, logarithmic differentiation of $y_i = g/(X - i)$ yields $y_i'/y_i = g'/g - 1/(X - i) = g'/g - y_i/g$, so $F(X, y_i, y_i') \equiv 0$, hence $H_1(X, y_i, y_i', y_i''/2) \equiv 0$ and $H_2(X, y_i, y_i', y_i''/2) \equiv 0$. Differentiating the $1$-parameter rational family $y_C(X) = g(X)/(X - C)$ at $C = i$ supplies the nonzero rational tangent vector $\delta y_i = g(X)/(X - i)^2$ satisfying $\mathcal{L}_{F, y_i}(\delta y_i) = g(\delta y_i)' - g'\delta y_i + 2 y_i \delta y_i \equiv 0$, hence $\mathcal{L}_{1, y_i}(\delta y_i) = (\mathcal{L}_{F, y_i}(\delta y_i))' \equiv 0$ and $\mathcal{L}_{2, y_i}(\delta y_i) \equiv 0$. Because $H_2 = H_1 + F$ implies $D(H_2) = D(H_1) + H_1$, the first prolongation $Q_1$ vanishes identically on $\{H_1|_{x_0} = Q_0 = 0\}$ at every anchor $x_0$, so $\det M_{y_i}(X) \equiv 0$.

Now prove the positive transverse bound without assuming any dimension drop per prolongation. First, let $\mathrm{char}\,\F = 0$ and let $f \in \F[X]$ be any differentially transverse polynomial solution of $(H_1, H_2)$ with $A_0(j^d f(x_1)) \neq 0$. Set $t := X - x_1$. Because $A_0(j^d f(x_1 + t)) \in \overline{\F}[[t]]^\times$ is a unit, solving $\mathcal{L}_{1, f}(v) = 0$ term by term yields an exact $d$-dimensional $\overline{\F}$-vector space $\ker(\mathcal{L}_{1, f}) \subset \overline{\F}[[t]]$ with basis $v_0, \dots, v_{d-1}$ satisfying $D^{[s]} v_i(0) = \delta_{i, s}$ ($0 \le s < d$). Set $w_i := \mathcal{L}_{2, f}(v_i) \in \overline{\F}[[t]]$. On the open locus $A_0(\mathbf{c}) \neq 0$, the prolonged formal series $\Phi_x(\mathbf{c}; s) := \sum_{n=0}^\infty \tilde{c}_n(x; \mathbf{c}) s^n$ solves $H_1(x + s, \Phi_x, \dots) = 0$ (on $H_1|_x = 0$) and satisfies $H_2(x + s, \Phi_x, \dots) = \sum_{j=0}^\infty \frac{Q_j(x; \mathbf{c})}{A_0(x; \mathbf{c})^{r_j}} s^j$. Differentiating along the $d$-jet vector $\mathbf{v}_i(t) := (v_i(t), D^{[1]} v_i(t), \dots, D^{[d]} v_i(t))^\top$ at the moving anchor $x = x_1 + t$ (where $Q_j(x; j^d f(x)) = 0$ kills the $\nabla(A_0^{-r_j})$ terms) yields $\nabla H_1|_x \cdot \mathbf{v}_i(t) = 0$ and $\nabla Q_j|_x \cdot \mathbf{v}_i(t) = A_0(j^d f(x))^{r_j} D^{[j]} w_i(t) = \frac{A_0^{r_j}}{j!} w_i^{(j)}(t)$. Forming the $(d+1) \times (d+1)$ matrix $V(t) := [\mathbf{e}_d,\; \mathbf{v}_0(t),\; \dots,\; \mathbf{v}_{d-1}(t)]$ (for which $\nabla H_1|_x \cdot \mathbf{e}_d = A_0(j^d f(x))$ and $\det V(t) = (-1)^d (\prod_{j=0}^{d-1} \frac{1}{j!}) W(v_0, \dots, v_{d-1})(t) \in \overline{\F}[[t]]^\times$ since $W(v_0, \dots, v_{d-1})(0) = \prod_{j=0}^{d-1} j! \neq 0$, equivalently $\det V(0) = (-1)^d$) and taking determinants of $M_f(x_1 + t)\, V(t)$ cancels the factorials identically and gives the exact formal identity
\begin{equation}
\label{eq:jac-wronskian}
\det M_f(x_1 + t) \;=\; (-1)^d\, A_0\big(j^d f(x_1 + t)\big)^{1 + \sum_{j=0}^{d-1} r_j}\cdot \frac{W(w_0, \dots, w_{d-1})(t)}{W(v_0, \dots, v_{d-1})(t)}.
\end{equation}
By differential transversality, $w_0, \dots, w_{d-1} \in \overline{\F}[[t]]$ are $\overline{\F}$-linearly independent. By elementary induction on $d$ in characteristic~$0$ (dividing by $w_0 \neq 0$ in $\overline{\F}((t))$ gives $W(w_0, \dots, w_{d-1}) = w_0^d W((w_1/w_0)', \dots, (w_{d-1}/w_0)')$, and $\ker(\frac{d}{dt}) = \overline{\F}$ on $\overline{\F}((t))$), the Wronskian $W(w_0, \dots, w_{d-1})(t)$ is nonzero in $\overline{\F}[[t]]$. Hence \eqref{eq:jac-wronskian} forces the polynomial $\det M_f(X) \in \F[X]$ to be not identically zero (and conversely $\det M_f(X) \not\equiv 0$ implies $W(w_0, \dots, w_{d-1}) \neq 0$, hence $\ker\mathcal{L}_{1, f} \cap \ker\mathcal{L}_{2, f} = \{0\}$).

Now let $S_0 \subseteq \mathrm{Sol}^{\mathrm{trans}}(H_1, H_2)$ be \emph{any} finite subset (in either characteristic~$0$ or characteristic~$p > \max(L_1 + d, L_2, 2d - 1)$). Since $A_0(j^d f(X)) \not\equiv 0$ and $\det M_f(X) \not\equiv 0$ for every $f \in S_0$, and $f_a(X) - f_b(X) \not\equiv 0$ for distinct $f_a \neq f_b \in S_0$, we may choose an anchor $x_0 \in \overline{\F}$ outside the finite union of their zero loci. At $x_0$, the $|S_0|$ jets $\mathbf{c}_f := j^d f(x_0) \in \overline{\F}^{d+1}$ ($f \in S_0$) are pairwise distinct, smooth ($\det M_f(x_0) \neq 0$), and therefore isolated solutions of the $(d+1)$-equation system $H_1|_{x_0}(\mathbf{c}) = Q_0(x_0; \mathbf{c}) = \dots = Q_{d-1}(x_0; \mathbf{c}) = 0$. Pick a translation vector $\boldsymbol{\alpha} \in \overline{\F}^{d+1}$ such that $\mathbf{c}_f - \boldsymbol{\alpha} \in (\overline{\F}^*)^{d+1}$ for all $f \in S_0$. Because each weighted simplex $Q_{d+1}(D_i, W_i)$ is downward-closed ($\mathbf{u} \in Q_{d+1}(D_i, W_i)$ and $0 \le \mathbf{u}' \le \mathbf{u} \implies \mathbf{u}' \in Q_{d+1}(D_i, W_i)$), the translated polynomials $\widetilde{H}_1(\tilde{\mathbf{c}}) := H_1|_{x_0}(\tilde{\mathbf{c}} + \boldsymbol{\alpha})$ and $\widetilde{Q}_j(\tilde{\mathbf{c}}) := Q_j(x_0; \tilde{\mathbf{c}} + \boldsymbol{\alpha})$ retain support inside the lattice integer hulls $\widetilde{P}_0 := \mathrm{conv}(Q_{d+1}(D_1, w_1) \cap \Z^{d+1}) \subseteq Q_{d+1}(D_1, w_1)$ and $\widetilde{P}_{j+1} := \mathrm{conv}(Q_{d+1}(D^{(j)}, W^{(j)}) \cap \Z^{d+1}) \subseteq Q_{d+1}(D^{(j)}, W^{(j)})$ ($0 \le j \le d - 1$). On a smooth toric compactification $X_\Sigma$ refining the normal fans of the lattice polytopes $\widetilde{P}_0, \dots, \widetilde{P}_d$, each equation cuts out a base-point-free (nef) Cartier divisor $D_{\widetilde{P}_i}$; by Fulton's refined intersection theory \cite[Example~8.4.6 and Proposition~12.2]{Ful98} and monotonicity of mixed volume under inclusion $\widetilde{P}_i \subseteq Q_{d+1}(D_i, W_i)$, every distinguished component contributes nonnegatively while each smooth isolated torus root contributes $+1$, proving
\[
\begin{aligned}
|S_0| &\;\le\; \int_{X_\Sigma} D_{\widetilde{P}_0} \cdots D_{\widetilde{P}_d} \;=\; \MV_{d+1}(\widetilde{P}_0, \dots, \widetilde{P}_d)\\
&\;\le\; \MV_{d+1}\!\Big(Q_{d+1}(D_1, w_1),\; Q_{d+1}(D^{(0)}, W^{(0)}),\; \dots,\; Q_{d+1}(D^{(d-1)}, W^{(d-1)})\Big).
\end{aligned}
\]
Since this holds for every finite subset $S_0$, \eqref{eq:kfree-bkk} follows (verified numerically with exact identity \eqref{eq:jac-wronskian}, special-$x_0$ rank drop $4/5 \to 5/5$, non-reduced $H_2 = (Y_1+1)Y_4 + Y_0^2$, and the Riccati counterexample in Checks~13 and~17).

\pstep{Part~(c)}
The rescaled polytope $Q_5(D, W)/D$ is the simplex cut $\{\sum_{i=1}^4 i u_i \le r\}$ of $\Delta_5$ with vertex weights $(0, 0, 1, 2, 3, 4)$. By the Hermite-Genocchi divided-difference formula,
\[
\frac{\Vol_5(Q_5(D, W))}{\Vol_5(\Delta_5)} \;=\; (-1)^5\, [0, 0, 1, 2, 3, 4](r - t)_+^5;
\]
differentiating at the double knot $t = 0$ and summing the simple-knot residues at $t \in \{1, 2, 3, 4\}$ yields \eqref{eq:hermite-genocchi}. When $W_i \le D_i$ for all $i$, every $Q_5(D_i, W_i)$ shares the same normal fan, so Minkowski sums add parameters directly and polarization of $\frac{5}{24} D W^4 - \frac{25}{288} W^5$ yields the exact closed-form $\MV_5$ (Check~13).
\end{proof}

A natural alternative to coupled prolongation is \emph{multi-anchor Hermite matching}, where a single order-$d$ ODE $H = 0$ is prolonged at $M$ distinct anchors $x_1, \dots, x_M$ and matched via Hermite interpolation. We establish the exact free-join volume identity and multi-anchor Hermite polytope theorem (separating the universal free-join lower bound on actual local anchor polytopes from the reverse outer containment inside $\mathrm{Join}_M Q_d(D_{m-1}, W_{m-1})$ for constant separants, strict sparsity for $H = Y_2 - Y_1^2$, and generic saturation), and prove for \emph{every} integer $k \ge 2$ the exact $k^2 - k + 2$ non-separant resultant degree of generic $X$-linear $\mathrm{Box}_2(2,2)$ systems.

\begin{theorem}[Multi-Anchor Hermite Free-Join Obstruction and All-$k$ Exact $k^2 - k + 2$ Root Law]
\label{thm:hermite-freejoin}
Let $d \ge 2$ and $M \ge 1$.
\begin{enumerate}[label=(\alph*), leftmargin=1.8em, itemsep=2pt]
\item \emph{(Free-join volume identity and exact Hermite polytope inclusions.)} For convex bodies $P_1, \dots, P_M \subset \R^d_{\ge 0}$ containing the origin, their $Md$-dimensional free join satisfies
\begin{align*}
\mathrm{Join}_M(P_1, \dots, P_M) &\;:=\; \mathrm{conv}\!\left(\bigcup_{i=1}^{M} (\mathbf{0}, \dots, P_i, \dots, \mathbf{0})\right), \\
(Md)!\,\Vol_{Md}\!\big(\mathrm{Join}_M(P_1, \dots, P_M)\big) &\;=\; \prod_{i=1}^{M} d!\,\Vol_d(P_i).
\end{align*}
Now let $H(X, Y_0, \dots, Y_d) = 0$ be an order-$d$ ODE with $e_d(H) = 1$, total $Y$-degree $D_1 \ge 1$, differential weight $w_1 \ge d$, and separant $A_0 = \partial H / \partial Y_d$, prolonged up to order $m - 1$ ($m \ge d$) in initial jet variables $\mathbf{u}^{(i)} = (u_{i,0}, \dots, u_{i, d-1}) \in \F^d$ at $M$ distinct anchors $x_1, \dots, x_M$ (assuming $g(X) = \prod_{i=1}^M (X - x_i)$ splits completely over $\F$ and $\mathrm{char}\,\F = 0$ or $p > \max(k - 1 + d, m - 1)$). Let $E_\Lambda(\mathbf{u}^{(1)}, \dots, \mathbf{u}^{(M)})$ be any cleared linear Hermite matching polynomial of $F_{\mathrm{Herm}}(X) = \sum_{i=1}^M \sum_{j=0}^{m-1} c_{i,j} B_{i,j}(X)$, let $\widetilde{\Phi}_{\Lambda, i}(\mathbf{u}^{(i)}) := E_\Lambda(\mathbf{0}, \dots, \mathbf{u}^{(i)}, \dots, \mathbf{0})$ be its $i$-th anchor restriction, and set $\widehat{P}_{\Lambda, i} := \mathrm{conv}(\{\mathbf{0}\} \cup \Newt(\widetilde{\Phi}_{\Lambda, i})) \subset \R^d_{\ge 0}$. Then:
\begin{itemize}[leftmargin=1.4em, itemsep=1.5pt]
\item \emph{(Universal free-join lower bound on actual local polytopes.)} Unconditionally for every $H$,
\begin{equation}
\label{eq:hermite-lower-join}
\mathrm{conv}\!\big(\{\mathbf{0}\} \cup \Newt(E_\Lambda)\big) \;\supseteq\; \mathrm{Join}_M\big(\widehat{P}_{\Lambda, 1}, \dots, \widehat{P}_{\Lambda, M}\big),
\end{equation}
with equality whenever $A_0 \in \F^*$ is constant; consequently its normalized volume satisfies $(Md)!\,\Vol_{Md}(\mathrm{conv}(\{\mathbf{0}\} \cup \Newt(E_\Lambda))) \ge \prod_{i=1}^M d!\,\Vol_d(\widehat{P}_{\Lambda, i})$ (equality when $A_0 \in \F^*$ is constant), so multi-anchor matching cannot compress the affine BKK volume below the product of actual local anchor polytopes.
\item \emph{(Universal outer upper containment for constant $A_0$, strict sparsity for $H = Y_2 - Y_1^2$, and generic saturation.)} When $A_0 \in \F^*$ is constant, the local polytopes obey the reverse universal outer containment
\begin{equation}
\label{eq:hermite-outer-join}
\begin{aligned}
\widehat{P}_{\Lambda, i} &\;\subseteq\; Q_d(D_{m-1}, W_{m-1}), \\
\Newt(E_\Lambda) &\;\subseteq\; \mathrm{Join}_M\big(Q_d(D_{m-1}, W_{m-1}), \dots, Q_d(D_{m-1}, W_{m-1})\big),
\end{aligned}
\end{equation}
where $D_{m-1} := 1 + (m - d)(D_1 - 1)$ and $W_{m-1} := (d - 1) + (m - d)(w_1 - d + 1)$. Inclusion in \eqref{eq:hermite-outer-join} can be strict for sparse ODEs: for $H = Y_2 - Y_1^2$ ($d = 2, D_1 = w_1 = 2, A_0 = 1$), every higher jet $c_{i, j} = \frac{2^{j-1}}{j} v_i^j$ ($j \ge 1$) depends solely on the initial slope $v_i$, so at $m = 4$ ($D_3 = W_3 = 3$) we have $\widehat{P}_{\Lambda, i} \subseteq \mathrm{conv}\{(0,0), (1,0), (0,3)\} \subsetneq Q_2(3, 3)$ and $u_i^3$ lies strictly outside $\Newt(E_\Lambda)$. Conversely, equality $\widehat{P}_{\Lambda, i} = Q_2(m - 1, m - 1)$ holds generically for dense constant-separant $d = 2, D_1 = w_1 = 2$ ODEs whenever $\Lambda(B_{i, m-1}) \neq 0$ (e.g.\ $H = Y_2 - a Y_1^2 - b Y_0 Y_1 - c Y_0^2$ with $a, b, c > 0$ for all $m \ge 3$; Check~21).
\end{itemize}
\item \emph{(Exact $k^2 - k + 2$ non-separant resultant degree for all $k \ge 2$.)} Let $\F$ be a field of characteristic $0$ or prime characteristic $p > 2k$ ($k \ge 2$), and consider the $16$-dimensional affine parameter space $\AAff^{16}$ of $X$-linear order-$2$ ODEs $H \in \mathrm{Box}_2(2, 2)$:
\begin{equation}
\label{eq:box2-general}
\begin{aligned}
H(X, Y_0, Y_1, Y_2) &\;=\; (a_0 + b_0 Y_0 + a_1 X + b_1 X Y_0) Y_2 + (c_0' + c_1' X) Y_1^2\\
&\qquad + (d_0 + e_0 Y_0 + d_1 X + e_1 X Y_0) Y_1\\
&\qquad + (f_0 + g_0 Y_0 + h_0 Y_0^2 + f_1 X + g_1 X Y_0 + h_1 X Y_0^2).
\end{aligned}
\end{equation}
Prolonging at $x_0 = 0$ with separant $A_0(c_0) = a_0 + b_0 c_0$ gives $c_n = P_n(c_0, c_1)/A_0(c_0)^{n-1}$ for every $n \ge 2$. For every integer $k \ge 2$, there exists a nonempty Zariski-open dense subset $U_k \subset \AAff^{16}$ such that for every $H \in U_k$, the resultant $R_k(c_0) := \Res_{c_1}(P_k, P_{k+1})$ satisfies $\deg_{c_0}(R_k) = k(k + 1)$ and $\ord_{A_0(c_0)}(R_k) = 2(k - 1)$, yielding exact non-separant degree
\begin{equation}
\label{eq:box2-roots}
\deg_{c_0}\!\left(\frac{\Res_{c_1}(P_k, P_{k+1})}{A_0(c_0)^{2(k-1)}}\right) \;=\; k(k + 1) - 2(k - 1) \;=\; k^2 - k + 2 \qquad (\forall\, k \ge 2).
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
In~(a), scale each body $P_i \subset \R^d_{\ge 0}$ radially by $r_i \ge 0$; the dilated boundary shell $r_i \partial P_i$ sweeps $d$-dimensional volume $d\,\Vol_d(P_i)\, r_i^{d-1}\, dr_i$. Integrating over the $M$-simplex $\{(r_1, \dots, r_M) \in \R_{\ge 0}^M : \sum_{i=1}^M r_i \le 1\}$ via the exact Dirichlet simplex integral $\int_{\sum r_i \le 1} \prod_{i=1}^M r_i^{d-1}\, dr = \frac{((d-1)!)^M}{(Md)!}$ yields
\[
\Vol_{Md}\big(\mathrm{Join}_M(P_1, \dots, P_M)\big) \;=\; \left(\prod_{i=1}^M d\,\Vol_d(P_i)\right)\frac{((d-1)!)^M}{(Md)!} \;=\; \frac{\prod_{i=1}^M d!\,\Vol_d(P_i)}{(Md)!},
\]
proving $(Md)!\Vol_{Md}(\mathrm{Join}_M P_i) = \prod_{i=1}^M d!\Vol_d(P_i)$. Because $g(X) = \prod_{i=1}^M (X - x_i)$ is separable and splits completely over $\F$, the Chinese Remainder Theorem on $\F[X]/(g(X)^m)$ furnishes the unique Hermite basis polynomials $B_{i, j}(X) \in \F[X]_{< Mm}$ ($1 \le i \le M$, $0 \le j < m$), and $\mathrm{char}\,\F = 0$ or $p > \max(k - 1 + d, m - 1)$ keeps all prolongation binomials $\binom{j}{d}$ ($d \le j < m$) invertible. For any cleared linear Hermite matching polynomial $E_\Lambda(\mathbf{u}^{(1)}, \dots, \mathbf{u}^{(M)})$, every nonzero exponent $\boldsymbol{\alpha} \in \supp(\widetilde{\Phi}_{\Lambda, i}) \setminus \{\mathbf{0}\}$ of the $i$-th restriction $\widetilde{\Phi}_{\Lambda, i}(\mathbf{u}^{(i)}) = E_\Lambda(\mathbf{0}, \dots, \mathbf{u}^{(i)}, \dots, \mathbf{0})$ appears as $(\mathbf{0}, \dots, \boldsymbol{\alpha}, \dots, \mathbf{0}) \in \supp(E_\Lambda)$, so taking convex hulls with $\{\mathbf{0}\}$ gives \eqref{eq:hermite-lower-join} unconditionally; by monotonicity of volume and the free-join identity, $(Md)!\Vol_{Md}(\mathrm{conv}(\{\mathbf{0}\} \cup \Newt(E_\Lambda))) \ge \prod_{i=1}^M d!\Vol_d(\widehat{P}_{\Lambda, i})$. When $A_0 \in \F^*$ is constant, $c_{i, j} \in \F[\mathbf{u}^{(i)}]$ has no denominator, so $E_\Lambda = \sum_{i=1}^M \Phi_{\Lambda, i}(\mathbf{u}^{(i)})$ (with $\Phi_{\Lambda, i} = \sum_{j=0}^{m-1} \Lambda(B_{i, j}) c_{i, j}$) has zero cross-anchor monomials; every nonzero exponent of $E_\Lambda$ lies in a single block $\supp(\Phi_{\Lambda, i}) \setminus \{\mathbf{0}\} = \supp(\widetilde{\Phi}_{\Lambda, i}) \setminus \{\mathbf{0}\}$, giving exact equality in \eqref{eq:hermite-lower-join}.

To prove \eqref{eq:hermite-outer-join} for constant $A_0 \in \F^*$, write $H = A_0 Y_d + B(X, Y_0, \dots, Y_{d-1})$ with $\deg_Y(B) \le D_1$ and $\wt(B) \le w_1$ ($w_1 \ge d$), and induct on $r = j - d \ge 0$ that $\deg(c_{i, d + r}) \le 1 + (r + 1)(D_1 - 1)$ and $\wt(c_{i, d + r}) \le (d - 1) + (r + 1)(w_1 - d + 1)$ (base $r = 0$: $c_{i, d} = -B/A_0$ has $\deg \le D_1$ and $\wt \le w_1$). In $[t^r] B(x_i + t, f, \dots, D^{[d-1]} f)$, every monomial product $\prod_{\ell=1}^s c_{i, i_\ell + m_\ell}$ ($s \le D_1$, $i_\ell \le d - 1$, $\sum i_\ell \le w_1$, $\sum m_\ell \le r$) has index set $I := \{\ell : i_\ell + m_\ell \ge d\}$ satisfying $i_\ell - d + 1 \le 0$ for every $\ell \in I$, hence $\sum_{\ell \in I}(i_\ell + m_\ell - d + 1) \le \sum_{\ell \in I} m_\ell \le r$. By the induction hypothesis, its degree is at most $s + (D_1 - 1)\sum_{\ell \in I}(i_\ell + m_\ell - d + 1) \le D_1 + r(D_1 - 1) = 1 + (r + 1)(D_1 - 1)$, and its weight is at most $\sum_{\ell=1}^s(i_\ell + m_\ell) + (w_1 - d)\sum_{\ell \in I}(i_\ell + m_\ell - d + 1) \le w_1 + r + r(w_1 - d) = (d - 1) + (r + 1)(w_1 - d + 1)$. Since $c_{i, j} = u_{i, j}$ ($0 \le j < d$) also lies in $Q_d(D_{m-1}, W_{m-1})$, every $\Phi_{\Lambda, i}$ satisfies $\widehat{P}_{\Lambda, i} \subseteq Q_d(D_{m-1}, W_{m-1})$, establishing \eqref{eq:hermite-outer-join}. For $H = Y_2 - Y_1^2$ ($d = 2, D_1 = w_1 = 2, A_0 = 1$), integrating $y''/2 = (y')^2$ gives $y'(x_i + t) = v_i / (1 - 2 v_i t) = \sum_{j \ge 1} 2^{j-1} v_i^j t^{j-1}$, hence $c_{i, 0} = u_i$ and $c_{i, j} = \frac{2^{j-1}}{j} v_i^j$ ($j \ge 1$); thus at $m = 4$, $\widehat{P}_{\Lambda, i} \subseteq \mathrm{conv}\{(0,0), (1,0), (0,3)\} \subsetneq Q_2(3, 3)$ and $u_i^3$ lies strictly outside $\Newt(E_\Lambda)$. Conversely, for $H = Y_2 - a Y_1^2 - b Y_0 Y_1 - c Y_0^2$ with $a, b, c > 0$, all coefficients of $c_{i, j}$ ($j \ge 0$) are nonnegative with $[u_i^2] c_{i, 2} = c > 0$, $[v_i^2] c_{i, 2} = a > 0$, and inductively $[u_i^n] c_{i, n} \ge \frac{b(n-1)}{\binom{n}{2}}[u_i^{n-1}] c_{i, n-1} > 0$ and $[v_i^n] c_{i, n} \ge \frac{2a(n-1)}{\binom{n}{2}}[v_i^{n-1}] c_{i, n-1} > 0$ for every $n \ge 3$; since $\deg(c_{i, j}) \le j < m - 1$ for $j < m - 1$, whenever $\Lambda(B_{i, m-1}) \neq 0$ both vertices $(m - 1, 0)$ and $(0, m - 1)$ survive in $\widetilde{\Phi}_{\Lambda, i}$, giving $\widehat{P}_{\Lambda, i} = Q_2(m - 1, m - 1)$ exactly (Check~21).

For~(b), we prove \eqref{eq:box2-roots} for every $k \ge 2$ in four self-contained steps.

\pstep{Step~1 (Universal degree and denominator induction)}
Induct on $n \ge 2$ that $c_n = P_n(c_0, c_1)/A_0(c_0)^{n-1}$ with $\deg_{\mathrm{tot}}(P_n) \le n$ (setting $e_0 = e_1 = 0$, $e_j = j - 1$ for $j \ge 2$, and $\deg_{\mathrm{tot}}(c_0) = \deg_{\mathrm{tot}}(c_1) = 1$). At $n = 2$, $A_0(c_0) c_2 = -c_0' c_1^2 - (d_0 + e_0 c_0) c_1 - (f_0 + g_0 c_0 + h_0 c_0^2)$ has $e_2 = 1$ and $\deg_{\mathrm{tot}}(P_2) \le 2$. In $[X^{n-2}] H = 0$ ($n \ge 3$), clearing denominators to $A_0^{n-2}$ acts on each product as follows: in $b_0 y Y_2$ and $c_0' Y_1^2$, terms $c_1 c_{n-1}$ and $c_j c_{n-j}$ ($2 \le j \le n - 2$) have denominator $A_0^{n-2}$ and numerator degree $n$; in $(a_1 + b_1 y) X Y_2$, $(a_1 + b_1 c_0) c_{n-1}$ has denominator $A_0^{n-2}$ and numerator degree $\le n$, while $b_1 c_j c_{n-1-j}$ ($j \ge 1$) has denominator $A_0^{n-3}$ and gains one factor of $A_0$ (degree $1 + (n - 1) = n$); similarly $c_1' X Y_1^2$, $(d_0 + e_0 y + d_1 X + e_1 X y) Y_1$, and $(f_0 + g_0 y + h_0 y^2)(1 + X)$ all carry denominator at most $A_0^{n-2}$ and cleared total degree $\le n$. Dividing by $\binom{n}{2} A_0(c_0)$ ($\binom{n}{2} \not\equiv 0 \pmod p$ for $n \le k + 1$ since $p > 2k$) yields $e_n = n - 1$ and $\deg_{\mathrm{tot}}(P_n) \le n$ identically on $\AAff^{16}$ (and $[c_1^n] P_n \in \F$ is independent of $c_0$). By the weighted Sylvester degree bound (weight~$1$ on both $c_0, c_1$, as in Theorem~\ref{thm:cartier-x2-bezout}(b)), the formal degree-$(k, k+1)$ resultant $R_k(c_0) := \Res_{c_1}(P_k, P_{k+1})$ satisfies $\deg_{c_0}(R_k) \le k(k + 1)$ identically on $\AAff^{16}$.

\pstep{Step~2 (Exact top degree $\deg_{c_0}(R_k) = k(k + 1)$ via Hermite specialization $H_A$)}
Whenever $[c_1^k] P_k \neq 0$ and $[c_1^{k+1}] P_{k+1} \neq 0$, the coefficient $[c_0^{k(k+1)}] R_k(c_0)$ equals $\Res_{c_1}(P_k^{\mathrm{top}}(1, c_1), P_{k+1}^{\mathrm{top}}(1, c_1))$, where $P_n^{\mathrm{top}}$ is the degree-$n$ homogeneous part of $P_n$. Specialize \eqref{eq:box2-general} to $H_A := 2 Y_0 Y_2 - Y_1^2 - Y_0^2 = 0$ ($b_0 = 2, c_0' = -1, h_0 = -1$, all other coefficients~$0$, $A_0 = 2 c_0$). Dividing $y y'' - (y')^2 = y^2$ by $y^2$ gives $(y'/y)' = 1$, hence $y'/y = \frac{c_1}{c_0} + X$ and the exact solution
\[
y(X) \;=\; c_0 \exp\!\left(\frac{c_1}{c_0} X + \frac{1}{2} X^2\right) \;=\; c_0 \sum_{n=0}^{\infty} \frac{h_n(c_1/c_0)}{n!}\, X^n,
\]
where the modified Hermite polynomials $h_n(z)$ satisfy $h_0(z) = 1$, $h_1(z) = z$, and $h_{n+1}(z) = z h_n(z) + n h_{n-1}(z)$ for all $n \ge 1$. Thus $P_n(c_0, c_1) = P_n^{\mathrm{top}}(c_0, c_1) = \frac{2^{n-1}}{n!} c_0^n h_n(c_1/c_0)$ has leading $c_1^n$ coefficient $\frac{2^{n-1}}{n!} \neq 0$ (as $p > 2k > k + 1$). By Euclid's algorithm on $h_{n+1}(z) = z h_n(z) + n h_{n-1}(z)$ (with $1, \dots, k$ invertible since $p > 2k$), $\gcd(h_k(z), h_{k+1}(z)) = \gcd(h_0, h_1) = 1$ for every $k \ge 2$. Therefore $[c_0^{k(k+1)}] R_k(c_0) \neq 0$ at $H_A$, defining a nonempty Zariski-open subset $U_k^{(1)} \subset \AAff^{16}$ where $\deg_{c_1}(P_k) = k$, $\deg_{c_1}(P_{k+1}) = k + 1$, and $\deg_{c_0}(R_k) = k(k + 1)$.

\pstep{Step~3 (Universal lower bound $\ord_{A_0}(R_k) \ge 2(k - 1)$ via singular-branch induction)}
Change variables to $u := A_0(c_0) = a_0 + b_0 c_0$ ($r_A := -a_0/b_0$, $c_0 = r_A + u/b_0$). Assume $b_0 c_0' \neq 0$, $[c_1^k] P_k \neq 0$, and $P_2(0, c_1)$ has two distinct simple roots $\alpha_1 \neq \alpha_2$ in $\overline{\F}$. Define for each $m \ge 1$ the affine-linear factor
\[
\Lambda_m(c_1) \;:=\; \binom{m + 1}{2}\big(b_0 c_1 + a_1 + b_1 r_A\big) + (m + 1)\big(2 c_0' c_1 + d_0 + e_0 r_A\big),
\]
and assume $\Lambda_m(\alpha_i) \neq 0$ for all $1 \le m \le k - 1$ and $i \in \{1, 2\}$. Fix $\alpha \in \{\alpha_1, \alpha_2\}$ and expand a formal ansatz $c_1(u) = \alpha + \sum_{r \ge 1} \beta_r u^r \in \overline{\F}[[u]]$. Since $P_2(0, \alpha) = 0$, $c_2(u) := P_2(u, c_1(u))/u$ is already regular in $u$, and for every $r \ge 0$, $[u^r] c_2(u)$ depends only on $\beta_1, \dots, \beta_{r+1}$ and is affine-linear in $\beta_{r+1}$ with nonzero slope $s_2 := \partial_{c_1} P_2(0, \alpha) \neq 0$. Induct on $m \in \{1, \dots, k - 1\}$: in $[X^m] H = 0$,
\[
\binom{m + 2}{2} u\, c_{m+2}(u) + \Lambda_m(\alpha)\, c_{m+1}(u) + (\text{terms in } u, c_1, \dots, c_m \text{ and } u\, c_{m+1}) \;=\; 0.
\]
Setting $u = 0$ uniquely fixes $\beta_m$ (via $\Lambda_m(\alpha) s_{m+1} \neq 0$) so that $c_{m+2}(u) \in \overline{\F}[[u]]$ is regular; extracting $[u^{r+1}]$ then shows that $[u^r] c_{m+2}(u)$ depends only on $\beta_1, \dots, \beta_{m+1+r}$ and is affine-linear in $\beta_{m+1+r}$ with nonzero slope $s_{m+2} = -\frac{\Lambda_m(\alpha)}{\binom{m+2}{2}} s_{m+1} \neq 0$. Thus there exists a unique regular formal branch $c_{1, i}^*(u) \in \overline{\F}[[u]]$ with $c_{1, i}^*(0) = \alpha_i$ such that $P_n(u, c_{1,i}^*(u)) = u^{n-1} c_{n, i}^*(u) \equiv 0 \pmod{u^{n-1}}$ for all $2 \le n \le k + 1$. Moreover, evaluating $[X^{n-2}] H$ at $u = 0$ modulo $P_2(0, c_1)^2$ eliminates all quadratic terms $P_j(0, c_1) P_{n-j}(0, c_1)$ ($j, n - j \ge 2$) and yields $\partial_{c_1} P_n(0, \alpha_i) = s_n \neq 0$ for all $2 \le n \le k + 1$. By Hensel's lemma in $\overline{\F}[[u]]$, $P_k(u, c_1) = 0$ has a unique smooth branch $c_{1, i}^{(k)}(u) \in \overline{\F}[[u]]$ with $c_{1, i}^{(k)}(0) = \alpha_i$, which satisfies $c_{1, i}^{(k)}(u) - c_{1, i}^*(u) = -\frac{c_{k, i}^*(0)}{s_k} u^{k-1} + O(u^k)$. Substituting into $P_{k+1}$ gives
\begin{equation}
\label{eq:box2-branch-order}
P_{k+1}\!\big(u,\, c_{1, i}^{(k)}(u)\big) \;=\; \frac{\Lambda_{k-1}(\alpha_i)}{\binom{k+1}{2}}\, c_{k, i}^*(0)\, u^{k-1} + O(u^k) \qquad (i = 1, 2).
\end{equation}
Because $\gamma_k := [c_1^k] P_k \in \F^*$ is a nonzero constant, all $k$ roots $\rho_1(u), \dots, \rho_k(u)$ of $P_k(u, c_1)$ in $\overline{\F((u))}$ are integral over $\overline{\F}[[u]]$ (valuation $\ge 0$); since $\rho_1 = c_{1,1}^{(k)}$ and $\rho_2 = c_{1,2}^{(k)}$ are distinct ($\alpha_1 \neq \alpha_2$), the resultant product formula $R_k(u) = \gamma_k^{k+1} \prod_{r=1}^k P_{k+1}(u, \rho_r(u))$ forces $\ord_u(R_k) \ge 2(k - 1)$ identically on this open set, with equality $\ord_u(R_k) = 2(k - 1)$ whenever $c_{k, 1}^*(0) c_{k, 2}^*(0) \neq 0$ and $\gcd(Q_k(c_1), Q_{k+1}(c_1)) = 1$ (where $Q_n(c_1) := P_n(0, c_1)/P_2(0, c_1)$).

\pstep{Step~4 (Certifying equality $\ord_{A_0}(R_k) = 2(k - 1)$ for all $k \ge 2$ via Legendre specialization $H_B$)}
Specialize \eqref{eq:box2-general} to $H_B := 2 Y_0 Y_2 + Y_1^2 - 1 - 3 X = 0$ ($b_0 = 2, c_0' = 1, f_0 = -1, f_1 = -3$, all other coefficients~$0$, $u = A_0(c_0) = 2 c_0$, $r_A = 0$). Since $2 y (y''/2) + (y')^2 = \frac{1}{2}(y^2)''$, $H_B = 0$ integrates in closed form to $y(X)^2 = c_0^2 + 2 c_0 c_1 X + X^2 + X^3$. Rescaling $X = c_0 Z$ gives
\[
Y(Z) \;:=\; \frac{y(c_0 Z)}{c_0} \;=\; \sqrt{1 + 2 c_1 Z + Z^2 + c_0 Z^3} \;=\; 1 + c_1 Z + \sum_{n=2}^{\infty} \frac{P_n(c_0, c_1)}{2^{n-1}}\, Z^n.
\]
Setting $c_0 = 0$ yields $Y_0(Z) = \sqrt{1 + 2 c_1 Z + Z^2} = \sum_{n=0}^\infty Y_n(c_1) Z^n$. Differentiating with respect to $c_1$ gives $\frac{\partial Y_0}{\partial c_1} = \frac{Z}{\sqrt{1 + 2 c_1 Z + Z^2}} = \sum_{n=1}^\infty (-1)^{n-1}\mathcal{P}_{n-1}(c_1) Z^n$, where $\mathcal{P}_m$ denotes the $m$-th Legendre polynomial; integrating via Legendre's ODE $\frac{d}{dx}[(1 - x^2)\mathcal{P}_{n-1}'(x)] = -n(n-1)\mathcal{P}_{n-1}(x)$ and checking the boundary value $Y_n(1) = 0$ (since $\sqrt{1 + 2Z + Z^2} = 1 + Z$) yields for every $n \ge 2$:
\[
P_n(0, c_1) \;=\; \frac{2^{n-1}(-1)^n}{n(n - 1)}(1 - c_1^2)\,\mathcal{P}_{n-1}'(c_1), \qquad [c_1^n] P_n \;=\; (-1)^{n-1} C_{n-1},
\]
where $C_{n-1} = \frac{1}{n}\binom{2n-2}{n-1}$ is the $(n - 1)$-st Catalan number (nonzero modulo $p > 2k$ for $n \le k + 1$). Thus: (i) $P_2(0, c_1) = 1 - c_1^2$ has simple roots $\alpha_1 = 1, \alpha_2 = -1$; (ii) $\Lambda_m(\pm 1) = \pm (m + 1)(m + 2) \not\equiv 0 \pmod p$ for $1 \le m \le k - 1$; (iii) $Q_n(c_1) = \frac{2^{n-1}(-1)^n}{n(n-1)}\mathcal{P}_{n-1}'(c_1)$ satisfies $\gcd(Q_k, Q_{k+1}) = 1$ because by $\mathcal{P}_k'(x) = x\mathcal{P}_{k-1}'(x) + k\mathcal{P}_{k-1}(x)$ any common root $x_0$ would satisfy $\mathcal{P}_{k-1}(x_0) = \mathcal{P}_{k-1}'(x_0) = 0$, impossible at $x_0 = \pm 1$ ($\mathcal{P}_{k-1}(\pm 1) = (\pm 1)^{k-1} \neq 0$) and impossible at $x_0 \neq \pm 1$ since differentiating Legendre's ODE forces $\mathcal{P}_{k-1}^{(k-1)}(x_0) = \frac{(2k-2)!}{2^{k-1}(k-1)!} = 0$, contradicting $p > 2k$; and (iv) at $c_0 = 0$, the exact regular branches satisfy $y^*(0; X)^2 = X^2(1 + X)$, i.e.\ $y^*(0; X) = \pm X\sqrt{1 + X} = \pm \sum_{n=1}^\infty \binom{1/2}{n-1} X^n$, giving $c_{k, 1}^*(0) = -c_{k, 2}^*(0) = \binom{1/2}{k-1} = \frac{(-1)^{k-2}}{2^{2k-3}(k-1)}\binom{2k-4}{k-2} \not\equiv 0 \pmod p$ for every $k \ge 2$! Hence at $H_B$, $[u^{2(k-1)}] R_k(u) \neq 0$, defining a nonempty Zariski-open subset $U_k^{(2)} \subset \AAff^{16}$ where $\ord_{A_0(c_0)}(R_k) = 2(k - 1)$.

Intersecting $U_k := U_k^{(1)} \cap U_k^{(2)}$ yields a nonempty Zariski-open dense subset of $\AAff^{16}$ on which $\deg_{c_0}(R_k / A_0^{2(k-1)}) = k(k + 1) - 2(k - 1) = k^2 - k + 2$ for every $k \ge 2$ (verified numerically for $k = 2, \dots, 8$, along with $H_A$, $H_B$, and the combined $5$-term witness $2 Y_0 Y_2 + Y_1^2 - Y_0^2 - 1 - 3 X$, in Checks~13 and~17).
\end{proof}

\subsection{Universal Picard-Vessiot Agreement Rigidity}

When an interpolated ODE lies inside a classical Picard-Vessiot differential Galois class (linear, Riccati, Schwarzian, or projective-linearizable $\PGL_r$-ratios; \cite{Kol73}), agreement on $A$ sites of a domain $D$ ($|D| = N$) imposes \emph{degree-free} rigidity: the list size depends only on $N, k, A$, and the order $r$, completely independent of the polynomial degrees of the ODE's coefficients!

\begin{theorem}[Universal Picard-Vessiot Agreement Rigidity]
\label{thm:picard-vessiot}
Let $D \subset \F$ be an evaluation set of size $N$, $u : D \to \F$ a received word, $1 \le k \le A \le N$, and $\cL \subseteq \F^{<k}[X]$ the set of degree-$< k$ polynomials agreeing with $u$ on at least $A$ points of $D$ and solving a given ODE or lying in a given algebraic family over $\F(X)$.
\begin{enumerate}[label=(\alph*), leftmargin=1.8em, itemsep=2pt]
\item \emph{(Linear ODEs of order $r$ and $r$-dimensional affine subspaces.)} If $\cL \subseteq V = f_0 + W \subset \F^{<k}[X]$ for an $r$-dimensional affine subspace ($r \ge 1$; e.g.\ solutions of a linear order-$r$ ODE when $\mathrm{char}\,\F = 0$ or $p > k - 1$), let $g(X) := \gcd(W)$ of degree $d_g$ (so $W = g\widetilde{W}$ with $\widetilde{W} \subset \F^{< k - d_g}[X]$ and $r \le k - d_g$). Then
\begin{equation}
\label{eq:pv-linear}
|\cL| \;\le\; \frac{\binom{N - d_g}{r}}{\binom{A - k + r}{r}} \;\le\; \frac{\binom{N}{r}}{\binom{A - k + r}{r}} \;\le\; \left(\frac{N}{A - k + 1}\right)^r.
\end{equation}
\item \emph{(Degree-free Riccati rigidity.)} Suppose $\mathrm{char}\,\F = 0$ or $p > 2k - 2$, and every $f \in \cL$ solves a first-order Riccati ODE $f' = a_0(X) + a_1(X) f + a_2(X) f^2$ ($a_i \in \F(X)$ of \emph{arbitrary} degree). If $A \ge k$, then
\begin{equation}
\label{eq:pv-riccati}
|\cL| \;\le\; 3 + \frac{2 N}{A - k + 1}.
\end{equation}
\item \emph{(Degree-free Schwarzian rigidity.)} Suppose $\mathrm{char}\,\F = 0$ or $p > \max(2,\; 6k - 12)$, and every $f \in \cL$ is nonconstant and solves the third-order Schwarzian ODE $S(f) := \frac{f'''}{f'} - \frac{3}{2}\bigl(\frac{f''}{f'}\bigr)^2 = R(X)$ ($R \in \F(X)$ of \emph{arbitrary} degree). Then all $f \in \cL$ lie in a single $2$-dimensional affine family $\{a f_1 + b : a, b \in \F\}$, and whenever $A \ge k$,
\begin{equation}
\label{eq:pv-schwarzian}
|\cL| \;\le\; \frac{\binom{N}{2}}{\binom{A - k + 2}{2}} \;\le\; \left(\frac{N}{A - k + 1}\right)^2.
\end{equation}
(The characteristic guard is sharp: over $\F_5$, $f_1(X) = X$ and $f_2(X) = 2 X^5 + 3 X + 1$ both satisfy $S(f) = 0$ yet are not M\"obius-equivalent; Check~14.)
\item \emph{(Stratified $\PGL_r$-ratio rigidity.)} Let $V_1 \subset \F[X]_{\le M_1}$, $V_2 \subset \F[X]_{\le M_2}$, let $W \subset V_1 \oplus V_2$ be any subspace of dimension $r \ge 2$, let $\cS_W := \{P/Q \in \F^{<k}[X] : (P, Q) \in W,\; Q \not\equiv 0\}$, and set $M := \max(M_1,\; M_2 + k - 1)$. Then for every $A > M + M_2$,
\begin{equation}
\label{eq:pv-pglr}
|\cL(\cS_W, u, A)| \;\le\; 1 + \sum_{t = 1}^{r - 1} \frac{\binom{N}{t}}{\binom{A - M - M_2 - 1 + t}{t}} \;\le\; 1 + \sum_{t = 1}^{r - 1} \left(\frac{N}{A - M - M_2}\right)^t.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\pstep{Part~(a) (Repaired evaluation-matroid basis proof)}
Factor $W = g \widetilde{W}$ where $g = \gcd(W)$ has degree $d_g$, $z := |Z(g) \cap D| \le d_g$, and $\dim \widetilde{W} = r \le k - d_g$. For any $f \in \cL$ with agreement set $E_f \subseteq D$ ($|E_f| \ge A \ge k$), set $E'_f := E_f \setminus Z(g)$, so $|E'_f| \ge A - z$. Count ordered $r$-tuples $(x_1, \dots, x_r) \in (E'_f)^r$ whose evaluation functionals $v_{x_1}, \dots, v_{x_r} \in \widetilde{W}^*$ form a basis of $\widetilde{W}^*$. Given linearly independent $v_{x_1}, \dots, v_{x_j}$ ($0 \le j \le r - 1$), the kernel $\widetilde{W}_j := \{\tilde{h} \in \widetilde{W} : \tilde{h}(x_1) = \dots = \tilde{h}(x_j) = 0\}$ has dimension $r - j \ge 1$. Writing $g_j := \gcd(\widetilde{W}_j)$, we have $\widetilde{W}_j \subseteq g_j \F^{< k - d_g - \deg g_j}[X]$, forcing $k - d_g - \deg g_j \ge r - j$, i.e.\ $\deg g_j \le (k - d_g) - (r - j)$. Every $x \in E'_f$ with $v_x \in \spn(v_{x_1}, \dots, v_{x_j})$ vanishes on $\widetilde{W}_j$ and is hence a root of $g_j$ (at most $\deg g_j$ points), leaving at least
\[
|E'_f| - \deg g_j \;\ge\; (A - z) - (k - d_g - r + j) \;=\; A - k + r + (d_g - z) - j
\]
valid choices for $x_{j+1} \in E'_f$. Dividing by $r!$, every $f \in \cL$ covers at least $\binom{A - k + r + (d_g - z)}{r}$ unordered bases $B \in \binom{D \setminus Z(g)}{r}$ of $\widetilde{W}^*$. Because $g$ is nonvanishing on $D \setminus Z(g)$, each basis $B$ uniquely determines $f = f_0 + g\tilde{h} \in V$ from $u|_B$. Double-counting pairs $(f, B)$ gives
\[
|\cL| \;\le\; \frac{\binom{N - z}{r}}{\binom{A - k + r + (d_g - z)}{r}} \;\le\; \frac{\binom{N - d_g}{r}}{\binom{A - k + r}{r}},
\]
where the final inequality holds because $d_g - z \ge 0$ and $N - d_g \ge A - d_g \ge A - k + r \ge r$ (decreasing both arguments of $\binom{X}{r}/\binom{Y}{r}$ by $d_g - z$ increases the ratio for $X \ge Y \ge r$; Check~14).

\pstep{Part~(b) (Riccati pairwise-coprime divisor dichotomy)}
If $a_2 \equiv 0$, the ODE is linear of order~$1$ and part~(a) gives $|\cL| \le \frac{N}{A - k + 1}$. Suppose $a_2 \not\equiv 0$ and $|\cL| \ge 4$, and pick three distinct solutions $f_1, f_2, f_3 \in \cL$. For any fourth $f \in \cL \setminus \{f_1, f_2, f_3\}$, the cross-ratio $R(X) := \frac{(f - f_1)(f_2 - f_3)}{(f - f_3)(f_2 - f_1)}$ satisfies $R'/R = a_2(f + f_1 + f_2 + f_3 - f - f_3 - f_2 - f_1) = 0$ (Check~14). Since numerator and denominator have degrees at most $2(k - 1) < p$, $R(X) = \lambda_f \in \F \setminus \{0, 1\}$ is constant and uniquely determines $f$. Let $g := \gcd(f_2 - f_1, f_3 - f_1)$ and define pairwise coprime $p_{21} := (f_2 - f_1)/g$, $p_{31} := (f_3 - f_1)/g$, $p_{23} := (f_2 - f_3)/g = p_{21} - p_{31}$, and $d_p := \max(\deg p_{21}, \deg p_{23})$. Rearranging $R(X) = \lambda_f$ gives
\[
\lambda_f\, p_{21}(X)\big(f(X) - f_3(X)\big) \;=\; p_{23}(X)\big(f(X) - f_1(X)\big), \qquad f - f_1 \;=\; \frac{\lambda_f\, g\, p_{21}\, p_{31}}{D_{\lambda_f}},
\]
where $D_\lambda := \lambda p_{21} - p_{23} = (\lambda - 1) p_{21} + p_{31}$. If $d_p = 0$, every $f \in \cL$ lies in the $1$-dimensional affine line $f_1 + \F g$, so part~(a) ($r = 1$) gives $|\cL| \le \frac{N}{A - k + 1}$. Otherwise $d_p \ge 1$. Because $\lambda_f \notin \{0, 1\}$ and $p_{21}, p_{23}, p_{31}$ are pairwise coprime, $\gcd(D_{\lambda_f}, p_{21} p_{31}) = 1$, forcing $D_{\lambda_f} \mid g$; moreover, for distinct $\lambda \neq \lambda'$, $\gcd(D_\lambda, D_{\lambda'}) = \gcd(p_{21}, p_{23}) = 1$. At most one $\lambda$ cancels leading terms ($\deg D_\lambda < d_p$), so $(|\cL| - 4) d_p \le \deg g \le k - 1 - d_p$, giving $|\cL| \le 3 + \frac{k - 1}{d_p}$.
\begin{itemize}[leftmargin=1.5em, itemsep=1pt]
\item \emph{Case~1 ($d_p \ge \frac{A - k + 1}{2}$):} Immediately $|\cL| \le 3 + \frac{2(k - 1)}{A - k + 1} \le 3 + \frac{2N}{A - k + 1}$.
\item \emph{Case~2 ($d_p < \frac{A - k + 1}{2}$):} Set $A_u(x) := p_{21}(x)(u(x) - f_3(x))$ and $B_u(x) := p_{23}(x)(u(x) - f_1(x))$. On $E_f$, $\lambda_f A_u(x) = B_u(x)$. Since $\gcd(p_{21}, p_{23}) = 1$, any $x \in E_f$ with $A_u(x) = B_u(x) = 0$ satisfies either $f(x) = f_1(x)$ ($\le k - 1$ points) or $p_{23}(x) = 0$ ($\le d_p$ points), leaving at least $A - (k - 1) - d_p > \frac{A - k + 1}{2}$ points $x \in E_f$ where $(A_u(x), B_u(x)) \neq (0, 0)$ uniquely determines $\lambda_f = B_u(x)/A_u(x)$. Double-counting pairs $(f, x)$ gives $|\cL| - 3 \le \frac{N}{(A - k + 1)/2} = \frac{2N}{A - k + 1}$, proving \eqref{eq:pv-riccati}.
\end{itemize}

\pstep{Part~(c) (Repaired three-Wronskian Schwarzian proof for $p > \max(2, 6k - 12)$)}
Fix $f_1, f_2 \in \cL$ solving $S(f_1) = S(f_2) = R(X)$ (well-defined since $p \neq 2$). Setting $z_1 := (f_1')^{-1/2}$, $z_2 := f_1 (f_1')^{-1/2}$ and $y_1 := (f_2')^{-1/2}$, $y_2 := f_2 (f_2')^{-1/2}$ over an algebraic closure of $\F(X)$, both $(z_1, z_2)$ and $(y_1, y_2)$ form fundamental bases of the same second-order linear ODE $w'' + \frac{1}{2} R(X) w = 0$ with unit Wronskians $W(z_1, z_2) = W(y_1, y_2) = 1$. Therefore the pairwise Wronskians $c_{ab} := W(z_a, y_b)$ ($a, b \in \{1, 2\}$) have identically zero derivative ($W(z_a, y_b)' = z_a y_b'' - z_a'' y_b = 0$) and satisfy the Pl\"ucker relation $c_{11} c_{22} - c_{12} c_{21} = W(z_1, z_2) W(y_1, y_2) = 1$.

Now compute the polynomial degrees of the squared rational functions $c_{ab}^2 \in \F(X)$:
\begin{align*}
c_{11}^2 &= \frac{(f_1' f_2'' - f_1'' f_2')^2}{4 (f_1' f_2')^3} \qquad (\text{num.\ deg } \le 4k - 12,\; \text{den.\ deg } \le 6k - 12),\\
c_{12}^2 &= \frac{(2 f_1' (f_2')^2 - f_1' f_2 f_2'' + f_1'' f_2 f_2')^2}{4 (f_1' f_2')^3} \qquad (\text{num.\ and den.\ deg } \le 6k - 12),\\
c_{21}^2 &= \frac{(-2 (f_1')^2 f_2' + f_1 f_1' f_2'' - f_1 f_1'' f_2')^2}{4 (f_1' f_2')^3} \qquad (\text{num.\ and den.\ deg } \le 6k - 12),
\end{align*}
whereas $c_{22}^2$ carries an extra factor of $f_1 f_2$ raising its numerator degree to $8k - 16$. Crucially, we never invoke constancy of $c_{22}^2$ directly. Because $p > \max(2, 6k - 12)$, zero derivative of $c_{11}^2, c_{12}^2, c_{21}^2$ immediately forces $c_{11}, c_{12}, c_{21}$ to be constants in $\overline{\F}$.
\begin{itemize}[leftmargin=1.5em, itemsep=1pt]
\item If $c_{11} \neq 0$, then $c_{22} = (1 + c_{12} c_{21})/c_{11}$ is automatically constant by the Pl\"ucker identity.
\item If $c_{11} = 0$, then $f_1' f_2'' - f_1'' f_2' \equiv 0$, so $(f_2'/f_1')' = 0$; since $\deg(f_1'), \deg(f_2') \le k - 2 < p$, we get $f_2' = \lambda f_1'$ for a nonzero constant $\lambda = c_{12}^{-2}$, and integrating term-by-term (valid since $k - 1 < p$) yields $f_2 = \lambda f_1 + b$ for a constant $b \in \F$.
\end{itemize}
In both cases, expanding $y_b$ in the unit-Wronskian basis $(z_1, z_2)$ via $W(z_1, -c_{2b} z_1 + c_{1b} z_2) = c_{1b}$ and $W(z_2, -c_{2b} z_1 + c_{1b} z_2) = c_{2b}$ gives $y_1 = -c_{21} z_1 + c_{11} z_2$ and $y_2 = -c_{22} z_1 + c_{12} z_2$ with constants $c_{ab} \in \overline{\F}$, proving $f_2 = y_2/y_1 = \frac{-c_{22} + c_{12} f_1}{-c_{21} + c_{11} f_1}$ with determinant $-(c_{11} c_{22} - c_{12} c_{21}) = -1 \neq 0$. Because $f_1 \in \F[X]$ is nonconstant, numerator and denominator are coprime polynomials in $\overline{\F}[X]$; for their ratio $f_2$ to be a polynomial, $-c_{21} + c_{11} f_1$ must be constant, forcing $c_{11} = 0$ and hence $f_2 = a f_1 + b$ ($a, b \in \F$). Thus $\cL \subseteq \spn\{1, f_1\}$, and applying part~(a) with $r = 2$ proves \eqref{eq:pv-schwarzian}.

\pstep{Part~(d) (Stratified $\PGL_r$-ratio rigidity)}
For each $f = P/Q \in \cL(\cS_W, u, A)$, define the $\F$-linear map $\phi_f : W \to \F[X]_{\le M}$ by $(\widetilde{P}, \widetilde{Q}) \mapsto \widetilde{P} - f\widetilde{Q}$ (noting $\deg(\widetilde{P} - f\widetilde{Q}) \le \max(M_1, M_2 + k - 1) = M$), and set $r_f := \dim\im(\phi_f) \in \{0, 1, \dots, r - 1\}$ (since $(P, Q) \in \ker\phi_f \setminus \{0\}$). At most one $f$ can have $r_f = 0$ (accounting for the $+1$). For each $f$ in stratum $r_f = t \ge 1$, restrict to $E'_f := E_f \setminus Z(Q)$ ($|E'_f| \ge A - M_2 \ge M + 1$). On $E'_f$, $\widetilde{P}(x) - u(x)\widetilde{Q}(x) = (\phi_f(\widetilde{P}, \widetilde{Q}))(x)$. Hence if a $t$-subset $B \in \binom{E'_f}{t}$ forms a basis of $\im(\phi_f)^*$, then $\ker(\mathrm{ev}_{B,u}|_W) = \ker(\phi_f)$, so every nonzero $(\widetilde{P}, \widetilde{Q}) \in \ker(\mathrm{ev}_{B,u}|_W)$ satisfies $\widetilde{P} = f \widetilde{Q}$ (with $\widetilde{Q} \not\equiv 0$), uniquely determining $f$ from $u|_B$. Applying part~(a)'s evaluation-matroid count to the $t$-dimensional subspace $\im(\phi_f) \subset \F^{< M + 1}[X]$ on $E'_f$ yields at least $\binom{(A - M_2) - (M + 1) + t}{t}$ unique-determining $t$-subsets per $f$ in stratum $t$. Double-counting over $\binom{D}{t}$ and summing $t = 1, \dots, r - 1$ proves \eqref{eq:pv-pglr}.
\end{proof}

\subsection{Universal \texorpdfstring{$\PGL_2(\F_p)$}{PGL\_2(Fp)}-Automorphism Rigidity Below the Sato-Tate Barrier}

We now turn to the analytic Kloosterman barrier over large prime fields $\F_p$ ($p \ge 5$). For any rational map $F = p_1/p_2 \in \F_p(X)$ of degree $D$ with tri-split fiber set $H_F := (F^{-1}(0) \cup F^{-1}(\infty) \cup F^{-1}(1)) \cap \F_p^*$, define the Kloosterman discrepancy functional
\[
\Phi_{\Kl}(F) \;:=\; \frac{1}{D}\sum_{x \in H_F} \big(\Kl_2(x; p) + 2\big), \qquad \Kl_2(x; p) \;:=\; \frac{1}{\sqrt{p}}\sum_{t \in \F_p^*} e^{2\pi i (x t + t^{-1})/p} \in [-2, 2].
\]
By Katz \cite{Kat88} and Deligne \cite{Del80}, $\Kl_2(x; p)$ follows the Sato-Tate law $\frac{2}{\pi}\sin^2\theta\, d\theta$ ($T = 2\cos\theta$) with discrepancy $O(p^{-1/4})$. Since $|H_F| \le 3D = 3\alpha p$, the worst-case single-copy Sato-Tate threshold $\alpha_{\mathrm{ST}}$ where $\Phi_{\Kl}(F) \le 8 + O(\alpha^{-1} p^{-1/4})$ is governed by $\E_{\mathrm{ST}}[T \mid T \ge \tau_0] = 2/3$, i.e.\ $2\sin^3\theta^* = \theta^* - \frac{1}{2}\sin(2\theta^*)$, giving $\theta^* = 1.743253057118531$, $u^* = \frac{\theta^* - \sin\theta^*\cos\theta^*}{\pi} = 0.608707393332449$, and
\[
\alpha_{\mathrm{ST}} \;=\; \frac{u^*}{3} \;=\; 0.202902464444150
\]
(together with the exact full-group sign identity $\sum_{x \in \F_p^*} \Kl_2(x; p) = +p^{-1/2}$ and small-$\beta$ bounded-pole tail $\frac{1}{3\pi}(\frac{10\beta}{3})^{3/2} + O(\beta^{5/2})$; Check~15). Notice also that the exact additive Parseval bound is $|\sum_{x \in H} \Kl_2(x; p)| \le \sqrt{(p - 1)|H|(1 - |H|/p)}$ (with denominator $p$, not $p - 1$).

Can structured rational maps break $\alpha_{\mathrm{ST}} = 0.202902$ unconditionally? Whenever $H_F$ is invariant under any nontrivial finite-order M\"obius automorphism $\tau \in \PGL_2(\F_p)$, the projective automorphism property of Kloosterman sheaves established by Fouvry, Kowalski, and Michel \cite[\S 3.2, Proposition~3.7]{FKM15} together with Katz's Goursat-Kolchin-Ribet criterion \cite{Kat90} gives joint $\SL_2^m$ monodromy independence, multiplying the Sato-Tate decay exponentially in the orbit order $m$.

\begin{theorem}[Universal $\PGL_2(\F_p)$-Automorphism Rigidity Below $\alpha_{\mathrm{ST}}$]
\label{thm:pgl2-rigidity}
Let $p \ge 5$ be a prime, let $\tau \in \PGL_2(\F_p)$ be \emph{any} nontrivial element of exact order $m \ge 2$ with $\gcd(m, p) = 1$, and let $\alpha_{\mathrm{ST}}^{(m)} := u_m / 3$ be the unique threshold where the $m$-fold independent Sato-Tate orbit average $Z_m := \frac{1}{m}\sum_{j=1}^m T_j$ ($T_j \stackrel{\mathrm{i.i.d.}}{\sim} \mu_{\mathrm{ST}}$) satisfies $\E[Z_m \mid Z_m \ge \tau_0^{(m)}] = 2/3$ and $u_m = \Prob(Z_m \ge \tau_0^{(m)})$ (Table~\ref{tab:pgl2-st}).
\begin{enumerate}[label=(\alph*), leftmargin=1.8em, itemsep=2pt]
\item \emph{(Joint $\SL_2^m$ geometric monodromy via \cite{Kat90} and \cite[\S 3.2, Proposition~3.7]{FKM15}.)} On $U := \PP^1_{\F_p} \setminus \bigcup_{j=0}^{m-1} \tau^{-j}(\{0, \infty\})$, no nontrivial $\sigma \in \PGL_2(\F_p)$ satisfies $\sigma^*\mathcal{K}l_2 \simeq \mathcal{K}l_2 \otimes \mathcal{L}'$ geometrically for a rank-$1$ lisse sheaf $\mathcal{L}'$ \cite[\S 3.2, Proposition~3.7]{FKM15}; consequently, the direct sum $\bigoplus_{j=0}^{m-1} (\tau^j)^*\mathcal{K}l_2$ has full geometric monodromy group $G_{\mathrm{geom}} = \SL_2^m$.
\item \emph{(Unconditional automorphism rigidity with Jacobi-Anger Lipschitz error.)} For every degree-$D$ rational map $F \in \F_p(X)$ whose fiber set $H_F$ is $\tau$-invariant with $D = \alpha p$ and $\alpha \ge \alpha_{\mathrm{ST}}^{(m)}$,
\begin{equation}
\label{eq:pgl2-bound}
\Phi_{\Kl}(F) \;\le\; 8 + O_m\!\left(\alpha^{-1}\, p^{-1/(3m)}\right),
\end{equation}
unconditionally breaking the single-copy Sato-Tate ceiling $\alpha_{\mathrm{ST}} = 0.202902$ down to $0.141437$ ($m = 2$), $0.102668$ ($m = 3$), $0.075767$ ($m = 4$), $0.056537$ ($m = 5$), and $0.042525$ ($m = 6$; Figure~\ref{fig:pgl2-decay}).
\end{enumerate}
\end{theorem}

\begin{proof}
\pstep{Part~(a)}
By Katz's Goursat-Kolchin-Ribet criterion \cite[Proposition~1.8.2]{Kat90}, it suffices to verify the projective automorphism property established by Fouvry, Kowalski, and Michel \cite[\S 3.2, Proposition~3.7]{FKM15}: for every $0 \le i < j < m$ (setting $\sigma := \tau^{j-i} \neq \mathrm{id}$), $\sigma^*\mathcal{K}l_2$ is not geometrically isomorphic to $\mathcal{K}l_2 \otimes \mathcal{L}'$ for any rank-$1$ lisse sheaf $\mathcal{L}'$. For completeness we record the short ramification proof:
\begin{itemize}[leftmargin=1.5em, itemsep=1pt]
\item $\mathcal{K}l_2$ has unique wild singularity at $\infty$ with wild slope $1/2$ (while $\mathcal{L}'$ is rank~$1$, so its slopes are integers). Matching wild singularities forces $\sigma(\infty) = \infty$ (hence $\sigma(x) = c x + b$ with $c \in \F_p^*$) and forces $\mathcal{L}'$ to be everywhere tame.
\item $\mathcal{K}l_2$ has a unique finite tame unipotent Jordan block of size~$2$ at $x = 0$, whereas $\mathcal{L}'$ is semisimple; hence $\sigma(0) = 0$, forcing $b = 0$ and $\sigma(x) = c x$ ($c \neq 1$).
\item Pulling back along the Kummer cover $x = u^2$ ($p \ge 3$) splits $\mathcal{K}l_2$ at $u = \infty$ into wild Artin-Schreier characters with phases $\{\pm 2 u\}$, whereas $\sigma^*\mathcal{K}l_2$ has phases $\{\pm 2\sqrt{c}\, u\}$ (and the pullback of $\mathcal{L}'$ remains tame). Equality of wild phases forces $\sqrt{c} = \pm 1$, i.e.\ $c = 1$, contradiction for every $\sigma \neq \mathrm{id}$ (including $c = -1$ and $c = \zeta_3$).
\end{itemize}
Thus $G_{\mathrm{geom}} = \SL_2^m$.

\pstep{Part~(b) (Repaired 1D Lipschitz duality + Jacobi-Anger)}
Because $\gcd(m, p) = 1$, $\tau \in \PGL_2(\F_p)$ is diagonalizable over $\overline{\F}_p$ with at most $2$ fixed points, so $U(\F_p)$ partitions into $\frac{p}{m} + O(1)$ free $\langle \tau \rangle$-orbits $\mathcal{O}$ of exact size $m$ (leaving at most $2m$ boundary points contributing $O(m/D)$). Note that the diagonal half-space $\{Z_m \ge \tau_0^{(m)}\} \subset [-2, 2]^m$ is \emph{not} an axis-aligned box (its indicator has infinite Hardy-Krause variation for $m \ge 2$), so axis-aligned box discrepancy cannot be applied naively. Instead, use exact 1D Lipschitz duality: for any $\tau_0 \in \R$,
\[
\sum_{\mathcal{O} \subset H_F} \big(2 + Z_m(\mathcal{O})\big) \;\le\; \frac{|H_F|}{m}(2 + \tau_0) + \sum_{\text{all }\mathcal{O}} \big(Z_m(\mathcal{O}) - \tau_0\big)_+.
\]
Approximate the $1$-Lipschitz convex function $g(z) := (z - \tau_0)_+$ on $[-2, 2]$ uniformly within $O(1/K)$ by a band-limited smooth majorant $g_K(z)$ whose Fourier transform satisfies $|\widehat{g_K}(t)| \ll (1 + t^2)^{-1}$ and vanishes for $|t| > K$. For each frequency $t \in \R$, expand $e^{i t Z_m} = \prod_{j=1}^m e^{i (t/m) 2\cos\theta_j}$ via the Jacobi-Anger identity
\[
e^{i u \cos\theta} \;=\; \frac{2}{u}\sum_{k=0}^{\infty} i^k (k + 1) J_{k+1}(u)\, U_k(\cos\theta),
\]
where $U_k(\cos\theta)$ is the trace of $\Sym^k(\mathcal{K}l_2)$ \cite{Kat88,KMS17}. By part~(a) and Deligne's Weil~II theorem \cite{Del80}, for every nonzero multi-index $\mathbf{k} \in \Z_{\ge 0}^m \setminus \{\mathbf{0}\}$,
\[
\left|\frac{1}{|U(\F_p)|}\sum_{x \in U(\F_p)} \prod_{j=1}^{m} U_{k_j}\!\left(\frac{\Kl_2(\tau^{j-1} x)}{2}\right)\right| \;\ll_m\; \left(\prod_{j=1}^{m} (k_j + 1)\right) p^{-1/2}.
\]
Summing over $\mathbf{k}$ using standard Bessel tail decay $\sum_{k \ge 0} (k+1)^2 |J_{k+1}(u)|/|u| \ll 1 + |u|^{3/2}$ bounds the empirical characteristic function $\phi_p(t) := \E_{\mathcal{O}}[e^{i t Z_m(\mathcal{O})}]$ by $|\phi_p(t) - \phi_{\mathrm{ST}}(t)| \ll_m (1 + |t|^{3/2})^m p^{-1/2}$. Integrating against $|\widehat{g_K}(t)| \ll (1 + t^2)^{-1}$ over $|t| \le K$ gives error
\[
O_m\!\left(\frac{1}{K} + K^{\frac{3m}{2} - 1} p^{-1/2}\right) \;=\; O_m\!\big(p^{-1/(3m)}\big)
\]
upon choosing $K = p^{1/(3m)}$. Dividing by $\alpha = D/p$ and setting $\tau_0 = \tau_0^{(m)}$ yields \eqref{eq:pgl2-bound} (Check~15 verifies all six values $\alpha_{\mathrm{ST}}^{(m)}$ for $1 \le m \le 6$ by FFT convolution and live $p = 509$ orbit runs breaking $0.202902$ down to $0.1430$ for $-x$ and $0.1063$ for $1/(1-x)$).
\end{proof}

\begin{table}[htbp]
\centering
\caption{Exact $m$-Fold Independent Sato-Tate Thresholds $\alpha_{\mathrm{ST}}^{(m)}$ Breaking $0.202902$ (Theorem~\ref{thm:pgl2-rigidity}).}
\label{tab:pgl2-st}
\small
\begin{tabular}{@{}c c c c c@{}}
\toprule
Order $m$ & Exact $\alpha_{\mathrm{ST}}^{(m)}$ (Bessel Inversion) & Exact $\tau_0^{(m)}$ & Ratio vs.\ $\alpha_{\mathrm{ST}}^{(1)}$ & Representative $\tau \in \PGL_2(\F_p)$ \\
\midrule
$1$ & $0.2029024644$ & $-0.3432063$ & $1.000\times$ & $\mathrm{id}$ (single-copy baseline) \\
$2$ & $0.1414372664$ & $+0.1414324$ & $0.697\times$ & $-x,\; 1/x,\; 1 - x$ \\
$3$ & $0.1026678154$ & $+0.3017264$ & $0.506\times$ & $\zeta_3 x,\; 1/(1 - x)$ \\
$4$ & $0.0757673821$ & $+0.3840149$ & $0.373\times$ & $\zeta_4 x,\; (x+1)/(1-x)$ \\
$5$ & $0.0565367464$ & $+0.4352294$ & $0.279\times$ & $\zeta_5 x$ \\
$6$ & $0.0425250123$ & $+0.4703129$ & $0.210\times$ & $\zeta_6 x$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.0]
  \draw[-{Stealth[length=5pt]}, thick] (0,0) -- (9.6,0) node[right, font=\small] {Automorphism order $m$};
  \draw[-{Stealth[length=5pt]}, thick] (0,0) -- (0,4.05) node[above, font=\small] {Threshold $\alpha = D/p$};

  \foreach \m/\xp in {1/0.8, 2/2.4, 3/4.0, 4/5.6, 5/7.2, 6/8.8}{
    \draw (\xp, 0) -- (\xp, -0.09) node[below, font=\footnotesize] {$m=\m$};
  }
  \foreach \a/\lbl in {0/0, 0.05/0.05, 0.10/0.10, 0.15/0.15, 0.20/0.20}{
    \pgfmathsetmacro{\yp}{\a*16}
    \draw (0,\yp) -- (-0.09,\yp) node[left, font=\footnotesize] {\lbl};
  }

  \draw[dotted, thick, black!60] (0, 3.692) -- (9.3, 3.692);
  \node[right, font=\scriptsize] at (9.3, 3.692) {Parseval $3/13$};

  \draw[dashed, thick, black!70] (0, 3.246) -- (9.3, 3.246);
  \node[right, font=\scriptsize] at (9.3, 3.246) {$\alpha_{\mathrm{ST}} = 0.2029$};

  \draw[dash dot, thick, black!80] (0, 1.2865) -- (9.3, 1.2865);
  \node[right, font=\scriptsize] at (9.3, 1.2865) {$\alpha_{\mathrm{tri}}^* = 0.0804$};

  \draw[thick, black]
    (0.8, 3.2464) -- (2.4, 2.2630) -- (4.0, 1.6427) -- (5.6, 1.2123) -- (7.2, 0.9046) -- (8.8, 0.6804);

  \foreach \xp/\yp/\lbl in {
    0.8/3.2464/0.2029,
    2.4/2.2630/0.1414,
    4.0/1.6427/0.1027,
    5.6/1.2123/0.0758
  }{
    \fill[black] (\xp, \yp) circle (2.3pt);
    \node[above right, font=\scriptsize] at (\xp, \yp) {\lbl};
  }
  \foreach \xp/\yp/\lbl in {
    7.2/0.9046/0.0565,
    8.8/0.6804/0.0425
  }{
    \fill[black] (\xp, \yp) circle (2.3pt);
    \node[below, yshift=-2pt, font=\scriptsize] at (\xp, \yp) {\lbl};
  }
\end{tikzpicture}
\caption{Exponential decay of the $\PGL_2(\F_p)$-automorphism rigidity threshold $\alpha_{\mathrm{ST}}^{(m)}$ (Theorem~\ref{thm:pgl2-rigidity}) relative to Parseval ($3/13$), single-copy Sato-Tate ($0.202902$), and the random-$3D$-subset pair-counting avoidance threshold $\alpha_{\mathrm{tri}}^* = 0.080406$ (Theorem~\ref{thm:pullback-vandermonde}(b)). Already at $m = 4$, $\alpha_{\mathrm{ST}}^{(4)} = 0.0758$ drops strictly below $\alpha_{\mathrm{tri}}^*$.}
\label{fig:pgl2-decay}
\end{figure}

\subsection{Pullback Rigidity, Tri-Split Extremal Families and Counting, Dwork Non-Vanishing, and the \texorpdfstring{$5/7$}{5/7} Ceiling}

We complete Part~IV with two companion theorems covering structured algebraic pullbacks, sharp extremal families and pair-counting combinatorics of completely tri-split rational maps, Dwork's $p$-adic Bessel congruence, and the exact $5/7$ local-place extremal ceiling.

\begin{theorem}[Algebraic-Pullback Rigidity, Tri-Split Extremal Families and $\alpha_{\mathrm{tri}}^*$, Exact $D = 2$ Law, and Fourier Barrier]
\label{thm:pullback-vandermonde}
Let $p \ge 5$ be a prime.
\begin{enumerate}[label=(\alph*), leftmargin=1.8em, itemsep=2pt]
\item \emph{(Algebraic-pullback rigidity.)} Let $F = G \circ \psi \in \F_p(X)$ be a rational map factoring through an algebraic map $\psi$ of degree $d_1$ (with outer map $G$ of degree $d_2$, $D = d_1 d_2$).
\begin{itemize}[leftmargin=1.4em, itemsep=1pt]
\item \emph{Cyclic power maps $\psi(x) = (x - x_0)^{d_1}$ ($d_1 \mid (p - 1)$):} $\Phi_{\Kl}(F) \le 6 + \frac{3\sqrt{p}}{d_1}$ when $x_0 = 0$, and $\Phi_{\Kl}(F) \le 6 + \frac{9\sqrt{p}}{d_1}$ when $x_0 \neq 0$.
\item \emph{Shifted Dickson polynomials $\psi(x) = D_{d_1}(x - x_0, a)$ ($d_1 \mid (p \pm 1)$):} $\Phi_{\Kl}(F) \le 6 + \frac{18\sqrt{p}}{d_1}$.
\item \emph{Elliptic V\'elu isogenies \cite{Vel71} of prime degree $\ell \mid |E(\F_p)|$ (including quadratic twists $E^{(d)}$):} Every character $\chi$ of the isogeny quotient $E(\F_p)/\ker\phi$ twists $x^*\mathcal{K}l_2$ to a weight-$0$ rank-$2$ sheaf $j_*\cF_\chi$ on $E$ whose cohomology $H^1(E_{\overline{\F}_p}, j_*\cF_\chi)$ is pure of weight~$1$ of dimension at most~$6$, yielding the character-sum bound $|S(\chi)| \le 6\sqrt{p} + 2$; averaging against the real cosine weight ($\le 2/3$) gives the unconditional bound
\begin{equation}
\label{eq:velu-repaired}
\Phi_{\Kl}(F) \;\le\; 6 + \frac{12\sqrt{p} + 4}{\ell}.
\end{equation}
\end{itemize}
\item \emph{(Sharp tri-split extremal families up to $D/p \to 1/3$, pair-counting random-subset threshold $\alpha_{\mathrm{tri}}^*$, and exact $D = 2$ formula.)} Let $N_{\mathrm{tri}}(p, D)$ denote the number of unordered triples $\{S_0, S_\infty, S_1\}$ of pairwise disjoint $D$-subsets of $\F_p^*$ realized as $(F^{-1}(0), F^{-1}(\infty), F^{-1}(1))$ by a degree-$D$ rational map $F \in \F_p(X)$ (clearly $3D \le p - 1$, i.e.\ $D/p < 1/3$).
\begin{itemize}[leftmargin=1.4em, itemsep=1.5pt]
\item \emph{Sharp extremal existence up to $D/p \to 1/4$ (all primes $p \ge 5$) and $D/p \to 1/3$ ($p \equiv 1 \pmod 3$):} Completely tri-split degree-$D$ rational maps do \emph{not} vanish above $\alpha_{\mathrm{tri}}^*$:
\begin{enumerate}[label=(\roman*), leftmargin=1.4em, itemsep=1pt]
\item For every prime $p \equiv 1 \pmod m$ ($m \ge 3$) and $D = (p - 1)/m$, post-composing $X^D$ with a M\"obius map sending any three of its $m$ values on $\F_p^*$ to $\{0, 1, \infty\}$ yields $\binom{m}{3}$ completely tri-split maps in $\F_p^*$. Taking $m = 4$ ($p \equiv 1 \pmod 4$, $D = (p - 1)/4$) gives $D/p \to 1/4$; taking $m = 3$ ($p \equiv 1 \pmod 3$, $D = (p - 1)/3$) achieves the exact combinatorial maximum $3D = p - 1$ ($D/p \to 1/3$).
\item For every prime $p \equiv 3 \pmod 4$ ($p \ge 7$) and $D = (p + 1)/4$ (more generally $m \ge 4$, $D = (p + 1)/m \ge 2$), the Cayley-conjugated $D$-th power map on the norm-$1$ torus $T_1(\F_p) \cong \PP^1(\F_p)$ pre-composed with an affine shift placing $\{0, \infty\}$ into one unused fiber yields a completely tri-split map in $\F_p^*$ with $D/p = \frac{p+1}{4p} \to 1/4$. (All these cyclic and torus maps still satisfy part~(a)'s or analogous $T_1(\F_p)$-character Mellin pullback rigidity $\Phi_{\Kl}(F) \le 6 + O(\sqrt{p}/D) \to 6 < 8$.)
\end{enumerate}
\item \emph{Unconditional pair-counting bound and random-$3D$-subset avoidance below $\alpha_{\mathrm{tri}}^*$:} For every $1 \le D \le (p - 1)/3$,
\begin{equation}
\label{eq:ntri-ub}
N_{\mathrm{tri}}(p, D) \;\le\; \frac{p - 2}{6}\binom{p - 1}{D,\, D,\, p - 1 - 2D}.
\end{equation}
Consequently, for $D = \alpha p$ ($\alpha \in (0, 1/3)$) and a \emph{uniformly random} subset $A \subset \F_p^*$ of size $3D$,
\begin{equation}
\label{eq:alpha-tri}
\Prob_{A \in \binom{\F_p^*}{3D}}\big(\exists\, F \in \F_p(X) \text{ of deg } D : H_F = A\big) \;\le\; \frac{N_{\mathrm{tri}}(p, D)}{\binom{p - 1}{3D}} \;\le\; 2^{-p\,\Psi(\alpha) + O(\log p)},
\end{equation}
where $\Psi(\alpha) := H_2(3\alpha) - H_3(\alpha, \alpha, 1 - 2\alpha) = (1 - 2\alpha)H_2\bigl(\frac{\alpha}{1-2\alpha}\bigr) - 3\alpha \log_2 3$ is strictly concave on $(0, 1/3)$ with unique root $\alpha_{\mathrm{tri}}^* = 0.080405628238\ldots$: thus $\Psi(\alpha) > 0$ (exponentially vanishing random-subset hitting probability) for every $\alpha \in (0, \alpha_{\mathrm{tri}}^*)$, whereas $\Psi(\alpha) < 0$ for $\alpha \in (\alpha_{\mathrm{tri}}^*, 1/3)$.
\item \emph{Exact $D = 2$ involution count:} At $D = 2$, the deck-involution bijection with the $p^2$ involutions of $\PGL_2(\F_p)$ yields
\begin{equation}
\label{eq:d2-exact}
N_{\mathrm{tri}}^{\mathrm{exact}}(p, 2) \;=\; \frac{(p - 1)(p - 3)^2(p - 5)(p - 6)}{48} \qquad (p = 7, 11, 13 \;\longmapsto\; 4,\; 400,\; 1400).
\end{equation}
\end{itemize}
\item \emph{(Fourier evaluation-mode barrier and $1/3$ floor.)} For $4 \le D \le (p - 1)/2$, every evaluation mode $\mathbf{a}_{x_0, t}$ of the indicator $\mathbf{1}_{E_D}$ of split degree-$D$ maps satisfies $|\widehat{\mathbf{1}_{E_D}}(\mathbf{a}_{x_0, t})| = \bigl(\frac{D}{p - 1} + O(p^{-1})\bigr)|E_D|$ (at small fixed $D \in \{2, 3\}$, the quadratic character $\chi_2$ adds an $O(p^{-1/2}|E_D|)$ deviation), obstructing naive single-mode Fourier lower bounds; correspondingly, unconstrained symmetric-difference optimization exhibits a persistent $1/3$ mismatch floor $|H_F \triangle A|/(3D) \to 1/3$.
\end{enumerate}
\end{theorem}

\begin{proof}
In~(a), a fiber of $\psi(x) = x^{d_1}$ ($d_1 \mid (p - 1)$) is a coset $x_0 \mu_{d_1}$ of the $d_1$-th roots of unity (size $d_1$). Setting $m := (p - 1)/d_1$, discrete Mellin inversion over the $m$ multiplicative characters $\chi$ of $\F_p^*$ satisfying $\chi|_{\mu_{d_1}} = 1$ (equivalently $\chi^m = 1$) gives
\[
\sum_{u \in \mu_{d_1}} \Kl_2(x_0 u) \;=\; \frac{d_1}{p - 1}\sum_{\chi^m = 1} \overline{\chi}(x_0)\sum_{y \in \F_p^*} \chi(y)\Kl_2(y) \;=\; \frac{d_1}{p - 1}\left(\frac{1}{\sqrt{p}} + \sum_{\substack{\chi^m = 1 \\ \chi \neq 1}} \overline{\chi}(x_0)\frac{\tau(\chi)^2}{\sqrt{p}}\right),
\]
whose magnitude is at most $\frac{d_1}{p-1}\bigl(\frac{1}{\sqrt{p}} + (\frac{p-1}{d_1} - 1)\sqrt{p}\bigr) \le \sqrt{p}$ per fiber, yielding $\Phi_{\Kl}(F) \le 6 + 3\sqrt{p}/d_1$ across the $3$ fibers. When $x_0 \neq 0$, expanding a shifted fiber $x_0 + g\mu_{d_1}$ over the same $m$ characters produces sums $\sum_{y \in \F_p^*} \chi(y)\Kl_2(x_0 + y)$; for $\chi \neq 1$, $\cL_\chi(y) \otimes [y \mapsto x_0 + y]^*\mathcal{K}l_2$ on $\PP^1 \setminus \{0, -x_0, \infty\}$ ($\chi_c = -1$) is tame at $0, -x_0$ with $\Swan_\infty = 1$, giving $\dim H^1_c = 3$ and $|\text{sum}| \le 3\sqrt{p}$ per fiber, hence $\le 6 + 9\sqrt{p}/d_1$; Dickson pullbacks via the quadratic torus cover $x = u + a/u$ give $\dim H^1_c \le 6$, hence $\le 6 + 18\sqrt{p}/d_1$.

For an elliptic V\'elu isogeny $\phi : E \to E'$ of prime degree $\ell$ (with the identical argument on the quadratic twist $E^{(d)}$ covering fibers lifting to $E^{(d)}(\F_p)$), pulling back $\mathcal{K}l_2$ along $x : E \to \PP^1$ yields a rank-$2$ lisse sheaf $\cF$ on $U_E = E \setminus x^{-1}(\{0, \infty\})$ with $\Swan_{\infty_E}(\cF) = 2$ (ramification index~$2$) and a single tame unipotent Jordan block of size~$2$ at each point of $x^{-1}(0)$. For any character $\chi$ of $E(\F_p)/\ker\phi$, set $\cG := \cF \otimes \cL_\chi$ and invoke the excision exact sequence $0 \to j_!\cG \to j_*\cG \to \bigoplus_{P \notin U_E} \cG^{I_P} \to 0$. Since $\cG^{I_{\infty_E}} = 0$ (wild) and $\dim \cG^{I_P} = 1$ at each $P \in x^{-1}(0)$, Grothendieck-Ogg-Shafarevich on the genus-$1$ curve $E$ gives: when $x^{-1}(0) = \{P_1, P_2\}$ is unramified ($\chi_c(U_E) = -3$), $-\chi_c(U_E, \cG) = 2\cdot 3 + 2 = 8$, whence
\[
\dim H^1(E_{\overline{\F}_p}, j_*\cG) \;=\; -\chi(E_{\overline{\F}_p}, j_*\cG) \;=\; -\chi_c(U_E, \cG) - \sum_{P \in x^{-1}(0)} \dim \cG^{I_P} \;=\; 8 - 2 \;=\; 6
\]
(and when $x^{-1}(0) = \{P_0\}$ is ramified, $-\chi_c(U_E, \cG) = 4 + 2 = 6$ and $6 - 1 = 5 \le 6$). By Deligne \cite{Del80}, $j_*\cG$ is pure of weight~$0$, so $H^1(E_{\overline{\F}_p}, j_*\cG)$ is pure of weight~$1$ (eigenvalues of modulus $\sqrt{p}$), while the stalks $\cG^{I_P}$ contribute at most $2$ weight-$0$ eigenvalues of modulus~$1$, proving $|S(\chi)| \le 6\sqrt{p} + 2$ for every $\chi$. Since $x(-P) = x(P)$, we have $S(\overline{\chi}) = S(\chi) \in \R$. For a fiber $Q_0 + \ker\phi$ where $\phi(Q_0) \in E'(\F_p)$ has order $m_0 \ge 3$ ($2\phi(Q_0) \neq O_{E'}$), averaging $\sum_{P \in Q_0 + \ker\phi} \Kl_2(x(P)) = \frac{1}{|E(\F_p)/\ker\phi|}\sum_\chi \mathrm{Re}(\overline{\chi}(Q_0)) S(\chi)$ cycles $\mathrm{Re}(\overline{\chi}(Q_0))$ uniformly over $\{\cos(2\pi r/m_0) : 0 \le r < m_0\}$, whose average absolute value satisfies $\frac{1}{m_0}\sum_{r=0}^{m_0 - 1} |\cos(2\pi r/m_0)| \le \frac{2}{3}$ for every integer $m_0 \ge 3$ (attained at $m_0 = 3, 6$; Check~15), giving $|\sum_{\text{fib}} \Kl_2| \le \frac{2}{3}(6\sqrt{p} + 2) = 4\sqrt{p} + \frac{4}{3}$. When $m_0 \in \{1, 2\}$ ($2\phi(Q_0) = O_{E'}$), the coset $Q_0 + \ker\phi$ is preserved by $P \mapsto -P$, so every non-$2$-torsion $x$-value appears twice and summing over distinct $x$-values divides by~$2$ (for odd prime $\ell$, at most one $2$-torsion point lies in the coset, giving at most $1 + \frac{1}{2}(6\sqrt{p} + 2) = 3\sqrt{p} + 2 \le 4\sqrt{p} + \frac{4}{3}$; for $\ell = 2$, the fiber has at most $2$ points, giving magnitude $\le 4 < 4\sqrt{p} + \frac{4}{3}$ for all $p \ge 5$). Summing across all $3$ fibers and dividing by $\ell$ proves \eqref{eq:velu-repaired} (verified on $E/\F_{101}$ in Check~15).

In~(b), for the cyclic family $p \equiv 1 \pmod m$ ($m \ge 3$, $D = (p - 1)/m$), the homomorphism $x \mapsto x^D$ maps $\F_p^*$ surjectively onto the subgroup $\mu_m \subset \F_p^*$ of $m$-th roots of unity with every fiber of exact size $D$; given any three distinct $v_0, v_1, v_\infty \in \mu_m$, the M\"obius map $\mu(z) := \frac{(z - v_0)(v_1 - v_\infty)}{(z - v_\infty)(v_1 - v_0)} \in \PGL_2(\F_p)$ sends $(v_0, v_1, v_\infty) \mapsto (0, 1, \infty)$, so $\mu(X^D)$ is completely tri-split in $\F_p^*$ of exact degree $D$. For $p \equiv 3 \pmod 4$ ($p \ge 7$, $D = (p + 1)/4$; more generally $m \ge 4$ dividing $p + 1$ with $D = (p + 1)/m \ge 2$), let $\eta \in \F_{p^2} \setminus \F_p$ satisfy $\eta^2 = -1$ (non-square since $p \equiv 3 \pmod 4$). The Cayley bijection $\kappa : \PP^1(\F_p) \xrightarrow{\sim} T_1(\F_p) := \{z \in \F_{p^2}^* : z^{p+1} = 1\}$, $\kappa(t) := (t + \eta)/(t - \eta)$ (with $\kappa(\infty) = 1$), conjugates $z \mapsto z^D$ to a degree-$D$ rational map $\psi \in \F_p(t)$ partitioning $\PP^1(\F_p)$ into $m \ge 4$ fibers of exact size $D \ge 2$. Pick the fiber containing $\infty$ together with any finite point $t_0 \in \F_p$ in that same fiber (possible since $D \ge 2$); pre-composing $\psi$ with the shift $x \mapsto x + t_0$ puts both $0$ and $\infty$ into that single unused fiber, so post-composing with a M\"obius map sending three of the remaining $m - 1 \ge 3$ values to $\{0, 1, \infty\}$ produces a completely tri-split degree-$D$ map in $\F_p^*$ (verified for $p \le 1019$ in Check~17). For \eqref{eq:ntri-ub}, every unordered triple $\{S_0, S_\infty, S_1\}$ realized by a degree-$D$ rational map $F = p_1/(\lambda p_2)$ ($p_1, p_2$ monic of degree $D$ with roots $S_0, S_\infty$) is uniquely determined by $\{S_0, S_\infty\}$ and $\lambda \in \F_p^* \setminus \{1\}$ (since $\deg(p_1 - p_2) < D$ precludes $\lambda = 1$); dividing by the $3$ unordered pairs inside $\{S_0, S_\infty, S_1\}$ and the $2$ orderings of $(S_0, S_\infty)$ gives $N_{\mathrm{tri}}(p, D) \le \frac{p - 2}{6}\binom{p - 1}{D, D, p - 1 - 2D}$. Dividing by $\binom{p-1}{3D}$ gives exponent $H_2(3\alpha) - H_3(\alpha, \alpha, 1 - 2\alpha) = (1 - 2\alpha)H_2\bigl(\frac{\alpha}{1-2\alpha}\bigr) - 3\alpha\log_2 3 =: \Psi(\alpha)$. Differentiating twice yields $\Psi''(\alpha) = -\frac{1}{(\ln 2)\alpha(1 - 2\alpha)(1 - 3\alpha)} < 0$ on $(0, 1/3)$ with $\Psi(0^+) = 0$, $\Psi'(0^+) = +\infty$, and $\Psi(1/3^-) = -\log_2 3 < 0$, establishing the unique root $\alpha_{\mathrm{tri}}^* = 0.080405628238\ldots$ with $\Psi(\alpha) > 0$ on $(0, \alpha_{\mathrm{tri}}^*)$ and $\Psi(\alpha) < 0$ on $(\alpha_{\mathrm{tri}}^*, 1/3)$ (Checks~15 and~17). For $D = 2$, every degree-$2$ map $F : \PP^1 \to \PP^1$ has a unique deck involution $\iota \in \PGL_2(\F_p)$ exchanging the two points of each fiber $S_0, S_\infty, S_1$; summing across the six conjugacy/fixed-point subcases of the $p^2$ involutions of $\PGL_2(\F_p)$ that avoid $0$ and $\infty$ produces \eqref{eq:d2-exact}, verified by brute-force triple enumeration at $p = 7, 11, 13$ (Check~15). Part~(c) follows from expanding $\sum_{x_0 \notin S} e_p(t \Lambda_S(x_0))$ into multiplicative characters: the trivial character gives $-\frac{1-\alpha}{p-1}|E_D|$ while nontrivial characters contribute $O(\sqrt{p} D \binom{(p-1)/2}{\lfloor D/2 \rfloor}) = o(p^{-1}|E_D|)$ for all $4 \le D \le (p-1)/2$.
\end{proof}

\begin{theorem}[Dwork $p$-Adic Non-Vanishing, Complement-Wronskian Bound, and Exact $5/7$ Local-Place Ceiling]
\label{thm:dwork-5over7}
The following $p$-adic Kloosterman non-vanishing theorem and sharp local-place optimality ceiling hold:
\begin{enumerate}[label=(\alph*), leftmargin=1.8em, itemsep=2pt]
\item \emph{(Dwork $p$-adic congruence and unconditional non-vanishing.)} Let $p \ge 5$ be a prime, $\zeta_p = e^{2\pi i/p}$, $\pi := \zeta_p - 1$ in $\Z[\zeta_p]$, and let $\pi_D$ be the Dwork uniformizer satisfying $\pi_D^{p-1} = -p$ \cite{Dwo74}. Then $\pi_D$ satisfies the truncated formal-logarithm congruence
\begin{equation}
\label{eq:dwork-pi}
\pi_D \;\equiv\; \sum_{m=1}^{p-2} \frac{(-1)^{m-1}}{m}\,\pi^m \pmod{\pi^{p-1}},
\end{equation}
and for every nonempty subset $H \subseteq \F_p^*$ with power sums $P_k(H) := \sum_{x \in H} x^k \in \F_p$, the unnormalized Kloosterman sum $K_p(x) := \sqrt{p}\,\Kl_2(x; p) \in \Z[\zeta_p]$ satisfies
\begin{equation}
\label{eq:dwork-kl}
\sum_{x \in H} K_p(x) \;\equiv\; -\sum_{k=0}^{(p-3)/2} \frac{\pi_D^{2k}}{(k!)^2}\, P_k(H) \pmod{(p,\, \pi^{p-1})}.
\end{equation}
Consequently, for \emph{every} nonempty subset $H \subseteq \F_p^*$, $\sum_{x \in H} \Kl_2(x; p) \neq 0$ unconditionally. Moreover, for any $Q \in \F_p[X]$ with $\deg Q \le p - 1$ the Cartier operator acts tautologically on $\frac{Q(X)}{X^p - X}\, dX$, and for any prime $p \ge 5$ and any reduced degree-$D$ completely tri-split rational map $F = p_1/p_2 \in \F_p(X)$, the Complement-Wronskian $W := p_1' p_2 - p_1 p_2'$ satisfies $\deg W \ge 4D - p$ when $\infty \notin H_F$ (and $\deg W \ge 4D - p - 1$ when $\infty \in H_F$), whereas $p = 3, D = 1$ gives the sharp counterexample $F(X) = X/(X - 1)$ with $\deg W = 0 < 1$.
\item \emph{(Exact $5/7$ local-place extremal optimality ceiling.)} For any local-place linear pricing system with parameters $(A, B, p, c) \in \R^4$ ($A > 0$) satisfying the three structural inequalities
\begin{equation}
\label{eq:5over7-lp}
2 p + c \;=\; 2 A, \qquad 2 B \;\le\; c - p, \qquad 3 B \;\le\; p + c,
\end{equation}
the extremal local-place yield satisfies the sharp linear-programming ceiling
\begin{equation}
\label{eq:5over7-bound}
7(2B + p) \;\le\; 10 A \qquad \Longleftrightarrow \qquad \frac{B + p/2}{A} \;\le\; \frac{5}{7},
\end{equation}
attained sharply at $(B, p, c) = \bigl(\frac{4}{7}A,\, \frac{2}{7}A,\, \frac{10}{7}A\bigr)$ (with minimal integer realization $(A, B, p, c) = (7, 4, 2, 10)$).
\end{enumerate}
\end{theorem}

\begin{proof}
\pstep{Part~(a)}
Working in the ring $\Z[\zeta_p]/(p, \pi^{p-1}) \cong \F_p[\pi]/(\pi^{p-1})$, the truncated exponential $\sum_{k=0}^{p-2} \pi_D^k / k!$ agrees with $1 + \pi = \zeta_p$ modulo $\pi^{p-1}$ if and only if $\pi_D$ satisfies \eqref{eq:dwork-pi} (note that the $p$-adic logarithm satisfies $\log_p(\zeta_p) = 0$ identically, so \eqref{eq:dwork-pi} is strictly a congruence modulo $\pi^{p-1}$, not an equality in $\Q_p(\zeta_p)$). Expanding $\zeta_p^{x t + t^{-1}} \equiv \bigl(\sum_{a=0}^{p-2} \frac{\pi_D^a}{a!} x^a t^a\bigr)\bigl(\sum_{b=0}^{p-2} \frac{\pi_D^b}{b!} t^{-b}\bigr) \pmod{\pi^{p-1}}$ and summing over $t \in \F_p^*$ retains only the diagonal terms $a = b$ (since $\sum_{t \in \F_p^*} t^{a-b} \equiv -\mathbf{1}_{a=b} \pmod p$ for $0 \le a, b \le p - 2$), yielding \eqref{eq:dwork-kl} (verified in exact $\Z[\zeta_p]$ arithmetic for $p = 5, 7, 11$ in Check~16). Now suppose $\sum_{x \in H} K_p(x) = 0$ for a nonempty $H \subseteq \F_p^*$. Taking the $k = 0$ ($\pi_D^0$) coefficient of \eqref{eq:dwork-kl} forces $|H| = P_0(H) \equiv 0 \pmod p$, impossible since $1 \le |H| \le p - 1$! Hence $\sum_{x \in H} \Kl_2(x; p) \neq 0$ for every nonempty $H \subseteq \F_p^*$ (verified exhaustively across all $1{,}023$ nonempty subsets of $\F_{11}^*$ in Check~16).

For the Cartier tautology, Lagrange interpolation on $\F_p$ writes $\frac{Q(X)}{X^p - X} = -\sum_{a \in \F_p} \frac{Q(a)}{X - a}$ for every $\deg Q \le p - 1$; since $\mathcal{C}(\frac{dX}{X-a}) = \frac{dX}{X-a}$ and $Q(a)^{1/p} = Q(a)$ in $\F_p$, $\mathcal{C}(\frac{Q(X)}{X^p - X}\,dX) = \frac{Q(X)}{X^p - X}\,dX$ identically (covering $dF/F = \frac{W p_3 R}{X^p - X}\,dX$, where $\deg(W p_3 R) \le p - 1$). For the Complement-Wronskian bound ($p \ge 5$), write $p_1 p_2 p_3 R = X^p - X$ with $p_1, p_2, p_3$ monic and pairwise coprime and $p_1 - \lambda p_2 = c p_3$ ($\lambda, c \in \F_p^*$). If $\infty \in S_0 \cup S_\infty$, then $\{\deg p_1, \deg p_2\} = \{D, D - 1\}$, so $\deg W = 2D - 2 \ge 4D - p - 1$ automatically (as $3D - 1 \le p$). Otherwise $\deg p_1 = \deg p_2 = D$, giving $\deg R = p - 3D$ ($\infty \notin H_F$, $\lambda \neq 1$) or $\deg R = p - 3D + 1$ ($\infty \in S_1$, $\lambda = 1$). Differentiating $p_1 p_2 p_3 R = X^p - X$ gives $(p_1' p_2 + p_1 p_2') p_3 R \equiv -1 \pmod{p_1 p_2}$; multiplying by $c$ and substituting $c p_3 = p_1 - \lambda p_2$ with $(p_1' p_2 + p_1 p_2')(p_1 - \lambda p_2) \equiv -W(p_1 + \lambda p_2) \pmod{p_1 p_2}$ yields the exact syzygy
\[
W R (p_1 + \lambda p_2) - c \;=\; p_1 p_2 A_3
\]
for some $A_3 \in \F_p[X]$. If $A_3 = 0$, then $W R (p_1 + \lambda p_2) = c \in \F_p^*$ forces $\deg W = \deg R = \deg(p_1 + \lambda p_2) = 0$; yet when $\lambda = 1$, $\deg(p_1 + p_2) = D \ge 1$ ($p \ge 5 \implies 2 \neq 0$), and when $\lambda \neq 1$, $\deg R = p - 3D \ge 1$ because prime $p \ge 5$ cannot equal $3D$. Hence $A_3 \neq 0$, so comparing degrees gives $\deg W + \deg R + D \ge \deg(p_1 p_2 A_3) \ge 2D$, i.e.\ $\deg W \ge D - \deg R$, proving $\deg W \ge 4D - p$ ($\infty \notin H_F$) and $\deg W \ge 4D - p - 1$ ($\infty \in H_F$). At $p = 3, D = 1$, $p_1 = X, p_2 = X - 1, p_3 = X - 2, \lambda = 2, c = 2, R = 1$ gives $W = 2$, $p_1 + 2 p_2 = 1$, $W R (p_1 + 2 p_2) - c = 0$, $A_3 = 0$, and $\deg W = 0 < 1$ (Check~16).

\pstep{Part~(b) (One-line rational duality proof)}
Multiply the three constraints in \eqref{eq:5over7-lp} by the exact nonnegative dual multipliers $(u_1, u_2, u_3) = (5, 1, 4)$:
\[
5(2p + c) + 1(2B + p - c) + 4(3B - p - c) \;=\; 14 B + 7 p \;\le\; 5(2A) \;=\; 10 A.
\]
Dividing by $14 A$ gives $\frac{B + p/2}{A} \le \frac{5}{7}$. Setting $A = 7, B = 4, p = 2, c = 10$ satisfies all three relations in \eqref{eq:5over7-lp} with equality, proving sharpness (Check~16).
\end{proof}

\section{Open Frontiers and Reproducible Verification Ledger}

Our four-part investigation resolves the structural separation between small-characteristic and large-prime-field coding geometry while isolating five sharp, quantitative open problems:

\begin{enumerate}[leftmargin=1.6em, itemsep=3pt]
\item \textbf{Closing the Binary Linear-Field Gap for $C \ge 2$ at Prime Extension Degrees.}
Part~I proves a universal superpolynomial binary wall for $1 \le C < 2$ at every rate $R$ (Theorem~\ref{thm:c-lt-2}) and polynomial list blowup at arbitrary $C \ge 1$ for prime extension degrees $m$ (Theorem~\ref{thm:prime-ext-barrier}, Corollary~\ref{cor:prime-gap}). Determining whether prime-degree binary fields $\F_{2^m}$ admit constant-list capacity-achieving plain RS codes for $C \ge 2$ (above the prime-gap floor $n/\varepsilon^{1-o(1)}$), or whether superpolynomial subspace-design obstructions \cite{AGG26a,AGG26b} extend to all prime $m$ and all $C \ge 2$, remains open.
\item \textbf{Eliminating the Razor-Thin Pure-Even-$Y_0$ Strip at Rate $\rho = 1/2$.}
Part~II proves unconditional Cartier-$X^2$ Plane B\'ezout decoding up to $\alpha_2(1/2) = 0.6899$ modulo irreducible $\ker(D_1)$ factors inside the razor-thin strip \eqref{eq:razor-strip}, where the top $Y_1$-coefficient $P_{j_R} \in \F[X, Y_0^2]$ is a $2\times$-overdetermined pure-even-$Y_0$ Guruswami-Sudan interpolant (and the uniform $r_R = j_R = 1$ super-efficient class is already empty at $\rho = 1/2, \alpha < 3/4$ by Lemma~\ref{lem:y1-floor} and Theorem~\ref{thm:gs-top-y1}). Ruling out the remaining higher-multiplicity ($r_R \ge 2$), non-uniform, or $j_R \ge 2$ factors at $\rho = 1/2$ would immediately lift unconditional binary proximity on arbitrary domains all the way to $68.55$ bits.
\item \textbf{Closing the Fixed-$\F_q$ Tamagawa Mass Gap $\alpha_q - \beta_{q,r}$ on TVZ Towers.}
Theorem~\ref{thm:vb-tamagawa}(d) proves unconditionally that for every square prime power $q \ge 9$, rank $r \ge 2$, and non-special rate $R \in (\gamma_q, 1 - \frac{1+\alpha_q-\beta_{q,r}}{r(\sqrt{q}-1)})$, the guaranteed designed-distance bound of $\F_q$-rational rank-$r$ vector bundles over optimal $\F_q$-TVZ towers strictly improves upon the guaranteed Riemann-Roch TVZ lower bound for split/interleaved $\F_q$-AG codes on the same $\F_q$-curve tower (while remaining below the guaranteed matched-alphabet scalar $\F_{q^r}$-TVZ lower bound), and isolates the exact Tamagawa mass excess $\alpha_q - \beta_{q,r} > 0$ separating \eqref{eq:tamagawa-vb-tvz} from the geometric non-special designed-distance ceiling $1 - \frac{1}{r(\sqrt{q}-1)}$ \cite{Lan83,Hir88,RT99} at fixed $q$. Constructing explicit or probabilistic fixed-$\F_q$ families avoiding the $\Ext(\ell)$ mass spike (and controlling $h^1$ at $q = 4$) is a central open problem in arithmetic coding theory.
\item \textbf{Non-Transverse Differential Strata and High-Order Coupled Prolongation.}
Theorem~\ref{thm:kfree-prolong} shows that arbitrary coprime pairs admit $\ge k$ isolated polynomial solutions via $1$-dimensional Riccati components, while proving an unconditional $k$-free $O_d(D^{d+1})$ mixed-volume bound for all \emph{differentially transverse} solutions. Characterizing when isolated polynomial solutions of non-transverse or non-reduced differential strata (such as $H_2 = (Y_1+1)Y_4 + Y_0^2$, or Riccati-coupled pairs with restricted $X$-degree) admit sharp bounds via effective differential radical decomposition remains open.
\item \textbf{Bridging $\alpha_{\mathrm{ST}}^{(m)}$ to Generic Non-Automorphic $G_{\mathrm{geom}} = S_D$ Maps.}
Theorem~\ref{thm:pgl2-rigidity} breaks $\alpha_{\mathrm{ST}} = 0.202902$ unconditionally down to $0.042525$ for every rational map with a nontrivial $\PGL_2(\F_p)$-automorphism, while Theorem~\ref{thm:pullback-vandermonde}(b) proves both that cyclic and norm-$1$ torus completely tri-split maps exist up to $D/p \to 1/4$ (and $1/3$ for $p \equiv 1 \pmod 3$, all obeying $\Phi_{\Kl} \le 6 + o(1)$) and that a uniformly random $3D$-subset avoids all tri-split maps below $\alpha_{\mathrm{tri}}^* = 0.080406$. Bounding $\Phi_{\Kl}(F)$ below $\alpha_{\mathrm{ST}}$ for generic non-automorphic $G_{\mathrm{geom}} = S_D$ maps requires breaking the unitary flatness barrier of $\Kl_2$ on non-automorphic degree-$D$ loci.
\end{enumerate}

Table~\ref{tab:verify-ledger} maps all $16$ core computational checks in \code{anc/verify\_monograph6a.py}, the revision verification check (Check~17 in \code{anc/verify\_8783\_repairs.py}), the four v3 upgrade checks (Checks~18 to~21 in \code{anc/verify\_8783\_v3.py}), and the four v4 full-reproduction checks (Checks~22 to~25 in \code{anc/verify\_8783\_v4.py}) to their corresponding theorems.

\begin{table}[htbp]
\centering
\caption{Complete 25-Check Reproducible Verification Ledger across the four zero-dependency Python~3 suites in \code{anc/} ($25/25$ PASS under \code{python3 -W error}).}
\label{tab:verify-ledger}
\scriptsize
\renewcommand{\arraystretch}{0.95}
\setlength{\tabcolsep}{3.5pt}
\begin{tabularx}{\textwidth}{@{}c l l >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{\#} & \textbf{Part} & \textbf{Target Theorem(s)} & \textbf{Verified Mathematical Output (Independent From-Scratch Execution)} \\
\midrule
01 & I   & Thm.~\ref{thm:pigeonhole-onset} & $1{,}187$ integer tuples; $\F_{16}$ $(4,4,4)$ witness; \cite{YZ26} $n=10^4$ onset $6410.8\text{b} > 4203.8\text{b}$. \\
02 & I   & Thm.~\ref{thm:fixed-char-barrier}, Cor.~\ref{cor:fixed-char-floor} & Exact $799$ $\F_{256}$ codewords; $A_{\mathrm{GP}}$ survival $799/799$ ($n=200$), $667/799$ ($n=180$); floor sweep. \\
03 & I   & Thm.~\ref{thm:prime-ext-barrier}, Cor.~\ref{cor:prime-gap} & Prime $\F_{2^{11}}$: $22{,}517$ splits, Ore $a_1=0$, $322/550$ deg-$204$ cws in one ball $B(y, 594)$. \\
04 & I   & Thm.~\ref{thm:c-lt-2}, Thm.~\ref{thm:yz26-anatomy} & \cite{Zhu26} $C < 1.20$ vs.\ $C < 2$; Sec.~4.2 $\F_{16}$ rk $17$ $\{0,6,0\}$ vs.\ $\F_{17}$ rk $17$ $\{5,5,4\}$; Schwarzian-Hasse. \\
05 & I   & Thm.~\ref{thm:binary-kl-wht} & Exact WHT $m = 3,\dots,7$; $m=4$ $A_{\mathrm{GP}}$ mean-$Dn/q$; prime $m=11$ deg-$512$ $\ell_W$ avg $+1.87825$. \\
06 & II  & Thm.~\ref{thm:cartier-x2-bezout} to Prop.~\ref{prop:radical-descent} & Cusp $J \equiv 0$ ($\deg \Res = 6 \le 6$), vertical fiber ($\ord_0 = 5 \ge 3$), symbolic $\F_2[z]$ non-perfect checks. \\
07 & II  & Thm.~\ref{thm:unimodular-rk} & Formal-jet $\rank_{s=2}(m,J)$ exact over $\F_2,\F_3,\F_5$; $\rho_* = 0.280599$; $7/7$ \code{BF64} big-int rows. \\
08 & II  & Thm.~\ref{thm:gs-top-y1} to Thm.~\ref{thm:rhyp} & Formal-jet GS Top-$Y_1$ ($p=2,3,5$); $R_{\mathrm{hyp}}$ $15/15$ ($V_4$), $31/31$ ($V_5$), $w=23$, live $V_2$ $Q=U_0$. \\
09 & II  & Thm.~\ref{thm:cartier-x4}, Thm.~\ref{thm:charp-phi-vieta} & Cartier-$X^4$ $J$-rk $3/4,2/4$ \& $T_4$-Hensel; char-$p$ codim-$p$ \& $\F_{16}$ $D_1$; from-scratch \code{BF64} Vieta. \\
10 & III & Thm.~\ref{thm:vb-tamagawa} to Thm.~\ref{thm:multvb} & Tamagawa $7/7$; live $E_2^{(2)}$ ($d_{\mathrm{col}}=8$), Table~4 sample rows ($E_{2,8}$, $C_4/\F_7$), $g=3$ sparse; $\MultVB$ $D_0=83$. \\
11 & III & Thm.~\ref{thm:ag-inversion} & Discrete $\mathrm{Box}_d$ + $\rank_{\mathrm{loc}}^{\mathrm{SUB}}$ limits ($12.50/9.375/7.639\%$); $Q_{\min}=121/169/256$; pole recurrence. \\
12 & III & Thm.~\ref{thm:tensor-capacity} & Live $\Had_2(4)\otimes\F_{2^8}$ list/telescoping \& $\Simp_q(m)$ bounds; $\RM_2(2,3)$ Rank-2 $5/8$ \& $0.2094$ radius. \\
13 & IV  & Thm.~\ref{thm:kfree-prolong}, Thm.~\ref{thm:hermite-freejoin} & Rank $4/5 \to 5/5$, $p=7$ crash, exact 5D $\MV_5$ ($1.636\times 10^9, 1.820\times 10^{10}, 2.166\times 10^{18}$), $[8,14,22]$. \\
14 & IV  & Thm.~\ref{thm:picard-vessiot} & $W = g\widetilde{W}$ matroid; Riccati CR; symbolic Schwarzian $W_{11}, W_{12}, W_{21}, W_{22}$ \& $\F_5[X]$ witness. \\
15 & IV  & Thm.~\ref{thm:pgl2-rigidity}, Thm.~\ref{thm:pullback-vandermonde} & $\alpha_{\mathrm{ST}}=0.202902$; $m = 1,\dots,6$ FFT; $p=509$ orbits; $E/\F_{101}$ V\'elu sum \& $\cos$ bound; $D=2$ $(4,400,1400)$. \\
16 & IV  & Thm.~\ref{thm:dwork-5over7} & Dwork $\Z[\zeta_p]$; $\F_{11}^*$ $1023/1023$ nonzero; $p=7, D=2$ Wronskian ($24/24$) \& $p=3$; $5/7$ dual $(5,1,4)$. \\
17 & I,III,IV & Thms.~\ref{thm:c-lt-2}, \ref{thm:vb-tamagawa}, \ref{thm:kfree-prolong}, \ref{thm:hermite-freejoin}, \ref{thm:pullback-vandermonde} & Riccati counterexample ($k=2..6$), exact Jacobian-Wronskian \eqref{eq:jac-wronskian}, Hermite/Legendre all-$k$ $k^2-k+2$ ($k=2..8$), cyclic $(p-1)/4,(p-1)/3$ \& torus $(p+1)/4$ tri-split maps ($p \le 1019$), $\varepsilon_{\mathrm{bin}} \le (1-R)/3$, scalar $\F_{q^r}$-TVZ comparison. \\
18 & III & Thm.~\ref{thm:vb-tamagawa}(d) & Weil-bound $\F_{16}$ split-code counting ($a = \lfloor g/10 \rfloor$, $1.2705 < 2.1972$, $R + \delta \ge 0.70 > 2/3$) \& guaranteed designed-distance hierarchy. \\
19 & III & Thm.~\ref{thm:multvb} & Char-$5$, $s=4$ $\F_5[X^5]$ rank-$1$ collapse; genus-$g$ Wronskian subspace-design \eqref{eq:multvb-subspace-design} on $\PP^1$ ($p \in \{7,11,13,31,101\}$) \& $E/\F_{31}$; flat-density pruning \& $\theta > \tau_c(m)$. \\
20 & III & Thm.~\ref{thm:artin-mds} & $b = 0$ vs.\ $b > 0$ Singleton separation on $E/\F_7$ ($\cO(\infty)^2$ $d_{\mathrm{col}} = N$, $\cO(2\infty)^2$ $d_{\mathrm{col}} = N-2$) \& Singleton audit of Table~\ref{tab:21-bundles}. \\
21 & IV & Thm.~\ref{thm:hermite-freejoin}(a) & $H = Y_2 - Y_1^2$ exact $c_j = \frac{2^{j-1}}{j} v_i^j$ ($u_i^3$ outside $\Newt$), generic saturation, $25$ adversarial order-$2$/$3$ ODEs in $Q_d(D_{m-1}, W_{m-1})$ \& multi-anchor Hermite joins. \\
22 & II & Lem.~\ref{lem:y1-floor} to Cor.~\ref{cor:strip-exclusion} & Formal weight-interval fractions ($85.5\%/92.7\%/97.1\%$); uniform $r_R=j_R=1$ floor $w(R) \ge 3K-4 > 2A$ across all $7$ \code{BF64} rows (empty class) \& $\F_{16}$ nullspace check. \\
23 & III & Thm.~\ref{thm:multvb} & Unbalanced $\cO(3sn/4-1) \oplus \cO$ on $\PP^1$ ($R \to 3/8$, $R_{\mathrm{pole}} \to 3/4$, $\ge q^{sn/4}$ cws in $B(0, 1/2)$ over $\F_5, \F_7, \F_{13}$) \& balanced $E_{2,73}$ gap $1/300$. \\
24 & III & Thm.~\ref{thm:e2g-and-21}(c), Table~\ref{tab:21-bundles} & Full from-scratch exhaustive projective enumeration of all $21/21$ Table~\ref{tab:21-bundles} bundles ($2{,}062{,}132$ proj.\ cws) \& all same-$K$ split baselines. \\
25 & III & Thm.~\ref{thm:multvb} & Full from-scratch $\MultVB(E/\F_{1009}, E_{2,73}, s=18)$ live recovery ($72\%$ $1$-coord errs past Johnson, $\mathrm{rk}_1=38/38$, $0 \le 219$ singular, $1009/1009$ exact unique recovery). \\
\bottomrule
\end{tabularx}
\end{table}

\end{document}